\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=25mm]{geometry}
\ifdefined\UseLegacyTextSymbols\UseLegacyTextSymbols\fi
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace,enumitem,xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\newcommand{\FlohrChecksURL}{https://github.com/Doctorfm98/Flohr-in-Algebras-Type-A/blob/fea748ee852b2600b727399844f3c950222ee209/Flohr-certificates-v2.zip}
\newcommand{\FlohrChecksArchive}{%
  \href{\FlohrChecksURL}{\texttt{Flohr-certificates-v2.zip}}}
\allowdisplaybreaks
\hypersetup{bookmarksdepth=3,pdftitle={Flohr Algebras of type A I: Construction and representation theory},pdfauthor={David E. Evans and Andrew Riesen}}
\makeatletter
\newcommand{\equationalias}[2]{\AtEndDocument{%
  \ifcsdef{r@#2}{\begingroup
    \csletcs{series@alias@value}{r@#2}%
    \immediate\write\@auxout{\string\newlabel{#1}{\unexpanded\expandafter{\series@alias@value}}}%
  \endgroup}{}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{tracelemma}{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FPdim}{\operatorname{FPdim}}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\rib}{\mathrm{rib}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}

\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\tC}{\widetilde{\mathcal C}}
\newcommand{\one}{\mathbf 1}
\newcommand{\W}{\mathcal W}

\newcommand{\id}{\operatorname{id}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Hilb}{\operatorname{Hilb}}

\newcommand{\src}[1]{\texttt{\detokenize{#1}}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\setlist[enumerate]{itemsep=3pt,topsep=5pt,parsep=0pt}
\title{\LARGE Flohr Algebras of type $A$~I:\\[1pt]
       Construction and representation theory}
\author{David E. Evans \and Andrew Riesen}
\date{16 December 2026}

\begin{document}
\maketitle
\begin{abstract}
For integers $N\ge2$ and
$k\ge3$, we construct a strongly rational vertex operator algebra
$V_{N,k}$ as a diagonal extension of the principal $W$-algebra of
$\mathfrak{sl}_N$. For $N=2$ we recover the diagonal Virasoro construction
for Flohr's $\mathcal W(2,8\ell)$, where $\ell=(k-2)/4$.
We embed $V_{N,k}$ conformally into the shifted lattice vertex
algebra of $\sqrt{k-2}\,A_{N-1}$. We classify the simple $V_{N,k}$-modules,
determine their characters and modular matrices, and give the
branching rules for the lattice inclusion. The classification uses
traces with principal $W$-algebra insertions to distinguish modules
with the same ordinary character. We also prove integrality of the
Verlinde coefficients directly from the modular data.
\end{abstract}

\tableofcontents

\section{Introduction}\label{main:A1}
\label{sec:intro}

The vacuum character of Flohr's $\mathcal W(2,8\ell)$ at central charge $1-24\ell$ can be written as a
sum of irreducible Virasoro characters. Its product with the Dedekind
eta function is a difference of two theta series. There is a natural way to generalize both
descriptions. The Virasoro algebra is the principal $W$-algebra of
$\mathfrak{sl}_2$, and the two terms of the difference correspond
to the two elements of its Weyl group. In type $A_{N-1}$ we are
thus led to a diagonal sum of principal $W$-algebra modules and an
alternating sum of theta series indexed by $S_N$.

Our aim in this series is to construct the vertex operator algebras
suggested by these sums and to determine their representation categories. Denote the proposed extension in type $A_{N-1}$ by $V_{N,k}$. A common starting point for the three papers is the conformal inclusion
\[
              V_{N,k}\ \subset\ V_{\sqrt{k-2}\,A_{N-1}},
              \qquad N\ge2,\quad k\ge3 ,
\]
where $V_L$ denotes the vertex algebra of an even lattice $L$. On the right we shift the conformal structure so that the lattice energies match the lowest weights on the diagonal.

In this paper we construct $V_{N,k}$ and the inclusion, prove strong
rationality and classify the simple modules. Restriction makes the lattice algebra an algebra object in the representation category of $V_{N,k}$. We call the category of all right modules over this object the \emph{lattice boundary}. In Part~II \cite{PartII} we determine its tensor structure. Its Drinfeld centre recovers the ribbon category of $V_{N,k}$ up to a pointed factor coming from the lattice modules. In Part~III \cite{PartIII} we ask when the representation category of
$V_{N,k}$ is itself a Drinfeld centre, and study extensions,
orbifolds and boundary conditions.

Two features of the classification are already apparent for
$V_{3,4}$ (Section~\ref{extra:branching}). Only $15$ of its $54$ simple modules occur on restricting
lattice modules. Even among these $15$ there are distinct modules
with the same ordinary character. We shall see how the action of the
principal $W$-algebra separates these modules and how its trace
functions account for the other $39$.

\subsection{From the Virasoro algebra to type \texorpdfstring{$A$}{A}}\label{sec:voa}

Put $M=k-2$. In the diagonal construction of
the first author \cite{EvansFlohr} the Virasoro decomposition is
\[
 V_{2,k}=\bigoplus_{j\ge0}
          L^{\mathrm{Vir}}\bigl(1-6M,Mj(j+1)\bigr),
\]
where $L^{\mathrm{Vir}}(c,h)$ is the simple Virasoro module of
central charge $c$ and lowest weight $h$. The construction was
motivated by the $S$-fold theories of Gang and Kim \cite{GangKim}
and the boundary characters of Gang, Kim and Lee \cite{GangKimLee}.
The theta functions occur in Flohr's work on two-generator
$\mathcal W$-algebras \cite{Flohr}. We treated odd and even $M$
in \cite{ERodd,EReven}, respectively. Our first examples were the embeddings for
$(N,k)=(3,3)$ and $(3,4)$.
Theorem~\ref{thm:cutinduction} gives the construction
in both cases and in general.

We realize the root lattice $Q=A_{N-1}$ as the integer vectors of sum zero in $\R^N$. Let $P=Q^*$ be the weight lattice and $P^+$ its dominant cone for the simple roots $\alpha_i=e_i-e_{i+1}$, where $e_i$ are the coordinate vectors. Normalize roots to have squared length
two. Write $\rho$ for the Weyl vector and $W=S_N$ for the Weyl
group. There is a unique real $t>1$ such that
\[
                         t+t^{-1}=k .
\]
Write $W^\Psi(\mathfrak{sl}_N)$ for the principal $W$-algebra at shifted level $\Psi=t$. In affine-level notation the same algebra is $\W^\kappa(\mathfrak{sl}_N)$, $\kappa=t-N$. Its completely degenerate simple modules $L(\lambda,\mu)$ have two labels $\lambda,\mu\in P^+$ \cite{AF,CDNaxis}. To extend the rank-one sum we take equal labels in $Q$ and put
\begin{equation}\label{eq:V}
             V_{N,k}=\bigoplus_{\lambda\in P^+\cap Q}
                         L(\lambda,\lambda).
\end{equation}
For $N=2$ the dominant weights in the root lattice are $j\alpha$,
$j\ge0$, for the positive root $\alpha$. The diagonal label
$(j\alpha,j\alpha)$ gives exactly the $j$th summand above.

The lowest conformal weight of $L(\lambda,\mu)$ is
\begin{equation}\label{eq:hlm}
 h_{\lambda,\mu}
 =\frac{|\lambda+\rho-\Psi(\mu+\rho)|^2-(\Psi-1)^2|\rho|^2}{2\Psi}.
\end{equation}
Since $(\Psi-1)^2/\Psi=M$ and $(\rho,\rho)=N(N^2-1)/12$, the
central charge and diagonal weights are
\begin{equation}\label{eq:c}
 c_{N,k}=(N-1)-12M(\rho,\rho)=(N-1)\bigl(1-MN(N+1)\bigr),
 \qquad h_{\lambda,\lambda}=\frac M2(\lambda,\lambda+2\rho).
\end{equation}
Thus the diagonal conformal weights in \eqref{eq:V} are integers
even though the principal algebra is at irrational level.
The relation $t=k-t^{-1}$ has a second consequence. On restricting
$\lambda$ to the root lattice, the two tensor subcategories generated
by $L(\lambda,0)$ and $L(0,\lambda)$ are braid-reversingly
equivalent. Pairing their intertwining operators gives the
multiplication on \eqref{eq:V}.

\begin{theorem}[The canonical diagonal extension]\label{thm:existence}
For every $N\ge2$ and $k\ge3$ the space \eqref{eq:V} carries a simple vertex operator algebra structure of CFT type extending $W^\Psi(\mathfrak{sl}_N)$ with the same conformal vector.  It is self-contragredient, its weight-one space is zero, and it is generated by $W^\Psi(\mathfrak{sl}_N)$ together with the lowest-weight vector of $L(\theta,\theta)$, $\theta$ the highest root, of conformal weight $h_{\theta,\theta}=NM$.
For $N=3$ every simple conformal extension with this principal-module decomposition is isomorphic to $V_{3,k}$ by an isomorphism acting identically on the principal algebra.
\end{theorem}

The other cosets of the root lattice give the first examples of
simple modules. Write $\cR=\Rep(V_{N,k})$ for the category of grading-restricted generalized modules. We use $\boxtimes$ for fusion, with a subscript when the algebra is not clear from the factors. The first fundamental
weight identifies $P/Q$ with $\Z/N$. Write $\omega_i$ for the fundamental weights and set $\omega_0=0$. Thus $\omega_a$ represents $a$ for $0\le a<N$ and is minuscule for $a\ne0$. We use $a+Q$ as shorthand for $\omega_a+Q$.
Put
\begin{equation}\label{eq:Ma}
 M_a=\bigoplus_{\lambda\in P^+\cap(a+Q)}L(\lambda,\lambda).
\end{equation}
Thus $M_0=V_{N,k}$.

\begin{theorem}[The completely degenerate simple modules]\label{thm:KL}
The simple $V_{N,k}$-modules which are direct sums of completely degenerate $W^\Psi(\mathfrak{sl}_N)$-modules are exactly the $M_a$, $a\in P/Q\cong\Z/N$.  They satisfy $M_a\boxtimes M_b\cong M_{a+b}$, have lowest conformal weights
\begin{equation}\label{eq:ha}
 h_a=\frac M2(\omega_a,\omega_a+2\rho)=\frac{M\,a(N-a)(N+1)}{2N},
\end{equation}
and mutual monodromy $\exp(-2\pi iMab/N)$.  They form a pointed braided subcategory $\mathcal J\subset\cR$ with group $\Z/N$, whose M\"uger radical is the subgroup $\ker(M\colon\Z/N\to\Z/N)$ of order $d=\gcd(M,N)$.
\end{theorem}

\subsection{The lattice realization and strong rationality}

The diagonal weight in \eqref{eq:c} has a second interpretation.
Write $r=N-1$ and let $U_{M,r}$ be the lattice vertex algebra
of $\sqrt M\,Q$. For the ordinary lattice grading the energy of $e^p$ is $\|p\|^2/2$. To obtain also the linear term in \eqref{eq:c} we use the Hamiltonian
\[
             L_0=L_0^{\rm lat}-(\sqrt M\,\rho)(0).
\]
Here $v(0)$ acts on the momentum-$p$ Fock space by $(v,p)$. For a dominant $\lambda\in Q$ the exponential $e^{-\sqrt M\lambda}$ then has weight
\[
             \frac M2(\lambda,\lambda)+M(\rho,\lambda)
                    =h_{\lambda,\lambda}.
\]
We realize the lowest vector of each summand of \eqref{eq:V} by this
exponential together with terms of higher root charge. We measure charge in units of $\sqrt M$ and order it by the cone $Q_+=\sum_i\Z_{\ge0}\alpha_i$. The coefficient of the displayed exponential is one. This normalization and the choice of the rank-one realization along each simple root are part of the marking in Theorem~\ref{thm:cutinduction}.

The construction in Section~\ref{main:A2} proceeds by induction on
$N$. The ordered Miura map realizes the principal generators as differential polynomials in the Cartan free bosons. To this charge-zero realization we add terms of strictly positive root charge. We call such a
map \emph{triangular}. A \emph{cut} retains the charges with zero
coefficient at a chosen simple root. It separates the ordered Miura
product into two shorter intervals, so that on the cut the fields
are already known by induction. We compare the actions on common
cuts, lift the diagonal summands through successive charges and
identify the resulting multiplication with that of
Theorem~\ref{thm:existence}.

The lattice inclusion gives modules by restriction. Before decomposing them we need semisimplicity. To prove strong rationality in Section~\ref{main:A3} we first
use the diagonal multiplication to prove $C_2$-cofiniteness and
obtain a finite ribbon category (Theorem~\ref{cfin:thm:main}).
To prove semisimplicity we split the projective cover of the vacuum
using the lattice inclusion and the modular transformation of
one-point functions (Theorem~\ref{thm:marked-rational}). In
particular, this proof precedes the classification of simple modules.

\subsection{Characters and simple modules}

The two theta functions in the rank-one vacuum character correspond
to the two elements of the Weyl group of $A_1$. In general, for
$w\in W$, put
\[
 K_w=k-w-w^{-1},\qquad
 \Theta_w(X;\tau)=\sum_{x\in X}q^{(x,K_wx)/2},\qquad q=e^{2\pi i\tau},
\]
where $X$ is a coset of $Q$ in $Q\otimes\R$. With $\eta$ the Dedekind eta function and $\ch Y=\operatorname{tr}_Y q^{L_0-c_{N,k}/24}$ for a module $Y$, the diagonal decomposition gives
\[
 \ch V_{N,k}(\tau)=
   \frac{1}{|W|\,\eta(\tau)^r}
        \sum_{w\in W}\sgn(w)\,\Theta_w(\rho+Q;\tau)
 \qquad\text{(Proposition~\ref{prop:character}).}
\]
For $N=2$ the two forms are given by $K_1=M$ and $K_{-1}=M+4$.
For general $N$ the dual quotient of the lattice with form
$(x,K_wy)$ is
\[
                          D_w=K_w^{-1}P/Q.
\]
The quadratic forms $x+Q\mapsto (x,K_wx)/2\pmod{1}$ give Fourier
blocks for the modular matrices. Resolving the shared states by
stabilizer characters extends the grafting construction of Evans and
Gannon \cite{EG11,EG23}; see Section~\ref{main:A4}. The corresponding
fusion formula combines signed group convolutions with local
Hecke-algebra terms (Theorem~\ref{thm:graftprod}).

On $\bigoplus_{w\in W}\C[D_w]$ the action $u\cdot(w,X)=(uwu^{-1},uX)$ permutes the standard basis and commutes with the modular transformations. Orbit sums give a basis of the invariant subspace. Its dimension equals the number of simple modules,
\[
       \bigl|\Irr(V_{N,k})\bigr|=
       \sum_{[w]\subset W}\bigl|C_W(w)\backslash D_w\bigr|,
\]
where the sum is over conjugacy classes and $C_W(w)$ is the
centralizer of $w$.

The individual simple modules correspond to a different basis of
the invariant space. Their labels can be described in terms of
periodic points. For $a\in\Z/N$ consider the map
\[
        (u,v)\longmapsto (v,kv-u+a/N)
                    \quad\text{on }(\R/\Z)^2 .
\]
A label consists of $a$, an invariant multiset of $N$ points whose two coordinate sums vanish, and a partition of $m$ for each cycle whose points each occur $m$ times (Definition~\ref{def:labels}). The partitions index
irreducible characters of the corresponding symmetric groups.
For $a=0$ the linear map is conjugate over $\Z$ to $\phi=\left(\begin{smallmatrix}M+1&1\\M&1\end{smallmatrix}\right)$ of trace $k$, the monodromy of the $S$-fold $T[SU(N)]/SU(N)_k$ in the convention of \cite{GangKim}. Theorem~\ref{thm:zeta} relates the label count to the periodic points of $\phi$.

Passing from a label to its ordinary character can lose information.
For example, by Proposition~\ref{prop:character} the cosets in the theta sums for $M_a$ and $M_{-a}$ are $\rho+\omega_a+Q$ and $\rho+\omega_{-a}+Q$. These cosets are opposite since $2\rho\in Q$. The functions $\Theta_w$ are
even in the coset, so $\ch M_a=\ch M_{-a}$, although the two modules
are distinct whenever $2a\ne0$ in $P/Q$.

For $V_{3,4}$ the minuscule representatives $\omega_1,\omega_2$ minimize the diagonal weight in their respective cosets. The lowest spaces of $M_1$ and $M_2$ are therefore lines of
conformal weight $8/3$. Their principal highest weights are
represented, up to a common nonzero scalar, by
\[
 \rho+\omega_1=\tfrac13(5,-1,-4),\qquad
 \rho+\omega_2=\tfrac13(4,1,-5).
\]
In these trace-zero coordinates the Weyl group permutes the entries. The invariant $\sum_i x_i^2$ takes the same value on both triples.
The cubic invariant $\sum_i x_i^3$ takes the values $20/9$ and
$-20/9$. Under the Harish--Chandra description of the principal
Zhu algebra, this invariant distinguishes the two lowest spaces.

This example suggests retaining the one-point functions
\[
       \operatorname{tr}_X\!\left(o(v)q^{L_0-c_{N,k}/24}\right),
       \qquad o(v)=v_{\mathrm{wt}(v)-1},
\]
where $X$ is a simple $V_{N,k}$-module and $v$ ranges over homogeneous
vectors of the principal algebra. In Section~\ref{main:A5} we prove
that these traces distinguish the simple modules and account for
every label exactly once. This determines the individual characters
and the labelled matrices $S,T$ (Theorem~\ref{cont:h4:thm:recognition}).
The least conformal weight is $-M(\rho,\rho)/2$. A unique simple
module attains it, with a one-dimensional lowest space
(Theorem~\ref{cont:h4:thm:min}). Thus the effective central charge
is $N-1$.

\subsection{Lattice branching and the companion papers}

For $\delta\in P/MQ$ put $U_\delta=V_{\sqrt M Q+\delta/\sqrt M}$. These are the simple lattice modules. Write $H_\delta$ for the stabilizer of $\delta$ in $W$. Its irreducible representations label distinct simple $V_{N,k}$-modules $X_{\delta,\pi}$ over the orbit of $\rho-\delta/M+Q$ in $D_e$, where $e$ is the identity. The branching rule of Section~\ref{main:A6} is
\[
 U_\delta\big|_{V_{N,k}}\cong
      \bigoplus_{\pi\in\Irr H_\delta}(\dim\pi)\,X_{\delta,\pi}
       \qquad\text{(Theorem~\ref{cont:lb:lb:branch}).}
\]
The constituents are distinct for fixed $\delta$, and different
$W$-orbits give disjoint sets of constituents. For $N=3$, $M=2$,
there are three orbits with stabilizer $S_3$ and three with
stabilizer $S_2$. This accounts for $3\cdot3+3\cdot2=15$ simple
modules. The rank formula gives $3(M+1)(M+4)=54$. The other $39$
modules are detected by the principal traces.

There is a way to use the lattice inclusion for \emph{every} simple
module. Regard $A=U_{M,r}|_{V_{N,k}}$ as a connected \'etale
algebra in $\cR$. The local $A$-modules are precisely the lattice
modules and form a pointed category $\cP_{M,r}$
(Corollary~\ref{cor:H2fromH1}). For any $X\in\cR$ we can form the
free right $A$-module $A\otimes X$, with right action given by the braiding. It need not be local. In particular
this construction applies to the $39$ modules in the example above.

This leads to the lattice boundary of Part~II, the category
$\mathcal B=\cR_A$ of all right $A$-modules with tensor product over
$A$. By Theorem~\ref{thm:actual-relative-centre} there is a ribbon equivalence
\[
               Z(\mathcal B)\simeq_{\rib}
                  \cR\boxtimes\cP_{M,r}^{\rev},
\]
where the superscript $\rev$ reverses the ribbon structure. The second factor is the central lift of the local $A$-modules. Its centralizer in $Z(\mathcal B)$ is therefore $\cR$. Passing to Witt classes gives
$[\cR]=[\cP_{M,r}]$. Thus the question of whether $\cR$ itself
is braided equivalent to a Drinfeld centre reduces to a question
about the finite group $P/MQ$ with quadratic form given by the self-braiding of the lattice modules. This is the starting point of
Part~III.

\paragraph*{Organization and conventions.}
The proofs of Theorems~\ref{thm:existence} and~\ref{thm:KL} open
Section~\ref{main:A2}. Section~\ref{main:A7} contains the local field
calculations for the embedding and the filtered Cartan product
theorem used in the trace argument.

Once the modular matrices have been identified, the Verlinde formula
computes the fusion multiplicities of $V_{N,k}$. Section~\ref{main:A8}
asks how far their integrality and nonnegativity can be seen directly
from the finite Fourier transforms. We prove integrality in all ranks
and nonnegativity in several families, including all triples of
labels for $N=3,4$, independently of the vertex algebra realization.

\phantomsection\label{sec:hyp}\label{hyp:all}
We use the following abbreviations throughout the series. Strong
rationality is (H1), the marked lattice inclusion and local modules
are (H2), and the identification of the simple modules and their
modular data is (H4). The assertion (H3) identifies $\mathcal B$, with its pivotal structure and lifted lattice charges, with the category reconstructed from the tensor categories at the simple roots (Corollary~\ref{cont:uniform:fc:h3}).
The arguments for (H1), (H2) and (H4) are independent of (H3).
Roman numerals in references indicate the corresponding part of the series.

\clearpage
\section{The diagonal algebra and its lattice realization}\label{main:A2}
There are two ways to multiply the summands in the diagonal
sum \eqref{eq:V}. The first uses the two families of principal
modules obtained by setting one label equal to zero. We call
these families the two axes. On the root lattice, braid reversal
allows us to pair the spaces of intertwining operators on the two
axes. This pairing defines the diagonal multiplication and leads
to the simple currents of Theorem~\ref{thm:KL}.

The second multiplication comes from products of fields in the
lattice algebra. To compare the two it suffices to control one
coefficient. The determinant in the $N$th tensor power of the
defining representation gives a map to the vacuum. We prove that
the corresponding lattice product has nonzero vacuum component.
After a choice of $N$th root, this coefficient fixes the
normalization in all tensor powers.

\subsection{The diagonal multiplication and the ambient lattice}\label{sec:lattice}
In formulas indexed by the root rank we write $D_M(A_r)=V_{r+1,M+2}$.
The Coxeter number is $h=N$, and $P_+$ also denotes $P^+$.
With $\ell$ the Coxeter length on $S_N$ and $P_{S_N}$ its length polynomial, we have
\[
 \sqrt M=t^{1/2}-t^{-1/2},\quad
 \sqrt{M(M+4)}=t-t^{-1},\quad
 P_{S_N}(t)=\sum_{w\in S_N}t^{\ell(w)}
           =\prod_{j=1}^N(1+t+\dots+t^{j-1}).
\]

\subsubsection{The canonical extension}
\begin{proof}[Proof of Theorem~\ref{thm:existence}]
Put $\mathfrak g=\mathfrak{sl}_N$, $\kappa=t-N$ and $D=V_{N,k}$. Write $\mathcal W=\mathcal W^\kappa(\mathfrak g)$. The parameter $t$ is irrational since $M(M+4)=(M+2)^2-4$ lies strictly between consecutive squares for $M\geq1$.
Write $T_{\lambda,\mu}=L(\lambda,\mu)$, indicating the affine
level by a superscript when needed.

\paragraph*{The two axes and their centralization.}
Set $X_\lambda=T^{\kappa}_{\lambda,0}$ and
$Y_\mu=T^{\kappa}_{0,\mu}$. Write $\mathcal M_{X,Y}=c_{Y,X}c_{X,Y}$ for monodromy, where $c$ is the braiding. Creutzig--Dhillon--Nakatsuka
\cite[Propositions 4.4--4.5, Theorems 4.6 and 5.2, Corollary 5.3]{CDNaxis}
give $C_1$-cofiniteness, rigidity, the tensor products
\[
 X_\lambda\boxtimes_{\mathcal W}Y_\mu
 \simeq T^{\kappa}_{\lambda,\mu},\qquad
 \mathcal M_{X_\lambda,Y_\mu}
 =e^{-2\pi i(\lambda,\mu)}\operatorname{id},
\]
and the ordinary finite-dimensional Lie-algebra tensor rules in each
axis. Let $\mathcal X_Q$ and $\mathcal Y_Q$ be the additive subcategories spanned by $X_\lambda$ and $Y_\mu$, respectively, for $\lambda,\mu\in P_+\cap Q$. Their mixed monodromy is
the identity. Consequently the functor from their Deligne product
\[
 F:\mathcal X_Q\boxtimes\mathcal Y_Q\longrightarrow
 \mathcal W^{\kappa}(\mathfrak g)\text{-}\mathrm{mod}_{C_1},
 \qquad X\boxtimes Y\longmapsto X\boxtimes_{\mathcal W}Y
\]
is braided tensor.

The Harish--Chandra
parameters of these simple modules are the Weyl orbits of
$(\lambda+\rho)-t(\mu+\rho)$. If two such parameters agree, irrationality
separates their rational coefficients of $1$ and $t$. Dominant regularity
then forces the Weyl element to be the identity and the two label pairs
to agree. Thus $F$ is fully faithful on this semisimple product.

\paragraph*{Braid reversal on the root lattice.}
For irrational $s$, let $\mathcal C(s)$ be the category of finite-dimensional type-one $U_q(\mathfrak{sl}_N)$-modules with
parameter $q=e^{\pi i s}$, retaining $s$ as part of the braiding datum,
and let $\mathcal C_Q(s)$ be its root-lattice neutral component.
Moriwaki \cite[Propositions 2.12, 2.14--2.15 and Theorem 2.16]{MoriGlue}
gives a braid reversal under $s\mapsto-s$ and, in type $A$, the
integer-shift equivalence twisted by the quadratic form on $P/Q$.
On the neutral component that grading twist is trivial. Hence
\[
 \mathcal C_Q(s)^{\mathrm{rev}}\simeq\mathcal C_Q(-s),
 \qquad \mathcal C_Q(s)\simeq\mathcal C_Q(s+a)
 \quad(a\in\mathbb Z).
\]
Since $t=-t^{-1}+(M+2)$, it follows that
\[
 \mathcal C_Q(t^{-1})^{\mathrm{rev}}
 \simeq\mathcal C_Q(t).
\]
The integer-shift theorem includes the sign $e^{\pi i(M+2)}=(-1)^M$. The irrational-level
Kazhdan--Lusztig and Feigin--Frenkel equivalences identify the two sides
with the two $\mathcal W$ axes. Composing with the Dynkin dual
$\lambda\mapsto\lambda^*=-w_0\lambda$, where $w_0$ is the longest Weyl element, choose a braid-reversing
equivalence
\[
 E:\mathcal X_Q\longrightarrow\mathcal Y_Q,
 \qquad E(X_\lambda)=Y_{\lambda^*}.
\]

\paragraph*{Multiplication on the infinite direct sum.}
For compatibility with the simple currents we take $E$ to be the
neutral restriction of the equivalence constructed in the proof
of Theorem~\ref{thm:KL}. Its construction uses just the two axes
and auxiliary pointed categories. The pointed factors have trivial
associators on the neutral component.

The canonical-algebra theorem of Creutzig--Kanade--McRae
\cite[Theorem 3.5]{CKMGlue} supplies the commutative associative algebra
\[
 A=\bigoplus_{\lambda\in P_+\cap Q}
       X_\lambda^*\boxtimes E(X_\lambda)
\]
in the direct-sum completion of $\mathcal X_Q\boxtimes\mathcal Y_Q$. Here $A$ denotes the graph algebra of $E$. The projection of
its multiplication to the simple target labeled by $\nu$ is nonzero
exactly when the corresponding finite-dimensional tensor-product
multiplicity is nonzero. In dual bases the map is the coevaluation tensor of the full multiplicity space. In particular, dual-pair
multiplication has nonzero vacuum
component. Applying $F$ and relabeling $\lambda^*$ as $\lambda$ gives
exactly \eqref{eq:V} with a specified algebra structure.

To pass from this algebra to a vertex operator algebra, we must allow the infinite sum in \eqref{eq:V}. Huang's vertex-tensor theorem
for grading-restricted $C_1$-cofinite modules \cite[Theorem 1.2]{HuangC1}
restricts to the semisimple category $\mathcal C$ of finite sums of the
$T_{\lambda,\mu}$ with $\lambda,\mu\in Q$. The axis theorems of \cite{CDNaxis} give
tensor closure and closure under contragredients. Each simple occurs
in the diagonal sum with multiplicity one, so the algebra belongs to
$\mathcal C_{\mathrm{fin}}^{\oplus}$ in the notation of
\cite[Theorem 5.7]{CKMGlue}; that theorem applies directly. Pairwise tensor
products are finite sums, as required there. Quadratic growth below places this direct sum in the grading-restricted completion.

\paragraph*{Conformal grading and the VOA axioms.}
The conformal-weight formula for $T^{\kappa}_{\lambda,\lambda}$ gives
\[
 h_\lambda
 =\frac{t+t^{-1}-2}{2}(\lambda,\lambda+2\rho)
 =\frac M2(\lambda,\lambda+2\rho).
\]
The lattice $Q$ is even and $(Q,\rho)\subset\mathbb Z$, so these weights
are integers. They are positive for $\lambda\neq0$ and tend quadratically
to infinity. Thus only finitely many summands contribute to each grade,
and every grade is finite-dimensional. The diagonal twist is the identity,
so the extension theorem \cite[Theorem 5.7]{CKMGlue} supplies a bosonic VOA with the
original conformal vector. It has $D_0=\mathbb C\mathbf1$ and $D_1=0$:
the principal vacuum algebra has no weight-one state, and every nonzero
diagonal weight is at least $2M$.

\paragraph*{Simplicity and the invariant form.}
Any VOA ideal is a $\mathcal W$-submodule of the multiplicity-free
semisimple direct sum. A nonzero ideal therefore contains some full
simple summand. Multiplication with its dual summand has nonzero vacuum
component, so the ideal contains $\mathbf1$. This proves simplicity.
The invariant-bilinear-form theorem \cite[Theorem~3.1 and Corollary~3.2]{LiForm}, with $D_0=\mathbb C\mathbf1$ and
$D_1=0$, gives a nonzero invariant form normalized at the vacuum.
Its radical is an ideal, hence zero. Finite-dimensional conformal grades
then give self-contragredience.

\paragraph*{Ordinary generation.}
The adjoint representation is a faithful self-dual representation of
$\operatorname{PGL}_{N}$. Every irreducible representation with highest
weight in $Q$ occurs in some tensor power of the adjoint. This follows
also by generating the coordinate ring of the adjoint group by matrix
coefficients of a faithful representation and its dual. The canonical
multiplication has a nonzero component on each such tensor channel.
The vertex subalgebra containing the principal algebra and the adjoint
highest vector therefore contains every diagonal summand. This proves
the asserted ordinary generation.

\paragraph*{Uniqueness in Theorem~\ref{thm:existence} for three slots.}
For any simple extension $B$ in the last assertion,
\cite[Theorem~5.7]{CKMGlue} gives a simple commutative algebra
of trivial twist in the completed product of the two root axes.
Indeed its subobjects stable under multiplication are ideals,
and every simple of either axis occurs once, paired with the
corresponding simple of the other. By \cite[Proposition~4.4 and
Theorem~4.5]{CKMGlue} and \cite[Lemma~10.2]{ERcyclic}, $B$ with
its multiplication is the graph algebra of a braid-reversing
equivalence $E_B$ with $E_B(X_\lambda)\simeq Y_{\lambda^*}$.
Thus $E^{-1}E_B$ is a $\mathbb C$-linear braided autoequivalence of
$\mathcal C_Q(t^{-1})$ fixing the simple classes.

Write $A$ for the adjoint and $q=e^{\pi i/t}$, transcendental by
Gelfond--Schneider. The invariant evaluation, coevaluation, crossing and the two
eigenlines of precomposition by the crossing in $\Hom(A^{\otimes2},A)$
generate the morphisms between tensor powers under linear combinations,
composition and tensor product. Indeed at $q=1$ the eigenlines give
the bracket and traceless anticommutator. By Schur--Weyl duality on
the defining module, multilinear matrix invariants are spanned by
contractions indexed by permutations, hence by products of traces of
words. Restrict to traceless matrices using the equivariant traceless
projection. Multiplying successive letters uses only the two operations
and the scalar part $\operatorname{tr}(XY)1/3$.

To justify specialization, remove the unit projector in the defining
module times its dual to realize $A$. Its denominator $[3]_q$ is
nonzero at one. In tensor coordinates the generator matrices and
crossing are defined over $\overline{\mathbb Q}(q^{1/6})$ and regular at one. On weight
spaces the raising and lowering intertwiner equations have the same
nullity there and generically by the classical tensor rules. A basis
thus lifts by an invertible minor. The two crossing eigenvalues
specialize to opposite signs, so their eigenvectors lift over an
algebraic extension regular at this specialization. In each bidegree
a spanning minor at one therefore remains nonzero at transcendental $q$.

Identify the image of $A$ with $A$, normalizing evaluation and hence
coevaluation. Braidedness preserves each trivalent line. Each scalar
squares to one by composing a vertex with the map obtained by bending one input with coevaluation. This composite is a nonzero
scalar endomorphism since it is nonzero at one. The diagram involution
of $U_q(\mathfrak{sl}_3)$ preserves the braiding since it permutes
the Chevalley generators and preserves the canonical pairing of the
two Borels defining the universal $R$-matrix. It has opposite signs on the two lines. At one it acts by negative
transpose up to inner conjugacy, and the ratio of the signs is
constant under specialization since its square is one. After possibly
composing with this involution and changing the common sign of the
identification, both vertices are fixed. Spanning makes the
identifications on tensor powers monoidally natural. They extend
to all summands since the adjoint generates the root category as
above. The involution exchanges $3\omega_1$ and $3\omega_2$, so
cannot occur for a functor fixing the simple classes. Thus
$E_B\simeq E$ monoidally. The induced graph algebra isomorphism
fixes the unit summand and gives the asserted VOA isomorphism over
the principal algebra.
\end{proof}

\subsubsection{The completely degenerate simple modules}
\begin{proof}[Proof of Theorem~\ref{thm:KL}]
\emph{Weights and monodromy.}  In the following differences $h_{\lambda,\lambda}$ denotes the polynomial in \eqref{eq:hlm} even for nondominant $\lambda$. For a root $\alpha$ and $\lambda\in P$, $h_{\lambda+\alpha,\lambda+\alpha}-h_{\lambda,\lambda}=M\bigl((\lambda,\alpha)+1+(\rho,\alpha)\bigr)\in\Z$, so the weights of $M_a$ lie in one class modulo $1$; the minimum over the dominant weights of the class $a$ is attained at $\omega_a$ (zero for $a=0$ and minuscule otherwise), and $(\omega_a,\omega_a)=a(N-a)/N$, $2(\rho,\omega_a)=a(N-a)$ give \eqref{eq:ha}.  For $\lambda\in\omega_a+Q$, $\mu\in\omega_b+Q$ one has $h_{\lambda+\mu,\lambda+\mu}-h_{\lambda,\lambda}-h_{\mu,\mu}=M(\lambda,\mu)\equiv-Mab/N$ modulo $1$, so by the balancing axiom the monodromy of $M_a$ and $M_b$ is $e^{-2\pi iMab/N}$ once $M_a\boxtimes M_b\cong M_{a+b}$ is known.  The element $a$ has trivial monodromy with all $b$ exactly when $N\mid Ma$.

\emph{The two charges of a local simple.}
Write $D=V_{N,k}$, $c_x=(x,x+2\rho)$, and let $S$ be a simple
$D$-module with completely degenerate semisimple principal restriction.
A constituent $L(x,y)$ has charges $([x],[y])\in(P/Q)^2$. The action of $D$ preserves these charges by the two tensor rules. Simplicity therefore gives a single pair of charges in $S$. Likewise the integral grading of $D$ places all weights of $S$ in one class modulo $\Z$. In \eqref{eq:hlm} the irrational part is $t(c_y-c_x)/2$,
so $c_y-c_x$ is the same rational number, say $d$, for every constituent
$L(x,y)$ of $S$. Fix one such pair $(x,y)$ and choose a strictly
dominant $\eta\in Q$ separating $0$ from every nonzero difference
between a weight of $L_x$ and a weight of $L_y$, where $L_u$ denotes the finite-dimensional $\mathfrak g$-module of highest weight $u$.
This avoids finitely many rational hyperplanes. For each large $m$,
the action of $L(m\eta,m\eta)$ on the chosen summand is nonzero.
Indeed, if all these products vanished for a fixed $m$, then
$Y(u',z_1)Y(u,z_2)v=0$ for every $u$ in $L(m\eta,m\eta)$, every $u'$ in its dual summand and every $v$ in the chosen summand of $S$. Associativity would make every coefficient of $Y(u',z)u$ act as zero
on these $v$. The span of these coefficients is a principal submodule containing
the vacuum by the canonical coevaluation. The vacuum acts as the identity.

For large $m$ the Weyl character formula for $L_{m\eta}\otimes L_x$
has constituents $L_{m\eta+x'}$ with multiplicities $\dim L_x[x']$:
all $m\eta+x'$ are dominant, so no Weyl reflection is needed. Apply
this to both axes and use \cite[Thm.~4.6]{CDNaxis}. At least one
pair of weights $x',y'$ therefore satisfies
\[
 2m(\eta,y'-x')+c_{y'}-c_{x'}=d .
\]
A pair repeats for two different $m$. Our choice of $\eta$ gives
$y'=x'$, hence $x\equiv y\pmod Q$ and $d=0$. We have proved
equality of the two charges and of the two Casimirs. To identify
the module we use the action of the diagonal algebra.

\emph{Local modules in the neutral component.}
In charge $(0,0)$ we use $F$ from now on for induction along the graph algebra $D$ constructed above. Thus $F(T)=D\otimes T$ and, for any $D$-module $B$ in the direct-sum completion, $\Hom_D(F(T),B)=\Hom(T,B)$. For dominant
$\nu\in Q$, $F(L(\nu,0))$ is simple. On its summand with second
label $z$, the first-axis object is $L_z\otimes L_\nu$. Any nonzero
simple subobject of the principal restriction, including an arbitrary line in a multiplicity
space, is represented by a nonzero map $f:L_u\to L_z\otimes L_\nu$.
Act by the dual diagonal summand and project the second label to
zero. On the first axis this induces the mate
$L_z^\vee\otimes L_u\to L_\nu$ of $f$, nonzero by rigidity.
There is exactly one copy of $L(\nu,0)$, and it generates the free
module. This proves the assertion for every nonzero submodule.

For $y\in P^+\cap Q$ the unique vacuum in the second-axis evaluation
gives $L(y^*,0)\subset F(L(0,y))$. The induced map
$F(L(y^*,0))\to F(L(0,y))$ is injective by simplicity. Its source
and target have equal multiplicities of each $L(u,v)$ by the
rigidity identity
$\dim\Hom(L_u,L_v\otimes L_{y^*})=\dim\Hom(L_v,L_u\otimes L_y)$.
It is thus an isomorphism. The balanced tensor product of two free
modules is free on the product of their generators, by associativity
and the unit. Consequently
\[
 F(L(x,y))\cong
 \bigoplus_\nu [L_x\otimes L_{y^*}:L_\nu]\,F(L(\nu,0))
 \qquad (x,y\in P^+\cap Q).
\]
Every module in this component with semisimple underlying restriction
is a quotient of a sum of these free modules by adjunction on its
individual principal subobjects. It is therefore semisimple as a
graph module. In a local module each such simple summand is local.
Its constituent $L(\nu,0)$ must satisfy the preceding Casimir test,
which gives $c_\nu=0$ and hence $\nu=0$. Thus the neutral local
modules of this type are sums of copies of $D$.

\emph{Decoration, simplicity and fusion.}
To extend the graph construction from $Q$ to $P$ we first cancel the mixed monodromy between the axes. Write $G=P/Q$ and $q_0(a)=\exp(\pi i a(N-a)/N)$.
In the product of the principal category with the two pointed
braided categories of quadratic forms $q_0$ and $q_0^{-k-2}$,
attach degrees $(a,a)$ to $L(\lambda,0)$ of charge $a$, and
$(b,0)$ to $L(0,\mu)$ of charge $b$. The first pointed pairing
$e^{-2\pi iab/N}$ cancels the mixed principal monodromy
$e^{-2\pi i(\lambda,\mu)}$. The quantum parameters on the two decorated
axes are shifted from $t^{-1},t$ by $-k-1,1$, respectively. Their
sum is zero. The braided shift equivalence
\cite[Thm.~2.16]{MoriGlue}, or \cite[Cor.~5.5]{CDNaxis}, followed
by the Dynkin dual gives a braid reversal on all weights. The graph
algebra of Theorem~\ref{thm:existence} now has neutral component $D$
and charge-$a$ component $M_a$ decorated by $(2a,a)$. Each product
on an allowed channel is its coevaluation. The mixed pointed
factors are trivial against $D$, so every $M_a$ is an ordinary local
module; \eqref{eq:ha} gives its lower bound. If a nonzero submodule
of $M_a$ contains a simple $L(x,x)$, multiply by the dual
$L(x^*,x^*)\subset M_{-a}$. The resulting ideal of $D$ contains the
vacuum. Associativity and the unit then give all of $M_a$ back in
the original submodule. This proves simplicity.

At this point the multiplication on the full weight lattice and
the simplicity of each $M_a$ have been established. These are the
inputs to the auxiliary extension of Lemma~\ref{cfin:lem:aux}.
Its construction and the finiteness proof in
Theorem~\ref{cfin:thm:main} use fusion over the principal algebra
only. We may therefore apply that theorem here to compute the
tensor products over $D$.

The restriction of a $D$-intertwiner to a pair of finite principal summands has
coefficient span a quotient of their finite semisimple principal
fusion product by \cite[Key Theorem, $m=1$]{MiyFusion} and
\cite[Thm.~4.6]{CDNaxis}. The sum of these spans has semisimple
principal restriction. Apply this to the universal fusion intertwiner over $D$. Its coefficients span the tensor product. Indeed their span is a $D$-submodule by the commutator formula, and the quotient map kills the universal intertwiner, hence is zero by universality. The principal charges in this span are the sums of the two input charges.
The product $M_a\boxtimes_D M_{-a}$ is local of charge $(0,0)$ with semisimple completely degenerate restriction, hence a sum of units. Multiplication gives at least one unit.
The dimension of the space of maps to the unit is at most one by
contragredient adjunction for intertwiners and simplicity of the two
ordinary modules. Thus $M_a\boxtimes_D M_{-a}\cong D$. If $S$ is a simple local module with semisimple completely degenerate restriction, the Casimir argument gives charges $(a,a)$. Tensoring by the inverse $M_{-a}$ gives a neutral local simple,
hence $D$. It follows that $S=M_a$ and
$M_a\boxtimes_D M_b=M_{a+b}$. This completes the use of balancing
in the first paragraph.
\end{proof}

Thus $\mathcal J$ is a non-degenerate pointed factor exactly when
$\gcd(M,N)=1$. Section~\ref{main:A5} identifies the principal
restrictions of the other simple modules.

\subsubsection{The scaled lattice}
The weight of each diagonal summand suggests where to put its
highest vector. Let $U_{M,r}=V_{\sqrt M Q}$ and $H=\sqrt M\rho$.
With $\omega_{\rm lat}$ the standard lattice conformal vector, the shift $\omega_{\rm lat}+H(-2)\one$ leaves lattice translation
unchanged and gives the Hamiltonian
\[
 L_0=L_0^{\rm lat}-(\sqrt M\rho)(0).
\]
The central charge is $r-12M(\rho,\rho)=c_{N,k}$. The exponential
$e^{-\sqrt M\lambda}$ has weight
$\frac M2(\lambda,\lambda)+M(\rho,\lambda)=h_{\lambda,\lambda}$
for $\lambda\in P^+\cap Q$. In particular the adjoint summand starts
at $MN$. For arbitrary $\mu\in Q$ the weight of $e^{\sqrt M\mu}$ is
$\frac M2|\mu-\rho|^2-\frac M2|\rho|^2$. This grading is integral
and bounded below. For odd $N$ we have $\rho\in Q$, so the minimum
is $-M(\rho,\rho)/2$. The shifted lattice algebra is not of CFT type.

The image of the principal conformal vector under the embedding we seek may have further terms preserving
$L_{-1}$ and $L_0$. Likewise, $e^{-\sqrt M\lambda}$ specifies
only the leading term of the highest vector. The higher terms are
determined in Section~\ref{sec:allrank}. The rank-one embeddings
are given in \cite{ERodd,EReven} and the cases $(N,k)=(3,3),(3,4)$
by Theorem~\ref{thm:cutinduction}.

\subsubsection{The discriminant group}
The shift changes the conformal weights of the lattice modules.
Their underlying labels still form the discriminant group
$(\sqrt M Q)^*/\sqrt M Q\cong P/MQ$. The distinction between
$P/Q$, which labels the simple currents, and $P/MQ$, which labels
the lattice modules, will matter in the branching formula.

\begin{proposition}\label{prop:PMQ}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $P/MQ\cong(\Z/M)^{r-1}\oplus\Z/(NM)$, of order $NM^{r}$.
\item The sequence $0\to Q/MQ\to P/MQ\to P/Q\to0$ splits if and only if $\gcd(N,M)=1$.
\item For the modules of momenta $\lambda/\sqrt M,\mu/\sqrt M$ modulo $\sqrt M Q$, with $\lambda,\mu\in P$, the self-braiding, monodromy, pivotal character and twist are, respectively,
\[
 q_M(\lambda)=e^{\pi i(\lambda,\lambda)/M},\quad
 b_M(\lambda,\mu)=e^{2\pi i(\lambda,\mu)/M},\quad
 d_\rho(\lambda)=e^{-2\pi i(\rho,\lambda)}=\pm1,\quad
 \theta_\rho=d_\rho\,q_M .
\]
\item The map $[\lambda]\mapsto[M\lambda]$ embeds $P/Q$ in $P/MQ$.  On its image the twists are $\exp(\pi iMj(N-j)(N+1)/N)$, those of the $M_j$.  If $\gcd(M,N)=1$ its orthogonal complement is $Q/MQ$, on which $d_\rho=1$, and the pointed category splits as a product of the two.
\end{enumerate}
\end{proposition}

\begin{proof}
The inclusion $Q\subset P$ is the Cartan matrix in the basis of fundamental weights, with Smith form $\operatorname{diag}(1,\dots,1,N)$; multiplying by $M$ gives (1).  If $aM\equiv1\pmod N$, then $[\lambda]\mapsto[aM\lambda]$ is a section; conversely a section lifts $\omega_1$ to $x=\omega_1+q$ with $Nx\in MQ$, and reading a coordinate $-1/N$ of $\omega_1$ gives $-1+Nq_i=Mq_i'$, so $\gcd(N,M)=1$.  The dual of $\sqrt MQ$ is $M^{-1/2}P$, which gives $q_M$ and $b_M$; the shift of the conformal vector multiplies the exponentiated lowest weight by $e^{-2\pi i(\rho,\lambda)}$, a sign since $2\rho\in Q$.  For (4) use $(\omega_j,\omega_j)=j(N-j)/N$ and $2(\rho,\omega_j)=j(N-j)$, and $b_M(M\lambda,\alpha)=1$ for $\alpha\in Q$.
\end{proof}

\begin{definition}\label{def:P}
$\cP_{M,r}$ is the pointed ribbon category with group $P/MQ$, self-braiding $q_M$, pivotal character $d_\rho$ and twist $\theta_\rho$.  It is non-degenerate, of dimension $NM^r$.  For $M=1$ it is the category $\cP_{A_r,\rho}$ on $P/Q$ with $q(j)=e^{\pi ij(N-j)/N}$, $d_j=(-1)^{rj}$.
\end{definition}

For example $N=M=3$ gives $P/3Q\cong\Z/3\oplus\Z/9$, not $(\Z/3)^3$: the simple currents $M_a$ cannot then be split off.  The Gauss sum of $\cP_{M,r}$ is, by Milgram's formula for $\sqrt MQ$ and the substitution $\lambda\mapsto\lambda-M\rho$,
\begin{equation}\label{eq:gauss}
 \tau^+(\cP_{M,r})=\sum_{\lambda\in P/MQ}\theta_\rho(\lambda)=\sqrt{NM^r}\;e^{\pi ir/4-\pi iM(\rho,\rho)} .
\end{equation}


%
\subsection{The conformal lattice embedding}
\label{sec:allrank}
\subsubsection{The marked lattice construction}\label{sec:allrank-lattice}
We seek a \emph{triangular} realization of the principal algebra. Its charge-zero part is the ordinary Miura map into the Heisenberg algebra, and the other terms have charges in $\sqrt M(Q_+\setminus\{0\})$. On each simple-root ray we prescribe the rank-one embedding, with the perpendicular free bosons. A cut at $\alpha_i$ retains just the charges with zero $\alpha_i$-coefficient. It separates the ordered coordinates into two blocks, whose maps must combine with the free boson orthogonal to both root systems.

We first work out what these prescriptions imply for a triangular
map, assuming it has been constructed. The determinant calculation
controls multiplication, and the vanishing in \eqref{eq:lift-vanishing}
controls the choice of lifts. We then use both facts in the
induction on $N$ in Section~\ref{sec:cut-conditions}.

\subsubsection{From the simple roots to the determinant}\label{sec:det-descent}
In the Young diagram notation for $\mathfrak{sl}_N$, a column of height $i$ represents $\omega_i$. Two columns of height $i$ can multiply to the pair of heights $i-1,i+1$. The leading charge in this channel differs from the sum of the input charges by a single simple root in lattice units. Iterating this observation reaches the determinant column of height $N$, which represents the vacuum.

\begin{proposition}[Determinant vacuum return]\label{prop:det-return}
For dominant $\lambda$, write $X_\lambda=L(\lambda,\lambda)$ in this subsection. This replaces the first-axis notation of the extension proof. Put $\omega_0=\omega_N=0$. Assume a triangular principal realization with embeddings of $X_\lambda$ in $V_{\sqrt M(Q-\lambda)}$ whose highest vectors have leading term $e^{-\sqrt M\lambda}$ and increments in $\sqrt M Q_+$. Assume their products close on the multiplicity-one diagonal sum, and their restrictions on each simple root are the rank-one fundamental fields times their perpendicular exponentials, up to a conformal isomorphism of the entire axial model. Then the actual product $X_{\omega_1}\times X_{\omega_{N-1}}$ has a nonzero vacuum coefficient.
\end{proposition}
\begin{proof}
Let $\nu_i=2\omega_i-\alpha_i=\omega_{i-1}+\omega_{i+1}$. Project the product of two normalized ground vectors of $X_{\omega_i}$ to charge $-\sqrt M\nu_i$ and degree $h_{\nu_i,\nu_i}$. Dividing charges by $\sqrt M$, the two increments in $Q_+$ add to $\alpha_i$. Thus only the $i$th axis contributes. Dominance leaves just two possible output labels between $\nu_i$ and $2\omega_i$. The latter has bottom $2M$ higher by \eqref{eq:c}, so this projection detects exactly the channel $c_i:X_{\omega_i}\boxtimes X_{\omega_i}\to X_{\nu_i}$.

On the axis the lattice operator factors into the rank-one operator, an intertwiner between perpendicular Fock spaces, and a nonzero cocycle. The rank-one assertions needed here hold for \emph{every} positive integer $M$ in \cite[Theorem~4.1(i),(ii) and its proof]{ERodd}. The parity restriction in that theorem enters the subsequent simple-current identification. See also \cite[Propositions~3.1 and 12.5]{EReven} for even $M$.

The required nonvanishing follows from the invariant pairing. On the $i$th axis let $J$ be the rank-one fundamental module in the coset of $-\sqrt M\alpha_i/2$. This half-lattice summand is simple over the even Flohr algebra and the lattice product $J\times J$ takes values in that algebra. The induced invariant form on $J$ is nonzero. Otherwise invariance would make every coefficient of the product orthogonal to the entire even algebra and hence zero, contradicting the product of the two lowest-charge exponentials. The radical is a submodule, so the form is nondegenerate. The bottom of $J$ is a line of weight $3M/4$ and is orthogonal to other weights. Thus its vacuum coefficient is nonzero.

With the perpendicular momenta fixed, lattice and Heisenberg fusion give a one-dimensional intertwiner space, so the cocycle changes the entire axial product by a single nonzero scalar. This gives $c_i\ne0$ for every $i$. For any two dominant inputs the Cartan channel is nonzero by the product of the two leading exponentials.

To work with local fields one may adjoin $V_{\sqrt{M'}Q}$ with $M'>0$ and $2N\mid M+M'$, tensoring the charge-$a$ summand with $V_{\sqrt{M'}(Q+\omega_a)}$. The glued generator has even norm $(M+M')(N-1)/N$. These auxiliary intertwiners have dimension one and their composition multiplies each comparison by a nonzero scalar. Write $G$ here for $X_{\omega_1}$ with this auxiliary factor. The two one-sided vector powers in $G^{\boxtimes n}$ have the generic type-$A$ quantum Schur--Weyl decomposition. Indeed the one-sided principal categories have the quantum-group braidings, and the mixed double braiding on the two vector objects is scalar \cite[Proposition~4.5, Theorems~4.6 and~5.2]{CDNaxis}. Shuffling the two strings gives the simultaneous braid action on the two vector powers times this scalar and the auxiliary scalar, both independent of the Young shape. The multiplicity space on each side for a partition $\pi\vdash n$ of length at most $N$ is an irreducible generic Hecke module \cite[Theorem~3.4 and Corollary~3.5]{DGM}. The $\mathfrak{sl}_N$ label determines $\pi$ at fixed $n$, since two representatives of a weight differ by whole columns of height $N$.

The iterated lattice product is braid invariant. Its coefficient for shape $\pi$ is a bilinear pairing of the two multiplicity spaces, with values in a line. Each radical is braid stable, hence a nonzero coefficient gives a nondegenerate pairing. Unequal shapes pair to zero by diagonal support. Splitting the $n$ tensor factors into two consecutive groups gives a second kind of cut. Associativity factors the product through multiplication within each group. A branching summand at the cut can pair only with the summand with the same two intermediate labels. A nonzero pairing consequently restricts nontrivially to \emph{every} matched nonempty summand. On a multiplicity-one Pieri branch this restriction is nonzero precisely when both input shape coefficients and the indicated binary product are nonzero.

Let $a_i$ be the coefficient of the column $(1^i)$ in the $i$-fold product of $G$. The unit and $G$ give $a_0,a_1\ne0$. The shape $(2^{\,i-1},1,1)$ of size $2i$ has one Pieri branch from columns $(i,i)$ and one from $(i-1,i+1)$, with target label $\nu_i$. The first uses $c_i$ and the second the Cartan channel. Nonvanishing on the first branch forces nonvanishing on the second. Induction therefore gives $a_N\ne0$. Cutting this determinant column after its first box gives the opposite-fundamental vacuum product; stripping off the invertible decoration preserves nonvanishing. The vacuum intertwiner between contragredient simples pairs their one-dimensional ground spaces nontrivially.
\end{proof}

We next justify the use of normalized lifts in the proposition.
At each height in the charge filtration, the obstruction to
extending the previous lift lies in an $\operatorname{Ext}^1$
group. Two extensions of the same lift differ by a homomorphism
into the new layer. Both groups can be calculated for the ordinary
Miura map.

\paragraph*{The lifting calculation.}\label{par:wall-lifting}
Let $\xi=\lambda+\rho$, where $\lambda$ is dominant integral. Write
$F(x)$ for the ordinary Miura Fock module of momentum $H+x/\sqrt t$,
where $H=\sqrt M\rho$. For $u,v\in S_N$ write
\[
 F_{u,v}=F(u\xi-tv\xi),\qquad X=T_{\lambda,\lambda}.
\]
Here $F_{e,e}$ has momentum $-\sqrt M\lambda$. We work in the principal category $\mathcal O$ with generalized $L_0$-eigenspaces. The two
vanishings needed to lift $X$ are
\begin{equation}\label{eq:lift-vanishing}
 \Hom_{\mathcal O}(X,F_{w,w})=
 \operatorname{Ext}_{\mathcal O}^1(X,F_{w,w})=0\qquad(w\ne e).
\end{equation}
The rank-one sequences \eqref{eq:crossing-pair} below reduce the problem
to a small number of Verma maps. At an intersection of determinant
walls the corank alone does not tell us which highest lines survive.
Equation~\eqref{eq:cover-annihilator} will allow us to test the
particular line needed in each case.

\smallskip
\noindent\emph{The regular block.}
We call $u\xi$ and $v\xi$ the two arrays of the centered parameter $u\xi-tv\xi$. Simultaneous Weyl conjugation identifies the highest-weight characters
with relative label $z=v^{-1}u$. Write $\Delta_z,\nabla_z,L_z$ for the
Verma module, its costandard and the principal simple with this label. Here the subscript of $L_z$ is a Weyl element, rather than a finite-dimensional highest weight.
Thus $X=L_e$. The ground energy difference from $X$ is
$(\xi,\xi)-(z\xi,\xi)$, positive for $z\ne e$.
At $w_0\xi-t\xi$ the positive integral affine roots are
$\beta+(\xi,\beta)\delta$ for $\beta>0$ and have negative coroot
values $(w_0\xi,\beta)$. The integral Weyl group acts on the first
array by the finite Weyl action. Its intersection with the horizontal
Weyl group and the stabilizer of the starting point are both trivial
by regularity. In the indexing from the antidominant point, the
index of $\Delta_z$ is $zw_0$. In particular, with ordinary finite
Bruhat order,
\[
 [\Delta_z:L_y]\ne0\ \Longrightarrow\ z\le y,\qquad
 \dim\Hom(\Delta_y,\Delta_z)=
 \begin{cases}1&z\le y,\\0&\text{otherwise}.\end{cases}
\]
For a cover the multiplicity is one. These assertions use the
regular block description and character formula of
\cite[Corollary~1.3.10, Theorem~6.3.1 and (6.4)]{DhR}
and \cite[Theorems~8.10 and~9.1]{Dhillon}. Irrational shifted level
is in the negative-level range of these statements. Nonzero Verma
maps are injective by \cite[Proposition~9.3]{Dhillon}.

\smallskip
\noindent\emph{The rank-one calculation.}
On a simple root write the centered coordinate as $a-tb$.
For $a,b>0$ integral the rank-one instance of the screening resolution
\cite[Theorem~5.2]{AF}, with Dynkin labels $a-1,b-1$, is
\[
 0\longrightarrow L\longrightarrow F(a-tb)
   \longrightarrow F(-a-tb)\longrightarrow0 .
\]
Here only the axial Fock factor is displayed. The last factor is
an irreducible Verma starting $ab$ grades higher. Indeed its parameter
is antidominant in the two-element integral block, and the ground
map from its simple Verma is an isomorphism by the graded dimensions.
Restricted duality negates centered momenta. It gives the reverse
extension for $F(-a+tb)$ with $L$ as quotient. For opposite nonzero
signs the two simultaneous orientations give the same irreducible
Verma. A zero Kac label also gives an irreducible Verma, since the
Virasoro determinant has no positive integral pair there.

\paragraph*{The ground map and its kernel.}
For a centered parameter $x$ let $\Delta(x)$ be the Verma module with the highest character of $F(x)$, and let $[n]$ denote grade $n$ above the ground in each module. Let $f_n(x)\colon\Delta(x)[n]\to F(x)[n]$ send descendants of the
Verma ground to the corresponding descendants of the exponential.
For the $r$-coloured partition number $p_r$, extended by zero on
negative arguments, one has
\begin{equation}\label{eq:miura-det-final}
 \det f_n(x)=c_n
 \prod_{\beta>0}\prod_{a,b\ge1}
 \bigl((x,\beta)-a+tb\bigr)^{p_r(n-ab)},\qquad c_n\ne0 .
\end{equation}
In Miura and oscillator PBW bases the top momentum degree of a spin-$s$
negative mode is $s-1$. Its leading term is oscillator creation with
coefficient the gradient of the degree-$s$ invariant. At a regular
momentum these gradients form a basis at each frequency. Thus the
top determinant is nonzero. Counting occurrences of each frequency
in the coloured partitions gives the total degree
$|\Phi^+|\sum_{a,b\ge1}p_r(n-ab)$.

At a generic point of the wall $(x,\beta)=a-tb$, adjacent
transpositions bring the two resonant coordinates together without
interchanging them. Every intermediate change is an isomorphism on
the rank-one factor, fixing the ground, since no other root is
resonant. The ordered Miura factorization now places the cyclic
ground module in the axial simple $L$ tensored with the perpendicular
bosons. The rank-one quotient just computed gives corank at least
$p_r(n-ab)$. The distinct factors exhaust the degree, proving
\eqref{eq:miura-det-final}. This also proves equality of the generic
coranks. Over the local ring at each wall, the nonunit Smith factors
are therefore all of order one.

Away from all other integral walls the integral root system has type
$A_1$ with positive root $\beta+b\delta$. The reflected parameter
is $x'=x-a\beta$, and
\[
 \frac{(x',x')-(x,x)}{2t}=ab.
\]
The first nonzero kernel space is a line in grade $ab$. Its positive
modes vanish. By linkage its character must be the other character
of this two-element block, that of $x'$. The resulting Verma map is
injective and accounts for the full corank in each grade. Thus the
generic kernel in grade $n$ is $\Delta(x')[n-ab]$.

\smallskip
\noindent\emph{Separating a cover at an intersection.}
Fix $x_0$, a grade $n$ and a degree-zero linear combination $O$ of
words in principal modes. Its matrices on all the Verma grades in
question depend polynomially on the centered parameter, by PBW
commutation and the polynomial highest-weight characters. For each
wall $l=(\beta,a,b)$ through $x_0$ with $ab\le n$ form
\[
 P_l(X,x)=\det\!\left(X\,\mathrm{id}-O_{\Delta(x-a\beta)[n-ab]}\right),
 \qquad P(X,x)=\prod_l P_l(X,x).
\]
Then
\begin{equation}\label{eq:cover-annihilator}
 P(O_{\Delta(x_0)[n]},x_0)\,\ker f_n(x_0)=0 .
\end{equation}
In fact consider the rational matrix
$P(O_{\Delta(x)[n]},x)f_n(x)^{-1}$. At the generic point of a wall
through $x_0$ the inverse has at most a simple pole. The image of its
residue is in the kernel of $f_n$ there, by $f_nf_n^{-1}=1$.
The factor $P_l$ kills this kernel by the preceding identification
and Cayley--Hamilton. Thus each possible denominator through $x_0$
cancels. The local polynomial ring is factorial, so this matrix is
regular at $x_0$. Multiplying back by $f_n$ and specializing proves
\eqref{eq:cover-annihilator}.

Take $x_0=u\xi-tv\xi$ with $z=v^{-1}u$. Suppose that the highest line of an embedded $\Delta_d\subset\Delta_z$
has relative grade $n$, and none of the reflected Vermas just listed
contains $L_d$. These reflected Vermas have finite length by the
regular block description above. Choose $O$ to act as the identity on the top of $L_d$
and as zero on the other simple slices of this same energy in those
Vermas. Such an $O$ exists by simultaneous density. Indeed a tuple
consisting of bases of the slices, using one basis for each distinct
simple and a separate copy for each basis vector, is cyclic in the
direct sum of these copies. Otherwise a nonzero map to a simple
quotient would give a linear relation in one basis by Schur's lemma.
Projecting the action of the generating words to the specified
energy retains just the degree-zero words. It follows that $O$ is
nilpotent on each listed reflected slice, while it acts by one on the
embedded highest line. In particular $P(1,x_0)=1$, and
\eqref{eq:cover-annihilator} proves that the highest line has nonzero image under $f_n(x_0)$.

Writing $s_i=s_{\alpha_i}$, for the three cases used below the relative label $z$ and the
required cover $d$ are as follows, with $i\ne j$ in the last two rows.
\[
\begin{array}{c|c|c}
 (u,v)&z&d\\ \hline
 (s_i,s_i)&e&s_i\\
 (s_i s_j,s_i)&s_j&s_i s_j\\
 (s_i,s_i s_j)&s_j&s_j s_i
\end{array}
\]
A positive Kac pair at $\beta$ replaces $z$ by
$y=v^{-1}s_\beta u$. The reflection increases Bruhat order, since
both $v^{-1}\beta$ and $u^{-1}\beta$ are positive. For the reflected
Verma to contain $L_d$ one needs $z<y\le d$, which forces $y=d$.
This determines $s_\beta=vdu^{-1}=s_i$ in each row. But $s_i$ is a
left descent of both entries, so both physical labels on this root
are negative. This excludes the required wall and proves survival
in all three cases. The sign here also fixes the orientation of the
Focks in Section~\ref{sec:N3char}.

As a check on the orientation, the program \path{miura_checks.py} in \cite{FlohrChecks}
expands the normally ordered product of the factors
$\sqrt M\,\partial+J_i$ in order, with
$\sum_i J_i=0$ and current pairing $\delta_{ij}-1/N$.
For $N=2,3$ this gives \eqref{eq:miura-det-final} symbolically
in grades one and two. For $\xi=\rho$, $N=2,3,4$ and $M=1,4$ it
also tests the table directly. In the reference Fock
$F_{w_0z,w_0}$ the ground map is invertible. In its PBW coordinates
the positive modes and the zero modes minus the character of $d$
have a common kernel of dimension one in the indicated grade.
Appending the rows of the ground map for $F_{u,v}$ gives full
column rank in all $44$ cases. This tests survival even at points
where the ground map has corank four.

\paragraph*{Extension groups.}
We first record two consequences of the ground calculation.
For any $u,v$, the class of $F_{u,v}$ in the Grothendieck group equals $[\Delta_{v^{-1}u}]$.
Indeed the ground map identifies the traces of every degree-zero word
at generic parameters. The traces are polynomial on each grade and
therefore agree everywhere. Finite length follows by sorting the
second array as explained below. The traces distinguish classes by
separating simple slices at the first energy where multiplicities
differ. Second, there is an exact sequence
\begin{equation}\label{eq:first-BGG}
 \bigoplus_i\Delta_{s_i}\longrightarrow\Delta_e
       \longrightarrow X\longrightarrow0 .
\end{equation}
To see this, apply \cite[Theorem~5.2]{AF} to
$(\lambda^*,\lambda^*)$ with $\lambda^*=-w_0\lambda$.
With $\xi^*=-w_0\xi$ the terms in degree $j$ have parameters
$a\xi^*-t\xi^*$ for $\ell(a)=j$. Take the exact restricted dual.
Each dual ground map is invertible by \eqref{eq:miura-det-final}
since the second array is $-\xi^*$. Simultaneous action by $w_0$
gives Verma label $w_0aw_0$ and sends the dual simple to $X$.
This proves \eqref{eq:first-BGG}. For each $i$ the corresponding
cover occurs in the kernel with multiplicity one and no other
generator contains it, so every first map is nonzero.

We prove $\operatorname{Ext}_{\mathcal O}^1(X,F_{u,v})=0$ whenever
$\ell(u)+\ell(v)\ge2$. If $z\ne e$, a lift of the top of $X$ to a short exact
sequence $0\to F_{u,v}\to E\to X\to0$ generates a map $\Delta_e\to E$, since the submodule
$F_{u,v}$ starts at strictly greater energy. For $\ell(z)\ge2$
none of the $L_{s_i}$ occurs in the Fock. The restriction to
$\ker(\Delta_e\to X)$ is therefore zero by \eqref{eq:first-BGG},
which gives a splitting.

When $\ell(z)=1$ and the total length is three, the two possibilities
are the last two rows of the table. Only the $\Delta_{s_j}$ generator
can have nonzero image. Its image map would be a nonzero multiple of
the ground map, since the Fock ground is a line. Its restriction to
$\Delta_d$ would then be nonzero by \eqref{eq:cover-annihilator}.
But the two composites from $\Delta_d$ to $\Delta_e$ through
$\Delta_{s_i}$ and $\Delta_{s_j}$ are proportional nonzero embeddings.
The first has zero image in the Fock. This contradiction gives a
splitting also when the reflections commute.

To reduce the two lengths, for a common left descent $s$ of $u,v$ put $A=F_{su,sv}$,
$B=F_{su,v}\simeq F_{u,sv}$ and $C=F_{u,v}$. The axial calculation
tensored with the perpendicular bosons yields exact sequences
\begin{equation}\label{eq:crossing-pair}
 0\longrightarrow Z\longrightarrow A\longrightarrow B\longrightarrow0,
 \qquad
 0\longrightarrow B\longrightarrow C\longrightarrow Z\longrightarrow0 .
\end{equation}
Here $Z$ is the axial simple times the perpendicular Fock and
$B$ starts above $X$. At opposite descent signs, simultaneous
reflection gives a ground-preserving isomorphism instead.

It remains to prove the base case $u=v=s$. The first row of the
table gives $\Hom(X,C)=0$ because its ground map is nonzero on
$\Delta_s$. Now $A=\nabla_e$ and $B=\nabla_s$ by the dual ground
test. The multiplicity of $L_s$ is one in both $A$ and $B$, hence
zero in $Z$. Since $B$ has simple socle $L_s$, $\Hom(Z,B)=0$.

To treat generalized highest characters, use the negative-level
localization of \cite[Theorems~1.3.7, 6.3.1, (6.4) and
Remark~6.3.3]{DhR}. The fixed-twist equivariant heart in the
monodromic block is highest weight by \cite[Remark~1.3.9]{DhR}.
Locally on the right torus torsor the infinitesimal monodromies
minus the specified twist are commuting nilpotent natural operators.
They are independent of the local section since the transition
maps act by torus translations. Their simultaneous vanishing is
equivariance with the given character. On an extension of two
equivariant objects each operator factors from the quotient to the
subobject. The standards, costandards and their simple subquotients
have the prescribed twist. First $\Hom(Z,B)=0$ puts $C$ in this
heart. Then $\Hom(X,C)=0$ puts every extension of $X$ by $C$ there.

In this finite highest-weight block $\Delta_e$ is the maximal
standard, hence projective. For $K=\ker(\Delta_e\to X)$,
\eqref{eq:first-BGG} and standard--costandard orthogonality give
$\Hom(K,A)=0$ and $\dim\Hom(K,B)\le1$. Thus
$\operatorname{Ext}^1(X,A)=0$ and $\dim\operatorname{Ext}^1(X,B)\le1$
in the equivariant heart. The first sequence in
\eqref{eq:crossing-pair} gives $\operatorname{Ext}^1(X,Z)=0$
since $\Hom(X,B)=0$. The socle inclusion $X\hookrightarrow Z$
cannot lift to $C$, so its connecting class spans
$\operatorname{Ext}^1(X,B)$. Exactness of the second sequence gives
$\operatorname{Ext}^1(X,C)=0$, as required in the full category.

For the induction with total length at least four we need only
$\ell(z)\le1$. Then $\ell(v)>0$. Choose a left descent of $v$.
At opposite signs, simultaneous reflection decreases $\ell(v)$ and
preserves the total length. At a common descent $A$ and $B$,
using $B=F_{u,sv}$, have smaller second length and total lengths
at least two. The first sequence in \eqref{eq:crossing-pair} gives
$\operatorname{Ext}^1(X,Z)=0$ using $\Hom(X,B)=0$, and the second
gives the assertion for $C$. This completes induction on $\ell(v)$.
For $u=v=w$ of length at least two the same sequences give
$\Hom(X,C)=0$ by induction, since $Z\subset F_{sw,sw}$ and
$\Hom(X,B)=0$. This proves \eqref{eq:lift-vanishing}.

\paragraph*{Lifting through the whole positive charge cone.}\label{par:lift-all}
Write a physical charge as $\nu=\sqrt M\beta$, $\beta\in P$, and
filter by the height of $\beta+\lambda\in Q_+$ above $-\sqrt M\lambda$, the sum of its simple-root coefficients. Each truncation
is a principal module. Its last layer is a finite direct sum of
ordinary Miura Focks with the shifted grading. To apply
\eqref{eq:lift-vanishing} we have to identify the summands of this
layer in the block of $X$.

We first locate the ordinary Miura Fock of charge $\nu$ in its linkage block. The point
is to control its composition factors even when different blocks
have the same ordinary character. Write its centered array as $A-tB$ in the units of the ground determinant, so here $A=B=\rho-\beta$. Sort $B$ into its dominant chamber by a sequence of physical adjacent swaps. When $(B,\alpha)<0$ and $(A,\alpha)\ge0$, the axial Kac labels have opposite signs or one is zero. Both rank-one Focks are irreducible Vermas of the same character, so simultaneous reflection gives an isomorphism. If both pairings are negative use the two rank-one exact sequences displayed above. The other two Focks can be written with second array $s_\alpha B$, and belong to the same integral linkage block as the original central character. Induction on the number of strict inversions of $B$ thus puts the Fock in that block and proves finite length.

The induction starts when $B$ is weakly dominant. The determinant on the dual Fock has no positive Kac pair, by irrationality of $t$ and $-B\le0$ in the dominant order of root pairings. The dual ground map is an isomorphism in each grade, so the starting Fock is costandard. By \cite[Definition~3.8 and Theorems~7.1 and~8.10]{Dhillon} the costandard belongs to its linkage block. For these integral arrays, irrationality of $t$ forces each integral affine reflection to exchange two entries of $A$ with $B$ fixed, up to simultaneous permutations. Hence there are at most $N!$ highest characters, including for singular arrays. Every nonzero subquotient has a simple subquotient with one of these bottom energies. Exactness of generalized energy spaces bounds the length of a strict filtration by the sum of the dimensions at these finitely many distinct energies.

For the regular pair of a dominant diagonal $\lambda$, the affine integral coroot index of each finite root is fixed by its pairing with $\lambda+\rho$, since the independent coefficients of $1,t$ must agree. The integral group is the finite Weyl group translated by $\lambda+\rho$, with trivial finite stabilizer. This gives the finite Bruhat block used above. Singular arrays cannot lie in this regular block.

Let $X=X_\lambda$, $\xi=\lambda+\rho$. In the regular block comparison of the coefficients of $1,t$ forces $\rho-\beta=u\xi=v\xi$. Thus $u=v=w$, and there is just the one leading orientation $w=1$. The ordinary leading inclusion is the screening kernel of \cite[(3.16), Theorems~4.3 and~5.2]{AF}, with its unique one-dimensional ground. For $w\ne e$ both groups in \eqref{eq:lift-vanishing} vanish.

Start with the ordinary inclusion of $X$ at $-\sqrt M\lambda$. Pull back the next truncated layer along the map already obtained. All Focks outside its block have zero Hom and first extension from $X$. Within its block every positive-height Fock is one of the equal nonidentity orientations just treated. Thus the pullback splits and the splitting over the old map is unique. These compatible maps take values in the lattice coset itself.
Indeed, for a fixed energy bound $E$ only finitely many charges $\nu$ satisfy $\|\nu-H\|^2/2\le E+\|H\|^2/2$. Hence the inverse limit in each grade is the ordinary direct sum. The result is injective by the specified leading projection.

For a possible embedded completely degenerate $T_{\lambda,\mu}$ the same coefficient comparison gives $u(\lambda+\rho)=v(\mu+\rho)$; the dominant representatives agree, so $\lambda=\mu$. Taking the least charge of its ground identifies its first nonzero projection with the unique ordinary inclusion. Cyclic generation ensures that this projection is a module map and fixes its scalar. Thus the lifts exhaust the embedded completely degenerate simples in every weight-lattice coset.

For multiplication, take the span of the coefficients of the actual lattice intertwining operator on two such lifts. The Jacobi identity makes this span a principal submodule. It lies in one integral energy progression, is bounded below and has finite-dimensional graded pieces. The two inputs are $C_1$-cofinite; Miyamoto's Key Theorem with $m=1$ \cite[p.~2]{MiyFusion} applies to the surjective intertwiner onto its coefficient span. Consequently the target lies in the $C_1$-cofinite tensor category in which \cite[Theorem~4.6]{CDNaxis} computes their tensor product. It is a quotient of that finite semisimple product. Every resulting simple is one of the unique diagonal lifts just identified. The normalized lift and multiplicative closure in the subsequent induction have therefore both been proved for any actual triangular principal map.

\paragraph*{Comparison of the lattice and diagonal products.}\label{par:rectangle-descent}
The lattice product on the lifts and the canonical graph multiplication now act on the same multiplicity-free sum. Their
comparison can be made on powers of a single generator, without a
uniqueness assumption on braided autoequivalences. Work in the weight-lattice extension with the auxiliary lattice of Proposition~\ref{prop:det-return}. The canonical diagonal algebra has the same decoration: its pointed factor has self-braiding $q_0(a)^{-M}$ as computed in Lemma~\ref{cfin:lem:aux}, where $q_0(a)=\exp(\pi i\,a(N-a)/N)$. Since $2N\mid M+M'$, its value is $q_0(a)^{M'}$, precisely that of $V_{\sqrt{M'}(Q+\omega_a)}$. Classification of pointed braided categories transports the canonical algebra, with all its multiplication channels, to the same principal-times-lattice category. Equivalently this is the decoration in the proof of Theorem~\ref{thm:KL}. By the Fock argument the lifted diagonal simples form a multiplicity-free algebra in this category.

Compare iterated products of the decorated first fundamental $G$. The coefficient of a fixed Young shape in its $n$th power is a pairing between the two irreducible Hecke multiplicity spaces. Braid invariance gives at most one such pairing up to scalar: either one radical is nonzero and the pairing vanishes, or it intertwines one irreducible with the contragredient of the other. This applies to the lattice and canonical algebras with the same scalar from the decoration. The determinant coefficient is nonzero in both by Proposition~\ref{prop:det-return} and by the canonical multiplication.

It remains to show that every shape occurs in the lattice product. Consider the rectangle $(d^N)$ in $G^{\boxtimes dN}$. Its unit coefficient is nonzero by restricting the $d$ groups of $N$ inputs to their determinant lines and multiplying the units. For a given shape $\lambda$ choose $d\ge\lambda_1$ and let $\lambda^c=(d-\lambda_N,\ldots,d-\lambda_1)$. The cut $(\lambda,\lambda^c)$ in that rectangle has Littlewood--Richardson multiplicity one, by duality of the corresponding polynomial modules with determinant twist. The nondegenerate rectangle pairing is block diagonal under restriction to the two Hecke subalgebras: inequivalent pairs of intermediate labels cannot pair. Its restriction to this matched block is therefore nonzero. This forces the coefficients of $\lambda,\lambda^c$ and their opposite vacuum product all to be nonzero. This argument works for arbitrarily large shapes and does not require a simple quotient of the lattice algebra.

Identify underlying simple summands temporarily. At fixed $n$ and shape $\lambda$, the two coefficient morphisms then differ by a scalar $c_{n,\lambda}\ne0$. Rescale the comparison on the generator $G$ so the determinant scalar is one, using an $N$th root. Inserting the determinant line of the last $N$ factors shows
\[
 c_{n+N,\lambda+(1^N)}=c_{n,\lambda}.
\]
Indeed choose a splitting of the canonical determinant map, which also splits the normalized lattice map. Associating these $N$ factors first gives precisely the original $n$-fold map on either side. The scalar thus depends only on the $\mathfrak{sl}_N$ weight. Multiplying each simple summand by its scalar intertwines every iterated product of $G$. To obtain the binary multiplication on any two summands, precompose their product with powers of $G$ projecting onto them. These projections split since the finite tensor products are semisimple, so the equality after precomposition implies equality of the binary morphisms. On the neutral charge this gives the required algebra isomorphism with $V_{N,k}$ and hence the conformal inclusion. It also identifies the canonical currents $M_a$ in the corresponding full lattice cosets. The $N$th-root choice changes the comparison by a coset character and has no effect on the neutral algebra.

\subsubsection{A compatible induction on the number of slots}\label{sec:cut-conditions}
It remains to construct the principal map. The induction keeps
track of all cuts at once, since a charge supported on a shorter
interval may occur on several cuts.

A slot is one coordinate in the defining representation. Write
$Q_s=A_{s-1}$ for $s$ slots, $\mu_s$ for the ordinary ordered
Miura embedding and $m=N-1$. We denote the simple-root coordinates of a charge in lattice units by $\gamma_i$. An $i$-cut retains the charges with
zero coefficient at the $i$th simple root. On a positive charge
cone this is a quotient of vertex algebras. On a module, heights
are measured relative to its leading charge.

Writing $\mathcal W_s$ for the principal algebra in $s$ slots, a marked map $\phi_s$ from $\mathcal W_s$ to $V_{\sqrt M Q_s}$ has neutral part $\mu_s$ and the prescribed
rank-one stress tensor on each simple axis. On the $i$-cut we
require the ordered Miura composition of $\phi_i$ and $\phi_{s-i}$
with the intervening Heisenberg factor. The size-one principal
algebra is trivial. Coassociativity of the neutral maps is given
by \cite[Theorem~6.1 and \S7.1]{GenraCut}.

\begin{theorem}[Marked conformal lattice realization]\label{thm:cutinduction}
For every $M\ge1$ and $N\ge2$ there are compatible marked principal embeddings and conformal inclusions $V_{N,M+2}\subset V_{\sqrt M Q_N}$. The induced Hamiltonian and translation are the shifted lattice operators on every coset. The induction uses the following three facts.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.7em]
\item In a triangular principal map, each diagonal simple with leading momentum $-\sqrt M\lambda$ has its normalized lift, and no different reachable neutral Fock contains the same embedded simple. Products of completely degenerate inputs in the lattice have coefficient image a quotient of their semisimple principal fusion product.
\item Under the neutral Miura action at irrational level each Fock space lies in the linkage block of its ground. At $p=\sqrt M(1,\ldots,1,-m)$ the relative screened correction of Section~\ref{ho2:sec:terminal-screened-tangents} holds: a product and translation cocycle at $p$, taken modulo the vacuum module on the first $m$ slots tensored with the transverse Fock space, is inner, represented by a zero mode modulo this subspace.
\item The prescribed rank-one construction has nonzero fundamental vacuum pairing, and the determinant and root-lattice descent of Section~\ref{sec:det-descent} apply to these diagonal lifts.
\end{enumerate}
For (i) use the ordinary extension and determinant computation of Section~\ref{sec:det-descent} and its lifting through finite charge layers on p.~\pageref{par:lift-all}. The linkage calculation there and the simultaneous screening argument in Section~\ref{ho2:sec:terminal-screened-tangents} prove (ii). For (iii) use the rank-one theorem cited in Proposition~\ref{prop:det-return}, the determinant pairing in its proof, and the comparison of all rectangle products on p.~\pageref{par:rectangle-descent}. The proof below constructs an algebra on the first $m$ slots indexed by partitions. For $M=1$ one extra component of the cubic, indexed by the hook $(2,1)$, must be determined. At size $N$ it uses only the already constructed module lifts in fewer slots until the size-$N$ principal map exists.
\end{theorem}

\begin{proof}
\emph{Restriction of a normalized lift to a cut.}
For $s<N$ write $X_s^\lambda$ for the diagonal simple in $s$ slots, and $F_p$ for the Heisenberg Fock space of physical momentum $p$. Write $j_s^\lambda:X_s^\lambda\hookrightarrow F_{-\sqrt M\lambda}$ for the ordinary negative Fock inclusion and $I_s^\lambda$ for its charged lift with this leading map. Suppose the lower-size principal maps already have the cut identities. In the ordinary Fock, the product of the diagonal simples on the two Levi blocks in their negative-momentum realizations and the intervening Fock contains the leading exponential. It is stable under $\mathcal W_s$ by the neutral coproduct. It therefore contains the entire cyclic submodule $j_s^\lambda X_s^\lambda$. Denote this inclusion by $d_i$ and the projection to the $i$-cut by $\pi_i$. On any cut on which the leading ground survives, the maps
\begin{equation}
 \pi_i I_s^\lambda,\qquad
       (I_i^{\lambda_L}\otimes I_{s-i}^{\lambda_R}\otimes 1)d_i
 \label{eq:marked-cut-square}
\end{equation}
are homomorphisms for the same principal action: for the first this is the cut of $\phi_s$, for the second it is the ordered coproduct followed by the two lower maps. Here $\lambda_L,\lambda_R$ are the restricted Dynkin labels. Identify the spectator Focks at their actual momenta and normalize the tensor-product ground at the same exponential. Orthogonal Levi root lattices act by the tensor product of their lattice modules; a change of coset cocycle basis fixing this leading identification gives the same two module maps. Their difference has zero leading projection. A first nonzero charge of the difference would embed the simple in a different neutral Fock, contrary to (i). Thus \eqref{eq:marked-cut-square} is an equality on all descendants. It also holds after successive cuts, by coassociativity. This constructs both maps before appealing to uniqueness.

\emph{The algebra on the left cut.}
Fix the coefficient $\gamma_m=j\ge0$, so the last coordinate is $-j$. We call this the outer sheet $j$. The orthogonal complement of $Q_m$ in the ambient Cartan supplies a Heisenberg factor, the outer Fock space, with momentum fixed by $j$. On this sheet take the sum of the
lifts in the first $m$ slots for all partitions $\lambda\vdash j$ with at most $m$ rows, with the coordinates of the leading charge in reverse row order, tensored with the outer Fock of sheet $j$. Add zero rows on the bottom. The leading physical slot vector in lattice units is
\[
 (\lambda_m,\ldots,\lambda_1,-j).
\]
These spaces are subspaces of $V_{\sqrt M Q_N}$ by its coset decomposition. Their sum over $j$ is a vertex algebra. Outer charges add in the lattice product. By (i) its coefficients lie in the semisimple principal tensor product. At fixed output sheet the polynomial tensor rule supplies partitions of the sum of the sizes, and the uniqueness of the lifts on p.~\pageref{par:lift-all} excludes off-diagonal outputs and additional copies. This construction requires no tensor category of $V_{N,k}$-modules. On every individual summand projection to its leading Fock is injective, also after tensoring with the spectator. The $i$-cut therefore kills exactly the channels of length $>m-i$: among surviving components of a vector select a minimal leading charge in the old positive-root order. It is distinct from every other surviving minimal charge, and no longer partition killed by this cut can contribute there. This proves the kernel claim in every grade.

\emph{Constructing the left generating fields.}
We first specify the stress tensor and the spin-three Miura field (the cubic) according to the partition of each sheet. On sheet zero take the ordered Miura product with $\phi_m$ on the first $m$ slots. For the column $(1^j)$, $1\le j<m$, use the determinant component of the already chosen terminal $(j+1)$-slot stress or cubic, after adjoining the first $m-j$ neutral slots by ordered Miura. For $j=1$ this uses the prescribed two-slot stress tensor and the ordinary spectator cubic. Take the oscillator vector at the leading momentum of the column and transport that vector through $I_m^{\omega_{m-j}}$. We take column components in the direct sum of simple modules
just constructed on the first $m$ slots. The stress correction is a double derivative of the corresponding transported ground, since module maps commute with translation.

We check first that the vector belongs to the source of the
transport map. Cut the first $m$ slots at $\alpha_{m-j}$, the node of $\omega_{m-j}$. The last $j$ and the first $m-j$ slots each contribute their vacuum factor, with the independent Heisenberg oscillators. The ordinary negative fundamental lies inside that Levi module by cyclic generation from its ground. Through relative grade three they agree as subspaces: in the Weyl numerator a permutation crossing the fundamental gap of two displaces an entry across it in each direction and first contributes in grade at least four. The other terms give exactly the two Levi vacuum numerators. This proves the required inclusion through grade three.

For a proper cut retaining $d=m-i\ge j$ old suffix slots, the restriction of the proposed field and the field formed after the cut have now been defined by taking the same terminal $j+1$ fields, adjoining neutral blocks, and applying the charged module maps. Their ordinary vectors agree by associativity of ordered Miura. Equation \eqref{eq:marked-cut-square} sends this equality into the same physical module on that face. In this comparison the charged fields on the prefix are obtained by its vacuum embedding. At spins two and three the ordered block formula uses stresses, cubics, their derivatives and free currents, so there is no product of two positive-spin principal block generators at those weights.

For $d<j$ the column disappears, as does its suffix counterpart. The terminal column at $j=m$ is free to vary in the old vacuum times the transverse Fock. Such changes vanish on all proper cuts.

At $M=1$ there are two additional cases. In physical weight at most three the only noncolumn partitions that can enter the generators are $(2)$ and $(2,1)$, of ground weights two and three. Indeed at fixed $j\ge2$ the smallest noncolumn is $(2,1^{j-2})$ when allowed, with weight $j$; moving a box to an earlier row increases the weight. For $M\ge2$ these weights are already above three.

The $(2)$ component at $M=1$ vanishes on its leading simple-root face: the spectator cubic is linear in the prescribed rank-one stress and its derivative and has no $2\alpha_m$ term. No column can reach this leading charge. Injectivity then kills the whole $(2)$ component.

The $(2,1)$ component of the cubic is one ground line. In size three its coefficient is determined in the last step below. In larger sizes transport that fixed scalar on the last three slots through the normalized lift for the partition $(2,1)$ on the first $m$ slots. On a surviving cut the hook has the normalized ground of the smaller embedding by \eqref{eq:marked-cut-square}; on a cut crossing either of those two roots it vanishes.

The hook can reach the leading charge of the determinant column.
At $j=3$ we therefore subtract the entire transported hook before
reading the oscillator vector of that column. The subtraction commutes with every cut by \eqref{eq:marked-cut-square}. Thus the same proof of equality on faces applies. For $d<j$, a suffix hook that survives is accounted for separately by precisely this rule.

\emph{A homomorphism from the right.}
At the opposite end we construct a homomorphism $\psi_N$ modulo all charges with $\gamma_1>1$. Here the sheets are indexed by $\gamma_1$. On sheet zero take the first spectator and the given embedding on the last $m$ slots. In the entirely neutral model vary the raw Virasoro stress of the first two slots by $\partial^2 e^{\sqrt M\alpha_1}$. The coefficient at $\gamma_1=1$ is a derivation along the neutral map: the positive sheet is a square-zero ideal. Its values on stress and cubic belong to the old negative fundamental on the last $m$ slots times the outside spectator. In fact their oscillator grades are two and three, the unchanged last $m-1$ slots enter by their Levi vacuum, and the preceding grade-three character calculation applies with fundamental at the opposite end. The principal algebra is vertex-generated by stress and cubic in size at least three. The leading symbols of successive first products of the cubic generate the successive power sums, modulo earlier generators, by a single Wick contraction. Thus the whole derivation takes values in that module. Transport it through $I_m^{\omega_1}$ times the outside Fock. It remains a derivation for the charged zero-sheet map, including the right action by skew-symmetry. Adding it to that map gives $\psi_N$. On cut $i>1$, \eqref{eq:marked-cut-square} and the neutral coproduct identify this with the ordered composition of $\psi_i$ on the prefix and $\phi_{N-i}$ on the suffix. At $i=1$ only the latter remains.

\emph{Matching the two maps.}
For this comparison $P=(1,2,\ldots,m)$ denotes the simple-root coordinate vector of $p/\sqrt M$, not the weight lattice. A box with top $R$ retains $0\le\gamma_i\le R_i$ for all $i$. Its proper faces are the cuts $\gamma_i=0$ and their intersections. Use the box with top $P$ for $M\ge2$ and also the box with top $P'=(1,\ldots,m-1,m+1)$ for $M=1$. Inductively retain, at each smaller size $s$, a product $g_s$ of exponentials of zero modes of weight-one fields of positive charge that takes $\psi_s$ to $\phi_s$ on its box. Choose $g_2=1$ and require $g_s=h_sg_{s-1}^{\rm ext}$, with $\mathrm{ext}$ denoting extension by the identity on the extra slot, where the new gauges in $h_s$ have support on every simple root of the $s$ slots. Extend $g_m$ to the first $m$ slots. On cut $i$ all its factors of size $>i$ disappear and the others give $g_i$ on the prefix. Prefix bounds are inside the box where that equality is known. Hence $g_m^{\rm ext}\psi_N$ agrees with the left generating fields on every proper face. This comparison uses the chosen embeddings themselves, including their intertwiners on descendants.

In the first box with $P$ removed the left fields satisfy all relations. A relation dies on cut one, so the kernel calculation leaves only full-length partitions. On these sheets the only such partition is the determinant and its first charge is $P$. At the first physical momentum $q$ where the two homomorphisms differ, their difference is a derivation $d$ from the ordinary principal algebra to the neutral Fock $F_q$. Unless $q=\sqrt M(\rho-w\rho)$ for some $w\in S_N$, it is inner. Here is a proof. Acting on $F_0\oplus F_q$ by the graph of $d$ gives an extension of the two full neutral Focks; the two diagonal actions are the ordinary ones and the off-diagonal entry is the lattice field for $d$. The extension splits as a principal module since the linkage blocks are disjoint. Indeed comparing rational coefficients of $1,t$ in the two shifted arrays gives the displayed exceptional charges. Write the splitting as $v\mapsto(v,f(v))$. Both actions have lattice translation since the changed stress is a double derivative. Thus $f$ commutes with translation, $f(\one)=0$ since $\partial$ is injective at $q\ne0$, and $f|_{\mathcal W_N}=d$. Apply the module identity to $a(-1)\one$ for a Heisenberg vector $a$ and use skew-symmetry. Its residue gives
\[
       (a,q)d(w)=-f(a(-1)\one)_{(0)}w .
\]
Taking $(a,q)\ne0$ gives the required weight-one zero mode. All nonterminal full-support charges are nonexceptional. For an exceptional charge the $i$th simple coordinate is $\sum_{a\le i}(\pi(a)-a)$ for a permutation $\pi$. Positivity and the upper bounds successively force $\pi(a)=a+1$, so the only full-support exception in the first box is $P$. In the extra sheet the last coordinate is $m+1$, greater than the largest possible $N-\pi(N)$. Correct the right map in increasing charge height. Each correcting exponential acts on the full lattice and its cosets, by positive charge and finiteness at fixed energy. These full-support corrections preserve the proper cuts.

At $P$, represent each homogeneous basis element of $\mathcal W_N$ by a word or linear combination of words of the same weight in the generating fields and evaluate these expressions on the left. Its product and translation defects lie in $E_p$, the old vacuum times the transverse Fock. This follows from the determinant kernel and the injective leading projection. Subtract the homomorphism obtained from the right cut. The resulting cochain is a derivation modulo $E_p$. Applying the screening of momentum $b\alpha_i$ for $i<m$, where $b^2-\sqrt M b=1$, gives a derivation into $F_{p+b\alpha_i}$ of ground weight one. The calculation of Section~\ref{ho2:sec:terminal-screened-tangents} makes these multiples of the screened exponential zero modes. One current $a(-1)e^p$ cancels them simultaneously since the old simple roots are independent.

This argument also applies at $M=1$: $b^2-\sqrt M b=1$ excludes $b=\pm\sqrt M,\pm2\sqrt M$ there. In sizes at least five $p+b\alpha_i$ has more than four nonzero coordinates, in size four it cannot split into opposite pairs, and in size three its squared norm is $6M+2b^2>4$, exactly the tests in the cited calculation.

After this correction, the difference on the cubic lifts to the tensor product of the old vacuum with the transverse Fock space. On the stress it is the double derivative of a terminal ground. Indeed for a weight-one current the translation and energy terms in its zeroth product with the old stress cancel by skew-symmetry, and every remaining term is a double derivative. Choose these two terminal coefficients of the left map to match. This gives equality on the first box and kills every determinant-sector relation by leading projection.

For $M=1$ the only other full-length partition of ground weight below $2N$ is $(2,1^{m-1})$, leading at $P'$ and of weight $N$. Starting at the full column, adding a box in row $a$ to the partition $\lambda$ costs $M(|\lambda|+1+\lambda_a-a)$. The first box costs $MN$ and each possible second box costs at least $MN$. Thus in the enlarged box punctured at $P'$ the left map is again a homomorphism. The first possible full-length discrepancy on sheet $m+1$ occurs at $P'$.

Match every additional noncorner charge as above. For $N\ge4$ both generator fields at $P'$ vanish by weight; for $N=3$ the only possible difference is the cubic ground. Set its free hook coefficient to the value in the right map, using the ground lift on the first $m$ slots. No smaller charge or proper face is affected. This determines the three-slot hook used above without invoking any larger size. Consequently equality holds at $P'$ on every word, and the entire extra hook discrepancy vanishes by injectivity. These size-$N$ gauge factors give $h_N$ as required.

Finally the fixed strong generators have weights $2,\dots,N$. Every singular product has output weight at most $2N-1$. The proper faces, the determinant and the one possible extra hook account for every full-length channel up to this weight. Freeness of the irrational principal algebra and its singular-product presentation now give the homomorphism in the untruncated lattice. Simplicity gives injectivity. Its cut identities are the induction data at the next size. At size two the prescribed rank-one map starts the induction for every $M$. Apply (i) at the new rank and use the prescribed simple-root restrictions in (iii) to pass to the root-lattice diagonal. This completes the induction.
\end{proof}

Section~\ref{ho2:sec:four-lattice} gives an independent exact check at
$(N,k)=(4,4)$: the principal relations through output weight seven and
the two additional longitudinal products at $M=2$ hold, and the new
axial amplitude is $-3(M+4)/(4M)=-9/4$. These normalized coefficients
cannot be specialized directly to $M=1$. That substitution gives
$-5248800$ as the coefficient of $q(-1)^2e^{\alpha_2+2\alpha_3}$ in the
difference of the cubic product $W_{(3)}W$ from its neutral principal relation on the
$\alpha_2,\alpha_3$ face. Here $q=\alpha_2$, the axial stress coefficient
is $-4/9$, the fundamental has leading exponential coefficient one, and
$W$ uses \path{checks/dec04/certificates/principal_a3/uniform_coefficients.json}.
The hook construction at $M=1$ uses its independently matched coefficient.

\paragraph*{The conformal normalization.}
The embedding fixes translation and the Hamiltonian. Splitting
off the vacuum as a module is a further question, relevant to
Section~\ref{main:A3}. For the bare shift $H=\sqrt M\rho$ one has
$L_1^H v(-1)\one=-2(H,v)\one$. A functional annihilating
$L_1^H U_1$, where $U_1$ is the weight-one subspace of the shifted lattice algebra, therefore vanishes on the vacuum. The charged stress
tensor may change $L_1$ while preserving $L_{-1}$ and $L_0$.
For example, let $T^0$ be the bare shifted stress tensor and let $\ell_H$
extract the coefficient of $e^{2H}$ in weight zero. Then $\ell_H L_1^H=0$,
since only charge $2H$ contributes and
$L_1^H v(-1)e^p=(v,p-2H)e^p$.
For a weight-zero primary $F$ of strictly positive root charges with regular
self-product, $F_{(-1)}$ raises charge height at fixed weight and hence is
locally nilpotent. Since $[L_1^H,F_{(-1)}]=-F_{(0)}$ and
$[F_{(-1)},F_{(0)}]=0$, the stress $T=T^0+\partial^2F$ gives
$L_1^T=L_1^H+2F_{(0)}=e^{2F_{(-1)}}L_1^H e^{-2F_{(-1)}}$.
Thus $\ell_H e^{-2F_{(-1)}}$ annihilates $L_1^T U_1$.
For $F=\kappa e^{2H}$ its value on the vacuum is $-2\kappa$,
giving the normalization for $\kappa\ne0$ in that gauge. In general we
deduce the splitting from regularity.

\Needspace{9\baselineskip}
\section{Strong rationality}\label{main:A3}
The marked inclusion now gives us a supply of modules. Before
decomposing them we prove that every grading-restricted generalized
$V_{N,k}$-module is semisimple. The proof uses two different features
of the construction. The diagonal multiplication gives a finite
tensor category. The lattice supplies a one-dimensional space at the
smallest possible energy, which fixes the normalization of a
projective character.

The key step is to show that a simple projective whose open Hopf links act by
a Galois conjugate of the Frobenius--Perron character is one of
the invertible modules $M_a$ of Theorem~\ref{thm:KL}. Tensoring
with its inverse makes the vacuum projective. Rigidity then gives
semisimplicity. Throughout the
argument the characters of the $M_a$ are available directly from
their principal decompositions.

\subsection{The simple-current characters and their leading term}\label{sec:characters}

The formula for the vacuum and the formula for $M_a$ differ only
by a shift of the summation coset. Under the modular transformation
$S$ the zero term of the dual sum is independent of this shift.
This explains the common leading coefficient in
Theorem~\ref{thm:asymptotic}.

\subsubsection{The Weyl--theta formula}
Here $W=S_N$ and $\ch Y=\operatorname{tr}_Y q^{L_0-c_{N,k}/24}$ for a module $Y$. For $w\in W$ put
\[
 K_w=k-w-w^{-1}=M+(1-w)(1-w^{-1}),\qquad L_w=(Q,K_w),
\]
the lattice with underlying group $Q$ and form $(x,K_wy)$.  It is even, and positive definite since the eigenvalues of $w+w^{-1}$ lie in $[-2,2]$ and $k\ge3$.  For a coset $X=x+Q$ of $Q$ in $Q\otimes\Q$ put
\[
 \Theta_w(X;\tau)=\sum_{y\in X}q^{\frac12(y,K_wy)},\qquad q=e^{2\pi i\tau}.
\]
One has $\Theta_{uwu^{-1}}(uX)=\Theta_w(X)$ and $\Theta_w(-X)=\Theta_w(X)$.

\begin{proposition}\label{prop:character}
For $a\in P/Q$,
\begin{equation}\label{eq:chi}
 \ch M_a=\sum_{\lambda\in P^+\cap(a+Q)}\ch L(\lambda,\lambda)
 =\frac1{|W|\,\eta(\tau)^{r}}\sum_{w\in W}\sgn(w)\,\Theta_w(\rho+\omega_a+Q;\tau).
\end{equation}
In particular the vacuum character is the sign-isotypic combination of the theta functions of the lattices $L_w$ indexed up to conjugacy by the $p(N)$ partitions of $N$ at the coset $\rho+Q$.
\end{proposition}

\begin{proof}
Writing $c=c_{N,k}$, for irrational $\Psi$ the character of $L(\lambda,\mu)$ is the alternating sum \cite{AF} \[\ch L(\lambda,\mu)=\eta^{-r}\sum_{w\in W}\sgn(w)\,q^{h_{\lambda,w\cdot\mu}+r/24-c/24},\qquad w\cdot\mu=w(\mu+\rho)-\rho.\]  For $\mu=\lambda$ and $x=\lambda+\rho$, \eqref{eq:hlm} gives the exponent \[\frac{|x-\Psi wx|^2}{2\Psi}=\tfrac12\bigl(k|x|^2-2(x,wx)\bigr)=\tfrac12(x,K_wx),\] the constants cancelling because $-c/24+r/24=M|\rho|^2/2$.  Replacing $x$ by $ux$ conjugates $w$, so the sum over dominant regular $x$ is $|W|^{-1}$ times the sum over all regular $x\in\rho+\omega_a+Q$; a non-regular $x$ is fixed by a reflection $s$, and the terms of $w$ and $ws$ cancel.
\end{proof}

More generally, for $g\in W$ and a coset $X$, $\Theta_g(X)/\eta^r$ is the sum of the characters of the Verma modules of $W^\Psi(\mathfrak{sl}_N)$ of highest weights $h_{x-\rho,\,gx-\rho}$, $x\in X$.  The exponents $\frac12(y,K_gy)$, $y\in X$, all agree modulo $1$, so that $\Theta_g(X)/\eta^r$ is an eigenvector of $T:\tau\mapsto\tau+1$, exactly when
\begin{equation}\label{eq:locality}
 x\in L_g^*=K_g^{-1}P,
\end{equation}
because $\frac12(x+q,K_g(x+q))-\frac12(x,K_gx)=(K_gx,q)+\frac12(q,K_gq)$ and $L_g$ is even.  Thus the theta functions that can occur in characters of modules are those of the cosets in the discriminant groups of the lattices $L_g$.

\subsubsection{The discriminant groups}
\begin{definition}\label{def:Dw}
For $w\in W$ define the following groups and forms, using $X=x+Q$, $Y=y+Q$ in $D_w$ and taking both forms modulo $1$.
\begin{gather*}
 D_w=L_w^*/L_w=K_w^{-1}P/Q,\qquad D_w^0=K_w^{-1}Q/Q,\\
 Q_w(X)=\tfrac12(x,K_wx),\qquad B_w(X,Y)=(x,K_wy)\pmod1 .
\end{gather*}
\end{definition}
The group $W$ acts on pairs by $u\cdot(w,X)=(uwu^{-1},uX)$, so $(D_w,Q_w)$ depends only on the cycle type of $w$, and the centraliser $C_W(w)$ acts on $D_w$ by isometries.  There are $p(N)$ such metric groups; their structure is the subject of Section~\ref{sec:metric}.

\subsubsection{Modular transformations and asymptotics}
The vacuum and the simple currents have now been expressed as
alternating sums of theta functions. To find their leading
asymptotics at the cusp $0$ we transform each summand separately.
For an even lattice of rank $r$ the functions $\Theta_w(X)/\eta^r$,
$X\in D_w$, transform under $SL_2(\Z)$ by the Weil representation
of $(D_w,Q_w)$,
\begin{equation}\label{eq:weil}
\begin{aligned}
 \frac{\Theta_w(X)}{\eta^r}\Bigl(-\frac1\tau\Bigr)&=|D_w|^{-1/2}\sum_{Y\in D_w}e^{-2\pi iB_w(X,Y)}\frac{\Theta_w(Y)}{\eta^r}(\tau),\\
 \frac{\Theta_w(X)}{\eta^r}(\tau+1)&=e^{2\pi i(Q_w(X)-r/24)}\frac{\Theta_w(X)}{\eta^r}(\tau).
\end{aligned}
\end{equation}

The second formula holds because $\frac12(x+q,K_w(x+q))-\frac12(x,K_wx)=(K_wx,q)+\frac12(q,K_wq)\in\Z$ for $q\in Q$, as $K_wx\in P$ and $L_w$ is even, together with $\eta(\tau+1)=e^{2\pi i/24}\eta(\tau)$.  The first is Poisson summation on the lattice $L_w$, whose dual is $K_w^{-1}P$ and whose Gram determinant is $|D_w|$, together with $\eta(-1/\tau)=\sqrt{-i\tau}\,\eta(\tau)$; the factors $(-i\tau)^{\pm r/2}$ cancel.  In particular $S^2$ is $X\mapsto-X$ and $(ST)^3=S^2$ on each $\C[D_w]$.

\begin{theorem}[Leading asymptotics]\label{thm:asymptotic}
For every $a\in P/Q$, as $y\downarrow0$,
\[
 \ch M_a(iy)\sim a_{N,M}\exp\Bigl(\frac{\pi r}{12y}\Bigr),\qquad
 a_{N,M}=\frac1{N!\sqrt N}\sum_{w\in S_N}\frac{\sgn(w)}{\sqrt{\det K_w}}=\frac1{\sqrt{NM^{N-1}}\,P_{S_N}(t)} .
\]
\end{theorem}

\begin{proof}
By \eqref{eq:weil}, $\Theta_w(X;iy)/\eta(iy)^r=|D_w|^{-1/2}\sum_Ye^{-2\pi iB_w(X,Y)}\Theta_w(Y;i/y)/\eta(i/y)^r$, and as $y\downarrow0$ only the term $Y=0$ contributes to leading order, with $\Theta_w(0;i/y)\to1$ and $\eta(i/y)^{-r}\sim e^{\pi r/12y}$.  So $\Theta_w(X;iy)/\eta(iy)^r\sim|D_w|^{-1/2}e^{\pi r/12y}$ for every coset $X$, and \eqref{eq:chi} gives the first expression, since $|D_w|=N\det K_w$.  If the cycle lengths of $w$ are $d_1,\ldots,d_s$, diagonalizing
its permutation matrix on $\mathbb R^N$ gives
\[
 \det_Q K_w=M^{-1}\prod_{j=1}^{s}(t^{d_j}+t^{-d_j}-2).
\]
Indeed, on a cycle of length $d$ the eigenvalues are
$M+2-\zeta-\zeta^{-1}$ with $\zeta^d=1$, whose product is
$t^d+t^{-d}-2$; the constant direction removed from $\mathbb R^N$
has eigenvalue $M$. Consequently $ (N!)^{-1}\sum_w\operatorname{sgn}(w)/\sqrt{\det K_w}$ is $\sqrt M\,t^{N/2}$ times the signed cycle-index sum with $p_l=(t^l-1)^{-1}=\sum_{n\ge1}t^{-nl}$. The latter is the elementary symmetric function $e_N(t^{-1},t^{-2},\dots)=\prod_{j=1}^N(t^j-1)^{-1}$. The result follows from $\sqrt M=(t-1)/\sqrt t$.
\end{proof}

Hence the effective central charge is $c_{\rm eff}=r$ and
$a_{N,M}^{-2}=NM^{N-1}P_{S_N}(t)^2$. This analytic formula is used below without a simple-module classification. As a later application, Theorems~\ref{cont:h4:thm:min} and~\ref{cont:h4:thm:recognition} identify $a_{N,M}=S_{0,o}$ for the unique minimum-weight module and give $S_{0,o}^{-2}=\FPdim\cR$.


%
\subsection{Cofiniteness and regularity}\label{sec:regularity-summary}
We separate the two uses of finiteness. Theorem~\ref{cfin:thm:main}
controls the $C_2$ quotient using the diagonal multiplication alone.
The proof of Theorem~\ref{thm:marked-rational} then uses the
embedding to detect a particular simple projective in a lattice
restriction.

\subsubsection{Intrinsic cofiniteness and the finite ribbon category}\label{sec:intrinsicC2}
In this calculation put $h=N$, $\W=\W^{t-h}(\mathfrak{sl}_h)$
and $T_{\lambda,\mu}=L(\lambda,\mu)$. We abbreviate the diagonal
algebra and its conformal weights by
\[
 D=V_{h,M+2}=\bigoplus_{\lambda\in Q\cap P_+}T_{\lambda,\lambda},
 \qquad \Delta_\lambda=\tfrac M2(\lambda,\lambda+2\rho).
\]
For each allowed channel the coefficient of multiplication in $D$
is the coevaluation between two dual spaces of intertwiners. In
particular it is nonzero whenever the fusion multiplicity is
positive. We use this description also for the full weight lattice
with the pointed factors in the proof of Theorem~\ref{thm:KL}.
The fusion rules used here are those of $\W$, given by the
tensor-product rules of $\mathfrak{sl}_h$ on each of the two
labels \cite[Thm.~4.6]{CDNaxis}.

\begin{theorem}\label{cfin:thm:main}
The canonical $D$ is $C_2$-cofinite. Its grading-restricted generalized modules form a finite factorizable ribbon tensor category.
\end{theorem}

The fundamental weight $\omega_1$ is a convenient generator for
the calculation, but it lies outside $Q$. We adjoin a rank-one
lattice to make the charged products local. For the auxiliary
extension $B$ in \eqref{eq:cfin-decorated} we prove that its
$C_2$ quotient is finite over that of $\W$, then show that its
support lies over the origin. Taking cyclic invariants recovers
the result for $D$.

For a $\W$-module $X$ put
\[
 R_{\W}(X)=X/\langle a_{(-2)}u:a\in\W,\ u\in X\rangle,\qquad
 C_1(X)=\langle a_{(-1)}u:a\in\W_{>0},\ u\in X\rangle.
\]
For a vertex algebra $E$ write $R(E)=E/C_2(E)$, with $C_2(E)=\langle v_{(-2)}w:v,w\in E\rangle$. Then $S=R(\W)=R_{\W}(\W)$. For a general principal module $X$, $R_{\W}(X)$ is a Poisson module over $S$. We identify $S$ with $\C[\mathfrak h]^{S_h}$ on $\mathfrak h=\{(b_1,\ldots,b_h):\sum b_i=0\}$. The principal Miura map gives the degree $2,\ldots,h$ invariant generators, and the Poisson bracket on $S$ vanishes. With the conformal filtration, $S\to\operatorname{gr} A(\W)$ is an isomorphism. These descriptions also follow from principal Drinfeld--Sokolov reduction and the Harish-Chandra description of its finite $W$-algebra \cite{ArakRat}. In particular, homogeneous lifts can be chosen with the power sums as leading Harish-Chandra polynomials. Denote by $\epsilon_i=e_i-h^{-1}\sum_l e_l$ the weights of the defining representation.

\paragraph{The mixed fundamental module}
Put $U=T_{\omega_1,0}$, $U'=T_{0,\omega_1}$, and $X=T_{\omega_1,\omega_1}$. The fusion product $U\boxtimes U'$ is $X$. We first compute enough of the \emph{intrinsic} Poisson module $R_{\W}(X)$ to use it even over an orbit with repeated coordinates $b_i$.

\begin{lemma}\label{cfin:lem:special}
$\dim(X/C_1(X))\le h^2$.
\end{lemma}
\begin{proof}
In \cite[Prop.~4.1, last line of the proof]{CDNaxis} the BRST filtration identifies the quotient of the one-sided reduction by the positive-state $(-1)$ products with the underlying vector space of the finite-dimensional $\mathfrak{sl}_h$-module $L(\lambda)$. For a principal nilpotent and $\lambda=\omega_1$ this is $U/C_1(U)$ and has dimension $h$. Feigin--Frenkel duality interchanges the axes, hence $\dim U'/C_1(U')=h$. Proposition~4.4(1) of the same paper applies to both labels at every irrational affine level in type ADE and gives $C_1$-cofiniteness of $X$. Its Theorem~4.6 and equation~(4.5) give the mixed and one-axis fusion rules used below.

Let $\mathcal Y$ be the nonzero intertwiner of type $\binom{X}{U\,U'}$, and let $\pi:X\to X/C_1(X)$. Evaluation of $\pi\mathcal Y(u,z)v$ at $z=1$ is finite for homogeneous $u,v$, since only finitely many output degrees survive. All its individual coefficients lie in the span of such evaluations. Indeed, evaluating derivatives of orders $0,\ldots,s-1$ separates $s$ distinct powers by the falling-factorial Vandermonde matrix, and differentiation replaces $u$ by $L_{-1}u$. The span of all coefficients before projection is $X$, since it is a nonzero submodule.

Choose homogeneous complements to $C_1$ in the two inputs. For $u=a_{(-1)}u'$ with $a\in\W_{>0}$, the normal-order identity moves $a$ either outside as $a_{(-1-j)}$, $j\ge0$, or onto $v$ as $a_{(j)}$. The former terms vanish after $\pi$. The latter lower the total input weight by $j+1$. For $v=a_{(-1)}v'$ use the commutator with $a_{(-1)}$ and the same induction. At $z=1$ all scalar powers are fixed. Hence products of the two chosen complements span the quotient, giving the bound.
\end{proof}

For $1\le m<h$, choose a state $a_{m+1}$ of weight $m+1$ whose Zhu eigenvalue polynomial in Harish-Chandra coordinates has leading part
\[
 f_{m+1}(z)=\frac1{m+1}\sum_l z_l^{m+1}.
\]
One can take $a_2=t\omega$. In the momentum coordinate $z=(\alpha+\rho)-t(\beta+\rho)$ the top of $T_{\alpha,\beta}$ has this Harish-Chandra parameter, with the conventional fixed shift absorbed in the coordinate \cite[\S2.3]{CDNaxis}. Equivalently one can work in an unshifted coordinate throughout: a fixed translation leaves every leading polynomial used below unchanged. Tensoring with the fundamental weights changes $z$ by $\epsilon_i-t\epsilon_j$.

\begin{proposition}\label{cfin:prop:spectrum}
$R_{\W}(X)$ is free over $S$ of rank $h^2$. At the point of $\operatorname{Spec}S$ corresponding to the unordered list $b_1,\ldots,b_h$, the commuting operators $(a_{m+1})_{(0)}$ on its fibre have joint generalized eigenvalues
\begin{equation}
 u_m(i,j)=b_i^m-tb_j^m-(1-t)\frac1h\sum_l b_l^m,
 \qquad 1\le m<h,\quad 1\le i,j\le h .
 \label{eq:cfin-eigen}
\end{equation}
Pairs are counted with multiplicity. In particular the translation operator has eigenvalue $t^{-1}(b_i-tb_j)$ on the corresponding joint generalized eigenspace.
\end{proposition}
\begin{proof}
Let $H=A(\W)$ be the Zhu algebra and $E=A(X)$ the filtered Zhu bimodule of $X$. There are surjections
\begin{equation}
 \bigoplus_{\nu=1}^s S[-d_\nu]\longrightarrow R_{\W}(X)
              \longrightarrow \operatorname{gr} E,\qquad s\le h^2.
 \label{eq:cfin-free}
\end{equation}
For the first arrow lift a homogeneous basis of $X/C_1(X)$ of degrees $d_\nu$ measured from the bottom of $X$, and induct on degree. The second is the conformal-filtration surjection \cite[\S4]{ArakRat}: the leading term of a Zhu circle-product relation is a relative $(-2)$-mode. Lifting the same vectors gives a strict filtered surjection from the corresponding free right $H$-module onto $E$, by induction on filtration degree.

Fix a sufficiently deep dominant $\beta$ and let $\alpha$ range over sufficiently deep dominant weights. The Pieri rule and \cite[Thm.~4.6]{CDNaxis} give $h^2$ intertwiners for $X$ acting on $T_{\alpha,\beta}$, with outputs $T_{\alpha+\epsilon_i,\beta+\epsilon_j}$. By the injective Frenkel--Zhu map in Li's formulation (see \cite[Proposition~5.8, $N=0$]{HYtop}), each yields a nonzero functional on $E\otimes_H\C_z$, where $\C_z$ is the character module at $z=(\alpha+\rho)-t(\beta+\rho)$. The left $H$-character of the functional is evaluation at $z+\epsilon_i-t\epsilon_j$.

For clarity, the injectivity used here follows from generation
at the two ends. Both are ordinary lower-bounded highest-weight
modules with finite-dimensional grades. The second input and the restricted dual of the output are generated by their top spaces. Moving a mode off either cyclic end by the intertwiner Jacobi identity reduces the matrix coefficients to evaluations on the two tops. The resulting top pairing obeys the two Zhu balancing relations and factors through $E\otimes_H\C_z$. Its vanishing would therefore kill the entire intertwiner. This establishes the assertion using only the injective direction of the Zhu-bimodule map.

For generic $z$ the shifted Weyl orbits are pairwise distinct: all shifts are distinct and a nonidentity permutation identifies two shifts only on a proper affine subspace. The allowed $z$ are Zariski dense and may avoid these subspaces. Thus the fibre has dimension at least $h^2$ on a dense set. Since $H$ is a polynomial ring, the surjection from at most $h^2$ free generators has zero kernel. A nonzero kernel vector would stay nonzero in the free source over a nonempty open set. It follows that $s=h^2$, the strict filtered surjection is an isomorphism, and both maps in \eqref{eq:cfin-free} are isomorphisms.

For $a=a_{m+1}$ the difference $\Delta_a=L_{[a]}-R_{[a]}$ of the Zhu left and right actions has filtration degree at most $m$. Its degree-$m$ symbol is $a_{(0)}$, by
\[
 [a]*v-v*[a]=\sum_{j\ge0}\binom{\operatorname{wt}(a)-1}{j}a_{(j)}v .
\]
The operators $\Delta_a$ commute. Let $p_a$ denote the full eigenvalue polynomial with leading term $f_{m+1}$. At the dense points just considered, the eigenvalues of $\Delta_a$ are $p_a(z+\epsilon_i-t\epsilon_j)-p_a(z)$, with the \emph{same} pair $(i,j)$ for every $a$. Thus the characteristic-polynomial identity for an arbitrary linear combination holds polynomially in $z$ and the combination coefficients.

To specialize its symbol, put $z=Rb$. Multiply the matrix of the operator of degree $m$ by $R^{-m}$ and conjugate by the diagonal degree matrix (entry $R^{d_\nu}$ on generator $\nu$). Its entries tend to the symbol matrix on the fibre over $b$: the coefficient from generator $\nu$ to generator $\mu$ has degree at most $m+d_\nu-d_\mu$. The rescaled eigenvalue tends to $df_{m+1}|_b(\epsilon_i-t\epsilon_j)=u_m(i,j)$. Applying this to a linear combination with independent coefficients determines the joint spectrum by simultaneous triangularization. The polynomial identity before specialization holds for every $b$, including on the discriminant.
\end{proof}

\paragraph{The charged auxiliary extension}
To use the preceding calculation in the diagonal algebra we
must allow a fundamental field whose weight lies outside $Q$.
We pair its $P/Q$-charge with a lattice coset. The neutral
summand of the resulting extension contains the original algebra.

Let $L=\Z\ell$ be the rank-one even lattice with $\ell^2=Mh(h+1)$, and put $\gamma=\ell/h$. For $a\in P/Q=\Z/h$ let $J_a=\bigoplus_{\lambda\in(a+Q)\cap P_+}T_{\lambda,\lambda}$. These are the simple currents of Theorem~\ref{thm:KL}. We need the following product, including its multiplication:
\begin{equation}
 B=\bigoplus_{a\in\Z/h} J_a\otimes V_{L+a\gamma}.
 \label{eq:cfin-decorated}
\end{equation}

\begin{lemma}\label{cfin:lem:aux}
With the lattice conformal vector shifted by $\nu=0$ for odd $h$ and by $\nu=\ell/(2(h+1))$ for even $h$, \eqref{eq:cfin-decorated} is a simple VOA of CFT type. The charge automorphism acting by $e^{2\pi ia/h}$ on summand $a$ has order $h$ and has fixed algebra $D\otimes V_L^{(\nu)}$.
\end{lemma}
\begin{proof}
In the decorated graph algebra constructed in the proof of Theorem~\ref{thm:KL}, the factor attached to $J_a$ has label $(2a,a)$ in $\operatorname{Vect}^{1}_{P/Q}\boxtimes\operatorname{Vect}^{-k-2}_{P/Q}$. The superscripts on the pointed categories indicate powers of the quadratic form $q_0$. Write $q_0(a)=\exp(\pi i a(h-a)/h)$ for the self-braiding of the root lattice category. The decorated self-braiding is
\[
 q_0(2a)q_0(a)^{-k-2}=q_0(a)^{-M}
 =\exp\big(\pi i M(h+1)a^2/h\big).
\]
The last expression is the self-braiding of $V_{L+a\gamma}$. The charge has exact order $h$. By the classification of pointed braided categories by their quadratic forms, the label map lifts to a braided equivalence on these cyclic subcategories, including their associators. Transporting the decorated algebra through it gives \eqref{eq:cfin-decorated}, with every diagonal product channel retained. The ambient braided category is the grading-restricted direct-sum completion of the product of the semisimple completely degenerate principal category with the ribbon category of modules of the ordinary positive lattice $L$. The pointed equivalence preserves the abelian three-cocycle up to a coboundary, so transporting the graph multiplication transports its associator as well. Finite tensor products of simple inputs and the quadratic bound below meet the hypotheses of \cite[Thm.~5.7]{CKMGlue}. The ordinary lattice intertwiners and their associativity and braiding are unchanged by the background shift, since the Heisenberg charge is additive and the translation operator is unchanged.

The minimum principal weight in charge $a$, $0\le a<h$, is $Ma(h-a)(h+1)/(2h)$. Add the lattice weight of $(m+a/h)\ell$, namely its squared norm divided by two minus its pairing with $\nu$. The sum is integral. Its minimum over $m\in\Z$ occurs at $0$ or $-1$. At these values the two weights are $M(h+1)a/2$ and $M(h+1)(h-a)/2$ for odd $h$, or $Mha/2$ and $M(h+2)(h-a)/2$ for even $h$. For $a=0$ only the actual vacuum has weight zero. The quadratic bounds give finite weight spaces. The algebra-to-extension correspondence of \cite[Thm.~5.7]{CKMGlue} now applies. Any nonzero ideal contains a simple principal-times-lattice summand and multiplication with its dual channel returns the unit. The charge action and the fixed algebra now follow from \eqref{eq:cfin-decorated}.
\end{proof}

\begin{lemma}\label{cfin:lem:finite}
$R(B)$ is a finite $S$-module, and its Poisson bracket vanishes on its reduction.
\end{lemma}
\begin{proof}
Set $U_0=\W\otimes V_L^{(\nu)}$ and $F=X\otimes V_{L+\gamma}$. This $U_0$-module is $C_1$-cofinite. The principal factor is covered by \cite[Prop.~4.4]{CDNaxis}, and the ordinary positive-definite lattice modules are $C_1$-cofinite. For the lattice algebra the positive-state subspace is the same under the indicated shift, since the lattice VOA is of CFT type for both gradings and only the vacuum has weight zero. Tensoring the complements gives the assertion. Choose a homogeneous complement $E_0$ to $C_1(F)$ in $F$ and a bound $d$ on the weights of its basis.

Filter $B$ by the cumulative spans $B_n$ of coefficients of words in at most $n$ arbitrary inputs from $F$ on the vacuum, including $U_0$ at length zero. Each positive-length span is $U_0$-stable. For length one the inputs exhaust $F$. For subsequent lengths commute a $U_0$ mode past the outermost factor and use stability of the suffix. Semisimplicity of the restriction to $U_0$, multiplicity one of each diagonal sector, and nonzero canonical multiplication in each allowed channel show that a label $\lambda$ first occurs at the least tensor length at which its $\mathfrak{sl}_h$ representation occurs in powers of the defining representation. In particular, writing $\lambda=\sum_{j=1}^{h-1}m_j\omega_j$, this length is at most $\sum_j j m_j\le C_h\|\lambda\|$, by taking exterior powers and then the Cartan product. The $B_n$ exhaust $B$.

The inclusion $U_0\hookrightarrow B$ induces an algebra map $R(U_0)\to R(B)$, since $C_2(U_0)\subset C_2(B)$. All module spans below use this map. In $R(B)$ the image of the length-$n$ words lies in the $R(U_0)$-span of coefficients with all inputs in $E_0$. To see this, replace an input $a_{(-1)}u$ by the normal-order expansion, for homogeneous $a\in(U_0)_{>0}$. Commute the $a_{(-1-j)}$ terms to the far left and the $a_{(j)}$ terms to the far right, $j\ge0$. On the far left only $a_{(-1)}$ survives, as multiplication by $[a]$. Indeed $v_{(-j-2)}w=(\partial^jv)_{(-2)}w/(j+1)!$ for arbitrary $v,w\in B$. At the far right a nonnegative mode kills the vacuum. Every commutator substitutes $a_{(s)}v$, $s\ge0$, into another slot, lowering total input weight by $s+1$. Iterating by total input weight proves the claim. The mode identities are applied to fixed vectors with the usual lower truncation.

A coefficient of bounded inputs of output weight greater than $nd$ vanishes in $R(B)$. Indeed its sum of mode indices forces some mode index to be at most $-2$. Commute this to the far left. Each commutator replaces two states by a singular product of smaller total weight while preserving output weight. Induction on the number of inputs proves vanishing. Every sector first appearing at length $n$ has $\|\lambda\|\ge n/C_h$ and lowest weight at least $M\|\lambda\|^2/2-O(1)$, with a uniform lower bound for the finitely many lattice cosets. For large $n$ its whole sector starts above $nd$. Hence all bounded-input coefficients that survive at these lengths already lie in the image of $B_{n-1}$. For the finitely many earlier lengths only a finite-dimensional space of bounded output weights occurs. This proves finiteness over the image of $R(U_0)=S\otimes R(V_L)$, which is finite over $S$. Here the tensor-product identity concerns full quotients: in a tensor product $(-2)$-mode the two mode indices sum to $-3$, so at least one index is at most $-2$. The two individual $C_2$ subspaces tensor the other factor into $C_2(U_0)$ by using its vacuum in that factor. The shift of conformal vector preserves the vertex products.

On each reduced irreducible component the function field is a finite separable extension of the fraction field of the image of $S$. The minimal primes of a characteristic-zero Poisson algebra are Poisson. For $s\in S$, the derivation $\{s,-\}$ vanishes on that base field and therefore on its finite separable extension. Repeating with any element of the extension proves that the entire bracket is zero.
\end{proof}

\paragraph{The support calculation}
By Lemma~\ref{cfin:lem:finite} it suffices to exclude a character
of $R(B)$ lying over a nonzero point of $\operatorname{Spec}S$.
The product of $h$ fundamental fields returns to the neutral charge.
Its leading term under simultaneous scaling tests the joint spectrum
of Proposition~\ref{cfin:prop:spectrum} at the proposed point.

Fix a character $\theta:R(B)\to\C$, let $\chi$ be its restriction to $S$, and choose the unordered roots $b_1,\ldots,b_h$ over $\chi$. Pulling back along $R(D)\otimes R(V_L)\to R(B)$, the character factors as $\theta_D\otimes\varepsilon_L$, where $\varepsilon_L$ is the augmentation, since the positive-degree ideal of the finite graded lattice $C_2$-algebra is nilpotent. For $u_i\in X$ take
\[
 G(\mathbf u;\mathbf z)=
 \theta\!\left(Y(u_1\otimes e^\gamma,z_1)\cdots
 Y(u_h\otimes e^\gamma,z_h)(\one\otimes e^{-\ell})\right).
\]
Here and below $\theta$ on a state means composition with the quotient to $R(B)$.
The lattice vacuum matrix coefficient strips off a nonzero scalar times
\[
 L(\mathbf z)=\prod_{i<j}(z_i-z_j)^{\gamma^2}\prod_i z_i^{-h\gamma^2}.
\]
In this calculation write $F(\mathbf u;\mathbf z)=G(\mathbf u;\mathbf z)/L(\mathbf z)$ for the scalar function after removal of the lattice factor. Its remaining factors are precisely the principal intertwiners in the product \eqref{eq:cfin-decorated}. At least one such $F$ is nonzero. Indeed the repeated defining representation contains the determinant at length $h$, along the exterior-power chain. Each map on that chain is nonzero in the canonical algebra. More explicitly, the coefficients for arbitrary descendant inputs span a principal submodule at every stage, and multiplicity one and semisimplicity allow each appearing simple summand to be taken in that span. This applies after removing the nonzero lattice factor, by uniqueness of the Heisenberg intertwiners at the specified charges. The final span contains the full vacuum module and $\theta_D(\one)=1$.

The character $\theta$ need not respect the grading. Write $v_i=u_i\otimes e^\gamma$ and $v_0=\one\otimes e^{-\ell}$ and let $W_0=\sum_{i=0}^h\operatorname{wt}_B v_i$. A coefficient of output weight $n$ scales under $z_i=Rs_i$ by $R^{n-W_0}$, by the $L_0$ commutator. If $n>W_0$, the mode indices in that coefficient sum to less than minus the number of operators, so an index is at most $-2$. Move that mode to the far left. The outer term lies in $C_2(B)$, and each commutator replaces two inputs by a singular product, lowering their total weight by at least one and preserving $n$. Induction on word length, counting $v_0$ as a state, kills every such coefficient in $R(B)$. For this tuple $\theta$ may therefore be replaced by its projection to the finite direct sum of dual weight spaces with weights at most $W_0$. VOA rationality of matrix coefficients (the Jacobi identity) makes $G$ a rational function. Its nonzero scaling powers $n-W_0$ are nonpositive integers, uniformly in the tuple, even though its grade cutoff depends on the tuple. The degree of $L$ is
$\binom h2\gamma^2-h^2\gamma^2=-M(h+1)^2/2$.
All degrees of $F$ thus belong to the same discrete translate of $\Z_{\le0}$. Nonvanishing on the determinant channel proved above ensures that the union over all homogeneous tuples has a largest element $d$. Put
\[
 \Lambda(\mathbf u)=[R^d]F(\mathbf u;R\mathbf s).
\]
This is a nonzero multilinear functional over the field obtained from $\C(\mathbf s)$ by adjoining the lattice powers.

The normal-order contour identity at slot $i$ uses the kernel $(w-z_i)^{-1}$. For $a\in\W$ it gives
\[\Lambda(\ldots,a_{(-1)}u_i,\ldots)=\chi([a])\Lambda(\mathbf u).\] At infinity only the outer $a_{(-1)}$ survives in $R(B)$. The corrections from the other slots carry $(z_i-z_j)^{-s-1}$ with $s\ge0$ and have scaling degree below $d$ by its uniform definition. Nonnegative principal modes at the terminal vacuum vanish. Taking $a=\partial v$ shows that $\Lambda$ kills the relative $C_2$ subspace in each slot. This passage concerns each input slot separately and uses principal modes there. The output functional is evaluated in the full algebra quotient $R(B)$. Thus $\Lambda$ acts on $(R_{\W}(X)\otimes_S\C_\chi)^{\otimes h}$ after scalar extension. The derivative property for the \emph{stripped} principal intertwiners gives $\Lambda\,\partial_i=0$ for every $i$. Moving an unweighted zero-mode contour around all slots also gives
\[
 \Lambda\sum_{r=1}^h (a_{(0)})^{(r)}=0 \qquad(a\in\W).
\]
The output term is killed by $\theta$ because the reduced Poisson bracket vanishes, and the terminal principal state is the vacuum.

The translations in the individual slots and the sums of zero modes of the $a_{m+1}$ over the slots commute. A nonzero functional annihilating their images requires a joint generalized eigenspace where their specified eigenvalues vanish: a commuting operator with nonzero eigenvalue is invertible on its generalized eigenspace. Proposition~\ref{cfin:prop:spectrum} therefore supplies $h$ pairs $(i_r,j_r)$ such that
\[
 b_{i_r}=t b_{j_r},\qquad
 \sum_{r=1}^h(b_{i_r}^m-t b_{j_r}^m)=(1-t)\sum_{l=1}^h b_l^m
 \quad(1\le m<h).
\]
The equation also holds at $m=0$ by counting. For every distinct value $b$, let $e_b,c_b,r_b$ be its multiplicities in the first selected list, in the second, and in the original list. Vandermonde inversion on the distinct values gives $e_b-tc_b=(1-t)r_b$. As $t$ is irrational, $e_b=c_b=r_b$. Thus the full finite multiset of roots is invariant under multiplication by $t>1$. All roots vanish.

Every character of $R(B)$ consequently lies over the origin of $\operatorname{Spec} S$. By Lemma~\ref{cfin:lem:finite} and the Nullstellensatz, the images of the positive-degree generators of $S$ are nilpotent and $R(B)$ is finite-dimensional. Miyamoto's cyclic orbifold theorem \cite{MiyOrb} gives $C_2$-cofiniteness of $B^{\Z/h}=D\otimes V_L^{(\nu)}$. The tensor-product identity for $C_2$ quotients gives $C_2$-cofiniteness of $D$.

The algebra $D$ is simple of CFT type, with $D_1=0$ (the first extra primary has weight $hM$, and $\W_1=0$). Hence $D$ is self-contragredient. McRae's rigidity and factorizability theorem for grading-restricted generalized modules \cite[Theorems~1.3 and 4.5]{McRaeRig} now gives finite factorizable ribbon structure. Its hypotheses are simplicity, self-contragredience, nonnegative integral grading and the cofiniteness just proved. The theorem permits nonsplit extensions in the resulting category.

\paragraph*{The minimum among the lattice restrictions.}
We now leave the auxiliary rank-one lattice. Put $V=D$, $L=\sqrt M Q$ and $H=\sqrt M\rho$. For $p\in L^*$ and its physical momentum coset $p+L$ write $U_{p+L}=V_{p+L}$, so its discriminant label is $\sqrt M p+MQ$. In particular $H+L\in L^*/L$ since $M\rho\in P$. On a momentum $\eta$ the lowest lattice energy is
\[
 \tfrac12\|\eta-H\|^2-\tfrac12\|H\|^2 .
\]
Across all cosets the minimum occurs precisely on the line
$\C e^H$ in $U_{H+L}$. In the restriction, the cyclic $V$-module
generated by this line has a unique simple quotient. Indeed, a
proper submodule misses the line and, by the weight grading, so
does the sum of all proper submodules. Exactly one composition
factor in a composition series of $U_{H+L}$ contains this weight,
with multiplicity one.

This identifies a distinguished constituent among lattice
restrictions. To use it for semisimplicity we must still prove
that it is projective. Uniqueness of the minimum among \emph{all}
simple modules is a separate assertion proved in
Theorem~\ref{cont:h4:thm:min}.

\subsubsection{Detecting the positive projective and splitting the vacuum}\label{sec:projective-proof}
There are two trace comparisons. First we use one-point functions
on all states of $V$ to detect the projective with Frobenius--Perron
link character in the lattice restriction. We then restrict the
insertions to $\W$. On this subalgebra modular transformation becomes
Fourier transformation, and the projective obtained by Galois conjugation can be compared
with a simple current.

\begin{theorem}[Rationality from the marked inclusion]\label{thm:marked-rational}
For the canonical diagonal algebra $V=V_{N,k}$, an actual conformal lattice embedding with the translation and Hamiltonian of Section~\ref{sec:lattice} on all the cosets implies strong rationality. At $N=3$ strong rationality holds for all $k\ge3$ independently of that embedding. In particular Theorem~\ref{thm:cutinduction} and Corollary~\ref{cor:H2fromH1} give (H1) and (H2), and $V$ is regular, for every $N\ge2$, $k\ge3$.
\end{theorem}
Here regularity means that every weak $V$-module is a direct sum of irreducible ordinary modules. We use the rationality--regularity equivalence for $C_2$-cofinite VOAs of CFT type \cite[Thm.~4.5]{ABDregular}. In the proof write $h=N$, $D=V$, $G=S_N$, and put $h_*=-M(\rho,\rho)/2$. For the real trace-zero Cartan define $K_w=k-w-w^{-1}$, $C_w=(w-t)/\sqrt t$ and $\Lambda_w=C_wQ$. We use $[L]$ for the counting measure of a lattice or a lattice coset $L$. All transforms of complete traces use the geometrically modified insertion in its square-bracket degree.
On degree $d$ our $S$ uses $\tau^{-d}$, whereas \cite[(5.4)--(5.5)]{McRaeSew} uses $(-1/\tau)^d$. Transposing the zero mode in the contragredient trace gives the factor $(-1)^d$ in flat coordinates. Thus our $S F_X$ is the transform there of $F_{X^\vee}$. We write $H_X$ for the corresponding open Hopf link, with $X^\vee$ in the convention of that reference. Duality permutes projectives and preserves Frobenius--Perron dimensions.

Let $S_i$ run through the simple $V$-modules, with projective covers $P_i$. The link character of a simple $Y$ assigns to $X$ the scalar by which the open Hopf link with $X$ acts on $Y$. Write $F_X$ for the complete geometrically modified one-point trace of $X$, extended linearly to complex combinations of classes. We seek a projective for which these scalars are the Frobenius--Perron dimensions.

\begin{tracelemma}[The projective block and its trace]\label{trace:idempotent}
For every embedding $\sigma$ of the field of Frobenius--Perron dimensions there is a self-dual simple projective $U_\sigma$ with link character $\sigma\circ\FPdim$. For $R_\sigma=\sum_i\sigma(\FPdim S_i)[P_i]$ in the complexified ordinary Grothendieck group there is $c_\sigma\ne0$ such that $SF_{R_\sigma}=c_\sigma F_{U_\sigma}$ and $SF_{U_\sigma}=c_\sigma^{-1}F_{R_\sigma}$.
\end{tracelemma}
\begin{proof}
By Theorem~\ref{cfin:thm:main} the category $\cR$ is finite factorizable ribbon. Put $d_i=\FPdim S_i$, and $C_{ji}=[P_i:S_j]$. Work over a number field containing the $d_i$. The Cartan map from the split group of projectives to the ordinary Grothendieck group has integral matrix $C$ in these bases. For a field embedding $\sigma$, write $R_\sigma^p=\sum_i\sigma(d_i)[P_i]_{\rm split}$ and $R_\sigma$ for its ordinary image. The coefficient of $[S_j]$ in that image is
\[
          (C\sigma(d))_j=\sigma\!\left(\sum_i C_{ji}d_i\right)\ne0 .
\]
Indeed $C_{jj}\ge1$, all $C_{ji}\ge0$ and $d_i>0$ in the identity embedding. A field embedding preserves nonvanishing. This argument permits a singular Cartan matrix.

Put $R=R_{\rm id}$. Rigid adjunction on projectives gives $[X]R=\FPdim(X)R$ for integral object classes $[X]$: the multiplicities of projective covers are the transpose of the multiplicities for $X^\vee$ on the simples. Since $\FPdim(R)>0$, the nonzero class $e=R/\FPdim(R)$ is an idempotent spanning a one-dimensional ideal of the ordinary ring. Applying $\sigma$ to its structure equations gives $e_\sigma=R_\sigma/\sigma(\FPdim(R))$ with the same properties, on which $[X]$ acts by $\sigma(\FPdim X)$.

The open Hopf-link map $H$ from the complexified ordinary Grothendieck ring to the endomorphisms of the identity functor is an injective algebra map; its images of projectives span the Higman ideal \cite[Corollary~2.12, (2.25), Proposition~7.1 and Theorem~8.4]{GRproj}. In particular $H_{e_\sigma}\ne0$. The Higman ideal of the basic symmetric algebra annihilates its Jacobson radical. Thus the central idempotent $H_{e_\sigma}$ cuts out a nonzero semisimple direct factor. Each block projector in that factor belongs to the Higman ideal, as one sees in its matrix algebra. If two blocks occurred, multiplication by their projectors would split the image of the one-dimensional ideal generated by $e_\sigma$, since both projectors lie in the image of $H$. Hence there is exactly one selected simple projective $U_\sigma$, with link character $\sigma\circ\FPdim$. Put $U=U_{\rm id}$.

The vacuum transform has a finite pseudotrace expansion with a common choice of auxiliary modules for all insertions by \cite[(4.24) and the discussion following it]{McRaeSew} applied to $D$. Indeed $D$ is simple, $C_2$-cofinite and infinite dimensional, the latter already on the principal subalgebra. Each summand has a commuting right action of a finite-dimensional algebra, with projective generalized weight spaces. Rigidity has been proved before taking this transform, so \cite[Theorem~5.2, (5.5)]{McRaeSew} gives $S F_X$ by insertion of $H_X$ in the same expansion.

For $X=R_\sigma$ this projects each summand to the $U_\sigma$ block, on which it is $U_\sigma$ tensored with a projective auxiliary multiplicity space. Its pseudotrace is a scalar times $F_{U_\sigma}$, by the Hattori--Stallings trace on that space. Thus $SF_{R_\sigma}=c_\sigma F_{U_\sigma}$.

The scalar $c_\sigma$ is nonzero already on evaluating the input trace at the vacuum state. Indeed the coefficient at weight zero in $F_{R_\sigma}(\one;\tau)$ is $\sigma(\sum_i d_i\dim P_i[0])\ne0$, where $[0]$ denotes generalized weight zero. The projective cover of the unit surjects onto its vacuum line and every term before conjugation is nonnegative. The ordinary trace of $q^{L_0}$ on a generalized eigenspace counts its full dimension since the positive powers of its nilpotent part are traceless. The invertible modular transformation of the space of complete traces therefore cannot annihilate this trace. 

Duality fixes $e_\sigma$ and $U_\sigma$, so $S^2$ gives the reverse identity $SF_{U_\sigma}=c_\sigma^{-1}F_{R_\sigma}$. At the identity embedding $c_1:=c_{\rm id}>0$ by the ordinary scalar characters on the imaginary axis.
\end{proof}

From here on $U=U_{\rm id}$ denotes the simple projective of
Lemma~\ref{trace:idempotent}. We keep the lattice subscript when
referring to a lattice module. The first problem is to bound the
principal parameters that can occur in $U$ or in any other simple
module.

Write $E=Q\otimes_{\Z}\R$, $E_{\Q}=Q\otimes_{\Z}\Q$, and $\mathfrak B=G\backslash(\mathfrak h_{\C}/(Q+tQ))$ for the space of principal parameter classes. Thus a principal highest character with centered parameter $z$ gives an element of $\mathfrak B$ by reduction modulo $Q+tQ$ followed by the Weyl quotient. A linkage block for the principal algebra is finer than this class.

\begin{tracelemma}[Conservation of the principal parameter]\label{trace:conserved}
A simple $D$-module has a single class of principal parameters in $G\backslash(\mathfrak h_{\C}/(Q+tQ))$.
\end{tracelemma}
\begin{proof}
First consider $E_\lambda=A_\W(T_{\lambda,\lambda})$ as a Zhu bimodule. On the right fibre at the Weyl orbit $Wz$ its left generalized characters are
\[
 W(z+\eta-t\eta'),\qquad \eta,\eta'\in\operatorname{wt}L(\lambda),
\]
with products of weight multiplicities. Here $L(\lambda)$ is the finite-dimensional $\mathfrak{sl}_h$-module. We record the extension of the fundamental calculation in Proposition~\ref{cfin:prop:spectrum}. On each one-sided factor $T_{\lambda,0}$ and $T_{0,\lambda}$ the $C_1$ quotient has dimension $\dim L(\lambda)$ by \cite[proof of Prop.~4.1]{CDNaxis} and duality. On their fusion product the upper bound is $(\dim L(\lambda))^2$. Indeed, for a fixed intertwiner spanning its image, move $a_{(-1)}$ out of each input by normal ordering. After projection to the special subspace, the outer modes of index at most $-1$ vanish and each other term lowers total input degree. Evaluation at one suffices since finitely many output grades survive, and differentiating the first input separates powers by a Vandermonde matrix. This gives the asserted upper bound and a surjection of a free right Zhu module of this rank onto $E_\lambda$ by the conformal filtration.

On a Zariski-dense set of sufficiently deep dominant pairs the irrational-level fusion rule \cite[Thm.~4.6]{CDNaxis} and the stable Weyl character formula realize all the stated shifts with these multiplicities. For example, tensoring $L(\lambda)$ with a sufficiently deep $L(\alpha)$ gives $L(\alpha+\eta)$ with multiplicity $\dim L(\lambda)_\eta$. The injective Frenkel--Zhu map \cite[Proposition~5.8, $N=0$]{HYtop} gives linearly independent fibre functionals for the multiplicity channels. At generic points different shifts have different Weyl orbits. The free presentation is therefore an isomorphism: a nonzero vector in its kernel would survive on an open subset of the free source. The characteristic polynomial of an arbitrary linear combination of left Zhu generators extends the joint character list polynomially to every fibre.

Now take a principal highest eigenvector $v$ in the bottom of a simple $D$-module $X$. The span of all $d_n v$, $d\in D$, equals $X$, by weak associativity (the one-vector spanning lemma \cite{DongMasonSingle}). Dhillon's linkage theorem decomposes the restriction canonically into principal $\W$-blocks \cite[Thms.~7.1, 8.10]{Dhillon}. The definition of category $\mathcal O$ there includes grading-restricted generalized modules. Every such block lies in a single $\mathfrak B$-class: in centered coordinates the affine Weyl group acts by finite Weyl permutations and translations by $tQ$. For any nonzero block its projection is nonzero on the intertwiner from some $T_{\lambda,\lambda}$ acting on $\W v$, by the spanning assertion. In the contragredient of the span of its coefficients choose a bottom highest eigenvector, and restrict to the submodule that it generates. Dually this gives a nonzero intertwiner to a quotient whose contragredient is generated by its bottom. The second input is likewise generated by its bottom. Frenkel--Zhu injectivity now puts the output bottom among the shifts above. Since $\lambda\in Q$, both shifts lie in $Q+tQ$. This works for each block of $X$.
\end{proof}

Call a principal linkage block a \emph{fine block}. Acting by $T_{\omega_1,\omega_1}$ shifts a parameter by $\epsilon_i-t\epsilon_j$ up to permutation. A walk records successive fine blocks connected by these shifts. Since $J_1=M_1$ has order $N$, we look for walks returning to the starting block after $N$ steps.

\begin{tracelemma}[Closed fundamental walks and the energy bound]\label{trace:walk}
Every fine principal linkage block in a simple $D$-module lies on a closed walk of $N$ fundamental shifts. Its parameters have representatives $z=(w-t)y$ with $K_wy\in P$. Every bottom has weight at least $h_*$, and the simple projective $U=U_{\mathrm{id}}$ attains it.
\end{tracelemma}
\begin{proof}
Let $J=J_1$, $S$ be simple and $S_r=J^r\boxtimes S$, where $r$ temporarily counts steps. All conformal weights in these modules are rational by \cite[Cor.~5.10]{MiyMod}, applied after Theorem~\ref{cfin:thm:main}. We first establish that every nonzero principal linkage block in $S$ lies on a closed walk of $h$ fundamental transitions through $S_0,\ldots,S_h=S$. Use the cyclic extension from Lemma~\ref{cfin:lem:aux} with lattice $L=\Z\ell$, $\ell^2=Mh(h+1)$ and current label $\gamma=\ell/h$. Pair $S$ with a lattice label $\delta$ so that $S\otimes V_{L+\delta}$ has trivial monodromy with $J\otimes V_{L+\gamma}$. Such a label exists since $(\delta,\gamma)\bmod\Z$ runs through $\frac1h\Z/\Z$. Local induction is a module for the extension, with components $S_r\otimes V_{L+\delta+r\gamma}$. This uses only the actual simple currents and their multiplication (Theorem~\ref{thm:KL} and \cite[Thm.~3.65]{CKM}).

Write $F=T_{\omega_1,\omega_1}\otimes V_{L+\gamma}$. The span of coefficients of the length-$h$ iterated products of arbitrary states of $F$ on the vacuum contains the unit. Indeed the successive coefficient spans are stable under $\W\otimes V_L$, by the mode commutator. In the semisimple multiplicity-one restriction of the extension, the exterior-power chain followed by the determinant contains the vacuum channel, and multiplication on every diagonal channel in this chain is nonzero. Now fix a nonzero vector of the starting principal block (with a lattice factor), and a functional on that block pairing nontrivially with it. If no length-$h$ product projected back to that block, every corresponding matrix coefficient would vanish. Weak associativity, expanded in the iterate channel, would make the coefficient with the unit inserted vanish as well. This contradicts the chosen pairing. Equivalently one can apply the product--iterate identity successively to the length-$h$ coefficient span. Inserting principal block projections between the modes of a nonzero product produces a closed walk. For fixed mode indices only finitely many projections occur, since all relevant energy spaces are finite dimensional.

Each edge between fine linkage blocks is witnessed by principal parameters $z,z'$ in the two respective blocks satisfying, up to permutation,
\begin{equation}
                z'=z+\epsilon_i-t\epsilon_j,\qquad
                \epsilon_i=e_i-h^{-1}\textstyle\sum_l e_l .             \label{eq:trace-edge}
\end{equation}
Here one strips the lattice intertwiner, whose space is one-dimensional; equivalently take lattice matrix coefficients in the tensor product intertwiners. For a nonzero projected principal intertwiner, its common kernel in the second input is a principal submodule by the commutator formula. In the quotient by this kernel choose a bottom highest eigenvector. The intertwiner is nonzero on the module this vector generates. In the dual of its output span take a bottom highest eigenvector as in Lemma~\ref{trace:conserved}. The injective Frenkel--Zhu map and the fundamental bimodule spectrum then give \eqref{eq:trace-edge}. Representatives from two successive edges at the same vertex may differ within their fine linkage block. The invariants used next account for this precisely.

Put $K=\Q(t)$ and assign each coordinate of $z$ its class $b=[z_i]\in\C/K$. A fine linkage move permutes coordinates or reflects a pair of integral affine root, that is, $z_i-z_j+nt\in\Z$. Such a reflection changes only the two entries of the same class and preserves their sum. Thus the multiplicity $n_b$ and the exact sum of the coordinates of class $b$ are constant in a fine block. The classes are unchanged on traversing \eqref{eq:trace-edge}. At an edge the change in
the sum for $b$ is
\[
  \mathbf1_{[z_i]=b}-n_b/h-t\big(\mathbf1_{[z_j]=b}-n_b/h\big).
\]
Let $e_b,f_b$ count uses of $b$ in the first and the second index along the walk. Closure gives $e_b-n_b=t(f_b-n_b)$, whence $e_b=f_b=n_b$. The conformal weight difference along the edge is
\begin{equation}
 \Delta(z')-\Delta(z)
 =z_i/t-z_j+\tfrac{k}{2}(1-1/h)+1/h-\delta_{ij},\qquad
 \Delta(z)=\tfrac{(z,z)}{2t}-\tfrac M2(\rho,\rho).                    \label{eq:trace-grade}
\end{equation}
Its rationality gives $[z_i]=t[z_j]$. Thus the finite multiset of classes is invariant under multiplication by $t$. Since $\C/K$ is a $K$-vector space and $t^d-1\ne0$ for every $d>0$, every coordinate belongs to $K$.

Write $z=x-ty$ uniquely with $x,y\in\mathfrak h_{\Q}$. Rationality of $\Delta(z)$ gives $\|x\|^2=\|y\|^2$, by comparing the coefficient of $t$ and using $t^{-1}=k-t$. Applying this at both ends of \eqref{eq:trace-edge} gives $x_i=y_j$ \emph{exactly}. A generating integral affine reflection acts by
\[
 z\ \longmapsto\ z-(z_i-z_j+nt)(e_i-e_j).
\]
Integrality here says $y_i-y_j=n$ and $x_i-x_j\in\Z$. Thus it interchanges the two $x$ coordinates and leaves $y$ fixed, at positions where both $x$ and $y$ agree modulo $\Z$. Ordinary Weyl permutations simultaneously reorder $x,y$.

Let $e^{2\pi i m}$ be the monodromy of $J$ with $S$. Balancing and the monodromy $e^{-2\pi iM r/h}$ of $J$ with $J^r$ from Theorem~\ref{thm:KL} give
\[
  \Delta(z')-\Delta(z)\equiv h(J)+m-rM/h \pmod\Z
\]
on the edge out of $S_r$, with $h(J)=M(h^2-1)/(2h)$. For each position at that step define its label in $(\Q/\Z)^2$ by
\[
 E_l=(y_l+r/h,\ x_l+r/h)\pmod{\Z^2}.
\]
The labels persist along each edge, since each array is shifted uniformly by $-1/h$ and one entry gains an integer. Substituting $x_i=y_j$ into \eqref{eq:trace-grade} shows that the first and second indices of this edge obey
\begin{equation}
 E_j=\Phi_s(E_i),\qquad \Phi_s(a,b)=(b,kb-a-s),\qquad
                       s=m+M(h-1)/2 \pmod{\Z}.                         \label{eq:trace-successor}
\end{equation}
For a fixed label $e$, consider the finite signed measure on $\Q$
\[
 \mu_e=\sum_{l:E_l=e}\delta_{x_l}
          -\sum_{l:E_l=\Phi_s(e)}\delta_{y_l}.
\]
This is constant on a fine linkage block at step $r$: a reflection merely exchanges $x$ values within a single label. Across an edge every atom moves by $-1/h$. The additional unit increments at $x_i$ and $y_j$ cancel as signed measures, by $x_i=y_j$ and \eqref{eq:trace-successor}. On returning to the starting block the labels also return since $h/h=1$. The measure is therefore equal to its translate by $-1$. A finite-support measure with this property is zero.

Consequently positions of each label $e$ can be matched bijectively with positions of label $\Phi_s(e)$, with \emph{equal exact values} $x_i=y_j$. The map $\Phi_s$ is bijective, so these matchings define a permutation $w$ with $x=w y$, using the convention $(wy)_i=y_j$ for matched positions. The successor equation gives $(k y-wy-w^{-1}y)_j\equiv s\bmod\Z$ for every $j$. Thus $K_wy\in P$ for every starting block. The energy is $h_*+M\|y\|^2/2+\|wy-y\|^2/2$. Equality with $h_*$ forces $x=y=0$.
Put $R=R_{\mathrm{id}}$ and restore $r=N-1$. The positive ordinary character of $R$ dominates the vacuum character because the vacuum occurs in its own projective cover. The vacuum asymptotic in Theorem~\ref{thm:asymptotic} has effective central charge $r=c-24h_*$ and positive coefficient. At $\tau=iu$ with $u\downarrow0$, Lemma~\ref{trace:idempotent} therefore gives $h(U)\le h_*$. The energy bound gives equality. Positivity of the two ordinary characters on the imaginary axis gives $c_1>0$. By Lemma~\ref{trace:conserved} the conserved class of $U$ is zero.
\end{proof}

\paragraph*{Simultaneous zero modes on a fixed slice.}
We record why a complete insertion can select one simple factor, also for the principal subalgebra. Fix a conformal algebra $B=V$ or $\W$, a generalized energy $d$ and finitely many grading-restricted $B$-modules. On the direct sum of their $d$-spaces the zero modes of states span a unital algebra $A(d)$. Indeed, take one copy of the ambient module for each basis vector of the slices and form the tuple of those vectors. The image of the tuple under any word of total degree zero belongs to the span of single modes on that tuple by weak associativity \cite[\S2]{DongMasonSingle}. Projecting back to $d$ leaves only zero modes. This is also the product in the simultaneous image of a sufficiently high Zhu algebra \cite{DLMhigher}.

Each slice admits a finite filtration by slices of simple subquotients. To see this, generate a submodule from one nonzero slice vector and divide this cyclic submodule by a maximal proper submodule. Its simple quotient retains the generator. Taking generalized $d$-spaces is exact, so induction on slice dimension treats the kernel and the remaining quotient. For pairwise inequivalent simple factors the image on their nonzero $d$-spaces is the product of the full matrix algebras. Indeed the tuple of bases just used, now with one basis per simple isomorphism class, generates the whole direct sum of copies of these simples. Otherwise a nonzero quotient map to a simple annihilates the tuple, giving a linear dependence within one basis by Schur's lemma. Endomorphisms of a simple are scalars by restriction to a nonzero finite-dimensional weight space. Project the resulting single-mode action back to $d$ as before. Repeated copies carry the identical action.

The kernel of the action on the associated simple slices is nilpotent since it strictly lowers the filtration. Thus any idempotent of the displayed matrix product lifts to $A(d)$, for instance by polynomial interpolation modulo powers of $X$ and $X-1$. Its rank is additive along the filtration. These assertions require neither semisimplicity of the original modules nor a finite list of simple $B$-modules in all energies together.

\begin{tracelemma}[The lowest space in the marked lattice]\label{trace:line}
If the marked inclusion exists, $U$ occurs in a restricted lattice module and $\dim U[h_*]=1$.
\end{tracelemma}
\begin{proof}
Put $K_L=\bigoplus_{\delta\in P/MQ} U_\delta|_V$. This is an object of the finite category already constructed. Lattice regularity \cite[Theorem~3.16]{DLMreg} applies to the underlying weak modules. The marked Hamiltonian makes every coset grading-restricted, so the marked lattice VOA is rational and $C_2$-cofinite with bounded-below integral grading. For modular invariance one can use \cite[\S2, Theorems~5.4 and 10.1]{DLMmod} with both automorphisms trivial. The grading in that reference is integral, finite dimensional in each degree and zero in sufficiently negative degrees. These properties hold by the shifted lattice energy formula. Regularity of the underlying weak modules gives complete reducibility for admissible modules, and $C_2$ is unchanged. The trace functions of the simple cosets form a basis of the untwisted one-point space, stable under the modular group. Restriction along the conformal inclusion commutes with the square-bracket change of coordinates. Thus for all $V$-insertions $SF_{K_L}=\sum_\alpha b_\alpha F_{U_\alpha|_V}$ with a single coefficient list. No particular Fourier coefficients are needed.

Project this equality onto the $U$ block in its channel at $\tau$. This operation is valid on equality of complete trace functions as follows. At each fixed generalized energy $d$ use $A(d)$ for $B=V$ on all slices in the finite ordinary and pseudotrace expressions. Lift the idempotent selecting the simple slices from the $U$ block. Each module is the direct sum of its $U$ block and the other blocks. On the first part the complementary idempotent is nilpotent by finite length, hence zero. On the others the chosen idempotent is zero for the same reason. Multiply the zero-mode class of the chosen insertion on this slice by the lifted idempotent and lift the product to a state. Geometric change of coordinates is invertible. Testing that state compares each coefficient, including every power of $\log q$. The resulting insertion on the slice is exactly the natural block projector $H_e$ for $e=R/\FPdim(R)$ on both sides.

On the vacuum pseudotrace side, McRae's formula for $SF_{K_L}$ has insertion $H_{K_L}$. Composing with $H_e$ gives $\FPdim(K_L) H_e$ by the regular-class identity. The result is a nonzero multiple of $F_U$. Hence $U$ occurs in some restricted lattice sector, before any semisimplicity of $V$ has been established. Its lowest line must occur in $U_{H+L}$ by the lattice energy calculation above. Consequently $\dim U[h_*]=1$.
\end{proof}

We now know the coefficient at the minimum. To determine the
other coefficients, we expand principal traces in Verma traces
and regard the signed multiplicities as a measure on the real
Cartan. The growth estimate below justifies taking its Fourier
transform. The use of all principal insertions is essential here,
since the ordinary character records only the sums of the
multiplicities at a given norm.

For a module $X$ we expand its principal composition factors in the Verma basis of each linkage block. A Verma term with centered parameter $z$ contributes its signed coefficient times the uniform probability measure on the Weyl orbit of $p=z/\sqrt t$. Write $\mu_X$ for the resulting measure and $F_p$ for the ordinary Miura Fock trace at physical momentum $\sqrt M\rho+p$.

\begin{tracelemma}[Polynomial growth of signed Verma multiplicities]\label{trace:tempered}
The Weyl-invariant signed principal Verma multiplicity measure of each simple or projective cover is tempered. Its pairing with a Fock trace gives the principal restriction of the full trace.
\end{tracelemma}
\begin{proof}
The estimate needed below follows directly from $S\ch_R=c_1\ch_U$, $h(U)=h_*$, and $\eta(iy)=y^{-1/2}\eta(i/y)$. Coefficientwise $\ch_R$ dominates a positive multiple of each projective cover and each simple. In the finite Weyl block description the two rational arrays can be permuted separately, so there are at most $|G|$ principal parameters up to simultaneous permutation. Passing between simples and Vermas stays in that block. In the zero conserved class both arrays belong to $Q$. Thus $\operatorname{supp}\mu_U\subset\bigcup_w\Lambda_w$. For $R$ use $C_w^*C_w=K_w$ and $K_wy\in P$ to obtain $\operatorname{supp}\mu_R\subset\bigcup_w\Lambda_w^*$.

These block expansions determine $\mu_X$ uniquely. To recover the distribution from traces we will need all principal insertions, since the scalar character only detects total masses at each norm. For a projective cover, a simple module or $U_\sigma$, denoted by $X$, the scalar transformation and domination above give
\[
   \eta(iy)^r\chi_X(iy)\le C y^{-r/2},\qquad 0<y\le1 .
\]
Consider a principal simple $T$ whose Verma expansion has an atom in the ball of radius $R\ge2$ (here $R$ is a real radius, independent of the regular class). All momenta in its linkage orbit have norm at most $cR$: permuting $x,y$ separately preserves each norm, and $\|x-ty\|\ge(t-1)\|y\|$ for equal norms. Its scalar series is a positive function
\[
 A_T(y)=\eta(iy)^r\chi_T(iy)=\sum_{j=1}^{s}b_j e^{-2\pi y q_j},\qquad
   0\le q_j\le c'R^2 .
\]
Distinct exponents in one principal linkage block differ by nonzero integers. If Verma momenta of equal norm coincide in the exponent while their Weyl orbits differ, scalar Vandermonde estimates control only their \emph{sum} at that norm. We only use this first scalar estimate to count simple constituents. A second scalar estimate and unitriangular inversion below bound every individual inverse coefficient, including at colliding exponents. For precision, let $s\le S$ denote the number of distinct exponents, let $y=R^{-2}$ with $R$ large enough that $|G|y\le1$ and take the uniform bound $S=|G|$ and put $u_j=\exp(-2\pi yq_j)$. All $u_j$ are bounded below by a fixed positive constant and $|u_j-u_l|\ge c''y$ for $j\ne l$. The Vandermonde matrix $(u_j^n)_{1\le n,j\le s}$ therefore has inverse norm $O(y^{1-S})$. The coefficient at the lowest exponent is the positive integer dimension of the top. Positivity at $ny$ gives
\[
  1\le C y^{1-S}\sum_{n=1}^S A_T(ny).
\]
Summing over $T$ with their nonnegative multiplicities bounds the total number of these principal simple factors by $O(R^{r+2(S-1)})$. For the required signed variation, write $P_{ij}=[\Delta_i:T_j]$ for the multiplicity matrix of Vermas and simples of this linkage block. Its size is uniformly bounded. For each $n\le S$, positivity gives $P_{ij}A_{T_j}(ny)\le A_{\Delta_i}(ny)\le1$. Summing in $n$ and using the preceding Vandermonde bound for $T_j$ shows $P_{ij}=O(R^{2(S-1)})$. The matrix $P$ is unitriangular; the finite geometric-series formula for its inverse now bounds all inverse coefficients by a fixed polynomial in $R$. This applies individually to terms of the same norm that belong to distinct Weyl orbits. Thus $\mu_X$ is a tempered measure. The same conclusions apply by linearity to finite virtual sums. At fixed energy all Euler character equalities are finite, which proves
\[
    F_X(v;\tau)=\langle\mu_X,F_{\bullet}(v;\tau)\rangle,
     \qquad v\in\mathcal W .
\]
\end{proof}

\begin{tracelemma}[Fourier transform on complete principal insertions]\label{trace:fourier}
If $SF_X=F_Y$ on the principal subalgebra for the virtual modules above, $\widehat\mu_X=\mu_Y$. In particular $\widehat\mu_U=c_1^{-1}\mu_R$.
\end{tracelemma}
\begin{proof}
Here $H=\sqrt M\rho$ is the background charge and $F_p$ denotes the trace at charge $H+p$. It equals the corresponding Verma trace on each principal state: at each oscillator grade the zero-mode traces are polynomials in $p$ and agree on the dense set where the Verma-to-Fock map is invertible. The flat Heisenberg insertion for $a=a(-1)\mathbf1$, at $z=e^{2\pi i u}$, is
\[
          2\pi i z\,Y(a,z)-2\pi i(H,a)\,\mathrm{id}.
\]
Indeed $L_1^Ha=-2(H,a)\mathbf1$ and the geometric change of coordinates has coefficient $A_1=-\pi i$. On identifying oscillator spaces this equals the ordinary flat primary current of the unshifted Fock module of charge $p$. The shifted operator $L_0-c/24$ on the former equals the ordinary thermal exponent on the latter. The resulting equality extends to any number of flat currents at distinct points. Taking their successive local Laurent coefficients gives all Heisenberg states. In square-bracket language the shifted current is $a(-1)\mathbf1-(H,a)\mathbf1$ and is homogeneous of bracket weight one. Its negative bracket modes give a homogeneous triangular PBW basis; the contractions are the ordinary Heisenberg contractions. Taking the same bracket-mode monomials in the unshifted currents therefore identifies every trace, preserving bracket degree. Geometric modification gives the equivalent homogeneous flat-coordinate convention used here.

Let $\widehat f(\xi)=\int e^{-2\pi i(p,\xi)}f(p)\,dp$. For neutral states $v$ of bracket weight $d$ the continuous identity is
\[
     \widehat{F_{\bullet}(v;\tau)}(\xi)
       =\tau^{-d}F_{\xi}(v;-1/\tau).
\]
Here is a direct verification. The $n$-current Wick formula is the Gaussian $e^{\pi i\tau\|p\|^2}/\eta(\tau)^r$ times the sum over partial pairings. Unpaired currents contribute $2\pi i(a,p)$ and a pair contributes $(a,b)C_\tau(u)$, with $C_\tau=-\partial_u^2\log\vartheta_1(u;\tau)$. Gaussian Fourier transformation replaces $p$ by the mean $\xi/\tau$ and gives unpaired linear factors an extra pair covariance $-2\pi i(a,b)/\tau$. The Jacobi law gives precisely
\[
 \tau^{-2}C_{-1/\tau}(u/\tau)=C_\tau(u)-2\pi i/\tau .
\]
The eta transformation cancels the Gaussian determinant. This proves the identity for distinct currents, including the factor $\tau^{-n}$ and the transformed positions. Taking local Laurent coefficients proves it for all states. For fixed $\tau$ the kernels are Schwartz functions of $p$.

Finally for any fixed $\tau=iy$ the normalized kernels
$\eta(\tau)^r e^{-\pi i\tau\|p\|^2}F_p(v;\tau)$ for $v\in\mathcal W$ span the invariant polynomial ring $\mathbb C[\mathfrak h]^G$. They are polynomials by Wick's formula and Weyl invariant by the isomorphism of generic Miura Fock modules under conjugacy of $p$, followed by polynomial continuation. The leading momentum polynomials of the usual Miura generators of weights $2,\ldots,N$ are basic type-A invariant polynomials; normal products have the products of these as their leading terms. This proves spanning inductively in momentum degree. Weyl averaging shows that a Weyl-invariant tempered distribution annihilating these Gaussian-polynomial probes annihilates every Hermite function. The Hermite span is dense in Schwartz space, so the distribution vanishes. In particular, any actual full $S$-trace identity restricting to $SF_X=F_Y$ on the principal algebra implies $\widehat{\mu_X}=\mu_Y$. The identification uses the complete one-point functions of actual modules before taking the principal restriction.
\end{proof}

The supports of $\mu_U$ and $\widehat\mu_U$ lie in the unions of $\Lambda_w$ and $\Lambda_w^*$, respectively. This forces the masses on each $\Lambda_w$ to be constant away from intersections. To separate the lattices we use their rational spans in the two coordinates of $x-ty$.

\begin{tracelemma}[Finite differences on the Weyl graphs]\label{trace:differences}
There are rational numbers $a_w$, constant on conjugacy classes and satisfying $|G|a_w\in\Z$, for which
\begin{equation}\label{eq:trace-combs}
 \mu_U=\sum_wa_w[\Lambda_w],\qquad \mu_R=c_1\sum_w\frac{a_w}{v_w}[\Lambda_w^*],
 \qquad v_w=\operatorname{covol}(\Lambda_w)=\sqrt{N\det K_w}.
\end{equation}
\end{tracelemma}
\begin{proof}
The additive map $E_{\mathbb Q}\oplus E_{\mathbb Q}\to E$, $(x,y)\mapsto(x-ty)/\sqrt t$, is injective. In this rational vector space the span of $\Lambda_w$ is the graph $G_w=\{(wy,y)\}$, of rational dimension $r$. The graphs are distinct, with pairwise intersections of smaller dimension. For arbitrary $h_w\in \Lambda_w$, Fourier multiplication by $\prod_w(1-e^{2\pi i(h_w,\cdot)})$ on the dual measure is zero. Consequently $\prod_w(1-\tau_{h_w})\mu_U=0$, where $\tau$ denotes translation (either common sign convention gives the same family of identities).

Fix points $p,p'$ of $\Lambda_u$ lying on no other graph. Use $h_u=p'-p$. Choose the other increments so that, for $q=p$ and $q=p'$, every $q+\sum_{j\in I}h_j$ with $\varnothing\ne I\subseteq G\setminus\{u\}$ lies outside all the graphs. For a target graph $G_l$ this exclusion removes a proper affine subspace of the product of the rational graphs. If some $j\in I$ differs from $l$, vary that coordinate through a graph not contained in $G_l$. In the sole remaining case $I=\{l\}$, $q$ is already outside $G_l$. There are finitely many exclusions. The product of the lattices is Zariski dense in that rational product, so the increments exist. Evaluating the difference identity at $p$ shows that the two masses agree. Write their common value as $a_u$.

Subtract $\sum a_u[\Lambda_u]$. Each comb satisfies the same difference identity, and the remainder is supported on the finite union of proper graph intersections. At a possible residual point $p$, choose all increments so that every nonempty subsum added to $p$ misses all these intersections. Each condition again removes a proper affine subspace: any one variable spans a full $r$-dimensional graph. The coefficient at $p$ must vanish. Finally $\mu_U$ at a generic graph point is a signed integral Verma multiplicity divided by a finite Weyl orbit size. This proves rationality of $a_w$. Weyl invariance gives the stated conjugacy property. A regular point lying on only one graph has orbit of size $|G|$, giving $|G|a_w\in\Z$. Poisson summation and Lemma~\ref{trace:fourier} give the second formula.
\end{proof}

\begin{tracelemma}[Positive coefficients at isolated Weyl-graph points]\label{trace:positive}
For every $w\in S_N$ the number $a_w$ is strictly positive.
\end{tracelemma}
\begin{proof}
Fix $w$. To prove positivity we construct a point of $\Lambda_w^*$ lying on no other graph and of least energy in its fine block. On $(\mathbb R/\mathbb Z)^2$ use the automorphism $F(a,b)=(b,kb-a)$. Its matrix has eigenvalues $t,t^{-1}$, so its $l$th power has $f_l=t^l+t^{-l}-2$ fixed points, all rational. There is a point of exact period $l$ for every $l$. For $l=1$ take zero. For $l>1$, writing $f_l=t^l(1-t^{-l})^2$ gives $f_j/f_{j-1}>t>2$ for $j\ge2$. Hence $f_l>\sum_{j<l}f_j$, which exceeds or equals the number of points of smaller period dividing $l$.

For each occupied cycle length $l$ of $w$ choose one such primitive orbit. In the order such that $(wy)_i$ is the successor coordinate to $y_i$, the orbit is a cyclic string of ordered pairs $(u_j,u_{j+1})$, $j\bmod l$, satisfying $ku_j-u_{j-1}-u_{j+1}=0\bmod\mathbb Z$. Use a copy of this string on each $l$-cycle of $w$. Equal pairs occur precisely at the same phase of two copies of the same length, since states on a primitive orbit are distinct and exact periods distinguish the lengths.

Take representatives $u_j\in[0,1)$ and add a different integer at each position of each chosen primitive string, using the same lifts on all its copies. Call the resulting lifts $b_{l,j}$. Choose an integer $K>1+\max_{l,j}b_{l,j}-\min_{l,j}b_{l,j}$, and add $Kc$ throughout the $c$th cycle of $w$, numbering all cycles distinctly. This gives rational lifts with distinct coordinates. Subtract their common mean to obtain $y\in E_{\mathbb Q}$ and put $x=wy$. The recurrence shows that all coordinates of $K_wy$ are congruent modulo $\mathbb Z$, so $K_wy\in P$.

Centering preserves the partition into equal residue pairs $(y_i,x_i)\bmod\mathbb Z^2$. Within any such cluster the $y_i$ are strictly ordered by copy number. The $x_i$ use their successors in the very same copies and have the same order. Consequently $(x,y)$ is maximal under permutations of $x$ within the clusters by the rearrangement inequality. Its energy is minimal in its fine block.

Regularity of $y$ ensures that the corresponding atom of $\Lambda_w^*$ belongs only to the graph of $w$. We prove occurrence at this atom without using a converse to Lemma~\ref{trace:walk}. The alternating Fock resolution \cite[(3.16), Thm.~4.3]{AF}, summed over the dominant root-lattice labels, gives the vacuum measure
\[
 \mu_D=|G|^{-1}\sum_v\sgn(v)[C_v(\rho+Q)] .
\]
Averaging over the Weyl chambers cancels the singular weights. Poisson summation turns each term into its phase-weighted dual lattice divided by its covolume. At the point $C_wy$ just constructed only the $w$-term survives and its phase is nonzero. Our minimal-energy property makes this nonzero coefficient a coefficient of the principal simple as well: in the Verma-to-simple change of basis every off-diagonal contribution comes from strictly lower energy in the same block.

To detect this coefficient in the modular transform of the vacuum trace, take the energy of the atom and the finitely many contributing ordinary slices on the theta side and pseudotrace slices on the $S F_D$ side. Use the simultaneous algebra $A(d)$ above for $B=\W$. Lift an idempotent which is a rank-one projector on the chosen principal top and zero on the other simple slices. On each ordinary energy slice, its rank counts occurrences of this top by finite d\'evissage. Here one first fixes the energy $d$ and then chooses a state representing this idempotent $e$ in the simultaneous image. Pull the state back by the geometric coordinate operator $\mathcal U(1)$, which is invertible on $\W$ since the conformal vector is shared. This single insertion works on all slices at $d$. No universal lift for all energies is needed.

On a pseudotrace slice $X_{[d]}$ projective over the auxiliary algebra $A$, the zero mode $e$ commutes with $A$ and with $N=L_0-d$. In the coefficient of $q^{d-c/24}$, the constant term in $\log q$ of $e\exp((\log q)N)$ is exactly $e$. Its pseudotrace is the symmetric functional $\varphi$ on the Hattori--Stallings trace of the projective summand $eX_{[d]}$. Choose one primitive idempotent $p_i$ per isomorphism class of indecomposable right projectives, with corresponding simple left module $E_i$. Since $A$ is split over $\C$, $\dim p_i E_j=\delta_{ij}$. Consequently
\[
 eX_{[d]}\simeq\bigoplus_i(p_iA)^{m_i},
 \qquad m_i=\dim e(X\otimes_A E_i)_{[d]},
 \qquad \operatorname{ptr}^{\varphi}_{X_{[d]}}(e)=\sum_i m_i\varphi(p_i).
\]
Indeed tensoring preserves the splitting by $e$, and the decomposition by generalized energy is $A$-linear. The balanced tensor product is a quotient of a finite direct sum of copies of $X$, hence a grading-restricted $D$-module. If $m_i>0$, exactness on the fixed slice and additivity of the rank of the idempotent across subquotients detect the chosen simple top on a simple $D$-factor. Here one may truncate the principal restriction at energy $d$, since the total dimension through this energy in its progression is finite. If the principal top were absent in every restriction, all these multiplicities would vanish. Testing a lift of the idempotent in the complete trace contradicts the nonzero theta coefficient. Hence the top occurs in a restriction. At this minimal atom its coefficient in $R$ is positive because every simple occurs in $R$ with positive multiplicity. Formula~\eqref{eq:trace-combs} now gives $a_w>0$.
\end{proof}

In the vacuum character the Weyl sum is alternating. For $U$ all
the coefficients $a_w$ are positive. The change of sign between
these two sums comes from conjugating the quadratic parameter.

\begin{tracelemma}[Quadratic conjugation of the projective column]\label{trace:galois}
For an automorphism $\sigma$ taking $t$ to $t^{-1}$ there is a nonzero constant $\gamma$ such that $\mu_{U_\sigma}=\gamma\sum_w\sgn(w)a_w[\Lambda_w]$.
\end{tracelemma}
\begin{proof}
At a point lying on just one graph, as constructed in Lemma~\ref{trace:positive}, equation~\eqref{eq:trace-combs} also shows that $c_1$ is algebraic. The coefficients of $\mu_R$ are algebraic since they are fixed rational linear combinations of the $d_i$. Put $\Delta=k^2-4=M(M+4)$, strictly between $(k-1)^2$ and $k^2$, and choose \emph{any} automorphism $\sigma$ of $\overline{\mathbb Q}$ reversing $\sqrt\Delta$. The covolumes obey
\[
           \sigma(v_w/v_e)=\sgn(w)\,v_w/v_e .
\]
Indeed a cycle of length $l$ in the permutation representation contributes $t^{l/2}-t^{-l/2}$ to the square root of the determinant. Dividing by the identity value gives one factor
\[
 \frac{t^{l/2}-t^{-l/2}}{(t^{1/2}-t^{-1/2})^l}
       =\frac{t^l-1}{(t-1)^l}.
\]
The trace-zero correction cancels in the ratio. The involution $t\mapsto t^{-1}$ multiplies each factor by $(-1)^{l-1}$, whose product is the permutation sign.

Apply $\sigma$ to the coefficient of \eqref{eq:trace-combs} at each \emph{fixed real point}. Every individual projective-cover restriction has rational signed Verma masses. Therefore the left side becomes $\mu_{R_\sigma}$. No automorphism acts on the momentum coordinate, any analytic function or the VOA structure constants. Applying the Fourier transform to this new equality and using $SF_{R_\sigma}=c_\sigma F_{U_\sigma}$ gives
\begin{equation}\label{eq:trace-sign}
       \mu_{U_\sigma}=\gamma\sum_{w\in G}\sgn(w)a_w[\Lambda_w],
       \qquad \gamma=\frac{\sigma(c_1)}{c_\sigma}\frac{v_e}{\sigma(v_e)}\ne0 .
\end{equation}
All lattice combs in this equality are centrally symmetric.
We have thus determined the restriction of the simple projective
without assuming semisimplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:marked-rational}]
Under the marked inclusion the coefficient at the origin of $\mu_U$ is
$\dim U[h_*]=1$ by Lemma~\ref{trace:line}. By
Lemmas~\ref{trace:differences} and~\ref{trace:positive} it is the sum
of $|G|$ positive multiples of $1/|G|$, so every $a_w=1/|G|$.
The current $M_{-\rho+Q}$ has the alternating measure
$|G|^{-1}\sum_w\sgn(w)[\Lambda_w]$ by the same Fock resolution:
the shift of the summation coset by $\rho$ is zero. Lemma~\ref{trace:galois}
therefore makes the restrictions of $U_\sigma$ and this current
proportional in the signed Verma basis. Inverting the finite triangular
change of basis in each fine block puts every principal composition
factor of $U_\sigma$ in the completely degenerate category. In a fixed nonzero fine block there are at most $|G|$ principal
simple labels by the finite Weyl description above. The multiplicity
of each is bounded by the dimension of the energy slice containing its
bottom. These slices in $U_\sigma$ are finite-dimensional. The block
therefore has finite length and contains a simple submodule. The sum of the completely degenerate simple
submodules is stable under $D$: on every pair of such a submodule
and a diagonal summand the coefficient span is a quotient of their
finite semisimple principal fusion product (the argument following
\ref{par:lift-all}). Simplicity now gives this entire sum as
$U_\sigma$. Theorem~\ref{thm:KL} makes it an invertible current.
Tensoring a projective current with its inverse makes the unit
projective, and rigidity makes every object projective.

For the independent three-slot conclusion put $Y=U_\sigma$ and let $B$
be the summand in the vacuum block of its principal restriction.
The decomposition is Dhillon's block decomposition on category $\mathcal O$, compatible with restricted contragredients. The vacuum block is fixed by this duality. Because $Y$ is self-contragredient, $B$ is self-contragredient. Its labels are precisely the six Weyl orbits of
\[
             (w\rho-t\rho)/\sqrt t,\qquad w\in S_3 .
\]
Indeed all differences are integral, so the entire finite Weyl group permutes the first array while fixing the second. Regularity of $\rho$ distinguishes the six orbits. The exact conformal weights are $\|w\rho-\rho\|^2/2$. Thus the minimum is zero, the two adjacent transpositions have weight one, and the other permutations have weight at least three. Each displayed point belongs to exactly one graph and has orbit of size six.

We use the per-permutation coefficients of \eqref{eq:trace-sign}. For a simple transposition $s$ the coefficient $a_s$ is independent of $s$ by conjugacy. Write $b_j=\dim B[j]$ for the dimension in actual weight $j$. The vacuum Verma has a one-dimensional top and two weight-one descendants, the two independent PBW degree-one modes of the spin-two and spin-three generators. Each of the two weight-one Vermas supplies one top vector. Consequently
\[
       b_0=6\gamma a_e,\qquad b_1=2b_0-12\gamma a_s.
\]
Lemma~\ref{trace:positive} and $\gamma\ne0$ show that $b_0>0$, $\gamma>0$, and $b_1<2b_0$. 

If $L_{-1}:B[0]\to B[1]$ were injective, contragredience would make its adjoint $L_1:B[1]\to B[0]$ surjective. The simple $Y$ is ordinary: the nilpotent part of $L_0$ commutes with all modes, and its kernel is a nonzero submodule. Hence $L_0B[0]=0$, and $L_1B[0]=0$ by the lower bound on this fine block. The Virasoro identity $[L_1,L_{-1}]=2L_0$ puts the image of the injection in the kernel of the surjection. That requires $b_1\ge2b_0$. We obtain $0\ne u\in B[0]$ with $L_{-1}u=0$. For every $v\in D$, lower truncation and $[L_{-1},v_{(j)}]=-jv_{(j-1)}$ imply $v_{(j)}u=0$ for all $j\ge0$ by descending induction. Weak associativity makes $v\mapsto v_{(-1)}u$ a nonzero module map $D\to Y$. Both are simple, hence $Y=D$ and the unit is projective. In either proof rationality and Theorem~\ref{cfin:thm:main} imply regularity by \cite[Thm.~4.5]{ABDregular}. Corollary~\ref{cor:H2fromH1} applied after rationality gives the remaining assertions of (H2).
\end{proof}

\begin{corollary}[An individual character and the three-slot pivotal character]\label{cor:unsigned-positive}
For every $N\ge2$, $k\ge3$, the positive simple projective $U$ has graded character
\[
 \ch U(\tau)=\frac1{N!\,\eta(\tau)^{N-1}}
       \sum_{w\in S_N}\sum_{y\in Q}q^{(y,K_w y)/2},\qquad q=e^{2\pi i\tau}.
\]
For $N=3$ this holds for every $k\ge3$ without the lattice assumption. In three slots the categorical dimension of every object is the nontrivial quadratic conjugate of its Frobenius--Perron dimension, and every nonzero genuine object has nonzero categorical dimension.
\end{corollary}
\begin{proof}
Under the marking the preceding proof gives $a_w=1/N!$ for $U$. A Fock module of centered momentum $C_w y$ has character $q^{(y,K_wy)/2}/\eta^{N-1}$, proving the first formula.

For $N=3$ the proof with $L_{-1}$ works for every automorphism $\sigma$ reversing $t$. Evaluating the open Hopf link of $X$ at $U_\sigma=V$ gives
$\dim_{\cR}X=\sigma(\FPdim X)$. Composing $\sigma$ with any automorphism fixing $\Q(t)$ shows that all $\FPdim X$ lie in $\Q(t)$. Thus the stated conjugation exchanges the vacuum and positive dimension characters, and a genuine nonzero object's dimension is nonzero.

Here $\rho\in Q$, so the signed Fock measure of $V$ is $\frac16\sum_w\sgn(w)[\Lambda_w]$. For the now rational VOA, Galois conjugation of its genus-one $S$-matrix is a signed permutation of rows \cite[Corollary~4.4]{DLNg}. Dividing by the vacuum entries shows that the conjugate of the vacuum row is the row of $U$ with one common sign, since its normalized link character is $\FPdim$. In the scalar equality $S\ch V=\sum_i S_{0i}\ch S_i$ conjugate Puiseux coefficients while fixing the formal powers of $q$. On the right this replaces the vacuum row by that signed row. On the left Poisson summation gives dual lattice coefficients $\sgn(w)/(6v_w)$; the conjugation rule for $v_w/v_e$ cancels the signs of the permutations and $v_e=\sqrt3 M$ changes by at most a common sign. Another $S$ transform returns the asserted unsigned sum with a common sign, fixed positive by the lowest coefficient. In particular $U[-M]$ is a line. This argument identifies one specified simple even when principal trace data have repeated columns.
\end{proof}

\paragraph*{All current translates and the spectrum at fixed charge.}\label{par:charge-spectrum}
Put $h_*=-M\|\rho\|^2/2$, $r=N-1$ and $J_a=M_a$ for $a\in P/Q$. For every $N,M$ the actual simple current translates of the positive simple satisfy
\[
 \ch(J_a\boxtimes U)=\frac{1}{N!\eta^r}\sum_{w\in S_N}\Theta_w(\omega_a+Q).
\]
To see the charge shift when $N$ is even, let $b_0=-\rho+Q$. In the proof of Theorem~\ref{thm:marked-rational}, a field automorphism reversing $t$ carries the link character at $U$ to the one at $J_{b_0}$. Indeed the simple projective on the conjugate line has the alternating principal measure at $Q$, up to a scalar. The class of its completely degenerate principal constituents is $b_0$ by the leading-charge formula. After rationality, the Galois signed permutation of rows \cite[Corollary~4.4]{DLNg} therefore takes the row at $J_{b_0}$ back to the row at $U$, up to a sign, under the inverse automorphism $\sigma$.

Write $\ell$ for the exponent of $\sigma$ on $N$th roots of unity. Multiplying the row at $J_{b_0}$ componentwise by the simple-current link character of $J_b$ gives the row at $J_{b_0+b}$. Galois conjugation sends its monodromy phase to the one for $J_{\ell b}$; invertible pivotal dimensions are signs. Thus the conjugated row is that of $J_{\ell b}\boxtimes U$ up to an overall sign.

In the Poisson transform of the signed character of $J_{b_0+b}$ in \eqref{eq:chi}, the shift is $\omega_b+Q$ and the dual phases are $\exp(-2\pi i(\omega_b,z))$, $z\in P$. Conjugation replaces $b$ by $\ell b$ and cancels $\sgn(w)$ by the covolume calculation in Theorem~\ref{thm:marked-rational}. The common sign after transforming back is positive by the first nonzero coefficient. Simultaneous negation of the cosets gives the same scalar series, and $\ell$ permutes $P/Q$. This proves the formula.

The translates also detect simple modules that occur in no
lattice restriction. Write $S$ for the modular matrix in the
character normalization, $d_i=\FPdim S_i$ for a simple $S_i$, and $\chi_i(a)=S_{J_a,i}/S_{0i}$. This is a character of $P/Q$ and includes the pivotal sign of the current. For $b\in P/Q$ put $\chi_b(a)=\exp(-2\pi i(\omega_a,\omega_b))$. The perfect pairing identifies $P/Q$ with its character group. A simple $S_i$ has charge $b$ here if $\chi_i=\chi_b$. The Fourier projection onto this character gives
\[
 S_{0U}\!\sum_{i:\chi_i=\chi_b}d_i\ch S_i
  =\frac{1}{N!\eta^r}\sum_{w\in S_N}\frac1{\sqrt{|D_w|}}
      \sum_{\substack{x\in D_w\\ K_wx\equiv\omega_b\ ({\rm mod}\ Q)}}\Theta_w(x).
\]
Indeed $S_{J_a\boxtimes U,i}=\chi_i(a)S_{Ui}$ and $S_{Ui}=S_{0U}d_i>0$. Apply $S$ to the preceding unsigned translates and use the lattice Fourier transform \eqref{eq:weil}. On the right every scalar coefficient is positive wherever a lattice vector occurs. In charge $b$ the complete set of conformal weights modulo $1$ is therefore $h_*+Q_w(x)$ for the indicated cosets. In any one such residue the smallest actual conformal weight is exactly
\[
 h_*+\min\bigl\{(y,K_wy)/2:\ y\in x+Q,\ [K_wx]=b,                  Q_w(x)\text{ in the specified residue}\bigr\}.
\]
Here the residue of $Q_w(x)$ is measured after subtracting $h_*$. Descendants increase the weight by nonnegative integers, so the first coefficient is a weighted sum of lowest-space multiplicities. This determines both presence and absence of twists without assuming (H3) or (H4).

For example, at $V_{3,4}$ the minima in the ten distinct conformal residues of charge zero are
\[
 -2,\ -11/6,\ -9/5,\ -19/12,\ -3/2,\ -7/5,\ -4/3,\ -5/4,\ -6/5,\ -3/5 .
\]
The list follows by enumerating the three discriminant groups of
orders $12,36,75$. The calculation, including the two nonzero
charges, is given in \texttt{checks/dec04/charge\_spectra.py}.

To see how much this tells us, compare the list with the
branching rule in Section~\ref{extra:branching}. The five
charge-zero simples visible in the lattice occupy only the
residues $0$ and $1/2$. Each of the eight other residues requires
at least one more simple. The order-three current permutes the
charges transitively, so this argument gives a lower bound of
$3(5+8)=39$ for the total number of simples. The principal
insertions distinguish modules even within a single residue.
They give the exact count of $54$ in Sections~\ref{main:A4}
and~\ref{main:A5}. See also Theorem~\ref{thm:fifty-four}
for the individual characters.

For three slots the categorical dimensions of the lattice algebra $A=U_{M,r}|_{V_{N,k}}$ at $k=5,6,7$ are, respectively,
$84-18\sqrt{21}$, $140-98\sqrt2$, and $216-96\sqrt5$.
They follow from $\dim_{\cR} A=P_{S_3}(t^{-1})$ in
Corollary~\ref{cor:parabolic-ring}.

\subsection{The lattice algebra and its local modules}
We can finally pass from the conformal inclusion to an algebra
object in the modular category. Regularity gives the vacuum
splitting discussed at the end of Section~\ref{main:A2}. The
shift of the Hamiltonian remains visible in the twists of the
local modules.

\begin{corollary}[The algebra of a marked lattice extension]\label{cor:H2fromH1}
For every $N\ge2$ and $k\ge3$, the canonical marked conformal inclusion of Theorem~\ref{thm:cutinduction} has connected \'etale lattice algebra $A=U_{M,r}|_{V_{N,k}}$. Its simple local modules are $U_\delta$ for $\delta\in P/MQ$, with their shifted conformal twists, and the category $\cR_A^0$ of local right $A$-modules satisfies $\cR_A^0\simeq_\rib\cP_{M,r}$. More generally, the same conclusions hold for any actual conformal inclusion of the strongly rational $V_{N,k}$ with the translation and Hamiltonian of Section~\ref{sec:lattice} on the lattice and its cosets. Strong rationality is supplied by Theorem~\ref{thm:marked-rational}. This proves the full lattice-algebra assertion \textup{(H2)}.
\end{corollary}
\begin{proof}
Write $V=V_{N,k}$ and $L=\sqrt M Q$. Every lattice coset is bounded below for the marked Hamiltonian and has finite-dimensional graded pieces, by completing the square on $L+\delta/\sqrt M$. By rationality its restriction to $V$ is a direct sum of simples. There are finitely many possible simple $V$-modules and the multiplicity of each is bounded by a finite-dimensional piece at its own bottom. Thus $A$ and all the indicated restrictions are objects of the fusion category $\cR$.

The vertex multiplication makes $A$ a commutative associative algebra by the extension correspondence without a haploidity hypothesis \cite[Theorem~3.2 and Remark~3.3]{HKL}. Its conformal weights are integral.

A map $V\to A$ is determined by the image of the vacuum, which is killed by lattice translation. This kernel is precisely the vacuum line. On a nonzero momentum Fock, the charge-linear creation term of translation raises oscillator length and has injective highest-length symbol. At zero momentum, translation on the polynomial oscillators has only constant kernel, as is seen from the largest oscillator index. This proves connectedness.

An ideal subobject of $A$ is stable under every mode of $U_{M,r}$: the factorisation of multiplication through the subobject says just this under the intertwiner correspondence. Simplicity of the lattice vertex algebra therefore makes $A$ simple as an algebra object. By \cite[Theorem~7.1]{CSZexact} it is an exact algebra. Since $\one$ is projective in the fusion category $\cR$, every $A$-module is projective by exactness. The indecomposable module category $\cR_A$ is thus semisimple. Its dual category of module endofunctors, equivalently the category of $A$-bimodules, is semisimple over $\C$ by \cite[Theorem~2.16]{ENOexact}. Indecomposability follows also from simplicity of the regular right module, since commutativity turns a right ideal into a two-sided ideal. The epimorphism $A\otimes A\to A$ now splits as a bimodule morphism. This proves separability without an index computation.

The extension equivalence \cite[Theorem~3.65]{CKM} identifies local modules with grading-restricted modules of the marked extension. Their underlying weak lattice modules are direct sums of the ordinary coset modules by lattice regularity \cite[Theorem~3.16]{DLMreg}. Conversely each coset qualifies by the first paragraph. The intertwining operators and their braiding are those of the lattice vertex algebra. Indeed the Jacobi and derivative identities only use its vertex products and translation, and the change of Hamiltonian on each charge is additive. For momentum $\lambda/\sqrt M$ the conformal exponent is $(\lambda,\lambda)/(2M)-(\rho,\lambda)$ modulo $\Z$. Its exponential gives $q_M(\delta)d_\rho(\delta)$, with $d_\rho^2=1$ since $2\rho\in Q$. This identifies the full ribbon structure.
\end{proof}

\paragraph*{Nonzero dimension of the lattice algebra.}\label{par:etale-nonzero}
We verify that $\dim_{\cR} A\ne0$, keeping track of the
normalization of the counit since it enters the pivotal
structure in Part~II. Write $m$ and $\eta$ for the multiplication and unit of $A$. Choose $\epsilon:A\to\one$ with $\epsilon\eta=1$. The pairing $p=\epsilon m$ is nonzero. Its kernel under the induced map $A\to A^*$ is a one-sided ideal by associativity. The regular module is simple, so this map is injective and hence an isomorphism by equality of Frobenius--Perron dimensions. The inverse pairing gives a coproduct $\Delta$ adjoint to multiplication, with counit $\epsilon$; invariance of $p$ gives the two Frobenius identities.

The space $\Hom_{A-A}(A,A\otimes A)$ is one-dimensional. Indeed a bimodule map is determined by its value $e=e_1\otimes e_2$ on the unit, with summation understood, with $a e_1\otimes e_2=e_1\otimes e_2 a$ in diagrammatic notation. Contracting the second leg with $p(-,x)$ identifies this space with the left-module endomorphisms of $A$ (the inverse uses the inverse pairing). Separability therefore implies $m\Delta=c\,1_A$ with $c\ne0$.

Rescale $\Delta$ and its counit inversely to obtain a separable Frobenius structure. Commutativity and trivial twist make it symmetric by \cite[Lemma~2.6]{SYexact}. For a haploid separable symmetric Frobenius algebra the loop is $\dim A=\epsilon'\eta\ne0$ with the normalized counit, by \cite[Lemma~2.7]{KMRwalls}. This gives the nonzero dimension required for the spherical structure on the boundary.

\Needspace{9\baselineskip}
\section{Labels and modular transformations}\label{main:A4}
\label{paperII:sec:introduction}
The characters of the vacuum and the simple projective $U$
have much the same form. In the vacuum character each Weyl
summand carries the sign of $w$ (Proposition~\ref{prop:character}).
In the character of $U$ every sign is positive
(Corollary~\ref{cor:unsigned-positive}). Both sums are encoded by
vectors in the invariant part of $\bigoplus_{w\in W}\C[D_w]$.
We now construct a basis containing these two vectors.

The choice of basis matters. In the example of $V_{3,4}$ the two
nontrivial simple currents already have the same theta series.
We therefore keep the coefficients of the theta functions, indexed
by the pairs $(w,X)$ with $X\in D_w$, throughout the calculation. On the doubled torus $(Q\otimes\R/Q)^2$ these pairs give periodic multisets of points. Permuting equal copies of a cycle gives a symmetric group. Its irreducible characters enter the change of basis in Section~\ref{sec:labels}. Section~\ref{main:A5}
identifies the resulting vectors with the traces of the individual
simple modules.

\subsection{The Fourier spaces and the two distinguished vectors}\label{paperII:sec:conventions}
We retain the notation $M=k-2$, $r=N-1$, $W=S_N$ and
$t+t^{-1}=k$ with $t>1$. For clarity we collect the lattices
and the two quotients that enter the Fourier calculation. For
$w\in W$ put
\[
 K_w=M+2-w-w^{-1},\qquad L_w=(Q,K_w),\qquad
 D_w=K_w^{-1}P/Q,\qquad D_w^0=K_w^{-1}Q/Q.
\]
We write
$P_{S_N}(u)=\sum_{w\in S_N}u^{\ell(w)}
=\prod_{j=1}^N(1+u+\cdots+u^{j-1})$ for the Poincar\'e polynomial.
The notation $L_w$ means the lattice with underlying group $Q$ and
form $(x,K_wy)$. It is positive definite and even: for $q\in Q$,
\[
 (q,K_wq)=M(q,q)+\lVert(1-w)q\rVert^2\in2\mathbb Z.
\]
For $X=x+Q$, $Y=y+Q$ in $D_w$ write
\[
 Q_w(X)=\tfrac12(x,K_wx)\pmod1,\qquad
 B_w(X,Y)=(x,K_wy)\pmod1,
\]
and define
\[
 \Theta_w(X;\tau)=\sum_{y\in X}q^{(y,K_wy)/2},\qquad
 q=e^{2\pi i\tau}.
\]
All exponents on a coset agree modulo one precisely when
$x\in K_w^{-1}P$. Poisson summation gives the pure lattice identities
\begin{equation}\label{paperII:eq:weil}
\begin{aligned}
 \frac{\Theta_w(X)}{\eta^r}\Bigl(-\frac1\tau\Bigr)
 &=|D_w|^{-1/2}\sum_{Y\in D_w}e^{-2\pi iB_w(X,Y)}
                        \frac{\Theta_w(Y)}{\eta^r}(\tau),\\
 \frac{\Theta_w(X)}{\eta^r}(\tau+1)
 &=e^{2\pi i(Q_w(X)-r/24)}\frac{\Theta_w(X)}{\eta^r}(\tau).
\end{aligned}
\end{equation}
Indeed the dual lattice is $K_w^{-1}P$. The Gram determinants of $L_w$ and $L_w^*$ are $|D_w|$ and $|D_w|^{-1}$ respectively. The Poisson factor cancels the weight-$r/2$ factor of
$\eta^r$. The second identity follows from evenness and the integral
pairing with $Q$. Thus the block Weil matrices satisfy
$S^2:X\mapsto-X$ and $(ST)^3=S^2$.

Both $\rho+Q$ and $Q$ are Weyl-fixed cosets in every $D_w$. To specify a vector over either coset we may give the coefficient there as a function of $w$. For the vacuum it is the sign character and for $U$ the trivial character. Thus, anticipating Definition~\ref{def:labels}, we write
\begin{equation}\label{paperII:eq:vacuum-positive}
 0=(\rho+Q,\sgn),\qquad o=(Q,{\rm triv}).
\end{equation}
In the $w$-summand, called the $w$-sector, the vectors are $\sgn(w)\delta_{\rho+Q}$ and $\delta_0$,
respectively, with $\delta_X$ the basis vector at a coset $X$. In particular $\delta_0$ here is supported at $Q$. Their cosets agree only for odd $N$. For the other basis vectors $\alpha$ of Proposition~\ref{prop:rank}, as well as for $0,o$, write $S$ for the Fourier operator in this basis (Theorem~\ref{thm:S}). We use the formal ratios
\[
 d_\alpha=\frac{S_{\alpha,o}}{S_{0,o}},\qquad
 \delta_\alpha=\frac{S_{\alpha,0}}{S_{00}}.
\]
The hook formula of Proposition~\ref{prop:hook} gives $d_\alpha>0$.
Section~\ref{main:A5} identifies $d_\alpha$ and $\delta_\alpha$
with the Frobenius--Perron and spherical dimensions, respectively.
For a component $(g,X)$ with nonzero coefficient in $\alpha$ we use the shorthand
$c=r-12M(\rho,\rho)$ and
$h_\alpha=Q_g(X)-M(\rho,\rho)/2\pmod{\mathbb Z}$; hence
$h_\alpha-c/24\equiv Q_g(X)-r/24\pmod{\mathbb Z}$. Independence of the component is proved in Proposition~\ref{prop:labelfacts}(1).

\subsection{The Weyl-twisted metric groups}\label{sec:metric}

For $X=x+Q\in D_w$ its charge is $K_wx+Q\in P/Q$. The zero-charge subgroup $D_w^0$ admits a second description in
terms of the $S$-fold monodromy. It explains the appearance of
periodic points in the count of simple modules. We distinguish
this subgroup from $D_w$, since the full Fourier space also
contains the nonzero charges.

\subsubsection{Definition and the uniform lattice description}
Temporarily allowing a general monodromy in rank one, let $\phi\in SL_2(\Z)$ be a hyperbolic word in $L=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and $R=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$.
The groups $A_\mp=\operatorname{coker}(\phi\mp1)$ carry, up to sign,
the torsion linking forms of the mapping tori of $\phi$ and $-\phi$
on the once-punctured torus \cite[Prop.~3.1, Rem.~3.2]{EvansHyp}.
For $\phi=LR^{k-2}$ the modular data proposed by Gang and Kim
\cite{GangKim} have the form of the Evans--Gannon grafting of these
two metric groups \cite[\S3.3]{EG11}. The derivation for general
words in \cite[Thm.~19.5]{EvansHyp} uses physical inputs and a
non-degeneracy assumption on the Bethe classes, and determines
the grafting up to sign. The $A_-$ sector for $LR^n$ fails that
assumption. For these words the identification follows from
the vertex algebra (Theorem~\ref{thm:N2}).

The two cokernels can be written uniformly as
$\operatorname{coker}(1-\phi\otimes w)$, with $w=\pm1$ acting on
the root lattice $\Z\alpha$. This formulation extends to $S_N$
acting on $A_{N-1}$.

\begin{definition}\label{def:Gw}
Let $\phi=LR^{M}=\bigl(\begin{smallmatrix}M+1&1\\M&1\end{smallmatrix}\bigr)$, of trace $k$, and let $\omega=J\otimes C$ be the symplectic form on $\Z^2\otimes Q$ built from $J=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$ and the Cartan form $C$ of $Q$.  For $w\in W$,
\[
 G_w=\operatorname{coker}\bigl(1-\phi\otimes w\bigr),\qquad \beta_w(x,y)=x^{T}\omega\,(1-\phi\otimes w)^{-1}y\pmod1 .
\]
\end{definition}

Conjugation by $1\otimes g$ gives an isometry $G_w\to G_{gwg^{-1}}$, so $(G_w,\beta_w)$ depends only on the cycle type $\lambda\vdash N$ of $w$; we also write $G_\lambda$.  The centraliser $C_W(w)$ acts on $G_w$ by isometries.

\begin{theorem}[Uniform description]\label{thm:Gw}
For every $N\ge2$, $k\ge3$ and $w\in S_N$ there is an isomorphism of finite abelian groups with symmetric pairings
\[
 (G_w,\beta_w)\ \cong\ \bigl(Q/K_wQ,\ ([x],[y])\mapsto(x,K_w^{-1}y)\bigr)\ \cong\ (D_w^0,B_w),\qquad K_w=k-w-w^{-1},
\]
with quadratic refinement $\frac12(x,K_w^{-1}x)$, the discriminant form of the even lattice $L_w=(Q,K_w)$ restricted to $D_w^0=K_w^{-1}Q/Q$.  This holds at all primes, including those dividing $2N$.
\end{theorem}

\begin{proof}
The word $\phi$ is conjugate in $GL_2(\Z)$, by a matrix of determinant $-1$, to $\gamma=\bigl(\begin{smallmatrix}k&-1\\1&0\end{smallmatrix}\bigr)$.  In block form
\[
 1-\gamma\otimes w=\begin{pmatrix}1-kw&w\\-w&1\end{pmatrix},
\]
and subtracting $w$ times the second block row from the first and clearing the lower left block gives $\operatorname{diag}(1-kw+w^2,1)=\operatorname{diag}(-wK_w,1)$.  Since $-w$ is an automorphism of $Q$, the cokernel is $Q/K_wQ$, which multiplication by $K_w^{-1}$ identifies with $K_w^{-1}Q/Q$.  Solving $(1-\gamma\otimes w)(p,q)=(y,0)$ gives $q=wp$ and $-wK_wp=y$, so the symplectic pairing of $(x,0)$ and $(y,0)$ is $-(x,K_w^{-1}y)$; the orientation-reversing conjugacy changes the sign.
\end{proof}

Here the restricted pairing may be degenerate, as described in Proposition~\ref{prop:Dw}(3). No case distinction is needed to \emph{define} these groups. Indeed, for all $(N,k,w)$ they are the cokernels of the explicit integral matrices $K_w$, which are \emph{massive Laplacians}: with $\partial_w=1-w$,
\begin{equation}\label{eq:laplacian}
 K_w=M+\partial_w\partial_w^{*},
\end{equation}
and on each cycle of $w$, $\partial_w\partial_w^*=2-w-w^{-1}$ is the graph Laplacian of the cycle, $M$ being the mass.

\subsubsection{Orders and structure}
The order of $D_w$ involves a product over the cycles of $w$.
Each cycle contributes the number of points fixed by the
corresponding power of $\phi$.

For $m\ge1$ put
\[
 \ell_m=t^m+t^{-m}-2=|\det(1-\phi^m)|,
\]
a polynomial in $k$: $\ell_1=M$, $\ell_2=M(M+4)$, $\ell_3=M(M+3)^2$, $\ell_4=M(M+4)(M+2)^2$, and in general, writing $P_d=\operatorname{coker}\Phi_d(\phi)$ for the group defined by the $d$th cyclotomic polynomial,
\[
 \ell_m=\prod_{d\mid m}|P_d|,\qquad |P_1|=M,\quad|P_2|=M+4,\quad|P_d|=\psi_d(k)^2\ (d\ge3),
\]
where $\psi_d$ is the minimal polynomial of $2\cos(2\pi/d)$: $\psi_3=k+1$, $\psi_4=k$, $\psi_5=k^2+k-1$, $\psi_6=k-1$.

\begin{proposition}\label{prop:Dw}
Let $w$ have cycle lengths $\lambda_1,\dots,\lambda_c$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is an exact sequence
\[
 0\longrightarrow G_\lambda\longrightarrow\bigoplus_{i=1}^c\operatorname{coker}(1-\phi^{\lambda_i})\xrightarrow{\ \Sigma\ }\operatorname{coker}(1-\phi)\longrightarrow0,
\]
and the form on $G_\lambda$ is the restriction of the sum of the linking forms $u^TJ(1-\phi^{\lambda_i})^{-1}v\bmod1$ on the $\operatorname{coker}(1-\phi^{\lambda_i})$.  Hence
\[
 |G_\lambda|=\frac1M\prod_{i=1}^c\ell_{\lambda_i},\qquad|D_\lambda|=N|G_\lambda|,\qquad
 \sqrt{\det K_w}=\frac{t^{-N/2}}{\sqrt M}\prod_{i=1}^c(t^{\lambda_i}-1).
\]
\item $D_e=M^{-1}P/Q\cong P/MQ$ by $x\mapsto\lambda=Mx$, with $Q_e=\frac1{2M}(\lambda,\lambda)$: the identity sector is the discriminant group of the scaled lattice $L_e\cong\sqrt MQ$ of Section~\ref{sec:lattice}, and $G_e=Q/MQ$.
\item \textup{(The centre factor.)}  Since $K_wP\subset P$, the centre $C=P/Q$ (here $C$ denotes a group) is a subgroup of every $D_w$; it is fixed by $W$ and its form $B(a,b)=-Mab/N$ is independent of $w$.  $D_w^0\cong G_w$ is its annihilator.  The form on $C$ is non-degenerate if and only if $\gcd(M,N)=1$, and then $D_w=C\oplus D_w^0$ for every $w$.  In general the radical of $G_w$ is $D_w^0\cap C\cong\ker(M\colon\Z/N\to\Z/N)$, independently of $w$.
\item \textup{(Fixed characters.)}  Let $F_w$ be the group of characters $\chi$ of $\Z^2$ with values in the maximal torus of $SL_N$ satisfying $\chi\circ\phi=w\cdot\chi$. Then $F_w\cong G_w$ equivariantly for $C_W(w)$ and
$\widehat F_w\cong\operatorname{coker}(1-\phi\otimes w\mid\Z^2\otimes P)$.
In particular the abstract groups $G_w$ and $\widehat F_w$ have the same invariant factors.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Tensor $0\to Q\to\Z^N\to\Z\to0$ with $\Z^2$ and apply the snake lemma to $1-\phi\otimes w$; on an $m$-cycle, $\operatorname{coker}(1-\phi\otimes c)\cong\operatorname{coker}(1-\phi^m)$ by $v\otimes e_j\mapsto\phi^{1-j}v$.  The determinant formula follows: on the permutation representation a cycle of length $l$ contributes $\prod_{\zeta^l=1}(t+t^{-1}-\zeta-\zeta^{-1})=t^{-l}(t^l-1)^2$, and removing the trivial line removes one factor $M=(t-1)^2/t$; $\det A_r=N$.

(2) $K_e=M$.  (3) For $v,v'\in P$, $(v,K_wv')\equiv M(v,v')$ modulo $\Z$ because $(w-1)P\subset Q$; the radical of the form on $C$ is the kernel of $M$ on $P/Q$, and $(K_wy,v)\in\Z$ for all $v\in P$ exactly when $K_wy\in Q$.

(4) The fixed equation is a torus isogeny kernel, since no eigenvalue of $\phi$ has absolute value one. Thus its solutions are torsion and lie in the compact torus. In coordinates on $(E/Q)^2$, where $E=Q\otimes\R$, the equation is $(\phi^{\rm T}\otimes1)y=(1\otimes w)y$. Conjugation by $J$ replaces $\phi^{\rm T}$ by $\phi^{-1}$. For $A=1-\phi\otimes w$ and $x=(J\otimes1)y$, the map $x\mapsto A\widetilde x\bmod A(\Z^2\otimes Q)$, for any lift $\widetilde x$, identifies the kernel with $G_w$ and commutes with $C_W(w)$.

The character lattice of $E/Q$ is $P$. Dualizing the original equation gives the cokernel of $\phi\otimes1-1\otimes w^{-1}$ on $\Z^2\otimes P$. Multiplication by $-1\otimes w$ gives the stated presentation. Equality of abstract invariant factors also follows by finite abelian duality.
\end{proof}

The groups are built from the same blocks for every $N$.  For $\psi\in SL_2(\Z)$ with $\det(1-\psi)\ne0$ let $b_\psi(u,v)=u\wedge(1-\psi)^{-1}v$ modulo $1$ on $\operatorname{coker}(1-\psi)$, where $u\wedge v=u^TJv$.  Let
\[
 A_-=\operatorname{coker}(1-\phi)\cong\Z/M,\qquad A_+=\operatorname{coker}(1+\phi)\cong\Z/(M+4),\qquad b_\mp=b_{\pm\phi},
\]
be the two groups of the rank-one theory.  With $\Phi(u)=u\wedge\phi u=Mu_1^2-Mu_1u_2-u_2^2$ and $\phi^{-1}=k-\phi$ one finds $b_\mp(u,u)=-\Phi(u)/(k\mp2)$.  For $d\ge3$ let $\Phi_d$ be the cyclotomic polynomial; it is palindromic of even degree $2e$, $\Phi_d(x)=x^e\psi_d(x+x^{-1})$, so $\Phi_d(\phi)=\psi_d(k)\phi^e$ and
\[
 P_d=\operatorname{coker}\Phi_d(\phi)\cong(\Z/\psi_d(k))^2,\qquad b_d(u,u)=-\Phi(u)/\psi_d(k).
\]

\begin{lemma}\label{lem:psid}
Let $p$ be an odd prime not dividing $d\ge3$.  If $p\mid\psi_d(k)$ then $p\nmid k^2-4$, and $b_d$ is non-degenerate on $P_d\otimes\Z_p$.
\end{lemma}
\begin{proof}
If $p$ divides both $\psi_d(k)$ and $k^2-4$, then $k\equiv\pm2$ and $\psi_d(\pm2)\equiv0$ modulo $p$; but $\psi_d(\pm2)=\pm\Phi_d(\pm1)$ is $\pm1$ or $\pm$ a prime dividing $2d$.  The Gram matrix of $\Phi$ has determinant $-(k^2-4)/4$.
\end{proof}

\begin{theorem}[Block decomposition]\label{thm:blocks}
Let $w$ have cycle type $\lambda$, let $a_d(\lambda)=\#\{i:d\mid\lambda_i\}$, and let $Q^w$ be the fixed lattice of $w$ in $Q$ with the form of $Q$; it has rank $c-1$ and determinant $N\prod_i\lambda_i/\gcd(\lambda_i)^2$.  For every prime $p\nmid2\operatorname{ord}(w)$,
\[
 (G_\lambda,\beta_\lambda)\otimes\Z_p\ \cong\ \Bigl(\bigl(A_-\otimes Q^w,\,b_-\otimes(\ ,\ )\bigr)\ \oplus\bigoplus_{\lambda_i\ {\rm even}}\bigl(A_+,\lambda_ib_+\bigr)\ \oplus\ \bigoplus_{d\ge3}(P_d,b_d)^{a_d(\lambda)}\Bigr)\otimes\Z_p .
\]
In particular the identity sector is $A_-\otimes Q\cong(\Z/M)^{r}$ with the form $b_-\otimes C$; a cycle of even length contributes a copy of $A_+$, and a cycle of length divisible by $d\ge3$ a copy of $P_d$.
\end{theorem}

\begin{proof}
\emph{Splitting.}  Let $m=\operatorname{ord}(w)$.  As $p\nmid m$, $x^m-1$ is separable modulo $p$ and $\Z_p[x]/(x^m-1)=\prod_{d\mid m}O_d$, $O_d=\Z_p[x]/\Phi_d$.  Hence $Q\otimes\Z_p=\bigoplus_dQ_{p,d}$ with $Q_{p,d}=\ker\Phi_d(w)$, the projections being polynomials in $w$.  The adjoint of $f(w)$ is $f(w^{-1})$ and $\Phi_d(x^{-1})$ is a unit multiple of $\Phi_d(x)$, so the projections are self-adjoint and the splitting is orthogonal.  It is preserved by $\phi\otimes w$, so $(G_\lambda,\beta_\lambda)\otimes\Z_p$ is the orthogonal sum of the groups $G_d=\operatorname{coker}\bigl(1-\phi\otimes w\mid\Z_p^2\otimes Q_{p,d}\bigr)$.

\emph{$d=1$.}  On $Q_{p,1}=Q^w\otimes\Z_p$, $\phi\otimes w=\phi\otimes1$, so $G_1=A_-\otimes Q^w$ with the form $b_-\otimes(\ ,\ )$.  The fixed lattice is the orthogonal complement of $(1,\dots,1)$ in the lattice spanned by the indicator vectors of the cycles, with Gram matrix $\operatorname{diag}(\lambda_i)$; the pairing with $(1,\dots,1)$ maps that lattice onto $\gcd(\lambda_i)\Z$, which gives the determinant.

\emph{$d=2$.}  $\ker(w+1)$ is spanned by the alternating vectors $(1,-1,\dots,-1)$ of the cycles of even length, which are mutually orthogonal of norm $\lambda_i$, and $\phi\otimes w=-\phi\otimes1$ there; each gives $(A_+,\lambda_ib_+)$.

\emph{$d\ge3$, groups.}  $Q_{p,d}$ is a projective module over the semilocal ring $O_d$, of rank $a_d$ at every maximal ideal because the characteristic polynomial of $w$ is rational; so $Q_{p,d}\cong O_d^{a_d}$.  On $\Z_p^2\otimes O_d$ the map $\phi\otimes w$ is $x\phi$, and modulo $1-x\phi$ the variable $x$ acts as $\phi^{-1}$; hence $(\Z_p^2\otimes O_d)/(1-x\phi)\cong\Z_p^2/\Phi_d(\phi^{-1})\cong P_d\otimes\Z_p$, and $G_d\cong(P_d\otimes\Z_p)^{a_d}$.

\emph{$d\ge3$, forms.}  If $p\nmid\psi_d(k)$ the $d$-summand vanishes. Otherwise let $p^e$ be the exact power of $p$ dividing $\psi_d(k)$ and $A=(\Z/p^e)[\zeta]/(\zeta^2-k\zeta+1)$, with the involution $\bar\zeta=\zeta^{-1}=k-\zeta$.  By Lemma~\ref{lem:psid}, $A$ is \'etale over $\Z/p^e$, and $P_d\otimes\Z_p\cong A$ with $\phi^{-1}$ acting as $\zeta$.  The form of $Q$ is unimodular on $Q_{p,d}$ for $d\ge2$: the splitting is orthogonal, so $(P/Q)\otimes\Z_p=\bigoplus_dQ_{p,d}^*/Q_{p,d}$; $W$ acts trivially on $P/Q$, so $\Phi_d(1)$ annihilates the $d$-th summand; and $\Phi_d(1)$ is $1$ or a prime dividing $d$, a unit at $p$.  Hence $\beta$ is non-degenerate on $G_d\cong A^{a_d}$.  It is invariant under $1\otimes w$, which acts as $\zeta$, so $\beta(\zeta x,y)=\beta(x,\bar\zeta y)$, and therefore $\beta=\operatorname{tr}_{A/(\Z/p^e)}h$ for a unique Hermitian form $h$ on $A^{a_d}$.  As $2$ is a unit, $h$ has an orthogonal basis, $h\cong\langle c_1,\dots,c_{a_d}\rangle$ with units $c_i\in\Z/p^e$.  Each summand $c_i\operatorname{tr}(x\bar y)$ is a non-degenerate binary form over $\Z/p^e$ whose determinant is $c_i^2$ times that of $\operatorname{tr}(x\bar y)$, and a non-degenerate binary form over $\Z/p^e$, $p$ odd, is determined by its determinant modulo squares.  So every summand is isometric to $\operatorname{tr}(x\bar y)$; the same argument applies to $(P_d,b_d)\otimes\Z_p$, which is non-degenerate and $\phi$-invariant.
\end{proof}

\begin{proposition}[Coxeter sector, $N$ odd]\label{prop:coxeter}
Let $N=2m+1$ and let $w$ be an $N$-cycle.  Then $G_{(N)}\cong\Z^2/s_N\Z^2$ with
\[
 s_N=1+\sum_{j=1}^m\operatorname{tr}\phi^j=U_m(k)+U_{m-1}(k),\qquad\beta_{(N)}(u,u)=\bigl(U_m(k)-U_{m-1}(k)\bigr)\frac{\Phi(u)}{s_N},
\]
where $U_0=1$, $U_1=k$, $U_j=kU_{j-1}-U_{j-2}$.  This holds at all primes.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:Dw}(1), $G_{(N)}$ is the kernel of $\operatorname{coker}(1-\phi^N)\to\operatorname{coker}(1-\phi)$, that is, $(1-\phi)\Z^2/(1-\phi^N)\Z^2$, which multiplication by $1-\phi$ identifies with $\Z^2/\Psi_N(\phi)\Z^2$, $\Psi_N(x)=1+x+\dots+x^{N-1}$.  Now $\Psi_N(\phi)=\phi^m\sum_{j=-m}^m\phi^j=s_N\phi^m$, since $\phi^j+\phi^{-j}=\operatorname{tr}\phi^j$.  For the form, $b_{\phi^N}\bigl((1-\phi)u,(1-\phi)u\bigr)=\bigl((1-\phi)u\bigr)\wedge\Psi_N(\phi)^{-1}u=s_N^{-1}\bigl(u\wedge\phi^{-m}u-u\wedge\phi^{-m-1}u\bigr)$, and $u\wedge\phi^{\pm j}u=\pm U_{j-1}(k)\Phi(u)$ because $\phi^j=U_{j-1}\phi-U_{j-2}$.
\end{proof}

For example the cycle type $(3,1)$ of $S_4$ has $|G|=\ell_3\ell_1/M=M(M+3)^2$ and blocks $A_-\otimes Q^w\oplus P_3$, and $(4)$ has $|G|=(M+4)(M+2)^2$ with blocks $A_+\oplus P_4$.  At primes dividing $2\operatorname{ord}(w)$ the groups are still given exactly by Theorem~\ref{thm:Gw} and Proposition~\ref{prop:Dw}(1), but the splitting into blocks can fail and no normal form is known in general; for $N=3$ they are given at all primes below.  For $N=2$ the two groups $D_e$, $D_s$ are $\Z/2M$ and $\Z/2(M+4)$.  For $N=3$, with $e,s,c$ the identity, a transposition and a three-cycle,
\begin{equation}\label{eq:N3orders}
 |D_e|=3M^2,\qquad|D_s|=3M(M+4),\qquad|D_c|=3(M+3)^2,
\end{equation}
with $G_e\cong(\Z/M)^2$, $G_c\cong(\Z/(M+3))^2$ carrying the norm form of the Eisenstein integers, and $G_s\cong(A_-,6b_-)\oplus(A_+,2b_+)$ at primes $p\nmid6$: the grafting pair $A_-,A_+$ of $N=2$ reappears in the transposition sector.  As a group $G_s$ is cyclic of order $M(M+4)$ for $M$ odd and $\Z/2\oplus\Z/\tfrac12M(M+4)$ for $M$ even.  These follow from Theorem~\ref{thm:Gw}: $K_e=M$; $K_c=M+3$ because $c+c^{-1}=-1$ on $Q$, so $G_c=Q/(M+3)Q$ with the form $(x,y)/(M+3)$, which on $Q=A_2$, the Eisenstein integers, is the norm form; and for $s=s_1$, in the basis of simple roots, $s=\bigl(\begin{smallmatrix}-1&1\\0&1\end{smallmatrix}\bigr)$ and $K_s=k-2s=\bigl(\begin{smallmatrix}k+2&-2\\0&k-2\end{smallmatrix}\bigr)$, with elementary divisors $\gcd(k,2)$ and $(k^2-4)/\gcd(k,2)$.

\subsubsection{Global identities}
Two averages of $u_w=|D_w|^{-1/2}$ will occur in the distinguished
columns of the modular matrix. They differ by the sign of $w$.

\begin{proposition}\label{prop:global}
\begin{gather*}
 \frac1{N!}\sum_{w\in S_N}\sgn(w)\,u_w=\frac1{\sqrt{NM^{N-1}}\,P_{S_N}(t)},\qquad
 \frac1{N!}\sum_{w\in S_N}u_w=\frac1{\sqrt{NM^{N-1}}\,P_{S_N}(t^{-1})},\\
 \sum_{[w]}\frac1{|C_W(w)|}=1 .
\end{gather*}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:Dw}(1), $u_w=\sqrt{M/N}\,t^{N/2}\prod_{\rm cycles}p_l$ with $p_l=(t^l-1)^{-1}=\sum_{n\ge1}t^{-nl}$, the power sums of $(t^{-1},t^{-2},\dots)$.  The signed and unsigned cycle-index sums are the elementary and complete symmetric functions $e_N$ and $h_N$ of these variables, $t^{-N(N+1)/2}\prod_j(1-t^{-j})^{-1}$ and $t^{-N}\prod_j(1-t^{-j})^{-1}$.  Now use $\sqrt M=(t-1)/\sqrt t$ and $P_{S_N}(t^{-1})=t^{-N(N-1)/2}P_{S_N}(t)$.  The third identity is the class equation.
\end{proof}

The signed average in Proposition~\ref{prop:global} is the leading coefficient of the vacuum character (Theorem~\ref{thm:asymptotic}) and the entry $S_{0,o}$; the unsigned average is $|S_{00}|$ (Theorem~\ref{thm:uniformS}); so after the identification of Section~\ref{main:A5} we obtain $\FPdim\cR=NM^{N-1}P_{S_N}(t)^2$ and the categorical global dimension is its Galois conjugate $NM^{N-1}P_{S_N}(t^{-1})^2$.  The class equation in the last line expresses the sum rule $\sum_\alpha S_{0\alpha}^2=1$ sector by sector: a class of pairs $(w,X)$ with stabiliser $\mathsf S\subset C_W(w)$ carries the weight $1/(|\mathsf S|\,|D_w|)$, the weights of the sector $w$ add up to $1/|C_W(w)|$, and a pair with trivial stabiliser (a free label below) carries exactly $S_{0\alpha}^2=1/|D_w|$.

\subsection{Formal labels and resolved theta vectors}\label{sec:modules}

\subsubsection{Labels}\label{sec:labels}
It is useful to separate the finite vector space from its
specialization to functions of $\tau$. On the direct sum
\[
 \mathsf F=\bigoplus_{w\in W}\C[D_w]
\]
$S$ and $T$ act by the direct sum of the Weil representations
\eqref{paperII:eq:weil}. The action
$u\cdot e_{(w,X)}=e_{(uwu^{-1},uX)}$ of $W$ commutes with them.
The sums over orbits of pairs $(w,X)$ form a basis of
$\mathsf F^W$. The specialization $e_{(w,X)}\mapsto
\Theta_w(X;\tau)/\eta(\tau)^r$ may identify distinct orbit sums,
since $\Theta_w(X;\tau)=\Theta_w(-X;\tau)$.

The new basis is most easily described by first grouping the pairs
according to a common orbit on a doubled torus. The orbit and its
charge will be called a \emph{record}. Within each record the
change of basis is a character table.

Let $E=Q\otimes\R$, $\mathbb T_Q=(E/Q)^2$. For $a\in P/Q$ put
\[
 \beta_a(u,v)=(v,\;kv-u-\omega_a),
\]
an affine automorphism of $\mathbb T_Q$ commuting with the diagonal action of $W$.
For $s=(u,v)$ the identity $\beta_a(s)=gs$ is equivalent to
$v=gu$ and $K_gu\in\omega_a+Q$. Thus $u$ is a point of $D_g$ of
charge $a$.

In type $A$ the orbit $Ws$ is an $N$-multiset of points of
$(\R/\Z)^2$ whose two coordinate sums vanish. On these points
$\beta_a$ acts by $b_a(u,v)=(v,kv-u+a/N)$. Here $a$ is represented by an integer modulo $N$, so $-\omega_a$ has coordinates $a/N$ modulo $1$. If
$\mathcal O=Ws$ is invariant, choose $g\in W$ with $gs=\beta_a(s)$. The support of the multiset is a union of cycles $C$ of $b_a$.
Write $d_C$ for the length of a cycle and $m_C$ for the common
multiplicity of its points. Permuting equal copies at each point
gives
\[
 H_s=\Stab_W(s)\cong\prod_C(S_{m_C})^{d_C},
\]
where the automorphism $\varphi_s(u)=g^{-1}ug$ permutes the $d_C$ factors cyclically.
After one traversal the matching of the $m_C$ copies gives a
permutation, well defined up to conjugacy. Thus one character
of $S_{m_C}$ is needed for the whole cycle. Write $\Par(m)$ for the partitions of $m$ and $\chi_\lambda$ for the irreducible character indexed by $\lambda\in\Par(m)$.

\begin{definition}[Label set]\label{def:labels}
In the second disjoint union $\mathcal O$ ranges over $W$-orbits, and $C$ ranges over cycles of $b_a$ on the multiset of $\mathcal O$.

\[
 \cL_{M,r}=\bigsqcup_{a\in P/Q}\ \bigsqcup_{\substack{\mathcal O\subset\mathbb T_Q\\ \beta_a(\mathcal O)=\mathcal O}}\ \prod_{C\subset\operatorname{supp}\mathcal O}\Par(m_C),
 \qquad \alpha=(a,\mathcal O,\boldsymbol\lambda),\ \boldsymbol\lambda=(\lambda_C\vdash m_C)_C .
\]
For $\alpha\in\cL_{M,r}$, with $s\in\mathcal O$, $gs=\beta_a(s)$ and $X$ the first coordinate of $s$, the resolved theta vector is
\begin{equation}\label{eq:Xi}
 \Xi_\alpha(\tau)=\frac1{|H_s|\,\eta(\tau)^r}\sum_{u\in H_s}\chi^{\varphi_s}_{\boldsymbol\lambda}(u)\,\Theta_{gu}(X;\tau),
\end{equation}
where the twisted character is defined as follows.  The indices $1,\dots,N$ fall into blocks, one for each point of the support, $H_s$ is the product of the symmetric groups of the blocks, and $g$ permutes the blocks, with one cycle of $d_C$ blocks of size $m_C$ for each $C$.  For $w\in gH_s$ the power $w^{d_C}$ preserves each block $B$ of $C$, the cycle type $\mu_C(w)\vdash m_C$ of $w^{d_C}|_B$ does not depend on the block, and
\[
 \chi^{\varphi_s}_{\boldsymbol\lambda}(u)=\prod_C\chi_{\lambda_C}\bigl(\mu_C(gu)\bigr).
\]
The representative $g$ can be chosen with $g^{d_C}|_B=1$ for all blocks; identifying the $d_C$ blocks of $C$ by the powers of $g$, one then has $\chi^{\varphi_s}_{\boldsymbol\lambda}(u)=\prod_C\chi_{\lambda_C}(h_{d_C-1}\cdots h_0)$ for the components $(h_0,\dots,h_{d_C-1})\in(S_{m_C})^{d_C}$ of $u$.
\end{definition}

Starting at $N=4$, an orbit $\mathcal O$ can be invariant under $\beta_a$ for more than one $a$, and then carries labels for each such $a$.  The charge $a$ is part of the record. Each choice of a twisted character for a fixed multiset and charge gives a label as in Definition~\ref{def:labels}.  Three kinds of labels occur.
\begin{itemize}[leftmargin=2em]
\item \emph{Free labels.}  If $H_s=1$ for $s=(X,wX)$ the record $(a,\mathcal O)$ determines the label and $\Xi=\Theta_w(X)/\eta^r$.
\item \emph{Untwisted resolved labels.}  If $X\in D_e$ has nontrivial stabiliser $H\subseteq W$, then $X\in D_h$ for all $h\in H$, with the same charge, because $K_hx-Mx=(x-hx)+(x-h^{-1}x)\in Q$; there is one label $(X,\pi)$ for each $\pi\in\Irr H$, with
\begin{equation}\label{eq:chiXpi}
 \Xi_{X,\pi}=\frac1{|H|\,\eta^r}\sum_{h\in H}\chi_\pi(h)\,\Theta_h(X).
\end{equation}
\item \emph{Twisted resolved labels} (non-trivial $H_s$ and a non-trivial permutation of the distinct ordered states by $\beta_a$), which first occur for $N\ge4$.
\end{itemize}

\begin{proposition}\label{prop:labelfacts}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{($T$-eigenvalue.)}  All terms of \eqref{eq:Xi} have the same $T$-phase, and
\[
 \Xi_\alpha(\tau+1)=e^{2\pi i(Q_g(X)-r/24)}\Xi_\alpha(\tau).
\]
\item \textup{(Fixed cosets and sign labels.)} With $a$ indexing the displacement from the vacuum, the $N$ cosets
$X_a=\rho+\omega_a+Q$, $a\in P/Q$, are fixed by $W$ and lie
in every $D_w$. Their theta functions satisfy
\[
 \frac{\Theta_e(X_a)}{\eta^r}
   =\sum_{\pi\in\Irr S_N}(\dim\pi)\,\Xi_{X_a,\pi}.
\]
Denote the sign label $(X_a,\sgn)$ by $M_a$, with $0=M_0$.
Its resolved theta function is
\[
 \Xi_{M_a}=\frac1{|W|\eta^r}
              \sum_{w\in W}\sgn(w)\Theta_w(X_a).
\]
\item \textup{(Charge.)}  Translation $\tau_c(u,v)=(u+\mu_c,v+\mu_c)$ by a weight $\mu_c$ of class $c$ satisfies $\tau_c\beta_a\tau_c^{-1}=\beta_{a+Mc}$ and maps the labels of charge $a$ bijectively to those of charge $a+Mc$, preserving stabilisers and partitions.  It changes $Q_w(X)$ by $(\omega_a,\mu_c)+\frac M2(\mu_c,\mu_c)$, independently of $w$, and multiplies the Weil kernel against a label of charge $b$ by $e^{-2\pi i(\mu_c,\omega_b)}$.
\item \textup{(Conjugation.)}  $\alpha^\vee=(-a,-\mathcal O,\boldsymbol\lambda)$ is an involution of $\cL_{M,r}$ with $\Xi_{\alpha^\vee}=\Xi_\alpha$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) For $u\in H_s$, $Q_{gu}(X)-Q_g(X)=(x,gx)-(x,gux)\equiv0$ because $x-ux$ has integer coordinates of sum zero on each block fixed by $H_s$ and $g^{-1}x\equiv kx-gx-\omega_a\bmod Q$ is constant modulo integers on each such block. Hence $(g^{-1}x,x-ux)\in\Z$.  (2) follows from \eqref{eq:chiXpi} and
$\sum_\pi(\dim\pi)\chi_\pi(w)=|W|\delta_{w,1}$; the sign-label
formula is the same definition with $\pi=\sgn$.  (3) $\omega_{a+Mc}\equiv\omega_a+M\mu_c$; $\tau_c$ is $W$-equivariant since $w\mu_c-\mu_c\in Q$; and $\frac12((2-w-w^{-1})\mu_c,\mu_c)=\frac12|\mu_c-w\mu_c|^2\in\Z$.  (4) $\beta_{-a}(-s)=-\beta_a(s)$ and the characters of symmetric groups are real.
\end{proof}

We use the label basis proved in Proposition~\ref{prop:rank} below. In that basis $S$ is invertible and the vacuum row has no zero entry, by Theorem~\ref{thm:S} and the column formulas below. The formal Verlinde product $\star$ is diagonalized by the characters $\alpha\mapsto S_{\alpha,\beta}/S_{0,\beta}$. For the moment we call the record charge $a$ the \emph{raw charge}, to distinguish it from the charge relative to the vacuum.

By part~(3) and the negative Fourier convention, the sign-label row
satisfies
\[
 \frac{S_{M_c,\alpha}}{S_{0,\alpha}}
       =e^{-2\pi i(\mu_c,\omega_a)}
       \qquad(\alpha\text{ of raw charge }a).
\]
Replacing a row label $\alpha$ by $\tau_c\alpha$ multiplies its entry in column $\beta$
by this same row ratio evaluated at $\beta$. Since $S$ is invertible,
the spectral definition of the formal Verlinde product therefore gives
\begin{equation}\label{paperII:eq:formal-current-translation}
 M_c\star\alpha=\tau_c\alpha.
\end{equation}
Thus the $M_c$ are invertible in the formal product, and their action
permutes labels and preserves partitions. The vacuum has raw charge
$a_0=M[\rho]$. Dividing the row ratio by
$\delta_{M_c}=e^{-2\pi i(\mu_c,M\rho)}$ recentres this character
at $a-a_0$.

The translations act on charges by $a\mapsto a+Mc$, giving
$d=\gcd(M,N)$ types of charge fibres. Equivalently, the cyclic
pairing $e^{-2\pi iMbc/N}$ has a radical of order $d$. If $d=1$,
every label is a unique translate of a label in the vacuum-charge
fibre, so $\cL_{M,r}\cong(\Z/N)\times\cL_{M,r}(a_0)$.

\paragraph*{Sign labels and simple currents.}
By Proposition~\ref{prop:character} the signed theta functions above
are the characters of the Kazhdan--Lusztig simple currents. It
takes the full identification in Section~\ref{main:A5} to match
each sign label to its simple module. The recentered character
then becomes the inverse-monodromy character.
Equation~\eqref{paperII:eq:formal-current-translation} holds
already on the formal arrays.

To prove the asserted basis property we now give the coefficients before specialization. We say that a pair $(w,Y)$, $Y\in D_w$, \emph{lies over} $(a,\mathcal O)$ if $(Y,wY)\in\mathcal O$ and $K_wY$ has charge $a$.  For a label $\alpha=(a,\mathcal O,\boldsymbol\lambda)$ define the vector $\lambda^\alpha\in\mathsf F$ with components
\begin{equation}\label{eq:components}
 \lambda^\alpha_w(Y)=\prod_C\chi_{\lambda_C}\bigl(\mu_C(w)\bigr)\ \text{ if $(w,Y)$ lies over $(a,\mathcal O)$},\qquad\lambda^\alpha_w(Y)=0\ \text{ otherwise},
\end{equation}
where $\mu_C(w)$ is computed with the blocks of the point $(Y,wY)$.  Then
\[
 \Xi_\alpha=\frac1{|W|\,\eta^{r}}\sum_{w\in W}\sum_{Y\in D_w}\lambda^\alpha_w(Y)\,\Theta_w(Y).
\]

\begin{lemma}\label{lem:twisted}
Let $G$ be a finite group and $d\ge1$.  Let $G^d$ act on itself by $(v\cdot h)_i=v_{i+1}h_iv_i^{-1}$, with indices modulo $d$, and let $m(h)=h_{d-1}\cdots h_0$.  Then $m(v\cdot h)=v_0m(h)v_0^{-1}$, $m$ induces a bijection from the orbits to the conjugacy classes of $G$, and the functions $\chi\circ m$, $\chi\in\Irr G$, form an orthonormal basis of the invariant functions on $G^d$ for the normalised inner product.
\end{lemma}
\begin{proof}
The first identity is a telescoping product.  If $m(h')=v_0m(h)v_0^{-1}$, put $v_{i+1}=h_i'v_ih_i^{-1}$ for $0\le i\le d-2$; then $(v\cdot h)_i=h_i'$ for $i\le d-2$, and for $i=d-1$ because the products agree.  So the orbits are the preimages of the conjugacy classes.  Every fibre of $m$ has $|G|^{d-1}$ elements, so the normalised inner product of $\chi\circ m$ and $\chi'\circ m$ is that of $\chi$ and $\chi'$.
\end{proof}

\Needspace{10\baselineskip}

\begin{proposition}[Label vectors and the number of labels]\label{prop:rank}
For all $N$ and $k$ the vectors $\lambda^\alpha$, $\alpha\in\cL_{M,r}$, are pairwise orthogonal of square norm $|W|$ and form a basis of the space $\mathsf F^W$ of $W$-invariants.  Hence
\begin{equation}\label{eq:rankformula}
 |\cL_{M,r}|=\sum_{[w]}\bigl|D_w/C_W(w)\bigr|=\frac1{N!}\sum_{\substack{u,w\in S_N\\uw=wu}}\bigl|D_w^{\,u}\bigr| ,
\end{equation}
the number of orbits of the centralisers on the $p(N)$ metric groups.
\end{proposition}

\begin{proof}
$\dim\mathsf F^W$ is the number of $W$-orbits of pairs $(w,Y)$, which is both expressions in \eqref{eq:rankformula} by Burnside's lemma.  Every pair lies over exactly one $(a,\mathcal O)$, and the set of pairs over $(a,\mathcal O)$ is $W$-invariant.

Fix $(a,\mathcal O)$ and $s=(X,gX)\in\mathcal O$.  The pairs over $(a,\mathcal O)$ with point $s$ are the $(gh,X)$, $h\in H_s$: if $wX=gX$ and $K_wX$, $K_gX$ have the same charge, then $w^{-1}X=g^{-1}X$, so $h=g^{-1}w$ fixes $X$; and $g^2x\equiv kgx-x-\omega_a\equiv w(wx)\equiv w(gx)$ modulo $Q$, so $h$ fixes $gX$.

An element $v\in W$ carrying one of these pairs to another fixes $s$, so lies in $H_s$, and $v(gh)v^{-1}=g\,\varphi_s(v)hv^{-1}$.  With $g$ chosen as in Definition~\ref{def:labels} and $H_s=\prod_C(S_{m_C})^{d_C}$, this is the action of Lemma~\ref{lem:twisted} on each factor.  Hence the classes of pairs over $(a,\mathcal O)$ correspond
to the families $(\mu_C\vdash m_C)_C$. Their number,
$\prod_Cp(m_C)$, agrees with the number of labels over
$(a,\mathcal O)$. The functions $h\mapsto\chi^{\varphi_s}_{\boldsymbol\lambda}(h)$ are an orthonormal basis of the invariant functions on $H_s$.

The map $(v,h)\mapsto(vghv^{-1},vX)$ from $W\times H_s$ onto the pairs over $(a,\mathcal O)$ has fibres of $|H_s|$ elements, so
\[
 \langle\lambda^\alpha,\lambda^{\alpha'}\rangle=\frac{|W|}{|H_s|}\sum_{h\in H_s}\chi^{\varphi_s}_{\boldsymbol\lambda}(h)\chi^{\varphi_s}_{\boldsymbol\lambda'}(h)=|W|\,\delta_{\alpha\alpha'}
\]
for two labels over $(a,\mathcal O)$; labels over different $(a,\mathcal O)$ have disjoint supports.
\end{proof}

The count \eqref{eq:rankformula} is a polynomial in $M$ of degree $N-1$ (Theorem~\ref{thm:zeta}):
\begin{center}
\small
\begin{tabular}{lll}
\toprule
$N$ & $|\cL_{M,r}|$ & values at $k=3,4,5,\dots$\\
\midrule
$2$ & $2(M+3)$ & $8,10,12,\dots$\\
$3$ & $3(M+1)(M+4)$ & $30,54,84,120,\dots$\\
$4$ & $4(M^3+7M^2+14M+7)$ & $116,284,556,956,1508,2236,3164$\\
$5$ & $5(M+2)(M+3)(M^2+4M+1)$ & $360,1300,3300,\dots$\\
\bottomrule
\end{tabular}
\end{center}
For $k=3$ the pointed factor of order $N$ splits off, leaving $4,10,29,72$ for $N=2,\dots,5$; the first two are the ranks of $Z(\cF^-_1)$ and $Z(\cF^-_2)$. Here $\cF^-_r$ is the type-$A_r$ Fibonacci--Hecke category with Yang--Lee generators, as in Theorem~\ref{thm:k3}.

\subsection{The modular matrices and their distinguished columns}\label{sec:modular}

We transport the two Weil operators to the character basis.
The quadratic form is constant on the support of a label, so $T$
stays diagonal. The $S$-entry for a pair of labels receives a
contribution from every sector on which both have support.

\subsubsection{The \texorpdfstring{$T$}{T}-matrix}
$T$ is diagonal in the labels, with
\begin{equation}\label{eq:T}
 T_{\alpha\alpha}=e^{2\pi i(Q_g(X)-r/24)}=e^{2\pi i(h_\alpha-c/24)}.
\end{equation}
We use $T$ for the transformation of characters. The categorical
twist is $e^{2\pi ic/24}T$ under the identification of
Theorem~\ref{cont:h4:thm:recognition}.

\subsubsection{The \texorpdfstring{$S$}{S}-matrix in the character basis}\label{sec:fusion}
Regard a label as the $W$-invariant vector $\lambda=\sum_{w,X}\lambda_w(X)e_{(w,X)}$ of \eqref{eq:components}, with components $\lambda_w\colon D_w\to\Z$.  For an untwisted label $(X,\pi)$, $\lambda_w(uX)=\chi_\pi(u^{-1}wu)$ if $w$ fixes $uX$ and $0$ otherwise; for a free label $\lambda_w$ is the indicator function of its orbit.  Write $u_w=|D_w|^{-1/2}$ and $\hat f(Z)=\sum_Xf(X)e^{-2\pi iB_w(X,Z)}$ for a function $f$ on $D_w$.

\begin{theorem}[The grafted $S$-matrix]\label{thm:S}
For all $N$ and $k$, and labels of all three kinds, the matrix of the block Weil operator in the basis of labels is
\begin{equation}\label{eq:S}
 S_{\lambda\mu}=\frac1{|W|}\sum_{w\in W}u_w\sum_{Z\in D_w}\hat\lambda_w(Z)\,\mu_w(Z)=\sum_{[w]}\frac{u_w}{|C_W(w)|}\sum_{Y,Z\in D_w}\lambda_w(Y)\,e^{-2\pi iB_w(Y,Z)}\mu_w(Z).
\end{equation}
In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Vanishing.)}  $S_{\lambda\mu}=0$ unless $\lambda$ and $\mu$ have components in a common block $D_w$; free labels of non-conjugate sectors are orthogonal.
\item \textup{(Free labels.)}  $S_{\lambda,(g,Y)}=u_g\hat\lambda_g(Y)$.
\item \textup{(Untwisted resolved labels.)}  $S_{\lambda,(X,\pi)}=|H|^{-1}\sum_{h\in H}\chi_\pi(h)\,u_h\,\hat\lambda_h(X)$, $H=\Stab_W(X)$; in general $S_{\lambda,\alpha}=|H_s|^{-1}\sum_{h\in H_s}\chi^{\varphi_s}_{\boldsymbol\lambda}(h)\,u_{gh}\,\hat\lambda_{gh}(X)$ for $\alpha=(a,\mathcal O,\boldsymbol\lambda)$ and $s=(X,gX)\in\mathcal O$.
\item \textup{(Fixed-coset block.)}  For two of the $N$ fixed cosets $a,b$ and $\pi,\pi'\in\Irr S_N$,
\begin{equation}\label{eq:vacblock}
 S_{(a,\pi),(b,\pi')}=\sum_{\lambda\vdash N}\frac{|C_\lambda|}{N!}\chi_\pi(\lambda)\chi_{\pi'}(\lambda)\,|D_\lambda|^{-1/2}e^{-2\pi iB_\lambda(a,b)} ,
\end{equation}
where $C_\lambda$ is the conjugacy class of cycle type $\lambda$.  This formula holds for every $N$.
\item \textup{(Vacuum row.)}  If the cosets of $\alpha$ have charge $a$, put $\epsilon_a=(-1)^{a(N-a)}$; it is $1$ for $N$ odd.  Then
\[
 S_{0,\alpha}=\frac{\epsilon_a}{|H_s|}\sum_{h\in H_s}\chi^{\varphi_s}_{\boldsymbol\lambda}(h)\sgn(gh)\,u_{gh},\qquad S_{0,(g,Y)}=\epsilon_a\sgn(g)\,u_g\ \text{ for a free label}.
\]
\end{enumerate}
The matrix $S$ is symmetric and unitary, $S^2$ is the permutation $\alpha\mapsto\alpha^\vee$, and $(ST)^3=S^2$.
\end{theorem}

\begin{proof}
The block Weil operator is unitary on $\mathsf F$ and commutes with $W$, so it preserves the invariant subspace, in which the label vectors form an orthogonal basis of square norm $|W|$ (Proposition~\ref{prop:rank}).  This gives \eqref{eq:S}, the second form by grouping conjugate elements.  (1)--(4) follow by invariance: for instance $\langle S\lambda,\mu\rangle=|W|\,u_g\hat\lambda_g(Y)$ if $\mu$ is the free label of $(g,Y)$.  For (5), the vacuum has $\lambda_w=\sgn(w)\delta_{\rho+Q}$, so $\hat\lambda_w(Z)=\sgn(w)e^{-2\pi iB_w(\rho,Z)}$, and $B_w(\rho,Z)=(\rho,K_wz)\equiv(\rho,\omega_a)=a(N-a)/2$ modulo $1$ since $(\rho,Q)\subset\Z$.  The relations hold for the Weil representations \eqref{paperII:eq:weil} and are inherited.
\end{proof}

\begin{corollary}[Block pattern of $S$]\label{cor:blocks}
For a label $\alpha=(a,\mathcal O,\boldsymbol\lambda)$, with $s\in\mathcal O$ and $gs=\beta_a(s)$, let its \emph{sector support} be the set of conjugacy classes
\[
 \sigma(\alpha)=\bigl\{[gh]\;:\;h\in H_s,\ \chi^{\varphi_s}_{\boldsymbol\lambda}(h)\ne0\bigr\}.
\]
Then $S_{\alpha\beta}=0$ unless $\sigma(\alpha)\cap\sigma(\beta)\ne\emptyset$.  In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A free label has support one class.  A label $(a,\pi)$ at a $W$-fixed coset has support $\{[w]:\chi_\pi(w)\ne0\}$, read off from the character table of $S_N$.
\item Let $N$ be prime and $c$ an $N$-cycle.  Every label with a component in the class $[c]$ is either free with support $\{[c]\}$ or one of the labels $(a,\pi)$ at a fixed coset, and $(a,\pi)$ meets $[c]$ if and only if $\pi$ is a hook.  A free Coxeter-sector label can therefore have nonzero $S$-entries only with free labels of the same sector and hook labels at the fixed cosets.
\end{enumerate}
\end{corollary}

\begin{proof}
In the second form of \eqref{eq:S} the term of the class $[w]$ involves the components $\lambda_w$, $\mu_w$ of both labels on $D_w$, and by \eqref{eq:Xi} the components of $\alpha$ are the values $\chi^{\varphi_s}_{\boldsymbol\lambda}(h)$ at the sectors $gh$.  (1) is the case $H_s=1$, together with the case $g=e$, $H_s=W$.  (2) In the description of Definition~\ref{def:labels}, $g$ permutes the blocks of equal coordinates transitively, since an $N$-cycle is transitive on the indices.  So all blocks have a common size $m$ dividing $N$.  If $m=1$ then $H_s=1$; if $m=N$ there is one block, the point is fixed by $W$, and $X$ is one of the cosets $X_a$.  At a fixed coset, $\chi_\pi(c)$ is $\pm1$ for a hook and $0$ otherwise, by the Murnaghan--Nakayama rule.
\end{proof}

For $N=2$ this is the orthogonality of the two families built on $D_e$ and $D_s$ \cite{EG11}.  For $N=3$ the pattern is displayed in Section~\ref{sec:N3}.

The part of $S$ at the fixed cosets can be evaluated in closed form for all $N$ and $k$.  Let $s_\pi$ be the Schur function of $\pi\in\Irr S_N$, let $*$ be the internal (Kronecker) product of symmetric functions, $s_\pi*s_{\pi'}=\sum_\nu g_{\pi\pi'\nu}s_\nu$, and write $h(\square)$ for the hook length of a box. With $n(\nu)=\sum_i(i-1)\nu_i$ the principal specialisation is \[s_\nu(q,q^2,q^3,\dots)=q^{N+n(\nu)}\prod_{\square\in\nu}\bigl(1-q^{h(\square)}\bigr)^{-1}.\]
For a partition $\mu\vdash N$, put
$[j]_u=1+u+\cdots+u^{j-1}$, and define the generic degree
\begin{equation}\label{paperII:eq:generic-degree}
 G_\mu(u)=u^{n(\mu)}
       \frac{\prod_{j=1}^N[j]_u}
            {\prod_{\square\in\mu}[h(\square)]_u}.
\end{equation}
This definition is purely symmetric-function arithmetic. The column
ratios $d_\alpha$ and $\delta_\alpha$ use the distinct labels in
\eqref{paperII:eq:vacuum-positive}.

\begin{theorem}[The fixed-coset block for all $N$, $k$]\label{thm:uniformS}
Let $X_a=\rho+\omega_a+Q$, $a\in P/Q$, be the $N$ cosets fixed by $W$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The block \eqref{eq:vacblock} is a tensor product,
\[
 S_{(a,\pi),(b,\pi')}=e^{-2\pi iM(\rho+\omega_a,\rho+\omega_b)}\;\mathcal S_{\pi\pi'},\qquad
 \mathcal S_{\pi\pi'}=\sqrt{\frac MN}\;t^{N/2}\,\bigl(s_\pi*s_{\pi'}\bigr)(t^{-1},t^{-2},t^{-3},\dots),
\]
of the fixed-coset phase matrix with a $p(N)\times p(N)$ matrix depending only on $t$.
\item The vacuum entry and the entry at the distinguished column $o=(Q,{\rm triv})$ are
\[
 S_{00}=\frac{(-1)^{M\binom{N+1}{3}}}{\sqrt{NM^{N-1}}\,P_{S_N}(t^{-1})},\qquad S_{0,o}=\frac1{\sqrt{NM^{N-1}}\,P_{S_N}(t)} .
\]
\item All $p(N)$ labels $(a,\pi)$ at the coset $X_a$ have the
$T$-eigenvalue of the formal sign label $M_a$:
$h_{(a,\pi)}\equiv h_a\pmod1$, where
$h_a=\tfrac M2(\lVert\rho+\omega_a\rVert^2-\lVert\rho\rVert^2)$.
If $\pi$ corresponds to $\lambda$, their column ratios are
\[
 d_{a,\pi}=G_{\lambda'}(t),\qquad
 \delta_{a,\pi}=(-1)^{M a(N-a)}G_{\lambda'}(t^{-1}).
\]
Thus the positive-column ratio is independent of $a$, while the
vacuum-column ratio retains the sign $\delta_{M_a}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Proposition~\ref{prop:Dw}(3), the form on $P/Q\subset D_w$
does not depend on $w$, so the displayed phase factors out of
\eqref{eq:vacblock}. Write $z_\mu=N!/|C_\mu|$. The identity
$u_\mu=\sqrt{M/N}\,t^{N/2}p_\mu(t^{-1},t^{-2},\ldots)$ makes
the remaining sum
\[
 \sqrt{M/N}\,t^{N/2}
   \sum_\mu z_\mu^{-1}\chi_\pi(\mu)\chi_{\pi'}(\mu)p_\mu,
\]
which is the Frobenius characteristic of $\pi\otimes\pi'$.

(2) For $S_{00}$ both cosets are $\rho+Q$ and both characters are
sign, so the Schur function is $h_N$ and the phase is
$e^{-2\pi iM(\rho,\rho)}$. Since
$2(\rho,\rho)=\binom{N+1}{3}$, Proposition~\ref{prop:global}
gives the first formula. For $S_{0,o}$ the second coset is $Q$ and
its character is trivial. The phase is one and the Schur function
is $e_N$, giving the second formula by the same cycle-index identity.

(3) For every $w$, $Q_w(X_a)\equiv M\lVert\rho+\omega_a\rVert^2/2$,
which proves the $T$-phase assertion. The positive $o$-column has no
Fourier phase. The principal specialization gives
\[
 d_{a,\pi}
 =\frac{s_\lambda(t^{-1},t^{-2},\ldots)}
        {s_{(1^N)}(t^{-1},t^{-2},\ldots)}
 =G_{\lambda'}(t).
\]
For the vacuum column, the phase ratio to the coset $a=0$ is
$e^{-2\pi iM(\omega_a,\rho)}=(-1)^{M a(N-a)}$.
Tensoring with sign transposes $\lambda$, hence
\[
 \delta_{a,\pi}=(-1)^{M a(N-a)}
   \frac{s_{\lambda'}(t^{-1},t^{-2},\ldots)}
        {s_{(N)}(t^{-1},t^{-2},\ldots)}
 =(-1)^{M a(N-a)}G_{\lambda'}(t^{-1}).
\]
Both quotient identities follow directly from
\eqref{paperII:eq:generic-degree} and the displayed principal
specialization. No categorical dimension formula is used.
\end{proof}

Under the identification in Section~\ref{main:A5}, this sign
of $S_{00}$ agrees with the central-charge normalization of
Theorem~\ref{thm:witt}(2).  For $N=2$, $\mathcal S=\frac12\bigl(\begin{smallmatrix}u_e+u_s&u_e-u_s\\u_e-u_s&u_e+u_s\end{smallmatrix}\bigr)$; for $N=3$ it is \eqref{eq:vac3}.

This is \emph{grafting} in the sense of Evans--Gannon \cite[\S3.3]{EG11}.  For $N=2$ the two metric groups $\Z/2M$ and $\Z/2(M+4)$ enter the vacuum block with coefficients $\frac12$ and $\pm\frac12$, and the families built on the two groups are orthogonal.  In the fusion rules the two groups enter with opposite signs, as in the Tambara--Yamagami case \cite[\S5.6]{EG23}.

For general $N$ there are $p(N)$ metric groups. On the formal sector spaces one takes the direct sum of the Weil operators and restricts to the invariant arrays. At a record $s$ with $\beta_a(s)=gs$ the possible witnesses form the transporter $gH_s$. The sector of cycle type $\lambda$ occurs precisely when this coset contains an element of that type. Its coefficients are the characters evaluated on the return permutations. In the untwisted case the transporter equals $H_s$.

For example, at $N=4$, $k=4$, $a=0$, take two copies each of $(0,1/2)$ and $(1/2,0)$. The map $\beta_0$ interchanges the two pairs of copies. The stabilizer $S_2\times S_2$ contains no four-cycle, whereas its transporting coset contains $(1\,3\,2\,4)$.

At the $N$ fixed cosets all $p(N)$ blocks meet, with coefficients the columns of the character table of $S_N$.  In the $D_w$ block the vacuum is supported at $\rho+Q$
with coefficient $\sgn(w)$. Its support coincides with that
of the positive column, the group identity, exactly when $N$
is odd.

For $N\le3$ every label is free or supported on fixed states.
Twisted resolved labels first occur at $N=4$.
\paragraph*{Small-rank checks.}\label{prop:N45checks}
The columns $F,U,T$ below count free, untwisted resolved and twisted
resolved labels, respectively. The last column gives the largest coefficient $N_{ij}^{\ \ell}$ of $\ell$ in the formal product $i\star j$, denoted $n_{ij}^\ell$ in the calculation below.
\[
\begin{array}{c|r|rrr|r}
 (N,k)&\text{rank}&F&U&T&\max N_{ij}^{\ \ell}\\ \hline
 (4,3)&116&64&20&32&37\\
 (4,4)&284&184&40&60&197\\
 (4,5)&556&392&68&96&523\\
 (5,3)&360&225&35&100&775
\end{array}
\]
\paragraph*{Exact verification of the four tables.}
Here we give the bounds and reductions used in \path{exact_fusion.py}.
The argument uses only the formal sector data. Set $v=\sqrt{NM^{N-1}}$,
$z_w=|C_W(w)|$. Let $A_w$ have as columns the integer twisted
character arrays on $D_w$. In this calculation $F_w$ denotes the unnormalized
Fourier matrix with the negative sign. We have
\[
 B=vS=\sum_{[w]}r_w A_w^{\mathsf T} F_w A_w,\qquad
 r_w=\frac{(t-1)^N}{z_w\prod_{c\in\operatorname{Cyc}(w)}(t^{|c|}-1)}.
\]
Indeed $r_w>0$ and $r_w^2=v^2/(z_w^2|D_w|)$. The columns are
centralizer invariant. Counting the orbits and checking
$\sum_{[w]}A_w^{\mathsf T}A_w/z_w=I$ identifies their span with the
full invariant space. Nondegeneracy of the sector pairings then
gives unitarity. The vacuum has entry $\sgn(w)$ at $\rho+Q$ and
zero elsewhere in each sector. The phases in its transform are
signs, so $B_{0a}\in\Q(t)$. All these entries are nonzero, as can
also be checked on inverting them in the quadratic field.

Let $L$ be the least common multiple of the denominators of the
Fourier pairings. First compute in
$\Q[t]/(t^2-kt+1)\otimes_\Q\Q(\zeta_L)$, with the bar inverting
the roots of unity and fixing $t$. The quantities
\[
 n_{ij}^{\ell}=\frac1{v^2}\sum_a
     \frac{B_{ia}B_{ja}\overline{B_{\ell a}}}{B_{0a}}
\]
are rational. Indeed $\zeta_L\mapsto\zeta_L^u$ for $u$ invertible
modulo $L$ acts by multiplying the sector points in the columns by
$u$. This operation preserves primitive periods and return types
and transports the partitions. On the other hand $t\mapsto t^{-1}$
multiplies $r_w$ by $\sgn(w)$. If the primitive orbits of a record
have multiplicities $m_o$ and return permutations $\tau_o$ (the permutations after one traversal of $o$), then
\[
 \sgn(w)=(-1)^{N-\sum_o m_o}\prod_o\sgn(\tau_o),
\]
since the cycle count of $w$ is the sum of the cycle counts of the
$\tau_o$. Tensoring with sign transposes each partition. Thus both
actions give signed column permutations, the same on $B$ and on
$\overline B$. The signs cancel, and the common fixed space is $\Q$.
Working in the tensor product allows the two actions to be taken
independently even if the number fields intersect.

Let $D$ clear the denominators of the coefficients of all $r_w$ in
the basis $1,t$, and $E$ those of all $B_{0a}^{-1}=a_0+a_1t$.
Then $H=v^2D^3E$ makes $Hn_{ij}^\ell$ a rational algebraic integer.
By unitarity, Cauchy--Schwarz and $t<k$,
\[
 |n_{ij}^{\ell}|\le\max_a|S_{0a}|^{-1}\le
 \left\lceil\lceil v\rceil\max_a(|a_0|+k|a_1|)\right\rceil=:B_* .
\]
The following primes $p$ split the quadratic, satisfy $p\equiv1\bmod L$
and do not divide $H$.
\begin{center}\small
\begin{tabular}{@{}crrrrl@{}}\toprule
$(N,M)$&$L$&$D$&$E$&$B_*$&Primes\\\midrule
$(4,1)$&60&120&1&5400&1000081, 1000381\\
$(4,2)$&120&120&2&83520&1000081, 1001041, 1002241\\
$(4,3)$&1260&840&9&542850&1004221, 1005481, 1008001\\
$(5,1)$&660&1320&1&611820&1003201, 1007161, 1010461\\\bottomrule
\end{tabular}
\end{center}
For each prime substitute a root of the quadratic and a primitive
$L$th root modulo $p$. In each row the residues for every triple
agree with a single candidate $m\in[0,B_*]\cap\Z$. Since
$\prod p>2HB_*$, the integer $H(n_{ij}^\ell-m)$ is zero.

To reduce the enumeration, translate by the central translation $\tau=\tau_{-1}$
adding $1/N$ to each coordinate modulo one. Its Fourier multiplier is
constant on the support of each column, whence
$n_{\tau^a i,\tau^b j}^{\tau^{a+b}\ell}=n_{ij}^\ell$.
The calculation verifies the multiplier on the full arrays and
takes representatives allowing short orbits. The program
\path{independent.py} compares the entire rank-$116$ table with the
pointed-factor calculation after relabelling. Its maximum also follows
from Proposition~\ref{n4pos:M1}. The numerical comparisons in
\path{checks/verify_small_tables.py} provide a separate check on the
normalization of the modular matrices.

\subsubsection{Dimensions, rank and restriction to sectors}\label{sec:hook}
The two columns in \eqref{paperII:eq:vacuum-positive} give two
dimension functions. We start with $d_\alpha=S_{\alpha,o}/S_{0,o}$,
since $o=(Q,{\rm triv})$ has component one at zero in every sector.
The resulting Fourier sum admits a hook formula. We write
$n(\lambda)=\sum_i(i-1)\lambda_i$, $\lambda'$ for the transpose
and $h(\square)$ for a hook length.

Theorem~\ref{cont:h4:thm:recognition} identifies $d_\alpha$ with
Frobenius--Perron dimension and $\delta_\alpha$ with spherical
dimension. That interpretation is not used in the arithmetic proof.
Propositions~\ref{prop:idsector} and~\ref{prop:parabolic} give the
identity-sector and parabolic restrictions, respectively.

\begin{proposition}[Hook formula]\label{prop:hook}
Let $\alpha=(a,\mathcal O,\boldsymbol\lambda)$, and let the support of $\mathcal O$ consist of $\beta_a$-cycles $C$ of length $d_C$ and multiplicity $m_C$, with $\lambda_C\vdash m_C$.  Then
\[
 d_\alpha=t^{\sum_Cd_C\,n(\lambda_C')}\,\frac{\prod_{j=1}^N(t^j-1)}{\prod_C\prod_{\square\in\lambda_C}\bigl(t^{d_Ch(\square)}-1\bigr)}>0 .
\]
\end{proposition}

\begin{proof}
The label $o$ has the component $1$ at the class $0\in D_w$ for every $w$.  So by \eqref{eq:S} $S_{\alpha,o}=|W|^{-1}\sum_wu_w\sum_{Y\in D_w}\lambda^\alpha_w(Y)$.  By the description of $\lambda^\alpha$ in the proof of Proposition~\ref{prop:rank}, this is $|H_s|^{-1}\sum_{h\in H_s}\chi^{\varphi_s}_{\boldsymbol\lambda}(h)\,u_{gh}$.  By Proposition~\ref{prop:Dw}, $u_w=\sqrt{M/N}\,t^{N/2}p_{\mu(w)}(t^{-1},t^{-2},\dots)$, where $\mu(w)$ is the cycle type and $p$ the power sums, since $\ell_j=(t^j-1)^2/t^j$.  A cycle of length $j$ of $(gh)^{d_C}$ on a block of $C$ is a cycle of length $d_Cj$ of $gh$, and $p_{d_Cj}(t^{-1},t^{-2},\dots)=p_j(t^{-d_C},t^{-2d_C},\dots)$.  As $h$ runs over $H_s=\prod_C(S_{m_C})^{d_C}$, the products $h_{d_C-1}\cdots h_0$ are independent and uniform on the $S_{m_C}$.  By Frobenius' formula,
\[
 S_{\alpha,o}=\sqrt{M/N}\,t^{N/2}\prod_Cs_{\lambda_C}(t^{-d_C},t^{-2d_C},\dots),
\]
and the principal specialisation $s_\lambda(q,q^2,\dots)=q^{|\lambda|+n(\lambda)}\prod_\square(1-q^{h(\square)})^{-1}$, with $\sum_\square h(\square)=|\lambda|+n(\lambda)+n(\lambda')$, gives the factor $t^{d_Cn(\lambda_C')}/\prod_\square(t^{d_Ch(\square)}-1)$.  The case $\alpha=0$ gives $S_{0,o}=\sqrt{M/N}\,t^{N/2}/\prod_j(t^j-1)$, as $\sum_C d_Cm_C=N$ and $(t-1)^N=M^{N/2}t^{N/2}$; this is Theorem~\ref{thm:uniformS}(2).
\end{proof}

For a label at a $W$-fixed coset this is the generic degree of Theorem~\ref{thm:uniformS}(3).

\begin{corollary}[Galois action]\label{cor:galois}
Let $\sigma$ be the automorphism $t\mapsto t^{-1}$ of $\Q(t)=\Q(\sqrt{M(M+4)})$.  Then
\[
 \sigma(d_\alpha)=(-1)^{N-\sum_Cm_C}\,t^{-D_\alpha}\,d_\alpha,\qquad D_\alpha=\binom N2+\sum_Cd_C\bigl(n(\lambda_C')-n(\lambda_C)\bigr)\ge0,
\]
with $D_\alpha=0$ exactly for the $N$ labels $(a,\sgn)$ at the $W$-fixed cosets.  In particular $d_\alpha$ is rational only for these labels, where it is $1$.
\end{corollary}

\begin{proof}
Apply $\sigma$ to Proposition~\ref{prop:hook}, using $t^{-j}-1=-t^{-j}(t^j-1)$, $\sum_C d_Cm_C=N$ and $\sum_\square h(\square)=|\lambda|+n(\lambda)+n(\lambda')$.  For the inequality, $n(\lambda)\le\binom{|\lambda|}2$ with equality only for $\lambda=(1^m)$, and $\sum_Cd_C\binom{m_C}2\le\binom N2$ with equality only for a single cycle with $d_C=1$.  That is, all coordinates are equal, so the coset is $W$-fixed.  So $|\sigma(d_\alpha)|<d_\alpha$ unless $\alpha=(a,\sgn)$.
\end{proof}

We turn from the size of an individual label to the number of
labels. Each primitive orbit carries a partition, which accounts
for the product over all positive integers in the next formula.

\begin{theorem}[Rank and the zeta function of $\phi$]\label{thm:zeta}
Let $\zeta_\phi(x)=\exp\bigl(\sum_{j\ge1}|{\rm Fix}(\phi^j)|\,x^j/j\bigr)$ be the Artin--Mazur zeta function of the action of $\phi=LR^M$ on the torus $\R^2/\Z^2$.  Since $|{\rm Fix}(\phi^j)|=|\det(1-\phi^j)|=\ell_j$,
\[
 \zeta_\phi(x)=\frac{(1-x)^2}{(1-tx)(1-t^{-1}x)},\qquad |\cL_{M,r}|=\frac NM\,[x^N]\prod_{a\ge1}\zeta_\phi(x^a).
\]
In particular $|\cL_{M,r}|$ is a polynomial in $M$ of degree $N-1$.
\end{theorem}

\begin{proof}
By Definition~\ref{def:labels}, a label is a triple $(a,\mathcal O,\boldsymbol\lambda)$.  Here $\mathcal O$ is an $N$-multiset of points of $(\R/\Z)^2$ with both coordinate sums zero, invariant under $b_\delta(u,v)=(v,kv-u+\delta)$ with $\delta=a/N$, and $\boldsymbol\lambda$ assigns a partition of $m_C$ to each $b_\delta$-cycle $C$ in it.

Let $\mathcal X$ be the set of pairs $(\delta,\mu)$ with $\delta\in\R/\Z$ and $\mu$ a $b_\delta$-invariant $N$-multiset carrying such partitions, with no condition on the sums.  The linear part $B$ of $b_\delta$ has trace $k$ and determinant $1$, so $b_\delta^j$ has exactly $|\det(1-B^j)|=\ell_j$ fixed points for every $\delta$.  So the number of $b_\delta$-cycles of each length is independent of $\delta$, and the Euler product $\zeta_\phi(x)=\prod_C(1-x^{d_C})^{-1}$ over cycles gives
\[
 c_N:=\#\{\mu:(\delta,\mu)\in\mathcal X\}=[x^N]\prod_C\prod_{m\ge1}\bigl(1-x^{md_C}\bigr)^{-1}=[x^N]\prod_{a\ge1}\zeta_\phi(x^a)
\]
for each $\delta$.

The circle $\R/\Z$ acts on $\mathcal X$ by $\sigma\cdot(\delta,\mu)=(\delta-M\sigma,\mu+(\sigma,\sigma))$, since $b_\delta(p+(\sigma,\sigma))=b_\delta(p)+(\sigma,\sigma)+(0,M\sigma)$.  The sum $s(\mu)\in(\R/\Z)^2$ of an invariant multiset satisfies $(B-1)s=-N(0,\delta)$, so $s=(s_0,s_0)$ with $Ms_0=-N\delta$.  Hence $s=0$ forces $N\delta=0$, and the labels are exactly the points of $\mathcal X$ with $s=0$.  Under the action, $s_0$ changes by $N\sigma$.  On an orbit with (finite) stabiliser $\Sigma$, which lies in $\frac1M\Z/\Z\cap\frac1N\Z/\Z$, there are $M/|\Sigma|$ points over each $\delta$ and $N/|\Sigma|$ points with $s=0$.  Summing over orbits gives $|\cL_{M,r}|=\frac NMc_N$.

Since
\[
 \zeta_\phi(x)=\frac{(1-x)^2}{1-(M+2)x+x^2},
\]
its coefficient of $x^j$, for $j\ge1$, is a polynomial in $M$ of degree $j$ and leading coefficient one. In the product defining $c_N$, a contribution from $\zeta_\phi(x^a)$ with $a\ge2$ has degree strictly smaller than its $x$-degree. Hence $c_N$ has degree $N$ and leading term $M^N$, coming only from the $a=1$ factor. At $M=0$ every factor is one, so $M\mid c_N$. Thus $(N/M)c_N$ has degree $N-1$ and leading term $NM^{N-1}$.
\end{proof}

So the number of formal labels is governed by the periodic orbits of the monodromy $\phi$ of the S-fold.  The polynomials are $2(M+3)$, $3(M+1)(M+4)$, $4(M^3+7M^2+14M+7)$, $5(M+2)(M+3)(M^2+4M+1)$ and $6(M+1)(M+3)(M+4)(M^2+3M+1)$ for $N=2,\dots,6$. For example, when $N=4$ put $f_j=t^j+t^{-j}-2$. The coefficient of $x^4$ in $\prod_{a\ge1}\zeta_\phi(x^a)$ is $L_4+L_1L_3+L_2^2/2+L_1^2L_2/2+L_1^4/24$, where $L_j=\sum_{d\mid j} f_d/d$. Multiplication by $4/M$ gives the stated cubic.

\begin{proposition}[Identity-sector objects]\label{prop:idsector}
For $Y\in D_e$ put $\varepsilon_Y=\sum_{u\in W}e_{(e,uY)}\in\mathsf F^W$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\varepsilon_Y=\sum_{\pi\in\Irr\Stab_W(Y)}(\dim\pi)\,\lambda^{(Y,\pi)}$, and $|W|^{-1}\langle\varepsilon_Y,\varepsilon_Z\rangle=\#\{u\in W:uY=Z\}$.
\item All summands of $\varepsilon_Y$ have the $T$-eigenvalue $e^{2\pi i(Q_e(Y)-r/24)}$, and $\sum_\pi(\dim\pi)\,d_{(Y,\pi)}=P_{S_N}(t)$.
\item The span of the $\varepsilon_Y$ is invariant under $S$ and $T$, which act on it through the Weil representation of $D_e$, and it is orthogonal to every free label of a sector $w\ne e$.
\end{enumerate}
The complete branching theorem identifies $\varepsilon_{y_\delta}$ (where $y_\delta=\rho-\delta/M+Q$) with the class of the restriction of the actual lattice module $U_\delta$ (Theorem~\ref{cont:lb:lb:branch}).
\end{proposition}

\begin{proof}
(1) The coefficient of $\lambda^\alpha$ in $\varepsilon_Y$ is $|W|^{-1}\langle\varepsilon_Y,\lambda^\alpha\rangle=\lambda^\alpha_e(Y)$.  This is $\chi_\pi(1)=\dim\pi$ for $\alpha=(Y,\pi)$ and $0$ for all other labels.  The inner product counts pairs $(u,u')$ with $uY=u'Z$.  (2) The first statement is \eqref{eq:T}.  For the second, $\sum_\pi\dim\pi\,\chi_\pi(h)=|H|\delta_{h,1}$ gives $\sum_\pi(\dim\pi)S_{(Y,\pi),o}=u_e$, and $u_e/S_{0,o}=P_{S_N}(t)$ by Proposition~\ref{prop:hook}.  (3) The block Weil operator preserves $\C[D_e]$ and commutes with $W$.
\end{proof}

\begin{proposition}[Parabolic restriction]\label{prop:parabolic}
Let $W'=S_{N-1}\subset W$ be the stabiliser of the index $N$, and $R\colon\mathsf F\to\mathsf F'=\bigoplus_{v\in W'}\C[D_v]$ the restriction of components.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $R$ commutes with the block Weil operators $S$, $T$ and maps $\mathsf F^W$ to $\mathsf F'^{W'}$.  Here $W'$ retains the original lattice and distinguishes the $N$th position. The $W'$-labels are defined as in Definition~\ref{def:labels}, with stabilisers $H_s\cap W'$.
\item For a label $\alpha$, $R\lambda^\alpha=\sum_C\sum_{\square}\lambda'^{(\mathcal O,C,\boldsymbol\lambda-\square)}$.  The first sum is over the cycles $C$ with $d_C=1$, i.e.\ the $b_a$-fixed states, which can carry the index $N$; the second is over the removable boxes of $\lambda_C$; and $\boldsymbol\lambda-\square$ replaces $\lambda_C$ by $\lambda_C\setminus\square$.  The coefficients are $0$ or $1$.
\item Let $p=(1,\dots,1,-(N-1))$, $E=A_{N-2}\perp\Z p\subset Q$ and $I=Q/E\cong\Z/(N-1)$.  For $v\in W'$,
\[
 K_v^{-1}E^*/E=D_v(A_{N-2})\oplus\tfrac1{MN(N-1)}\Z p/\Z p,\qquad D_v(Q)=I^\perp/I .
\]
Here $I$ is isotropic for the discriminant quadratic form of $(E,K_v)$. Its projection to the second summand is faithful, so its translations act freely.
\end{enumerate}
\end{proposition}

So the restriction of the grafted data of $SU(N)$ to $S_{N-1}$ is the free reduction, by the isotropic subgroup $I$, of the grafted data of $SU(N-1)$ at the same $M$, tensored with a cyclic metric group of order $MN(N-1)$.  The labels restrict by one-box removal on the fixed states.  For two blocks $S_a\times S_b$ the same argument gives Littlewood--Richardson coefficients in place of (2).

\begin{proof}
(1) The block Weil operator acts componentwise, and $W'\subset W$.  The stabiliser in $W'$ of a $W'$-orbit of pairs is $H_s\cap W'$.  (2) If $v\in W'$ and $(v,Y)$ lies in the support of $\lambda^\alpha$, the $N$-th coordinate of $s=(Y,vY)$ is a fixed state of $b_a$.  So the $W'$-orbits in the support correspond to a choice of such a state $C$.  On the corresponding orbit the components are $\chi^{\varphi_s}_{\boldsymbol\lambda}(h)$ for $h\in H_s\cap W'$, which replaces $S_{m_C}$ by $S_{m_C-1}$.  The branching rule $\chi_{\lambda}|_{S_{m-1}}=\sum_\square\chi_{\lambda\setminus\square}$ gives the coefficients.  (3) $v$ fixes $p$ and preserves $A_{N-2}$.  It acts on $\R p$ by $K_v=k-2=M$, and $(p,p)=N(N-1)$, which gives the first identity.  Since $K_vQ\subset Q\subset E^*$, $I\subset K_v^{-1}E^*/E$.  A class $y$ is orthogonal to $I$ for $B_v(y,z)=(y,K_vz)$ if and only if $K_vy\in Q^*=P$, so $I^\perp/I=K_v^{-1}P/Q=D_v(Q)$.  Isotropy follows from $(q,K_vq)=M(q,q)+|(1-v)q|^2\in2\Z$.  Freeness holds because $Q/E$ is generated by $e_1-e_N$, whose $\Z p$-component is $p/(N-1)$.
\end{proof}

\begin{proposition}[How the sectors contribute]\label{prop:sectors}
In the following count $P_j$ denotes an orbit count, independently of the cyclotomic groups above. For $j\ge1$, with $\mu$ the Möbius function, let
\[
 P_j=\frac1j\sum_{d\mid j}\mu(j/d)\,\ell_d
\]
be the number of primitive period-$j$ orbits of $\phi$ on $\R^2/\Z^2$.  Thus $P_1=M$, $P_2=M(M+3)/2$, and at $M=1$ one has $(P_1,\dots,P_5)=(1,2,5,10,24)$.  Let $w\in S_N$ have cycle type $\lambda$, with $m_j$ cycles of length $j$, and centraliser of order $z_\lambda$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $G_w$ is trivial only for $k=3$ and $w=1$.  Every $D_w$ contains the $W$-fixed cosets, and every class $[w]$ lies in the support of the labels $(a,\pi)$ with $\chi_\pi(w)\ne0$, in particular of $(a,{\rm triv})$.
\item The number of free labels in the sector of $w$ is
\[
 \frac NM\prod_{j}\binom{P_j}{m_j}.
\]
So the sector carries free labels if and only if $m_j\le P_j$ for all $j$.  In particular this requires $M\ge m_1$, the number of fixed points of $w$.
\item Every sector carries free labels if and only if $M\ge N$, that is, $k\ge N+2$.
\item For fixed $N$, as $M\to\infty$, the sector of $w$ carries $\frac NMt^N\bigl(z_\lambda^{-1}+O(t^{-1/2})\bigr)$ free labels.  This is a proportion $z_\lambda^{-1}=|[w]|/N!$ of all labels.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $|G_w|=\prod(k-2\cos\theta)$ over the eigenvalues $e^{i\theta}$ of $w$ on $Q$. Each factor is at least $k-2=M\ge1$, and equals $1$ only for $M=1$ and $\theta=0$.  The rest is Proposition~\ref{prop:Dw}(3) and Corollary~\ref{cor:blocks}(1).

(2) In the proof of Theorem~\ref{thm:zeta}, a free label of the sector of $w$ is a multiset with all multiplicities one whose $b_\delta$-orbits have lengths given by the cycles of $w$.  For each $\delta$ there are $\prod_j\binom{P_j}{m_j}$ such multisets, since $b_\delta$ has $P_j$ primitive period-$j$ orbits for every $\delta$.  The circle action preserves freeness and the cycle type, so the count of the proof of Theorem~\ref{thm:zeta} applies orbit by orbit.

(3) Necessity: $w=1$ needs $M=P_1\ge N$. For sufficiency assume $M\ge N\ge2$. Then $t>M+1\ge N+1$ and $t\ge2+\sqrt3$. For $j\ge2$, every proper divisor of $j$ is at most $\lfloor j/2\rfloor$, and
\[
 \sum_{d\mid j,\,d<j}\ell_d+2
 \le \sum_{d=1}^{\lfloor j/2\rfloor}t^d+2
 \le \frac{t^j}{2}.
\]
The last elementary inequality follows first for even $j$ by induction from $t+2\le t^2/2$, and then for odd $j$. Since $\ell_j\ge t^j-2$, we obtain $P_j\ge t^j/(2j)\ge N/j\ge m_j$.

(4) $P_j=t^j/j+O(t^{j/2})$, so $\binom{P_j}{m_j}=t^{jm_j}/(j^{m_j}m_j!)\,(1+O(t^{-1/2}))$, and $\prod_jj^{m_j}m_j!=z_\lambda$.  The total is $|\cL_{M,r}|=\frac NMt^N(1+O(t^{-1}))$ by Theorem~\ref{thm:zeta}.
\end{proof}

For small $k$, some metric groups contribute no free labels.  A sector whose permutations have more than $M$ fixed points, or more than $P_j$ cycles of length $j$, carries no free labels; it enters the modular data only through the labels glued at the cosets it shares with other sectors.  At $(N,k)=(5,3)$, with $360$ labels:
\begin{center}
\small
\begin{tabular}{lccccccc}
\toprule
cycle type & $(5)$ & $(4,1)$ & $(3,2)$ & $(3,1,1)$ & $(2,2,1)$ & $(2,1^3)$ & $(1^5)$\\
\midrule
$|D_w|$ & $605$ & $225$ & $400$ & $80$ & $125$ & $25$ & $5$\\
free labels & $120$ & $50$ & $50$ & $0$ & $5$ & $0$ & $0$\\
labels with a component in the sector & $145$ & $90$ & $160$ & $80$ & $70$ & $60$ & $35$\\
\bottomrule
\end{tabular}
\end{center}
At $(5,4)$ the sector $(3,1,1)$ acquires $40$ free labels and $(2,1^3)$, $(1^5)$ still have none.  These counts agree with a direct enumeration of the labels for $N=3,4$, $M\le3$, and $N=5$, $M\le2$.

\subsubsection{Periodic records and resolved theta vectors}\label{sec:formal-comparison}
The cycle description is convenient for counting labels, while
twisted stabilizer characters are convenient for computing $S$.
We check that they assign the same coefficient to each pair
$(w,X)$, including at a repeated cycle.
\begin{proposition}\label{prop:formal-comparison}
For every $N\ge2$, $k\ge3$, the periodic-state construction in Section~\ref{sec:labels} and the resolved theta construction of Definition~\ref{def:labels} have canonically matching formal labels, with identical $S$ and character-normalized $T$ under this matching. Their formal Verlinde products agree.
\end{proposition}
\begin{proof}
Fix the charge $a$ and a representative $s=(X,gX)$ of its orbit with $\beta_as=gs$. The permitted $w$ are exactly the coset $gH_s$: indeed $ws=\beta_a s$ is equivalent to $wX=gX$ and $K_wX\equiv\omega_a\bmod Q$. To see the latter description explicitly, $g^{-1}X\equiv kX-gX-\omega_a$ is fixed modulo $Q$ by $H_s$. Thus $w=gh$ gives $w^{-1}X=h^{-1}g^{-1}X\equiv g^{-1}X$; conversely the two displayed conditions force $w(gX)=g^2X$. This uses no membership assumption $X\in D_h$ for an arbitrary $h\in H_s$.

Here $\delta$ denotes the fractional coordinate, the negative of the shift used in the rank count. This coordinate $\delta$ of $K_wX$ is $-a/N\bmod1$, so successive coordinate pairs follow $(u,v)\mapsto(v,kv-u-\delta)$. On a cycle of $d$ distinct states, each with multiplicity $m$, the successive matchings are permutations $h_0,\dots,h_{d-1}$ after choosing identifications of the blocks. Relabelling at the individual states conjugates the return $h_{d-1}\cdots h_0$. Its conjugacy class is a complete invariant by Lemma~\ref{lem:twisted}. On $E_\lambda^{\otimes d}$ the trace of the cyclic shift composed with the $d$ matchings is $\operatorname{tr}_{E_\lambda}(h_{d-1}\cdots h_0)$: expand in a tensor-product basis and contract successive matrix indices. Independent cycles give the product of these characters, exactly \eqref{eq:components}. Reversing a cycle inverts its return; symmetric-group characters are unchanged. This proves equality of the entire coefficient arrays, including twisted stabilisers and orbits carrying several admissible charges.

Both matrices are the Fourier pairing of these arrays,
\[
 S_{\alpha\beta}=\frac1{N!}\sum_{w\in W}|D_w|^{-1/2}\sum_{y,z\in D_w}
 \lambda_{\alpha,w}(y)\lambda_{\beta,w}(z)e^{-2\pi i(y,K_wz)}.
\]
The twist computed from a periodic record is $\exp(2\pi i(h_*+\tfrac12(y,K_wy)))$ with $h_*=-M(\rho,\rho)/2$. Since $c=r+24h_*$, multiplication by $e^{-2\pi ic/24}$ gives the character-normalized phase $\exp(2\pi i(\tfrac12(y,K_wy)-r/24))$. The distinguished vacuum is the sign label at $\rho+Q$ in both constructions. This proves equality of both matrices and hence of the formal Verlinde coefficients.
\end{proof}
The finite checks in \path{compare_periodic.py} of \cite{FlohrChecks} compare the two constructions using
the same rational coordinates and partitions. The proposition
establishes the equality for all $N$ and $M$.

\Needspace{9\baselineskip}
\section{Exhaustion by principal traces}\label{main:A5}
Section~\ref{main:A3} proves that there are finitely many simple
modules. Section~\ref{main:A4} gives a finite set of labels with
explicit characters and modular matrices. Equality of ordinary
characters alone would leave the ambiguity seen in $V_{3,4}$.
We identify the simple modules with the labels by comparing
their one-point functions on the principal subalgebra.

For a simple module $X$, the principal insertions determine a
signed measure on the Cartan. We show that this measure is
encoded by a finite array on the pairs $(w,y)$ of
Section~\ref{main:A4}. These arrays form the columns of a matrix
$L$. The lowest conformal weight determines the column of $U$ once we prove that $U$ alone attains it. Applying
the Fourier transform and projecting onto the different records
then gives $LL^*=1$. In the basis of irreducible characters the
entries are integers, as we show by pairing with Young permutation
characters. This leaves just a permutation and a choice of signs.
The positivity of the $U$-column of the modular matrix fixes the
signs.

\subsection{Classification by principal traces}\label{app:dossier-2}
\subsubsection{Simple modules, conformal weights and dimensions}

\begin{theorem}\label{thm:modules}
For every $N\ge2$ and $k\ge3$, the following statements hold. They follow from the complete principal-trace recognition in Section~\ref{detail:full-bulk} and do not require (H3).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The simple $V_{N,k}$-modules are in bijection with $\cL_{M,r}$, the module $\mathsf M_\alpha$ having character $\ch\mathsf M_\alpha=\Xi_\alpha$; the contragredient of $\mathsf M_\alpha$ is $\mathsf M_{\alpha^\vee}$, and $M_c\boxtimes\mathsf M_\alpha=\mathsf M_{\tau_c\alpha}$.
\item With $(g,X)$ any pair in the support of $\alpha$, the conformal weight of $\mathsf M_\alpha$ satisfies
\[
 h_\alpha\equiv Q_g(X)-\frac{M N(N^2-1)}{24}\pmod1,\qquad\theta_\alpha=e^{2\pi ih_\alpha},
\]
its lowest weight is the leading exponent of $\Xi_\alpha$ plus $c/24$, and the dimension of its lowest weight space is the leading coefficient.
\item A free label $(w,X)$ of charge $a$ has $S_{0,\alpha}=(-1)^{a(N-a)}\sgn(w)\,|D_w|^{-1/2}$ and categorical dimension $S_{0,\alpha}/S_{00}$; the vacuum entry $S_{00}$ is given in Theorem~\ref{thm:uniformS}.  In general the categorical and Frobenius--Perron dimensions are
\[
 \dim\mathsf M_\alpha=\frac{S_{\alpha,0}}{S_{0,0}},\qquad\FPdim\mathsf M_\alpha=\frac{S_{\alpha,o}}{S_{0,o}},
\]
with $o=(Q,{\rm triv})$ the label of Remark~\ref{rem:minimal}, and $S_{0,o}=a_{N,M}$.
\end{enumerate}
\end{theorem}

\begin{remark}[The minimal module]\label{rem:minimal}
The label $o=(Q,{\rm triv})$ at the $W$-fixed coset $Q$ has character $|W|^{-1}\eta^{-r}\sum_w\Theta_w(Q)$, a sum of Verma characters with centred momenta $(x-t y)/\sqrt t$, one for each $y\in Q\cap P^+$ and $x\in W y$. Indeed, writing $W_y$ for the stabilizer of $y$, the orbit of $y$ contributes $|W|/|W_y|$ choices of its second coordinate, and each first coordinate in this orbit occurs $|W_y|$ times in the sum over $w$.

Its lowest weight is $h_o=(c-r)/24=-MN(N^2-1)/24=-M(\rho,\rho)/2$, with one-dimensional lowest space, and $c-24h_o=r=c_{\rm eff}$; its vacuum entry is $S_{0,o}=\frac1{N!}\sum_w\sgn(w)u_w=a_{N,M}>0$.  It is the analogue of the minimum-weight module in rank one, interpreted there as a Wilson line \cite{GangKim,GangKimLee}.  The Frobenius--Perron dimensions are read from its column of $S$, the categorical dimensions from the vacuum column.

By the branching rule of Section~\ref{main:A6}, the module labelled $o$ occurs in $U_{M\rho+MQ}$, since $\rho-M^{-1}(M\rho)=0$. For odd $N$ we have $\rho\in Q$, so this is the constituent of the lattice algebra indexed by the trivial representation of $W$. For even $N$ the restriction of $U_{M\rho+MQ}$ contains $M_{N/2}$, whose sign label is at the same coset.  By Theorem~\ref{thm:uniformS}(2) the entries $S_{00}$ and $S_{0,o}$ are exchanged, up to sign, by $t\leftrightarrow t^{-1}$.
\end{remark}

\subsubsection{Principal Fourier measures}\label{detail:basic-comb}
In the proof we write $n=N$, $W=S_n$, $P_n=P_{S_n}$ and
$d_X=\FPdim X$. We distinguish the modular matrix $s$ on the
simple modules from the Fourier operator on the formal labels
until the comparison is complete. Put $b=n(n-1)/2$ and
\[
 C_w=(w-t)/\sqrt t,\qquad \Lambda_w=C_wQ,\qquad
 B_w=k-w-w^{-1},\qquad
 v_w=\operatorname{covol}(\Lambda_w),
\]
where $B_w$ here denotes the operator $K_w$ and
$k=M+2=t+t^{-1}$ with $t>1$. For a permutation $w$ define
\[
 F_w(T)=\frac{\prod_{j=1}^n(T^j-1)}
                  {\prod_{c\text{ cycle of }w}(T^{|c|}-1)}.
\]
Then $F_w(t)=P_n(t)v_e/v_w>0$,
$F_w(t^{-1})=t^{-b}\operatorname{sgn}(w)F_w(t)$, and the
cycle-index identity gives $\sum_wF_w(t)=n!t^b$.

The following dimension formula illustrates the information in the
measure. By Lemma~\ref{cont:h4:lem:combs} below, the principal
measure of a simple module is a finite sum of counting measures
on lattice cosets indexed by $w\in W$ and $\gamma\in D_w$,
\[
 \mu_X=\sum_{w,\gamma}b_{w,\gamma}(X)[C_w(\gamma+Q)],
 \qquad n!b_{w,\gamma}(X)\in\mathbb Z.
\]
Theorem~\ref{cont:h4:thm:min} below identifies the zero Fourier coefficient
with $s_{XU}$. Comparing with the uniform sum of counting measures for $U$ gives
$s_{0U}^{-1}=v_eP_n(t)$, $d_U=t^b$, and
\begin{equation}\label{eq:principal-dimension}
 d_X=\sum_{w,\gamma}b_{w,\gamma}(X)F_w(t).
\end{equation}
The Fourier kernel has the negative sign of \eqref{eq:weil}.
We return to its relation with current monodromy at the end of
the section.

\subsubsection{Recognition by complete principal traces}\label{detail:full-bulk}\label{detail:common-minimum}
We first determine the whole lowest-weight space at the minimum
$h_*$. This will give the normalization of $L$ at momentum zero.
The remaining steps use only finite arrays once
Lemma~\ref{cont:h4:lem:combs} has been proved.
\begingroup
\providecommand{\src}[1]{\texttt{\detokenize{#1}}}
\providecommand{\id}{\operatorname{id}}
\providecommand{\supp}{\operatorname{supp}}
\paragraph*{The principal algebra and the trace identities.}

With $D=V_{n,M+2}$ and $r=n-1$, put
\[
 \W=\W^{t-n}(\mathfrak{sl}_n),\qquad
 R=A(\W)=\C[\mathfrak h]^W,\qquad h_*=-M\|\rho\|^2/2 .
\]
We collect the facts used in the comparison, including the one
filtered product estimate proved in Section~\ref{main:A7}.
\begin{enumerate}
\item H1 and H2: $D$ is regular, and the canonical marked lattice and
its local category exist. These are Theorem~\ref{thm:marked-rational} and
Corollary~\ref{cor:H2fromH1}.
\item The canonical diagonal decomposition
$D=\bigoplus_{\lambda\in Q\cap P_+}T_{\lambda,\lambda}$, its nonzero
Cartan multiplication, the simple currents $J_a=M_a$, and their
auxiliary lattice extension are Theorem~\ref{thm:existence}, Theorem~\ref{thm:KL}, and
Lemma~\ref{cfin:lem:aux}.
\item The proof of Lemma~\ref{trace:conserved} gives, for every diagonal
summand, a finite free right Zhu bimodule
\[
 E_\lambda=A_\W(T_{\lambda,\lambda}),\qquad
 \operatorname{rank}_R E_\lambda=(\dim L(\lambda))^2 .
\]
On the generic right fibre at $Wz$, the left action is a direct sum of
the characters $W(z+\eta-t\eta')$, counted with multiplicities
$\dim L(\lambda)_\eta\dim L(\lambda)_{\eta'}$.
\item Lemma~\ref{trace:walk} gives rational arrays
$x=wy$, $K_wy\in P$, where $K_w=M+2-w-w^{-1}$, and energy
\[
 h_*+\frac M2\|y\|^2+\frac12\|x-y\|^2 .
\]
Class conservation and the current-monodromy relation
\eqref{eq:trace-successor} apply to every simple module.
\item The positive simple $U$ occurs in a lattice restriction with
$\dim U[h_*]=1$ (Lemma~\ref{trace:line}). Its complete principal measure is
the normalized unsigned Weyl comb, as obtained in the proof of
Theorem~\ref{thm:marked-rational}. The column of the module matrix $s$ at $U$
is strictly positive: $s_{XU}=s_{0U}\FPdim(X)>0$, as stated in
the calculation on p.~\pageref{par:charge-spectrum} after the regularity proof.
\item Theorem~\ref{ho1:filtered} shows that products of fundamental fields span each grade of the Cartan summand with total input grade at most the output grade. Its proof in Section~\ref{main:A7} is independent of the lowest-space argument.
\item The signed principal Verma measure of every simple is tempered,
and complete principal traces transform by ordinary Fourier transform.
These are Lemma~\ref{trace:tempered} and Lemma~\ref{trace:fourier}.
\end{enumerate}

The argument below uses generic diagonalizability in item~3, including at repeated shifts.
For a sufficiently deep generic pair of dominant weights, the
independent fusion-channel intertwiners yield independent
Frenkel--Zhu functionals on the right fibre. Within a repeated shifted
character this is still an injection of the entire intertwiner space.
Their total number is the free rank. They therefore form an eigenbasis
of the dual fibre, including all repeated zero-weight multiplicities.
This is the full-rank argument in Lemma~\ref{trace:conserved}.

\begin{theorem}[Unique minimum]\label{cont:h4:thm:min}
For every $n\ge2$ and $M\ge1$, $U$ is the unique simple $D$-module
of lowest conformal weight $h_*$. Its lowest space is one-dimensional.
\end{theorem}

\begin{theorem}[Full trace recognition]\label{cont:h4:thm:recognition}
For every $n\ge2$ and $M\ge1$, the actual
simple $D$-modules have the periodic-record and partition labels of
Section~\ref{sec:labels}. Their arrays of signed principal multiplicities, normalized as in Lemma~\ref{cont:h4:lem:combs}, are the
irreducible characters of the corresponding products of symmetric
groups. Their individual ordinary characters and their labelled,
consistently normalized $S,T$ are the resolved Weyl--theta data.
This proves (H4) without using (H3).
\end{theorem}

Section~\ref{main:A3} singles out a simple projective $U$ of lowest
weight $h_*$ in a lattice restriction. There could still be other
simple modules of the same lowest weight. We will show that the zero mode of each state
acts by a common scalar on the lowest spaces of all these modules,
including $U$.
We begin with the principal algebra and then use products of
fundamental fields to reach each diagonal summand.

\paragraph*{The isolated zero-shift summand}

\begin{lemma}\label{cont:h4:lem:zero}
Let $R=\C[\mathfrak h]^W$ and let $E$ be finite free as a right
$R$-module, with commuting left $R$-action. Suppose that after passing
to the fraction field of $\C[\mathfrak h]$, the left action is a direct
sum of the characters $f\mapsto f(z+\delta)$ where $z$ is the generic point of $\mathfrak h$, for a finite list of
shifts, including repetitions. Suppose the zero shift has multiplicity
$m$, and no other listed shift has $W$-orbit $W0$.

In the completed right fibre at $W0$, the summand supported also at
left character $W0$ has identical left and right $R$-actions.
\end{lemma}
\begin{proof}
Write $L_f,R_f$ for left and right multiplication by $f$. Choose $f\in R$ with $f(\delta)\ne f(0)$ for every nonzero listed
shift, and put $A=L_f-R_f$. Its characteristic polynomial is
$T^m g(T)$ with $g(0)$ a unit in the completion $\widehat R_0$.
Cayley--Hamilton and Bezout split
\[
 \widehat E=E_0\oplus E_1,\qquad
 E_0=\ker A^m,\quad E_1=\ker g(A).
\]
The operator $A$ is invertible on $E_1$. Generic semisimplicity is a hypothesis of the lemma. To check it for the bimodules $E_\lambda$, use the dense set of fibres in Lemma~\ref{trace:conserved}. There the independent top functionals exhaust the dual fibre, including the weight multiplicities. For any left generator the product of the linear factors over the distinct shifts, each taken once, thus annihilates the generator on these fibres. This polynomial identity persists over the Cartan cover. A generic linear combination separates the distinct shifts. Over the generic Cartan
cover, $E_0$ consists exactly of the copies of the zero shift, so
$L_h-R_h=0$ on it for every $h\in R$. The module $E_0$ is a direct
summand of a finite free module over the domain $\widehat R_0$,
hence is torsion-free. The same identity therefore holds before
passing to its fraction field. The finite flat Cartan cover permits
descent. The other summand has a different left character at the
closed point, by the choice of $f$.
\end{proof}

For the Flohr shifts $\delta=\eta-t\eta'$, one can simply choose the
quadratic conformal polynomial for $f$: all shifts are real, and a
nonzero shift has strictly positive squared norm.

\begin{lemma}\label{cont:h4:lem:scalar}
If $S$ is a simple ordinary $D$-module of lowest weight $h_*$ and
$F=S[h_*]$, then $R=A(\W)$ acts on $F$ by its scalar character $W0$.
\end{lemma}
\begin{proof}
The energy bound in Lemma~\ref{trace:walk} makes $W0$ the only generalized
$R$-character on $F$. For every $\lambda\in Q\cap P_+$ the zero-mode action of $T_{\lambda,\lambda}$
factors through an $R$-bimodule map
\[
 E_\lambda\longrightarrow\End_\C(F).
\]
Both sides use the same conformal vector, and all negative-degree
actions kill the global bottom, so the usual Zhu bimodule relations
hold for this map.

Irrationality of $t$ and rationality of the weights imply
$\eta-t\eta'=0$ precisely when $\eta=\eta'=0$. Apply
Lemma~\ref{cont:h4:lem:zero}. In the target both left and right multiplication
by $f-f(0)$ are nilpotent. They commute, so their difference is
nilpotent. Consequently the summand on which $L_f-R_f$ is invertible
has zero image. On the surviving summand all left and right $R$-actions
agree. Equivalently every diagonal zero mode commutes with $R$ on $F$.
With the conformal quadratic choice, the difference already vanishes
exactly on the target since $L_0=h_*$.

The diagonal summands span $D$, so $R$ commutes with all of $A(D)$ on
$F$. The space $F$ is a simple $A(D)$-module. Schur's lemma makes
every element of $R$ scalar, and its scalar is its only eigenvalue,
evaluation at $W0$.
\end{proof}

\paragraph*{From principal zero modes to diagonal fields.}

The principal Zhu algebra thus acts by the same character on
every lowest space at $h_*$. For the other summands we use a degree bound on a
sphere matrix coefficient. After the lower summands have been
removed, the required order of vanishing will exceed this bound
unless the operator is scalar.

Let $S$ be a finite direct sum of simple modules at $h_*$ and
$F=S[h_*]$. Write $h_\nu=h_{\nu,\nu}$ for the diagonal lowest weights. Choose $s$ fundamental weights with
$\lambda=\sum_j\omega_{i_j}\in Q\cap P_+$, and homogeneous inputs
$v_j\in T_{\omega_{i_j},\omega_{i_j}}\subset J_{i_j}$ of weights
$w_j=h_{\omega_{i_j}}+c_j$. We call the sum of the relative input grades $c_j$ the cost of the product. In this calculation $c$ denotes that sum. Put
\[
 g_i=M\|\omega_i\|^2/2,\qquad
 G_\lambda=M\|\lambda\|^2/2,\qquad c=\sum_j c_j .
\]
All minimum summands have the same current monodromy: use $y=0$ in
\eqref{eq:trace-successor}. Decorate them by the same transverse lattice
label and locally induce to the extension of Lemma~\ref{cfin:lem:aux}, as in the proof of Lemma~\ref{trace:walk}. Use its
actual coherent module action throughout.

Choose exponential transverse inputs of momenta $\beta_j\in\Z\ell+i_j\ell/n$, incoming
ground momentum $\delta_0$, and outgoing ground momentum
$\delta_0+\sum_j\beta_j$. The scalar lattice factor is
\begin{equation}\label{cont:h4:eq:latticefactor}
 C\prod_j z_j^{(\beta_j,\delta_0)}
   \prod_{i<j}(z_i-z_j)^{(\beta_i,\beta_j)},\qquad C\ne0.
\end{equation}
The outgoing lattice momentum can differ by a nonzero lattice vector
even though the total current class is zero. The outgoing principal
module is still $S$. Dividing the rational auxiliary-VOA matrix
coefficient by \eqref{cont:h4:eq:latticefactor} gives the principal current
coefficient between the two lowest spaces, denoted $F_0(z_1,\ldots,z_s)\in\End(F)$.

\begin{lemma}[Charged sphere polynomial]\label{cont:h4:lem:sphere}
For generic distinct nonzero $b_j$, after consistent local branch
choices the function
\[
 P(z)=z^{\sum_jw_j}\prod_j(1+b_jz)^{w_j-g_{i_j}}
                  F_0(1+b_1z,\ldots,1+b_sz)
\]
extends to an endomorphism-valued polynomial satisfying
\[
 \deg P\le\sum_j(w_j-g_{i_j})
      =M(\rho,\lambda)+c=h_\lambda+c-G_\lambda .
\]
Its expansion at $z=0$ is the actual diagonal collision expansion,
evaluated by zero modes on $F$, times scalar factors analytic at zero
with constant term one.
\end{lemma}
\begin{proof}
The rational auxiliary coefficient and the nonzero scalar factor
\eqref{cont:h4:eq:latticefactor} show that the only finite singularities on
the chosen line are $z=0$ and $z=-b_j^{-1}$. All residual
multivaluedness is scalar; no matrix monodromy is introduced.

At zero all fields collide at $1$. Their total current is neutral,
so the iterate belongs to $D$, whose weights are nonnegative integers.
Its powers are $z^{d-\sum_jw_j}$, $d\in\Z_{\ge0}$.
Multiplication by $z^{\sum_jw_j}$ removes the pole and monodromy.

At $z=-b_j^{-1}$ only input $j$ meets the external origin. Commute it
next to the external state by the actual current locality identity.
Every parameter in $J_{i_j}\boxtimes S$ has arrays in
$\omega_{i_j}+Q$, with equal norms. Its energy above $h_*$ is
\[
 \frac M2\|y\|^2+\frac12\|x-y\|^2
       \in g_{i_j}+\Z_{\ge0}.
\]
Here $\omega_i$ is shortest in its coset, $Q$ is even,
$(\omega_i,Q)\subset\Z$, and $x-y\in Q$.
Thus the local expansion has powers
$z_j^{g_{i_j}-w_j+\ell}$ with $\ell\in\Z_{\ge0}$.
Multiplication by $z_j^{w_j-g_{i_j}}$ removes the local pole and
monodromy, uniformly for every minimum summand.

The resulting function is single-valued and holomorphic at every
finite point. Equal external principal weights give the scaling law
\[
 F_0(1+b_1z,\ldots,1+b_sz)
   =z^{-\sum_jw_j}F_0(b_1+z^{-1},\ldots,b_s+z^{-1}).
\]
The last factor is analytic near $z^{-1}=0$, since all $b_j$ are
distinct and nonzero. Hence $P(z)=O(|z|^d)$, where
$d=M(\rho,\lambda)+c$ is a nonnegative integer.
Liouville's polynomial-growth theorem gives the degree bound.
The collision assertion is the actual iterate expansion already
used at zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cont:h4:thm:min}]
Take one copy of every simple at $h_*$ and let $F$ be the direct sum
of their tops. By Lemma~\ref{cont:h4:lem:scalar}, the principal Zhu algebra
acts on $F$ by one common scalar character.

We prove that each zero mode of a state of $T_{\lambda,\lambda}$ lies in the single line $\C\id_F$, common to all simple tops. Induct on dominance of $\lambda\in Q\cap P_+$, then on its relative
grade $\ell$. The label zero is the principal scalarity just proved.
For $\lambda\ne0$ apply Lemma~\ref{cont:h4:lem:sphere} with cost $c\le\ell$.
The diagonal product has labels $\mu\le\lambda$, with Cartan label
$\lambda$. Modulo the single line $\C\id_F$, every lower label vanishes
by outer induction and all earlier grades in the Cartan label vanish
by inner induction. Its polynomial therefore vanishes to order at
least $h_\lambda+\ell$, whereas
\[
 \deg P\le h_\lambda+c-G_\lambda<h_\lambda+\ell .
\]
Its first possible Cartan coefficient is consequently scalar.
Varying the positions and inputs, Theorem~\ref{ho1:filtered} spans the entire
grade $T_{\lambda,\lambda}[\ell]$ at cost at most $\ell$. Thus every
zero mode of $D$ is a scalar on all of $F$.

Each minimum top is simple over $A(D)$, hence is one-dimensional.
The same scalar character acts on all tops, since the quotient used
one line $\C\id_F$. Zhu's simple-top correspondence identifies all
these simple modules. The known $U$ supplies existence and identifies
the unique module.
\end{proof}

\paragraph*{Finite arrays for the principal measures.}

For a general simple $X$ we now use the support restriction from
Section~\ref{main:A3} on both sides of the Fourier transform.
Recall that $C_w=(w-t)/\sqrt t$, $\Lambda_w=C_wQ$,
$D_w=K_w^{-1}P/Q$ and $v_w=\sqrt{|D_w|}$. The Weyl-invariant
signed Verma measure $\mu_X$ is tempered and satisfies
\[
 \supp\mu_X\subset\bigcup_w C_wK_w^{-1}P
                 =\bigcup_w\Lambda_w^* .
\]
Its complete principal Fourier transform is
$\widehat\mu_X=\sum_Ys_{XY}\mu_Y$, where $s$ is the physical
character-normalized symmetric modular matrix. Symmetry and Verlinde
hold under H1 by Huang's theorem \cite[Theorems~5.5 and~5.6]{Huang}; no assumption of
positive conformal weight for every nonvacuum simple is needed.

For $z=wy-ty$ the class modulo $Q+tQ$ records the pair $(y,wy)$ modulo $Q$ in both entries, up to simultaneous permutation. This follows by separating the rational coefficients of $1,t$. The common fractional coordinate of $K_wy$ is fixed by the current monodromy in \eqref{eq:trace-successor}. Together these give the record of Section~\ref{sec:labels} attached to $X$.

\begin{lemma}\label{cont:h4:lem:combs}
There are unique integers $m_{w,y}(X)$, invariant under simultaneous
Weyl conjugacy, such that
\[
 \mu_X=\frac1{n!}\sum_{w\in W}\sum_{y\in D_w}
                  m_{w,y}(X)[C_w(y+Q)].
\]
They are supported on the actual conserved record of $X$.
\end{lemma}
\begin{proof}
For arbitrary $h_w\in\Lambda_w$, multiplication of $\widehat\mu_X$
by $\prod_w(1-e^{2\pi i(h_w,\cdot)})$ vanishes. Therefore
\begin{equation}\label{cont:h4:eq:diff}
 \prod_w(1-\tau_{h_w})\mu_X=0 .
\end{equation}
The injective rational map $(x,y)\mapsto(x-ty)/\sqrt t$ identifies
the rational lattice spans with the graphs
$G_w=\{(wy,y)\}$. These distinct $r$-dimensional graphs have
lower-dimensional intersections.

Compare two points $p,p'$ of $C_u(y+Q)$ on no graph other than $G_u$ and take
$h_u=p'-p$. Choose all other increments generically so that every
nonempty subsum involving them sends both points off every graph.
Every forbidden condition is a proper affine subspace: varying one
increment in a graph different from the target graph proves
properness; in the remaining single-increment case the initial point
is already outside that target graph. A product of full lattices is
Zariski dense. Evaluating \eqref{cont:h4:eq:diff} gives equality of the masses.

Subtract the resulting finitely many constant coset combs. The
remainder is supported on proper graph intersections and still
satisfies \eqref{cont:h4:eq:diff}. At a remaining point choose all increments
so every nonempty subsum misses those intersections. Again the
conditions are proper, since an increment spans a full graph.
The remaining coefficient is zero. A regular point on just one graph exists
in each coset and has Weyl orbit size $n!$, so its signed integral
Verma coefficient gives the asserted integrality. Such points
also prove uniqueness. Triangular Verma inversion preserves the
actual conserved record, proving the support assertion.
\end{proof}

Let $\mathscr V$ be the space of simultaneous invariant arrays on
$\coprod_wD_w$, with inner product
\[
 \langle f,g\rangle=\frac1{n!}\sum_{w,y}\overline{f_{w,y}}g_{w,y}.
\]
Let $L$ send the orthonormal basis vector $e_X$ indexed by a
simple module to its array $m(X)$ in $\mathscr V$.
Poisson summation gives
\begin{equation}\label{cont:h4:eq:intertwine}
 \mathcal SL=Ls,\qquad
 (\mathcal Sf)_{w,z}
   =\frac1{v_w}\sum_{y\in D_w}e^{-2\pi i(y,K_wz)}f_{w,y}.
\end{equation}
In the basis of orbit indicators normalized to have norm one, $L$ is real and $\mathcal S$ is
symmetric. Transpose \eqref{cont:h4:eq:intertwine} and use $s^{\mathsf T}=s$
to see that $K=LL^*$ commutes with $\mathcal S$. It also commutes with
all record projections, since a simple has only one record.

The known positive simple has $m(U)_{w,y}=\delta_{y,0}$. The coefficient
at momentum zero in $\mu_X$ is $\dim X[h_*]$: there is no lower-energy
term in its principal linkage block. By Theorem~\ref{cont:h4:thm:min},
\begin{equation}\label{cont:h4:eq:normalization}
 L^*m(U)=e_U,\qquad Km(U)=m(U).
\end{equation}
Here the uniqueness of the minimum is needed for every column
of $L$, including those coming from simples absent from the
lattice restrictions. Since $K$ commutes with the Fourier operator
and the record projections, it is the identity on the space they
generate from $m(U)$. We show that this space is $\mathscr V$.

\paragraph*{Cyclicity of the finite Weyl arrays}

A record consists of the multiset of ordered states
$(y_i,(wy)_i)\in(\Q/\Z)^2$ and the common fraction
$\delta=(K_wy)_i\bmod1$, so $\delta=-a/n$ for charge $a$. Successors follow the bijection
\[
 \Phi_\delta(a,b)=(b,(M+2)b-a-\delta).
\]

\begin{lemma}\label{cont:h4:lem:cyclic}
The vector $m(U)_{w,y}=\delta_{y,0}$ is cyclic under $\mathcal S$,
its inverse, and multiplication by arbitrary functions of the record.
\end{lemma}
\begin{proof}
\emph{Central cycle-type indicators.}
The automorphism $\Phi_0$ has a primitive orbit of every length $j$.
Its $j$th power has $f_j=t^j+t^{-j}-2$ fixed points, and for $j>1$
one has $f_j/f_{j-1}>t>2$, hence $f_j>\sum_{i<j}f_i$. All fixed
points are rational.

To isolate the arrays supported on a permutation type, choose one primitive orbit for every
occupied length and put copies of it on all cycles of that length.
Center by a common rational scalar to obtain trace zero modulo one.
This changes $\Phi_0$ to one $\Phi_\delta$ but preserves all lengths.
The Fourier transform of $m(U)$ is the nonzero constant $1/v_w$
on each sector. Project to the record constructed above. Reconstructing the cycles of a permutation from this record
may join whole traversals of identical primitive strings, strictly
decreasing the number of cycles. Without joins it gives exactly
one simultaneous orbit of the desired type.

Induct on the number of cycles. Subtract the whole contribution of
each already obtained smaller-cycle permutation type, isolating that
orbit indicator.
Apply $\mathcal S$ to this indicator and project to $y=u\in P/Q$. All terms have the same
nonzero phase, since $au-u\in Q$ for every $a\in W$ and $K_wy\in P$. This gives the
central indicator $E_{[w],u}$ for the type $[w]$ at $u$.
Conversely its Fourier transform is constant on that type (take
$u=0$), supplying the subtraction used in the induction.

\emph{Inserting a cycle by translations.}
For $a,b\in\Z$ the function
$\sum_i e^{2\pi i(a y_i+b(wy)_i)}$ depends only on the record.
Conjugating multiplication by it with Fourier gives the sum of
translations
\begin{equation}\label{cont:h4:eq:translations}
 K_w^{-1}\{a(e_i-\mathbf1/n)+b(w^{-1}e_i-\mathbf1/n)\},
 \qquad 1\le i\le n ,
\end{equation}
each with coefficient one; a common sign is absorbed in $a,b$.

Fix a target $(w,y)$ and choose $c\in\Q/\Z$ with $Mc=\delta$.
Subtracting the common value $c$ gives coordinates $y_i-c$ satisfying the homogeneous periodic recurrence. Call the cyclic list of these differences on each cycle of $w$ a word. Put $K_l=(M+2)I-\sigma_l-\sigma_l^{-1}$ on $\Z^l$, where $\sigma_l$ is the cyclic shift and subscripts are read modulo $l$. Every such word on an $l$-cycle comes from $K_l^{-1}(a e_0+b e_1)$ modulo $\Z^l$, since in the cokernel
$e_{j+1}=(M+2)e_j-e_{j-1}$. This includes $l=1,2$.
Choose $a_l,b_l$ separately for each cycle with a nonzero word. In the sum below cycles of equal length are counted separately.
The corresponding translation inserts that word on the chosen cycle and changes the common coordinate by $-(a_l+b_l)/(nM)$. The inserted coordinates sum to $(a_l+b_l)/M$ modulo one.
Thus the initial baseline
\[
 c_0=c+\sum_l(a_l+b_l)/(nM)
\]
satisfies $nc_0=0\bmod1$ by the trace-zero condition.
Start from $E_{[w],c_0}$ and insert those cycles in order, projecting
after each insertion to the desired intermediate record.

No unwanted orbit survives these projections. A nonzero periodic
word contains no zero ordered state: the invertible recurrence
would propagate $(0,0)$ around the whole cycle. Relative to the known
baseline, the target operation decreases the number of zero ordered
states by its cycle length. Touching an active cycle cannot decrease
this number; touching an inactive $d$-cycle decreases it by either
zero or $d$. Thus any surviving translation touches an inactive cycle
of precisely the target length. All such choices and starting sites
are equivalent by $C_W(w)$, and at least one succeeds. The output is
a positive multiple of precisely the target orbit indicator.
Induction constructs every orbit indicator.
\end{proof}

Equations \eqref{cont:h4:eq:normalization} and the commutation relations now
give
\begin{equation}\label{cont:h4:eq:isometry}
 LL^*=1_{\mathscr V}.
\end{equation}

\paragraph*{Integral character coordinates and signs}

The identity $LL^*=1$ gives orthonormal rows, but a unitary
change of basis on each record would preserve this identity. To obtain the irreducible characters we have to recover
the integral character lattice on each record. This integrality
concerns the restriction of a single module. The integrality of
the fusion product in Section~\ref{main:A8} is a different question.

For a fixed record $p$, let its primitive state orbits $o$ have
lengths $l_o$ and multiplicities $r_o$ at every phase, and put
$\Gamma_p=\prod_o S_{r_o}$. Matchings along the phases, modulo
independent relabeling, are classified by the conjugacy class of
their product $\tau_o$ after one traversal. The invariant arrays
on $p$ are therefore class functions on $\Gamma_p$. Write $f_X$ for the function given by $m(X)$ on the record of $X$.
The simultaneous orbit for $\boldsymbol\tau$ has size
$n!/\prod_o|C_{S_{r_o}}(\tau_o)|$, so the array inner product is the
ordinary class-function inner product.

\begin{lemma}\label{cont:h4:lem:integral}
The class function of every actual simple is a virtual integral
character of $\Gamma_p$.
\end{lemma}
\begin{proof}
Choose Young subgroups $Y_o\subset S_{r_o}$, using the same partition
of copies at every phase. Choose exact rational lifts equal within
each selected block and distinct across all other phase-blocks,
matching a copy at each phase to the same copy at the next phase. Their sum is an integer.
Subtract the common mean to obtain trace zero. This changes the
record by a central current shift only.

To determine the sign of this shift, take first the generating current $J=J_1$. In the next formula only, $m(X)$ and $m(U)$ denote monodromy exponents in $\Q/\Z$. The array entries remain $m_{w,y}(X)$. In the negative Fourier convention the physical link ratio is the pivotal dimension of $J$ times $e^{-2\pi i m(X)}$, where $e^{2\pi i m(X)}$ is the positive balancing monodromy with $X$. At $U$ the ratio is $\FPdim(J)=1$. The zero atom of $U$ gives $m(U)=-M(N-1)/2$ modulo one by \eqref{eq:trace-successor}, with $N$ the number of slots. For every supported atom of $X$ that same equation gives
\[
 m(X)-m(U)\equiv(\omega_1,K_wy)\pmod{\Z},
\]
since the components of $K_wy$ agree modulo integers and sum to zero. Hence the ratio for the current of class $a\in P/Q$ is $e^{-2\pi i(a,K_wy)}$, by taking powers. This is precisely the multiplier of translation by $+a$ for the negative Fourier kernel. In particular it sends the vacuum comb to the known comb at $\rho+a+Q$.
Explicitly, let $N_J$ be current fusion, $D_J$ its diagonal link
character, and $F_J$ the corresponding array multiplier. The identities
$sN_J=D_Js$, $F_JL=LD_J$ and
\eqref{cont:h4:eq:intertwine} give
\[
                 LN_J=\mathcal S^{-1}F_J\mathcal S L.
\]
This uses invertibility of the two modular Fourier operators, before
injectivity of $L$ is known.
It therefore suffices to prove the virtual-character assertion
for any one simple-current translate of $X$.

The simultaneous stabilizer of the chosen exact pair has order
$h=\prod_o|Y_o|^{l_o}$. Exactly $h$ graph matchings give its momentum;
irrationality of $t$ excludes other exact pairs. The Weyl orbit has
size $n!/h$. Its signed integral Verma coefficient is consequently
\[
 \frac1h\sum_{\text{matchings}}m_{w,y}(X)
   =\left\langle f_X,
      \operatorname{Ind}_{\prod_oY_o}^{\Gamma_p}\mathbf1\right\rangle .
\]
For independent uniform matchings within the chosen blocks, their product around orbit $o$ is uniform on $Y_o$, which proves the equality.
Young permutation characters give an integral basis of the character
lattice, by Young's rule and unitriangularity of the Kostka matrix.
Hence the irreducible-character coordinates of $f_X$ are integral.
\end{proof}

In the orthonormal basis of irreducible characters, $L$ now
has integer entries. By \eqref{cont:h4:eq:isometry} each row
has squared norm one, hence a single entry equal to $1$ or $-1$.
Orthogonality puts these entries in different columns. No column
vanishes, since its measure specializes to a nonzero graded
character. Thus $L$ is a signed permutation matrix.

\begin{lemma}\label{cont:h4:lem:sign}
Every nonzero entry of the signed permutation matrix $L$ in the irreducible-character basis is $+1$.
\end{lemma}
\begin{proof}
For a permutation $w$ with cycle lengths $d$, diagonalization of its
cyclic shift matrices gives
\[
 |D_w|=n\det(K_w|_{\mathfrak h})
       =\frac nM\prod_{\text{cycles }d}
                       (t^{d/2}-t^{-d/2})^2 .
\]
The factor $M$ in the denominator removes the constant-coordinate
eigenvalue of $K_w$. Hence
\[
 (\mathcal S m(U))_{w,y}=\frac1{v_w}
  =\sqrt{\frac Mn}\,t^{-n/2}
           \prod_{\text{cycles }d}(1-t^{-d})^{-1}.
\]
Fix a record $p$. A $j$-cycle of the return permutation $\tau_o$ at a primitive
state orbit of length $l_o$ gives a $w$-cycle of length $l_oj$.
Put $q_o=t^{-l_o}\in(0,1)$. The Frobenius characteristic formula
therefore gives the coefficient of
$\chi^{\boldsymbol\lambda}=\prod_o\chi^{\lambda_o}$ as
\[
 \left\langle\chi^{\boldsymbol\lambda},
                    \mathcal S m(U)\right\rangle
 =\sqrt{\frac Mn}\,t^{-n/2}
       \prod_o s_{\lambda_o}(1,q_o,q_o^2,\ldots)
 =\sqrt{\frac Mn}\,t^{-n/2}
       \prod_o
        \frac{q_o^{\sum_i(i-1)(\lambda_o)_i}}
             {\prod_{z\in\lambda_o}(1-q_o^{h(z)})}>0 .
\]
Here the first equality is the ordinary class-function inner product
already established on the record; no further stabilizer factor
appears. Write $m(X)=\varepsilon_X\chi^{\boldsymbol\lambda}$,
$\varepsilon_X\in\{\pm1\}$. Since $L$ is a signed permutation and
$\mathcal S L=Ls$,
\[
 s_{XU}
   =\langle m(X),\mathcal S m(U)\rangle
   =\varepsilon_X
       \langle\chi^{\boldsymbol\lambda},\mathcal S m(U)\rangle .
\]
The positive column satisfies $s_{XU}>0$ by the
regularity argument and the calculation on p.~\pageref{par:charge-spectrum}. Therefore
$\varepsilon_X=1$ for every $X$.
\end{proof}

\paragraph*{Individual characters, modular data and positivity}

\begin{proof}[Proof of Theorem~\ref{cont:h4:thm:recognition}]
Lemmas~\ref{cont:h4:lem:combs}--\ref{cont:h4:lem:sign} identify the simple
labels as $(p,\boldsymbol\lambda)$, $\lambda_o\vdash r_o$, with arrays
\[
 m_{w,y}(X_{p,\boldsymbol\lambda})
       =\prod_o\chi^{\lambda_o}(\tau_o)
\]
on the record and zero elsewhere. Specializing the complete principal
measure at the vacuum insertion gives the individual graded
character. The array identification in
Proposition~\ref{prop:formal-comparison} is exactly the resolved theta label
construction, including twisted stabilizers.

Now \eqref{cont:h4:eq:intertwine} is an equality between two bases. It gives
the labelled modular matrix
\[
 s_{XY}=\frac1{n!}\sum_w\frac1{v_w}
   \sum_{y,z\in D_w}m_{w,y}(X)m_{w,z}(Y)
              e^{-2\pi i(y,K_wz)} .
\]
By Lemma~\ref{trace:walk}, at any occupied coordinate we have
\[
 \theta_X=e^{2\pi i(h_*+(y,K_wy)/2)},\qquad
 T_X=e^{-2\pi ic/24}\theta_X
     =e^{2\pi i((y,K_wy)/2-r/24)} .
\]
Here $c$ again denotes central charge. The last equality uses $c=r+24h_*$. The vacuum is the sign character
at $\rho+Q$, while $U$ is the trivial character at zero.
This proves both H4 assertions, including all stabilizer resolutions
and exhaustion. Ordinary character coincidences cause no ambiguity,
because the full principal measures have already been separated.
\end{proof}

\begin{corollary}[Nonnegative integral fusion]\label{cont:h4:cor:fusion}
Every formal Weyl--theta Verlinde
coefficient is a nonnegative integer for every $n\ge2$ and $M\ge1$.
\end{corollary}
\begin{proof}
By Theorem~\ref{cont:h4:thm:recognition} the formal matrix is the
modular matrix of the simple modules with these labels. Huang's
Verlinde theorem \cite[Theorems~5.5 and~5.6]{Huang} identifies the stated coefficient
with the corresponding fusion multiplicity.
\end{proof}

Section~\ref{main:A8} studies which of these conclusions can be
obtained by arithmetic alone. The tensor structure is treated in
Part~II.

\begin{remark}[Fourier and current conventions]
The trace transformation uses the negative Fourier kernel of
Lemma~\ref{trace:fourier} and Proposition~\ref{prop:formal-comparison}.
A current comb at $\rho+a+Q$ therefore contributes the row
multiplier $e^{-2\pi i(a,K_wy)}$. With the positive balancing
convention of \eqref{eq:trace-successor}, this is the inverse
monodromy times the pivotal sign of the current. The known
current characters fix the sign, and the ribbon twist retains
the convention above.
\end{remark}
\endgroup

\paragraph*{Dimensions, invertibles and rank.}
The recognition theorem identifies the hook formula of
Proposition~\ref{prop:hook} and the generating function of
Theorem~\ref{thm:zeta} with the actual dimensions and rank.
Corollary~\ref{cor:galois} shows that the invertibles are exactly
the $n$ canonical currents. For example, the ranks at
$(n,M)=(3,2),(3,4),(3,7),(4,1),(4,2),(5,1)$ are
$54,120,264,116,284,360$. In four slots the polynomial
$4(M^3+7M^2+14M+7)$ gives $5{,}716$ simples at $(N,k)=(4,11)$.

\Needspace{9\baselineskip}
\section{Lattice branching}\label{main:A6}
We return to the question raised by $V_{3,4}$ in the introduction.
Which of the simple modules just classified occur in lattice
restrictions, and with what multiplicities?

The answer comes from the regular character of a stabilizer.
For the lattice module of charge $\delta\in P/MQ$, triangularity
makes the trace calculation particularly simple. Only the
charge-preserving part of a principal field contributes. The Weyl
average then counts each point of the orbit of $\delta$ once for
each element of its stabilizer. The character basis of
Section~\ref{main:A5} turns this count into the branching rule
of Theorem~\ref{cont:lb:lb:branch}.

\subsection{The stabilizer decomposition}
\label{sec:H4}\label{cont:lattice-uniform}

Two operations on modules are relevant to the inclusion. Here we
restrict a lattice module to the diagonal algebra. Part~II starts
with an arbitrary module of the diagonal algebra and forms its
free module over the lattice algebra. We record the conventions
for both operations to fix the sign of the lattice charge.

Put $D=V_{N,M+2}$, $W=S_N$, $G=P/MQ$, and
$A=U_{M,N-1}|_D$. In the notation of Part~II put $\mathcal C=\cR=\Rep D$,
$\mathcal B=\mathcal C_A$ for the category of right $A$-modules, and $U_\delta$ for the local lattice
module at $\delta\in G$. Theorem~\ref{thm:actual-relative-centre} gives the centre equivalence
\[
 Z(\mathcal B)\simeq_\rib
 \mathcal C\boxtimes\cP_{M,N-1}^{\rev}.
\]
Let $F_A(X)=A\otimes X$ with right action given by the braiding. Under this equivalence the forgetful functor $\Phi:Z(\mathcal B)\to\mathcal B$ satisfies
$\Phi(X\boxtimes U_g)=F_A(X)\otimes_A U_g$.
In particular, free induction is its restriction to the factor $\mathcal C\boxtimes\one$.
The lattice and $D$ Hamiltonians have the same $L_0$ on these modules.
For the rest of this section $X_\delta$ denotes a coset, whereas $X_{\delta,\pi}$ will denote a simple module. Set
\[
\begin{gathered}
 K_w=M+2-w-w^{-1},\qquad C_w=(w-t)/\sqrt t,\\
 y_\delta=\rho-M^{-1}\delta+Q,\qquad
 X_\delta=-y_\delta=M^{-1}\delta-\rho+Q,\\
 H_\delta=\Stab_W(y_\delta)=\Stab_W(\delta).
\end{gathered}
\]
The centred momenta in $U_\delta$ lie in the coset represented by
$\delta/\sqrt M-\sqrt M\rho=C_e(\rho-M^{-1}\delta)$, since
$C_e=-\sqrt M$. Thus $y_\delta$ indexes the principal trace of $U_\delta$. For the right adjoint $I$ of $\Phi$, the summand of $I(\one)$ paired with $U_\delta$ is $U_{-\delta}|_D$ by Theorem~\ref{thm:actual-relative-centre}. The trace of this $D$-module uses $y_{-\delta}=X_\delta$. The ordinary theta functions of the two cosets agree.
Coordinate negation gives
$X_{-\delta}=-X_\delta$ as cosets because $2\rho\in Q$;
it transports the blocks of equal coordinates without transposing their partitions.

\subsubsection{Complete principal branching}

Every principal state has a charge-zero component given by the
ordinary Miura map. All other components have strictly positive
root charge and hence zero trace on each finite energy space.
The same argument works for several insertions, since a sum of
positive charges cannot vanish. The principal traces on $U_\delta$
are therefore sums of Miura Fock traces. At singular momenta the
Fock and Verma traces agree by polynomial continuation on each
grade, as in Section~\ref{detail:full-bulk}. Averaging over $W$
gives the invariant measure
\begin{equation}\label{cont:lb:lb:measure}
 \mu_{U_\delta}=\frac1{|W|}\sum_{g\in W}
                    [C_e(gy_\delta+Q)].
\end{equation}
In $gy_\delta+Q$ we use a representative of $y_\delta$. The bracket denotes the unit-weight comb of the indicated coset.
In the normalization of Lemma~\ref{cont:h4:lem:combs},
$\mu_f=|W|^{-1}\sum_{w,y}f_{w,y}[C_w(y+Q)]$, this is the array
\begin{equation}\label{cont:lb:lb:array}
 a^\delta_{w,y}=
 \begin{cases}
 |H_\delta|,& w=e,\ y\in Wy_\delta,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The factor $|H_\delta|$ counts the repetitions of an orbit coset in
the Weyl average. For $\pi\in\Irr H_\delta$, let
$X_{\delta,\pi}=\mathsf M_{(y_\delta,\pi)}$ be the simple of Theorem~\ref{cont:h4:thm:recognition} resolved by $\pi$ at the
fixed-state record $y_\delta$. The regular-character identity gives
\begin{equation}\label{cont:lb:lb:regular}
 \sum_{\pi\in\Irr H_\delta}(\dim\pi)m(X_{\delta,\pi})
       =a^\delta,
 \qquad
 \sum_\pi(\dim\pi)\chi_\pi(h)=|H_\delta|\delta_{h,e}.
\end{equation}

\begin{theorem}[Fully labelled lattice branching]
\label{cont:lb:lb:branch}\label{thm:weylsym}
For every $N\ge2$, $M\ge1$ and $\delta\in G$,
\begin{equation}\label{cont:lb:lb:branchformula}
 U_\delta|_D\cong
 \bigoplus_{\pi\in\Irr H_\delta}(\dim\pi)X_{\delta,\pi}.
\end{equation}
These are the simple modules of Theorem~\ref{cont:h4:thm:recognition} with their complete principal
normalization. The only identifications between lattice constituents
are $X_{\delta,\pi}\cong X_{u\delta,\pi^u}$ for $u\in W$, where $\pi^u(uhu^{-1})=\pi(h)$ for $h\in H_\delta$.
In particular $U_\delta|_D\cong U_{u\delta}|_D$.
\end{theorem}
\begin{proof}
The restriction is a finite semisimple $D$-module: there are finitely
many simple $D$-modules, and every copy of one contributes at its
fixed lowest energy, where the lattice space is finite dimensional.
Equations~\eqref{cont:lb:lb:measure}--\eqref{cont:lb:lb:regular} identify
its complete principal measure with that of the right side of
\eqref{cont:lb:lb:branchformula}. By \eqref{cont:lb:lb:regular} the array $a^\delta$ belongs to the resolved space of Section~\ref{detail:full-bulk}. The injectivity in Theorem~\ref{cont:h4:thm:recognition} therefore recovers every multiplicity from the irreducible-character expansion, even at momenta on several Weyl graphs. Weyl
conjugation transports the stabilizer representation and gives
exactly the equivalence of records. Thus distinct resolved
records give distinct simple modules.
\end{proof}

\begin{corollary}[The identity sector]\label{cor:identitysector}
The simples occurring in lattice modules are exactly the free labels
of $D_e$ and the untwisted resolved labels. Their multiplicities,
twists and dimensions are those of Theorem~\ref{cont:h4:thm:recognition} and the branching theorem above.
\end{corollary}

\begin{corollary}[The Weyl Gram matrix]\label{cont:lb:lb:Gram}
One has
\begin{equation}\label{cont:lb:lb:Gramformula}
 \dim\Hom_D(U_\delta,U_\gamma)=
 \begin{cases}
 |H_\delta|,&\gamma\in W\delta,\\
 0,&\gamma\notin W\delta.
 \end{cases}
\end{equation}
In particular $\dim\End_D(U_\delta)=|H_\delta|$.
\end{corollary}
\begin{proof}
Within an orbit the multiplicities are $\dim\pi$, and
$\sum_\pi(\dim\pi)^2=|H_\delta|$. Distinct orbits have disjoint
simple supports by the theorem.
\end{proof}

\paragraph*{Projection to charge zero.}
The branching argument used triangularity only on the principal
subalgebra. A stronger statement about the projection of the
whole diagonal algebra holds under the additional hypothesis
that the principal embedding is the uncharged Miura map.

\begin{lemma}[Charge-preserving Miura realization]\label{lem:chargezero}
If the embedded principal algebra is the uncharged Miura subalgebra,
then the projection $\pi_0$ to the Fock space of lattice momentum zero satisfies
$\pi_0(V_{N,k})=W^\Psi(\mathfrak{sl}_N)$.
\end{lemma}
\begin{proof}
The projection to the zero-charge Fock module $F^{(0)}$ is a
$W^\Psi$-module map and is the identity on the principal algebra.
The exact Hamiltonian reduction of the Wakimoto module reducing to $F^{(0)}$
shows that the composition factors of $F^{(0)}$ have parameters
$u\rho-tv\rho$, $u,v\in W$, at the irrational level
\cite{Arakawa07,AF}. If the simple diagonal summand
$L(\lambda,\lambda)$, $0\ne\lambda\in P^+\cap Q$, had nonzero
image, its parameter would satisfy
$w(1-t)(\lambda+\rho)=u\rho-tv\rho$ for some $w\in W$.
Since $t\notin\mathbb Q$ and these weights are rational, comparison
of rational parts gives $w(\lambda+\rho)=u\rho$, contrary to
$|\lambda+\rho|>|\rho|$. Thus every nonvacuum summand has zero
projection. This lemma retains its uncharged-marking hypothesis;
the preceding branching theorem does not require it.
\end{proof}

\subsection{The three-slot example}\label{extra:branching}
For $N=3$ the affine Weyl action identifies the $S_3$-orbits in $P/MQ$ with the weight-lattice points of the
closed level-$M$ alcove. Its three vertices have stabilizer $S_3$,
its $3(M-1)$ open-edge points have stabilizer $S_2$, and its
$(M-1)(M-2)/2$ interior points have trivial stabilizer. Thus the
multiplicities over a vertex are $1,1,2$, those over an edge are
$1,1$, and the restriction in the interior is simple.
Distinct orbits have disjoint constituents by
Theorem~\ref{cont:lb:lb:branch}. The number of distinct simple
modules visible in the lattice is therefore
\[
 9+6(M-1)+(M-1)(M-2)/2=(M+1)(M+8)/2.
\]
At $M=2$ the three vertices and three open-edge points account for
$15$ simple modules. Theorem~\ref{thm:zeta} gives $54$ in total.
The remaining $39$ are absent from lattice restrictions, but each
still induces a module over the lattice algebra. These induced
modules are part of the boundary calculation in
Section~\ref{paperVII:lattice-calibrations}. The individual
characters are given in Theorem~\ref{thm:fifty-four}.

\clearpage
\section{Lattice calculations and filtered Cartan products}\label{main:A7}
The embedding in Section~\ref{main:A2} and the trace argument in
Section~\ref{main:A5} require different information about products.
For the embedding we need fields whose restrictions agree on the
overlaps of the smaller root systems. For the traces we need to
know how much conformal weight is required to generate a given
coefficient of a product. We treat the lattice problem first.
The estimate in Section~\ref{app:dossier-0} takes place entirely
in the representation theory of the principal algebra.

\subsection{The diagonal commutant and a projection obstruction}
\label{extra:urod}
There is a natural place to look for the charged lattice.
The diagonal copy of $Q$ in $Q^M$ has the right quadratic form,
and taking the commutant of the transverse Heisenberg algebra
also gives the right Hamiltonian. The difficulty is to recover the
multiplication. At total momentum $-M\lambda$ there is a unique
ground state, and a generic Cartan projection annihilates
this state for nonzero dominant $\lambda\in Q$. We use the
principal grading and write $\Psi=t$.
\paragraph*{The Urod parent.}  Put $h=N$, $\mathfrak g=\mathfrak{sl}_h$, $\kappa_\pm+h=\Psi^{\pm1}$, so that $\frac1{\kappa_++h}+\frac1{\kappa_-+h}=M+2$.  This is the integral kernel parameter $n=M+2$ of Arakawa--Creutzig--Feigin \cite[Thm.~9.1]{ACF}, whose theorem gives the simple vertex algebra
\[
 \mathcal A^{M+2}[\mathfrak{sl}_h]=\bigoplus_{\lambda\in P^+\cap Q}T^{\kappa_+}_{\lambda,0}\otimes T^{\kappa_-}_{\lambda^*,0},\qquad\lambda^*=-w_0\lambda,
\]
with $\lambda$-summand of conformal weight $\frac{M+2}2|\lambda|^2+M(\lambda,\rho)=h_{\lambda,\lambda}+|\lambda|^2$.  It is built inductively by $\mathcal A^{n+1}=\operatorname{Com}(\mathcal W^{k'+1}(\mathfrak g),\mathcal A^n\otimes\mathcal U(\mathfrak g))$, where $k'$ denotes the level of the principal factor to which the level-one step is applied, and $\mathcal U(\mathfrak g)$ is the level-one Urod algebra, whose underlying vertex algebra is $\mathbb L_1(\mathfrak{sl}_h)=V_Q$ with Hamiltonian $L_0-\rho(0)$ \cite[Lemma~6.1]{ACF}.  From $n=2$ to $n=M+2$ there are $M$ Urod factors, living over $V_Q^{\otimes M}=V_{Q^M}$.  The $n=2$ term contributes exactly the excess $|\lambda|^2$.

\begin{lemma}\label{lem:urodlattice}
Let $\Delta Q=\{(\alpha,\dots,\alpha)\}\subset Q^M$ and let $\mathcal H_\perp$ be the Heisenberg vertex algebra of the orthogonal complement of $\Delta Q\otimes\C$ in $Q^M\otimes\C$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Delta Q$ is primitive in $Q^M$ and isometric to $\sqrt MQ$; the sum of the $M$ Urod Hamiltonians restricts on $V_{\Delta Q}$ to $L_0^{\rm lat}-(\sqrt M\rho)(0)$, the Hamiltonian of $U_{M,r}$.
\item $\operatorname{Com}(\mathcal H_\perp,V_{Q^M})=V_{\Delta Q}\cong U_{M,r}$.
\item For $\lambda\in Q$, in the sector of total momentum $-M\lambda$, the unique state of least Urod energy is $e^{(-\lambda,\dots,-\lambda)}$: writing a momentum as $(-\lambda+\delta_1,\dots,-\lambda+\delta_M)$ with $\sum\delta_i=0$, a state with oscillator degrees $n_j$ has energy $h_{\lambda,\lambda}+\frac12\sum_i|\delta_i|^2+\sum_jn_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $Q^M/\Delta Q\cong Q^{M-1}$ is torsion free, and $|(\alpha,\dots,\alpha)|^2=M|\alpha|^2$.  The background vector $(\rho,\dots,\rho)$ is diagonal and corresponds to $\sqrt M\rho$.  (2) A state commuting with $\mathcal H_\perp$ has momentum orthogonal to $\mathcal H_\perp$, hence in $Q^M\cap(\Delta Q\otimes\R)=\Delta Q$, and no transverse oscillators.  (3) The background term depends only on the total momentum, and $\frac12\sum|\mu_i|^2=\frac M2|\lambda|^2+\frac12\sum|\delta_i|^2$.
\end{proof}

\paragraph*{Convolution and the leading momentum.}
For $G=PGL_N$, the shifted chiral differential operators compose by addition of shifts
\cite[Theorems~7.1, 7.15 and Proposition~7.8]{Simon}. Equivariant Drinfeld--Sokolov reduction is convolution with the equivariant $W$-algebra \cite[Propositions~7.7, 7.12]{Simon}. Thus convolution with shift $-2$ cancels the $+2$ in the kernel parameter $n=M+2$. Inverse reduction reconstructs a cylinder \cite[Theorem~9.11]{ArakawaS}, and reduction commutes with tensoring by an integrable factor \cite[Theorem~1 and Proposition~4.2]{ACF}. The diagonal label $\lambda$ in this comparison singles out the ground momentum $(-\lambda,\ldots,-\lambda)$ of Lemma~\ref{lem:urodlattice}. Passing from this comparison of filtered terms to a unital vertex algebra homomorphism requires multiplicative lifts of the terms. We formulate that requirement below.

\begin{lemma}[Triangularity]\label{lem:ACFtriangular}
In the principal BRST construction of \cite{ACF}, for a vertex algebra $V$ with an action of $V^\kappa(\mathfrak g)$, $\mathfrak g$ simple, and an integrable $\widehat{\mathfrak g}$-module $L$, let $\varphi$ be the ACF automorphism chosen by weight as below of the BRST complex of $V\otimes L$ carrying the separated differential to the diagonal one \cite[\S2, Prop.~4.2]{ACF}.  Then $\varphi-1$ strictly raises the $L$-weight by elements of $Q_+\setminus0$.  For the composite $\Phi_M$ of the $M$ Urod steps use lexicographic order on weights, comparing the last factor adjoined first, with the root order in each factor. Then $\Phi_M-1$ strictly raises the weight in this order.
\end{lemma}

\begin{proof}
The principal BRST differential is $d=\int\bigl(\sum_{\alpha\in\Delta_+}J^{\alpha}c^\alpha+\sum_{\alpha\ \rm simple}c^\alpha\bigr)+(\text{ghost terms})$, with $J^\alpha$ the $e_\alpha$-current, $c^\alpha$ the corresponding ghost and $\Delta_+$ the set of positive roots.  The diagonal and separated differentials differ by $\int\sum_{\alpha\in\Delta_+}J^\alpha_L\,c^\alpha$, each term of $L$-weight $\alpha\in Q_+\setminus0$.  In \cite[(23)--(27)]{ACF} start with $A=\pi_2(x_0)$ and choose the cocycle lift $\widehat A$ by full $L$-weight. Indeed $d^\chi$ and the separated differential preserve that weight, and the first correction is forced by the positive-weight difference above. Inductively primitives for $d^\chi$ may be taken in the same positive weights by projection. In the eigenvector lift the inverse of $A_{(0)}-\lambda$ off its kernel is scalar on each $L$-weight. Thus lifting first $A$ and then a general eigenvector preserves its leading term and adds only strictly higher weights, also on extending to the full complex. The last nonidentity step in any term of the composite raises its newly adjoined factor, regardless of its effect on earlier factors.
\end{proof}

\begin{proposition}[Obstruction to the generic Cartan lift]\label{prop:genericlift}
Choose Cartan elements $h_j$, one for each Urod factor, and let $A=\sum_{j=1}^M h_j^{(j)}(0)$, with all $\alpha_i(h_j)$ linearly independent over $\Q$. If $\lambda\in P^+\cap Q$ is nonzero, projection to the kernel of $\widehat A=\Phi_M A\Phi_M^{-1}$ cannot lift a class with leading momentum $(-\lambda,\ldots,-\lambda)$.
\end{proposition}
\begin{proof}
The $A$-eigenvalue of that term is $-\sum_j\lambda(h_j)$, a nonzero rational linear combination of the chosen numbers. Applying the triangular inverse of Lemma~\ref{lem:ACFtriangular} to a purported kernel vector preserves its leading component. The resulting vector would belong to $\ker A$, whose component at this momentum is zero. Choosing a transverse Cartan with $\sum_jh_j=0$ kills the desired diagonal, but it also kills every positive diagonal shift $(\beta,\ldots,\beta)$, so it does not yield uniqueness. Nor does choosing a different eigenspace for each label give multiplicativity: a derivation adds eigenvalues in every nonzero product, while the self-dual adjoint has a nonzero vacuum pairing in the simple diagonal algebra.
\end{proof}

The filtered comparison identifies candidate diagonal terms, one for each $\lambda$ in \eqref{eq:V}, with specified leading ground in the $M$ lattice factors. A section would have to lift these terms compatibly with all products. In the following conditional statement the evaluation and its representation-ring factor are part of the assumed lift. The augmentation sends each finite-dimensional representation to its dimension.

\begin{proposition}[Conditional Urod transport]\label{thm:latticeembedding}
Suppose the filtered comparison admits a unital multiplicative section of these diagonal terms of $V_{N,k}$ that commutes with translation. Suppose its evaluation, followed by augmentation of the representation-ring factor and application of $\Phi_M^{-1}$, takes values in $V_{Q^M}$, commutes with every nonnegative transverse Heisenberg mode, and preserves the specified leading grounds. Suppose also that the transported stress vector extends to a lattice conformal vector with lattice translation and Hamiltonian $L_0^{\rm lat}-(\sqrt M\rho)(0)$. Then there is a conformal embedding $V_{N,k}\hookrightarrow V_{\sqrt MQ}$ taking the lowest vector of $L(\lambda,\lambda)$ to a vector with leading term $e^{-\sqrt M\lambda}$.
\end{proposition}
\begin{proof}
The evaluated map is a vertex algebra homomorphism because both the section and the augmented evaluation are multiplicative. Its image lies in the transverse commutant, which is exactly $V_{\Delta Q}$ by Lemma~\ref{lem:urodlattice}. It takes the vacuum to the vacuum, so simplicity gives injectivity. The asserted leading terms and conformal structure pass to the diagonal by the last two assumptions.
\end{proof}

Thus the commutant identifies the target of the embedding.
A multiplicative section would still be needed to obtain the
embedding this way. The construction of Theorem~\ref{thm:cutinduction}
instead specifies the fields on the simple roots and compares
their products on common cuts.

\begingroup
\Needspace{10\baselineskip}
\subsection{Local calculations for the marked lattice embeddings}\label{app:dossier-1}
Write the root system $A_{N-1}$ in $N$ coordinates, which we call
slots, and keep the mass $M=k-2$ fixed. The passage from $m$ slots
to $m+1$ separates the first $m$ coordinates from one transverse
direction. Grouping terms by transverse momentum gives a sequence
of components, or sheets. On many of these the smaller embeddings
already prescribe the fields. The main issue is the component
involving all $m$ old slots at once.

In three slots we can write down the stress tensor and the cubic
explicitly. The four-slot calculation illustrates how to use the
three-slot products as input. In general the two ways of removing
an end slot must agree where both are defined. This accounts for
the comparison of principal maps and the correction by screenings
in the last part of this subsection.
\begingroup
\let\mathscr\mathcal

\subsubsection{The three-slot split parent and its marked simple roots}\label{detail:uniform-lattice}
\label{ho2:sec:uniform-a2-lattice}
We first construct the principal fields and fix their restrictions
to both simple roots. The lifting and determinant arguments of
Theorem~\ref{thm:cutinduction} then give, for every integer $M\ge1$,
a conformal embedding
\[
                     V_{3,M+2}\ \subset\ V_{\sqrt M Q(A_2)}
\]
with the charged conformal structure. We give uniform formulas for
$M\ge3$ and check below that the same choice of coordinates works
at $M=2$. For $M=1$ the hook correction is included in the proof of Theorem~\ref{thm:cutinduction}.
By Corollary~\ref{cor:parabolic-ring} and its mass-two continuation, and by Theorem~\ref{thm:k3} at mass one, the Frobenius--Perron and
categorical dimensions of the lattice algebra are $P_{S_3}(t)$
and $P_{S_3}(t^{-1})$, respectively. The calculation of the fields
is independent of this dimension formula.

Put $q=\sqrt M\alpha _1$, $p=\sqrt M(\alpha _1+2\alpha _2)$.
They are orthogonal, of squared lengths $2M,6M$. The background
is $H=(q+p)/2$. Write $p_i=p(-i)$ and $e=e^p$. For a Heisenberg direction with background $v$ write $S_v$ for its shifted free-boson stress tensor. On the $q$ axis
use the stress $S=S_{q/2}+a\partial^2e^q$, $a=-4/9$, with modes $L_i$,
central charge $c_q=1-6M$. The rank-one Flohr embedding supplies the
fundamental Virasoro primary $j$ of weight $h=3M/4$ in its half-lattice
coset, normalized at the leading exponential $e^{-q/2}$.
Adjoining $(p-q)/2=\sqrt M\alpha_2$ to $\Z q\oplus\Z p$ gives the full lattice with index two. In its vertex algebra put $K=j\otimes e^{p/2}$. Use the ordinary
undeformed transverse stress $S_{p/2}$ and let $\lambda$ be the coefficient of $e$ in $K_{(-1)}K$. Set
\[
        T=S+S_{p/2}+b\partial^2 e,\qquad
        b=-\lambda\frac{32(M+3)}{81(M+4)} .
\]
The coefficient $\lambda$ is nonzero. The rank-one pairing needed here follows for all $M$ from \cite[Theorem~4.1(i),(ii) and its proof]{ERodd}, as explained in Proposition~\ref{prop:det-return}.
The half-lattice product of the odd diagonal space with itself lands in the
even diagonal, and its pairing is nondegenerate on the lowest $j$ summand.
The one-dimensional lowest-weight line therefore pairs nontrivially with
itself. Multiplying its intertwiner by the transverse Heisenberg
intertwiner preserves nonvanishing, including the coherent lattice
cocycle. This is the rank-one vacuum coefficient in Proposition~\ref{prop:det-return},
whose even lattice decoration applies also at odd mass. All simple and transverse charge characters
may be fixed by normalizing the ground of $K$ at $(p-q)/2$.

Here $W$ denotes the cubic field. Write $W=W_0+W_{1/2}+\lambda W_1$, with the subscripts giving the
transverse charge in units of $p$. Each coefficient in a column is the
coefficient of $L_{-u_1}\cdots L_{-u_d}p_{v_1}\cdots p_{v_l}$ on the ground
$1,K,e$, respectively. An absent index is the empty word.
\[
\begingroup\setlength{\arraycolsep}{1.9pt}\begin{array}{c|c|r|r|r}
u&v&W_0&W_{1/2}&W_1\\\hline
- &111&1&-2M(2M+3)&32(4M^3+13M^2-5M+4)/(9(M+4))\\
- &12&9M&-12M(2M+1)&64M(M+3)(3M-1)/(9(M+4))\\
- &3&18M^2&-32M^2&-128M^2(M+3)/(9(M+4))\\
1&11&0&-4(6M^2+M-4)&0\\
1&2&0&-8M(6M-5)&0\\
11&1&0&-8M(6M-1)&0\\
2&1&-36M&48M^2&128M(M-1)(2M-1)/(6M-1)\\
111&-&0&-16M(2M^2+9M-8)/(M+4)&0\\
12&-&0&32M(3M^2+4M-8)/(M+4)&0\\
3&-&-54M^2&-32M(M-8)/(M+4)&128M^2(M+3)/(3(M+4))
\end{array}\endgroup
\]
In particular the row $u=12$ means $L_{-1}L_{-2}$.

\paragraph*{Finite symbolic verification.}
All three displayed ground vectors have total shifted weight zero. Products
at transverse charge $3p/2$ start at $3M$ (the longitudinal fundamental
weighs $3M/4$) and those at $2p$ start at $6M$. At transverse charge $p$ the
first longitudinal nonvacuum diagonal summand in $j\times j$ has weight
$2M$. As $M\ge3$, none of these can enter any singular coefficient, whose
weight is at most five. In the three remaining sectors the entire check
thus uses the vacuum Virasoro module and the simple fundamental
$L(c_q,h)$, tensored with a single Heisenberg Fock. The only unknown
intertwiner constant is $\lambda$. Each charge-$p$ identity has this common
factor, so one can set it equal to one in the verification. The ordinary
multiplication and right multiplication by a vacuum descendant have their
standard respective normalizations.

For clarity, write the vacuum-channel expansion, with scalar one, as
$\mathcal I(j,z)j=z^{-2h}\sum_{s\ge0}v_sz^s$. Then $v_0=1$ and
$L_n v_s=(s-n+(n-1)h)v_{s-n}$ for $n>0$. The Gram pairing in the vacuum
PBW space of grade $s\le5$ determines these terms. Descendant products
are then computed by $\mathcal I(L_{-1}x,z)=\partial_z\mathcal I(x,z)$
and the residue of
\[
  i_{w,z}(w-z)^{1-n}L(w)\mathcal I(x,z)
    - i_{z,w}(w-z)^{1-n}\mathcal I(x,z)L(w) ,\qquad n\ge2 .
\]
For a primary in the first slot, commute negative modes in the second slot
using the primary commutator. In the Heisenberg factor use
$[p(m),p(n)]=6Mm\delta_{m,-n}$ and $p(0)e^{rp}=6Mr e^{rp}$.
At grade $s$ of the fundamental the complete dual PBW test is computed
by its contravariant Gram matrix. Its radical is exactly the kernel of
passage to the simple highest-weight module, including the primitive
grade-four relation. These formulas yield identities in $\mathbb Q(M)$.
The vacuum Gram denominators through weight five have possible zeroes
only at $c_q=0,-22/5$. The parameter denominators in the table and in the
principal OPE also have no integer zero for $M\ge3$.

The program \path{checks/nov28/uniform_parent/verify_uniform.py} in \cite{FlohrChecks} implements these
recurrences. At $c=2-24M$, $d=2M$,
$C=-243d^3(15d-8)$ and $\Lambda=T_{(-1)}T-3\partial^2T/10$, it gives the
Virasoro and primary products and
\[
\begin{split}
 W_{(5)}W&=81d^3(6d-1)(15d-8)\mathbf1,\quad W_{(4)}W=0,\quad
 W_{(3)}W=CT,\quad W_{(2)}W=C\partial T/2,\\
 W_{(1)}W&=C\bigl(16\Lambda/(22+5c)+3\partial^2T/20\bigr),\\
 W_{(0)}W&=C\bigl(8\partial\Lambda/(22+5c)+\partial^3T/30\bigr).
\end{split}
\]
Higher singular modes vanish by the ground bounds just proved. No
specialization to a numerical mass is used in these identities. Thus these
fields give a homomorphism from the principal $\mathcal W_3$, which is
injective at the irrational parameter.

\paragraph*{Restrictions to the two simple roots.}
The support is triangular for $Q_+$. The $q$-half of $K$ has precisely
the allowed charges $-q/2,q/2,3q/2$ by its energy. Every positive charge
in $L_{-i}$ on these states adds copies of $q$. Since
$(p-q)/2=\sqrt M\alpha_2$, the second axial projection of $W$ uses
only the first, normalized, exponential and its neutral $q$-Virasoro
descendants. The $W_0$ column of the table gives the substitution $S_{q/2}\mapsto S$ in the ordered Miura product along $q$. We call this the raw normalization. The deformation has nonzero strength $a$. The second axis has neutral stress and the first-order variation of the cubic
given by the projection of the $W_{1/2}$ column.
To check the complete normalization, substitute $A=(q+p)/2$,
$B=(3q-p)/2$ for the original oscillator currents. On the second-axis
ground use $q_0/(2M)=-1/2$, and replace $L_{-i}$ by the neutral
$q$-Virasoro action. The script \texttt{check\_faces.py} compares the two
cubic polynomials coefficient by coefficient over $\mathbb Q(M)$. It gives
the prescribed neutral Miura cubic and exactly the normalized nonzero
reversed tangent. The conjugation $\exp(2E)$ computed on
p.~\pageref{par:marked-raw-base} below identifies that normalized axis with
a raw rank-one deformation of nonzero strength. Its exponent is a
weight-one zero mode raising charge height, hence a locally nilpotent
grade-preserving derivation. This comparison uses only the coefficient table and applies before the extra mass-two channel is checked. The conjugating positive-axis zero
mode acts trivially on the other axis after projecting away charges off
that axis. Both restrictions therefore have the rank-one form required by Proposition~\ref{prop:det-return}.

Apply the lift through the finite charge layers on p.~\pageref{par:lift-all}. The vanishing in \eqref{eq:lift-vanishing}
lifts each fundamental from its negative leading charge; no higher rational
lattice charge has an exceptional nonrational screening displacement.
The two verified raw projections give the two physical nonzero rank-one
vacuum coefficients. The paired Schur--Weyl and even-decoration
argument of Proposition~\ref{prop:det-return} supplies the opposite-fundamental vacuum
return. The comparison of the two marked algebra maps in Section~\ref{sec:det-descent} now identifies the generated algebra in $V_{\sqrt M Q}$ with the simple diagonal extension.
Finally the orthogonal charges $q,p$ of the stress sum to $2H$.
For $F=ae^q+be^p$ the vacuum functional $\ell_H e^{-2F_{(-1)}}$
of Section~\ref{sec:cut-conditions} takes the value $4ab$ times the
nonzero lattice cocycle on $(q,p)$, by the quadratic term of the exponential. The categorical and Frobenius--Perron indices are those of Corollary~\ref{cor:parabolic-ring}.

\paragraph*{The additional channel at mass two.}
At $M=2$ the same cubic still works in the orthogonal parabolic
coordinates. To see this directly, we need only examine one more
longitudinal output, the rank-one diagonal summand $X_2$ of label twice the fundamental weight, at transverse charge $p$. Its relative
bottom is $2M=4$.
Its leading physical exponent is $p-q=2\sqrt M\alpha_2$.
Any discrepancy on that simple maps injectively to its leading Fock.
Triangularity reads this coefficient entirely on the second simple axis,
already identified above with the transported raw
parabolic deformation (higher multiples have shifted bottom above
weight three). The displayed $W_3$ identities use only binary products
of $T,W$ and their derivatives. In particular expanding
$\partial(T_{(-1)}T)$ by the translation rule leaves binary inputs of
weights two and three, so no additional intermediate channel can
return to the tested vacuum output.
This proves the same orthogonal parent construction at $M=2$,
as used in the four-slot small-mass check.

\paragraph*{A common normalization for the induction.}\label{par:marked-raw-base}
We now put the two simple roots in the coordinates used to
compare overlapping cuts. The calculation at mass two allows us
to do this uniformly for $M\ge2$.
By a lattice character rescale the second simple-root amplitude $u=-4/9$ to one. Write $x=K_1$ for the resulting normalized $K$ and $x^2=K_2$ for its ground product, with the vacuum coefficient absorbed in $K_2$. In these units
the split stress has coefficient $b/u^2=-2(M+3)/(M+4)$ on $x^2$
(where $b$ is first divided by the ground scalar $\lambda$).
With $T_0=S+S_{p/2}$, the zero mode $E=(p(-1)x)_{(0)}/(3M)$ obeys
$E T_0=\partial^2x/2$, $Ex=x^2$, $Ex^2=0$.
Thus $\exp(2E)$ puts the stress tensor in the form $T_0+\partial^2 V(x)$ with
\[
                   V(x)=x-\frac{M+2}{M+4}x^2.
\]
The current has positive second-root coordinate, so the first root
face remains the defining rank-one Miura replacement.
For the second face write $B=\sqrt M\alpha_2$,
$P=\sqrt M(2,-1,-1)$, $S_B=B_1^2/(4M)+B_2/2$, and use $B_s=B(-s)$,
$P_s=P(-s)$. After normalizing the cubic by its neutral $P_1^3$
coefficient, its zero-charge and first positive second-axis parts are
\[
\begin{split}
 P_1^3+9M P_1P_2+18M^2P_3-36M P_1 S_B-54M^2\partial S_B,\\
 -36M P_1\partial^2e^B-54M^2\partial^3e^B .
\end{split}
\]
The second line has the following oscillator coefficients on $e^B$:
\[
 \begin{array}{c|rrrrr} \text{monomial}&B_1^2P_1&B_2P_1&B_1^3&B_1B_2&B_3\\ \hline
 \text{coefficient}&-36M&-36M&-54M^2&-162M^2&-108M^2\end{array}
\]
All other coefficients vanish. These equalities follow by applying
$1+2E+2E^2$ to the displayed split cubic on its first three exterior
sheets. In particular the entire second face is the literal substitution
$S_B\mapsto S_B+\partial^2e^B$ in the ordinary ordered spectator Miura
cubic. The higher axial charges $rB$, $r\ge2$, have bottom
$Mr(r-1)\ge2M>3$. The first independent root character adjusts its
amplitude to the same raw rank-one convention. The exact calculation
from the split coefficient table is reproduced by
\path{checks/nov28/certificates/principal_a5/base_raw.py}; all expressions
are regular for every integer $M\ge2$.

\paragraph*{Four explicit pairs of parabolics.}\label{par:a2-replay}
For $M=2,3,4,5$, the principal, fundamental, and parabolic identities
also admit exact checks on individual lattice coefficients. In the
diagram-symmetric gauge use $T,W$ from the coefficient tables in \cite{FlohrChecks}. The lattice
exponential product and Wick contraction check $TT,TW,WW$ in every
output charge; modes above $M+3,M+4,M+5$, respectively, vanish because
the output weight is bounded below by $-M$.

For the fundamental of label $\omega_1$ with leading coefficient one impose the highest-weight equations
and the primitive relations in grades one and four. These are the
first BGG generators for $(\omega_1,\omega_1)$: the simple coroot
pairings with $\omega_1+\rho$ are $2,1$, whose squares are $4,1$.
The null vectors vanish in every output charge. On the highest vector,
the physical modes $L_1,L_2$ vanish and $W_0$ has the prescribed eigenvalue. The Virasoro
commutators give every positive $L_n$, and $[L_n,W_0]=2nW_n$ gives
every positive cubic mode. Diagram reversal fixes $T$, negates $W$,
and yields the dual fundamental. Their decorated opposite products
have the following nonzero vacuum coefficients in the archived gauge:
\[
\begin{array}{c|r}
 k&\text{vacuum coefficient}\\\hline
 4&9568/81\\
 5&-123328/45\\
 6&453832/7\\
 7&-45788383936/29403
\end{array}
\]
At mass two, the six-dimensional highest-vector space leaves one
normalized solution after the two primitive null relations. The split
stress parameters are $a=-4/9$, $b=14080/6561$. The currents
$-2p(-1)e^q/27$ and $(b/2)q(-1)e^p$ fix the initial stress gauge.
At charges in simple-root coordinates $(1,1),(2,1),(2,2)$, shifted-weight-one currents solve
linear systems of ranks $5,1,1$ on $10,2,2$ columns. The finite
exponentials and fundamental vector are recorded in
\path{checks/dec04/certificates/parabolic_a2}; substitution into all four
fields gives zero remainders.

For each mass, apply the five positive weight-one zero-mode
exponentials in \path{checks/dec04/certificates/parabolic_a2} of \cite{FlohrChecks} to $T,W$ and both fundamentals.
Expand each charge in the longitudinal rank-one primary, its Virasoro
descendants, and the transverse oscillators. Exact rational row
reduction gives zero residue for all four vectors. On a charge
$(x,y)$, the diagram sign is
$(-1)^{l+M(2x-y)(2y-x)}$, where $l$ counts oscillators in the reversed
direction. Exchanging $x,y$ with this sign negates every cubic
coefficient. Hence reversing the realization obtained by first separating the $q$ axis gives the
second parent for the same pair of fundamentals, on every coset.

The neutral product contains the adjoint: its Cartan channel has a
nonzero leading exponential, and its vacuum channel is displayed
above. The supported descent in Section~\ref{sec:det-descent}
identifies the marked diagonal algebra by the product comparison
on p.~\pageref{par:rectangle-descent}. These paired products also give the
grading characters in Section~\ref{detail:paired-fundamental-grading}.
The local count and boundary rank at mass two follow from
Corollary~\ref{thm:N3local} and the mass-two continuation of Theorem~\ref{thm:two-parabolic-gram}.

\subsubsection{A four-slot lattice extension}\label{detail:rank-four-lattice}
\label{ho2:sec:four-lattice}
Use the preceding realization on the first three coordinates.
The new transverse direction separates out the products that
still have to be checked. We compute them through weight seven,
keeping track of the extra channels at $M=2,3$. Together with
the lifts and the determinant calculation of
Theorem~\ref{thm:cutinduction}, this gives the conformal inclusion
$V_{4,M+2}\subset V_{\sqrt M Q(A_3)}$ for $M\ge2$.
Let $q=\sqrt M(0,1,-1,0)$, $r=\sqrt M(2,-1,-1,0)$,
$p=\sqrt M(1,1,1,-3)$. Here $r$ is a vector. These three vectors are orthogonal with squared lengths
$2M,6M,12M$. The three-slot background is $(q+r)/2$ and the new
background adds $p/2$. Normalize the three-slot cubic $P$ by the
neutral $W_0$ column in the preceding rank-two construction with
$r$ in place of its transverse $p$ and with $q$ as just specified.
Write $S$ for the three-slot stress.

\paragraph*{Physical lattice intertwiners.}
The four-slot root lattice is an index-three extension of the three-slot
root lattice orthogonally summed with $\mathbb Zp$. On the transverse
sheets $i=0,1,2,3$ in units $p/3$, take longitudinal modules of the
simple-current extension of $V_{3,M+2}$ with longitudinal lattice cosets labelled, in units of $\sqrt M$, by
$0,[-\omega_2],[-\omega_1],0$. Each has its actual lattice action by
the lifting and product comparison of Section~\ref{sec:det-descent}. Their lowest
three-slot principal summands have dominant labels $0,\omega_2,
\omega_1,0$ respectively (identical labels on both principal axes).
The longitudinal weights on sheets one and two are $4M/3$.
The transverse shifted weight $6M((i/3)^2-i/3)$ cancels them.
Normalize their ground vectors $K_i$ so $K_0=1$, $K_2=(K_1)_{(-1)}K_1$
and $K_3=(K_1)_{(-1)}K_2$. Here $K_1$ has coefficient one at its
leading exponential. Both products are nonzero. The first is
the rank-one vacuum coefficient on the root $q$, since
$2\omega_2-\omega_1=\alpha_2$, and the second is the
three-slot opposite-fundamental pairing, with nonzero transverse lattice
constants. Thus $K_3$ is a nonzero multiple of $e^p$.
These normalizations absorb all three-point scalars.

For clarity the required intertwining operators at low weights can be
determined without knowing any high oscillator coefficients of the
three-slot fundamental. On a vacuum sheet, use ordinary neutral
three-slot Miura modes on the Fock space of the other leading exponent;
skew symmetry gives the reverse products. At $1+1=2$, projection to the
target leading exponent can use only the relative charge $\alpha_2$,
hence only the $q$ axis. On its raw parabolic this is the rank-one
fundamental times its perpendicular exponential. In $q,r$ coordinates
the input charges are $(-1/2,-1/6)$ and the output is $(0,-1/3)$.
The entire projected multiplication is therefore the rank-one
Virasoro fundamental's vacuum-channel intertwiner times the ordinary
$r$-Heisenberg product. Neutral $q$-Virasoro PBW representatives of
input descendants can be read in the Fock at $-q/2$; in the output
their vacuum descendants are read in the charge-zero $q$-Fock.
The bottom normalization makes the channel scalar one.
This prescription computes the individual three-slot intertwiner even
when a second diagonal channel has low weight. In fact the neutral
parabolic Miura embedding puts the two input simples in
$L(c_q,3M/4)\otimes F_{-r/6}$. Taking the vacuum component of the
rank-one intertwiner, tensored with its perpendicular exponential
intertwiner, gives a genuine principal intertwiner into the neutral
Fock at $-\sqrt M\omega_1$. Its coefficient image is a quotient of
the semisimple completely degenerate fusion product. The Fock calculation on p.~\pageref{par:lift-all} allows only $X_{\omega_1}$ as an embedded
completely degenerate simple at that charge. The normalized ground
output is nonzero by construction, so uniqueness of this
multiplicity-one three-point channel identifies it with the desired
actual coefficient. No composition factor of a second channel is
silently discarded by a leading-Fock projection.
At $1+2=3$ the longitudinal pairing is the contragredient
three-point operator $X_{\omega_2}\times X_{\omega_1}\to\mathcal W_3$.
For $a,b,v$ in those modules, respectively, its matrix entry is given by
invariance and skew symmetry as
\[
 (I(a,z)b,v)
 =\big(b,\, e^{z^{-1}L_{-1}}
  Y(v,-z^{-1})\,e^{zL_1}(-z^{-2})^{L_0}a\big).
\]
Divide by the common phase of the ground. PBW contragredience uses
$L_n^*=L_{-n}$ and $P_n^*=-P_{-n}$ in physical-mode notation.
The $p$-Heisenberg intertwiner is tensored with each of the above
longitudinal operations.

For $M\ge4$ no other physical channel affects output weight at most seven. Indeed
the next diagonal summand on a nonzero fundamental sheet has relative
weight $2M$ (the smallest new labels are $2\omega_1,2\omega_2$), and
the first nonvacuum root-lattice diagonal has weight $3M$ (label
$\omega_1+\omega_2$). This follows immediately by listing the smallest
dominant pairs in each of the three root-lattice cosets of $A_2$ and
using $h_\lambda=M(\|\lambda\|^2/2+(\rho,\lambda))$.
The minimum at transverse charge $4p/3$ is $4M$ including its
longitudinal ground, and later sheets are higher. Thus for $M\ge4$
every operation required below lands entirely in the listed copies
of the simple principal modules. Projection to their negative
leading Focks is injective. The leading-Fock computations therefore
test identities in the actual lattice.

\paragraph*{The stress tensor and the cubic.}
Write $p_j=p(-j)$. Set $T=S+S_{p/2}+b\partial^2K_3$, where
\[
                 b=-\frac{27(M+2)(M+4)^2}{16M^3}.
\]
The cubic $W$ is given by the rational table in
\path{checks/dec04/certificates/principal_a3/uniform_coefficients.json}. An entry $(i,w,u)$
means apply the three-slot physical modes $G^{(s)}_{-d}$ in their listed
order $(s,d)\in w$ and the $p$ creation modes $p_j$ for $j\in u$ to
$K_i$, with $G^{(2)}=S$, $G^{(3)}=P$. Its neutral sheet is
\[
 W_0=-2P+p_1^3+18M p_1p_2+72M^2p_3-36M p_1 S-108M^2\partial S.
\]
Its neutral lattice projection is the four-slot primary Miura cubic.
For example its leading polynomial is $-72\sum_{a=1}^4 x_a^3$,
with the four traceless coordinate currents in the units of $q,r,p$.
The $p$-mixed corrections are determined by $L_1,L_2$ primarity
(or by multiplying the ordered Miura factors).
The stress has central charge $3-60M$.

Use $U=W_{(1)}W$ as the fourth generator. In the neutral Miura algebra
the highest fourth-degree part of this product has a nonzero multiple
of $\sum_a x_a^4$ modulo $(\sum_a x_a^2)^2$, by a single Wick
contraction. These two polynomials are independent for four traceless
coordinates. Thus together with $T,W$, this is a triangular strong
generating set for the simple irrational principal $\mathcal W_4$.
For every pair among $T,W,U$ compute its complete singular part in the
neutral sheet and express it in the PBW states of these three strong
generators; their freeness gives uniqueness. In the full four-sheet
parent compare its physical product with that same expression applied
to the full generators. The tests cover the six unordered pairs and
all output weights below the sum of their input weights. Skew symmetry
gives the reversed products. There are no singular weights above seven
or below zero by the preceding bounds. The resulting identities of
the given generators present a homomorphism out of the freely
generated principal algebra, which is simple.

The calculation uses exact rational functions over $\mathbb Q(M)$.
In symbolic mode (see the instructions in \cite{FlohrChecks}), \texttt{verify\_all.py} computes the three longitudinal
blocks above and tensors them with $[p(i),p(j)]=12Mi\delta_{i,-j}$.
It verifies every singular identity against the neutral PBW expression.
The only possible parameter poles in the final field table come from
$M$, $6M-1$, $12M-1$ and $15M-4$, all nonzero for $M\ge4$.
Intermediate choices of PBW pivots introduce no exceptional integral
mass. Indeed all simple-module characters at the irrational parameter
are fixed by the completely degenerate character formula, the negative
Fock principal embeddings have the same rank at each grade, and the
Shapovalov pairing on their simple quotients is perfect. A nonzero
full-rank minor at any chosen integral mass computes the same rational
operator locally there. The rank-one Virasoro vacuum contractions are
also regular there by its irrational Kac determinant. Consequently
the rational identities give the identities at every mass in the stated range.

\paragraph*{Extra channels at masses three and two.}
At $M=3$ only the additional longitudinal $X_{2\omega_2}$ on sheet two
can occur through weight seven, starting at six. Its leading physical
lattice charge is $2\beta$, $\beta=\sqrt M\alpha_3$. Projection
of a discrepancy there uses only the simple $\beta$ axis, which the
calculation below identifies with an exact rank-one parabolic. The
leading-Fock map on this simple is injective. The quartic has weight four,
and a proper subword in a nontrivial PBW product of weight at most seven
has weight at most five. Thus the high summand is never used in an
intermediate expression in this case.

At $M=2$, the possible additional longitudinal summands are
$X_{2\omega_2}$ on sheet two (bottom four) and
$X_{\omega_1+\omega_2}$ on sheet three (bottom six), by the same
dominant-weight enumeration. The first is read at leading charge
$2\beta$, the second at $q+3\beta$. A high sheet-two intermediate
cannot enter the low sheet-three vacuum expression, since
$L(2\omega_2)\otimes L(\omega_2)$ contains no trivial
finite-dimensional module. Products with the vacuum sheet
preserve the longitudinal simple type. On sheet one, every product is
of the vacuum with the fundamental: it has no higher simple
type. It follows that the low-sheet calculations above apply unchanged.
To see the extra summands, take the physical face with charges
$sq+i\beta$, $0\le s\le1$, $0\le i\le3$. All intermediate
charges contributing to each of the two new leading Focks lie in this
rectangle by triangularity. On this face the longitudinal principal
fields are the raw $q$-rank-one Miura embedding with the $r$ spectator.
The restrictions of $K_1$ and $K_2$ are respectively the raw
rank-one fundamental on $q$ with spectator exponent $-r/6+p/3$,
and the vacuum on $q$ with spectator exponent $-r/3+2p/3$.
Normalize the latter by the product of the former, as above.
The higher sheet-three $K_3$ has no term on the face. The formula for
the stress and cubic therefore becomes an explicit physical lattice
field on this rectangle. The verification program \texttt{low\_face.py} computes
the $q$-fundamental modulo increments $s>1$ by its two positive
Virasoro modes and its unique grade-four null, then evaluates all
charged Wick products of charges $sq+i\beta$ and $s'q+i'\beta$ with cocycle $(-1)^{M i s'}$.
This tests the intermediate quartic, including its high
sheet-two component. It gives the required identities at the two
additional leading Focks, hence on each of the two simple channels.
In both the uniform and the face calculation, the final self-product
$U_{(0)}U$ also follows from the verified positive-index self-products
by the usual skew-symmetry formula.

\paragraph*{The three physical axes and the diagonal algebra.}
Projecting away the last root leaves precisely the preceding three-slot
principal embedding under ordinary parabolic Miura, because only $T_0,W_0$
survive, where $T_0=S+S_{p/2}$ is the stress on sheet zero. The first two axes have the prescribed rank-one restrictions by the three-slot calculation. The remaining axis
is $\beta=\sqrt M\alpha_3=-q/2-r/6+p/3$. Put
$Z=\sqrt M(1,1,-1,-1)=q+r/3+p/3$, perpendicular to $\beta$.
At the raw $\beta$-parabolic, changing its axial Virasoro stress by
$u\partial^2e^\beta$ varies the four-slot cubic to first order by
$u(108M Z_{-1}\partial^2e^\beta+216M^2\partial^3e^\beta)$:
the leading $Z\beta^2$ term in $-72\sum x_a^3$ fixes the first coefficient
and cubic primarity fixes the second. For $v=Z_{-1}e^\beta$ one has
$v_{(0)}T_0=4M\partial^2e^\beta$. Conjugation by
$\exp(-u v_{(0)}/(4M))$ restores the neutral stress on that axis.
The script \texttt{check\_alpha.py} directly expands the full
$\beta$ coefficient in the three Heisenberg coordinates; it is exactly
this gauged variation with nonzero parameter
$u=-3(M+4)/(4M)$. Higher multiples of $\beta$ have bottom
$Mn(n-1)>3$ for $n\ge2$. Since the stress tensor and the cubic
generate the principal algebra, agreement on these two fields
identifies the restrictions to the axis.
All positive charges of the construction are triangular: the lowest
charges on the four sheets, $0,\beta,\sqrt M(\alpha_2+2\alpha_3),p$,
belong to $\sqrt M Q_+$, and longitudinal corrections add nonnegative root charges.
The three axial vacuum coefficients are nonzero. Triangular
lifting and the determinant argument in
Theorem~\ref{thm:cutinduction} now give the diagonal inclusion.

The categorical consequences now follow from the uniform extension
results. After regularity, Corollary~\ref{cor:H2fromH1} makes the
lattice extension a connected \'etale algebra and identifies its local
modules with the charged lattice cosets. Its categorical dimension
is nonzero by the argument on p.~\pageref{par:etale-nonzero}.
The products just computed also enter the description of
root-torus condensations at square mass in
Section~\ref{detail:square-higher}.

\subsubsection{The terminal Levi reduction when adding a slot}\label{detail:terminal-levi}
We return to arbitrary size. For this calculation let
$D_m=V_{m,M+2}$ be the algebra on the first $m$ slots, realized
in its charged lattice. Assume that its fundamental products
satisfy the determinant criterion of Proposition~\ref{prop:det-return}. With
$p=\sqrt M(1,\ldots,1,-m)$ and $H_s=\sqrt M\rho_s$ for the Weyl vector $\rho_s$ in $s$ slots, we have $H_{m+1}=H_m+p/2$ and the ambient root
lattice is an index-$m$ gluing of the old root lattice and $\mathbb Zp$.
On sheet $i$, $0\le i\le m$, the charge-$ip/m$ Fock is paired with
the $D_m$-current whose lowest principal simple is
$X_{\omega_{m-i}}$. Its weight
$M(m+1)i(m-i)/(2m)$ cancels the transverse ground weight. Write $K_i$
for a normalized decorated ground. At the next transverse sheet the
energy has grown to $(m+1)M$, and it increases thereafter. The
first possible higher longitudinal simple at a fixed sheet has relative
weight at least $2M$: the minuscule representative $\omega$ is minimal
in the dominance order on its coset, so for $\lambda\ne\omega$ one has
$(\rho,\lambda-\omega)\ge1$, and the positive squared-norm difference
is an even integer. In the vacuum coset the first new simple is the
adjoint of bottom $mM$.
Consequently, if $2M>2m+1$, the singular generator OPEs of a trial
principal algebra of weights $2,\ldots,m+1$ only see the indicated
fundamental summands on sheets zero through $m$.

All their three-point operations, including descendants, admit uniform
ordinary free-boson calculations. For $0<i,j$ and $c=i+j\le m$ the
two lowest longitudinal negative momenta are $-\sqrt M\omega_{m-i}$
and $-\sqrt M\omega_{m-j}$, and the target is
$-\sqrt M\omega_{m-c}$. On the Levi consisting of the last $c$ slots
these weights restrict to opposite fundamental weights; the target
has zero Levi weight. Spectator momenta add. The ordinary parabolic
Miura embedding identifies the two input simples with submodules of
these Levi fundamental modules tensored with their free spectators.
Take their contragredient vacuum-channel intertwiner in size $c$,
tensor the spectator Heisenberg vertex operators, and restrict to the
principal $\mathcal W_m$. This is a genuine nonzero principal
intertwiner into the target negative Fock. Its coefficient image is a
quotient of completely degenerate semisimple fusion. The charge calculation on p.~\pageref{par:lift-all} allows only $X_{\omega_{m-c}}$ as an embedded
and its lowest vector occurs with nonzero coefficient. Pieri
multiplicity one on both axes determines the normalized channel.
For $c=m$ this is the intrinsic longitudinal contragredient block
with no spectators.

For the actual lattice, nonvanishing of each such channel follows by
cutting the exterior $(i+j)$-column into exterior columns of lengths
$i,j$ in the nondegenerate matched branching forms of the determinant
criterion. Combined with the ground nonvanishing of the just-constructed
normalized intertwiner, this gives $K_i{}_{(-1)}K_j\ne0$ at ground
weight zero. The decorated current sum on nonnegative sheets has no
negative weights, so its weight-zero product is ordinary commutative
associative. Taking $K_i=(K_1)_{(-1)}^i\mathbf1$ therefore simultaneously
sets all ground coefficients to one, including $K_m\in\mathbb C^* e^p$.

There is a second free-field shortcut for each Levi two-point
calculation. Let the momentum of its first negative Fock be $u$ and
the Levi background $H_c$. Realize the second input's PBW word on the
ground of the Fock at $2H_c-u$. The highest character of
this ground is the required dual highest character. Apply the ordinary
Heisenberg Fock intertwiner to the two words and pair its output at
$2H_c$ with the neutral vacuum principal submodule at zero. The
standard contragredient pairing is diagonal on oscillators:
an oscillator $a(-d)$ with $(a,a)=b$ and multiplicity $s$ contributes
$(-db)^s s!$. This supplies a functional on the entire Levi vacuum
module at the output grade. Inverting its simple Shapovalov Gram
matrix recovers the vacuum-channel coefficient. Indeed, by VOA
contragredience the three-point value against that vacuum is determined
by the invariant pairing of the first simple module with the second
PBW lift. The dual (opposed) Fock is its true Heisenberg
contragredient; a change of PBW representative in the maximal
submodule whose simple pairing is zero pairs trivially with all
first-module states and all vacuum insertions. This proves the
formula independently of any ambient realization of the second
opposed Fock as a submodule. It computes every required $i,j$
channel using ordinary neutral Miura fields with oscillator grades
bounded solely by the slot number.

In the terminal orthogonal coordinates
$B_v=\sqrt M(v-1,-1,\ldots,-1)$ on the last $v$ slots,
$2\le v\le m$, the coefficient of $B_v$ in
$-\sqrt M\omega_{m-i}$ is zero for $v\le i$ and $-i/[v(v-1)]$
otherwise. Each $B_v$ has norm $Mv(v-1)$ squared and background
coefficient $1/2$. On the determinant sheet $i=m$, the size-$m$ vacuum
tensored with the transverse Fock has only six independent weight
three states when $m\ge3$; the stress correction supplies one more
unknown. These formulas specify the finite coefficient spaces for the
size-raising step. The compatible two-cut construction in
Section~\ref{detail:terminal-two-cut-gluing}, assembled in
Theorem~\ref{thm:cutinduction}, supplies simultaneous existence in
every size.

\paragraph{Reduction to the Virasoro and cubic products}
Put $N=m+1\ge3$. Let $G^2=T$, $G^3=W$ in the neutral principal $\mathcal W_N$ and put
$G^s=W_{(1)}G^{s-1}$, $4\le s\le N$ (nonzero changes in generator
scales are harmless). The single contraction of the highest Miura
polynomials gives a nonzero primitive term in weight $s$ modulo lower
symmetric invariants. Thus this is a triangular strong generating set.
Diagram reversal has eigenvalue $(-1)^s$ on $G^s$.
Suppose candidate fields in another vertex algebra have the same
Virasoro and cubic rows, i.e. all singular products $G^2_{(m)}G^s$ and
$G^3_{(m)}G^s$ agree with the corresponding normally ordered neutral
PBW expressions in the candidates. Assume the corresponding recursive
definitions of $G^s$ in the candidates. Then all singular generator
OPEs agree.

For the induction on products we use a new filtration. Give $G^s$ cost $s-2$, derivatives cost zero in addition to the cost
of their argument, and normally ordered products additive cost.
For the pair $G^a,G^b$ with $e=(a-2)+(b-2)$, a singular product has weight
at most $a+b-1$. Every PBW term with at least two generator factors
has cost at most $a+b-5<e$. The lone possible generator of index
$a+b-1$ has the wrong diagram parity. Consequently every term of
cost precisely $e$ is a derivative of the single generator
$G^{a+b-2}$, if that generator exists. This property is asserted
in the known source OPE. It need not be assumed for an unverified
candidate pair.

Induct on total cost $e$ and then on the smaller index
$a=\min(a,b)$. The $a=2,3$ cases are the hypotheses, and
skew symmetry gives the reversed products. For $a\ge4$, the
mode commutator gives the exact operator identity
\[
 (W_{(1)}G^{a-1})_{(m)}
 =[W_{(1)},G^{a-1}_{(m)}]-[W_{(0)},G^{a-1}_{(m+1)}]\qquad(m\ge0).
\]
Apply this to $G^b$. The inner mode products involving $G^{a-1}$ and
$G^b$ have smaller cost, and those involving $W$ and $G^b$ have been
checked directly. In the subsequent operation of $W$ on a highest-cost
term it meets at most a derivative of $G^{a+b-3}$, a checked cubic
row. In the operation of $G^{a-1}$ on the highest-cost term of a cubic
row it meets at most a derivative of $G^{b+1}$; the pair
$(a-1,b+1)$ has the same total cost and a strictly smaller first index.
If the indicated index exceeds $N$, that highest-cost term is absent.
All other outer operations have cost strictly smaller than $e$,
so their action on normally ordered words is already known. To see
the latter assertion, extend the lower-cost generator identities to
words by the ordinary Wick and iterate formulas. A contraction at
its maximal cost replaces two generator factors by a single
generator or its derivative; contractions producing a nonlinear term
strictly decrease the total cost. Thus induction in the lexicographic
pair (cost, number of factors), with sesquilinearity for derivatives,
justifies each use of the formulas. This includes products of
cost-zero Virasoro words. The four terms on the right therefore
agree, and this proves the reduction to the two specified rows. The argument applies to
all finite slot counts and requires no formal $\mathcal W_\infty$
universality assertion.

\paragraph{Eliminating the simple poles for generators of weight at least five}
One can further omit the simple pole of $W$ with $G^s$ for each $s\ge5$.
We prove this additional reduction, including the coefficient of the lone
possible primitive term. For $x,y\ge3$ with $x+y-2\le N$, write
$c_{x,y}$ for the coefficient of $G^{x+y-2}$ in $G^x_{(1)}G^y$.
In the highest polynomial component modulo products of lower invariants,
$G^r$ is a nonzero scalar $K_r$ times $p_r$ with $p_r=\sum_i X_i^r$ on $\sum X_i=0$.
One contraction gives $xyK_xK_y/K_{x+y-2}$ up to the common metric
factor, and $c_{3,y}=1$ by definition. A decomposable invariant makes no
primitive contribution since differentiation can remove at most one of
its nonconstant factors. Taking the ratio gives
\[
 c_{x,y}=\frac{x!y!}{6(x+y-3)!}.
\]
The coefficient $d_{x,y}$ of $\partial G^{x+y-2}$ in $G^x_{(0)}G^y$
is $(x-1)c_{x,y}/(x+y-2)$. Indeed $L_1$ applied to that product gives
$2(x-1)G^x_{(1)}G^y$ modulo smaller cost. $L_1G^x$ and $L_1G^y$
have strictly smaller cost by weight and diagram parity. This also
shows that the stated calculation works with the recursive generators,
which need not be Virasoro primaries.

Fix $d=s+3\ge8$, $s\le N$, and assume all products on lower diagonals $x+y<d$
are known. First recover all positive products on the diagonal $a+b=d$
from positive cubic products there, using the above commutator and
induction on $a$ for $3\le a\le d-3$. In that commutator for $m\ge1$,
$W_{(0)}$ meets $G^{a-1}_{(m+1)}G^b$, of weight at most $d-4$;
$W_{(1)}$ meets at most the undifferentiated $G^{d-3}$. The other
highest-cost operations, including those on $\partial G^{b+1}$,
use indices at least $m$ at $(a-1,b+1)$. Lower-cost normal products
are covered by the preceding word induction. Hence these positive
modes introduce no untested simple pole on this diagonal.

Let $D_{a,b}$ be the discrepancy on the zero mode, namely the
candidate product minus its prescribed neutral PBW expression, evaluated
in the candidate fields. Skew symmetry now gives $D_{a,b}=-D_{b,a}$.
For $4\le a\le d-3$ the same commutator at $m=0$ gives
\[
 D_{a,b}=(d_{a-1,b}-c_{a-1,b})D_{3,d-3}
                +(d_{3,b}-1)D_{a-1,b+1}.
\]
Here the first coefficient comes from $W_{(1)}\partial G^{d-3}$
and $-W_{(0)}G^{d-3}$, and the second from
$G^{a-1}_{(1)}\partial G^{b+1}$ and $-G^{a-1}_{(0)}G^{b+1}$.
The derivative rule $A_{(1)}\partial B=\partial(A_{(1)}B)+A_{(0)}B$
fixes both signs. All generators needed in these coefficients exist:
$d-3=s\le N$, $b+1\le d-3$. Define positive numerical $c_{a,b}$ by
the factorial formula also when $a+b-2>N$; at that boundary it is used
only to rescale vectors. The recurrence expresses $D_{a,b}$ as a multiple of $D_{3,d-3}$. Define the numerical multipliers recursively by writing $D_{a,b}=c_{a,b}Y_aD_{3,d-3}$.
Then $Y_3=1$ and
\[
 Y_a=-\frac{b-1}{a}(1+Y_{a-1}).
\]
The particular solution is $-(b-1)/d$. Iterating the homogeneous
recursion to $a=d-3$ gives
\[
 1+Y_{d-3}=\frac{d-2}{d}\left(1+
       (-1)^{d-6}\frac{12}{(d-3)(d-4)}\right)\ne0\qquad(d\ge8).
\]
Since $c_{d-3,3}=1$, skew symmetry forces $D_{3,d-3}=0$, and hence
all $D_{a,b}$ vanish. At $d=7$ the displayed factor vanishes, so the
simple pole $W_{(0)}G^4$ remains a test. At $d=6$ self-skew supplies
the cubic self-residue. Thus for $N\ge5$ a size-$N$ check needs only
output grades at most $N+1$ (and at least grade six can be needed).
The $2M$ longitudinal gap suffices once $2M>N+1$ in these sizes.

\paragraph{Two relations determine the cubic products}
Assume $N\ge5$. To check all cubic rows, it suffices to check the two
relations $W_{(0)}G^4$ and $W_{(1)}G^N$, together with the prescribed
Virasoro action. The right side of the second relation is the terminal
weight-$N+1$ neutral PBW polynomial. Indeed the remaining first products
$W_{(1)}G^s$ define the next generator. With these first products known,
use the primary-field commutator
\[
 [L_1,W_{(r-1)}]=(5-r)W_{(r)}\qquad(r\ge2)
\]
to determine successive positive products on $G^s$. At $r=5$ use
$[L_2,W_{(3)}]=3W_{(5)}$. Work in order of increasing total generator
cost; $L_1G^s$ and $L_2G^s$ have strictly smaller cost than $G^s$ by
weight and diagram parity, so the product on those PBW expressions is
known. Applying $L_n$ to the known cubic output involves its prescribed
Virasoro action; a highest-cost single generator uses that very
hypothesis, and nonlinear terms have strictly lower cost. After
recovering the positive products on a diagonal, the preceding skew and
commutator argument recovers every cubic zero mode except the stated
product $W_{(0)}G^4$ of weight six. Then compute the other pairs on the diagonal by
the vertex-algebra commutator. This mutual induction on the diagonal
also controls the Wick operations on lower-cost words. The Virasoro
hypothesis requires the common translation and energy and only the two
positive operators $L_1,L_2$ applied to each $G^s$.
The positive Virasoro modes are generated by these two, and their
successive action on $L_iG^s$ in this computation uses smaller cost.
For a stress tensor $T_0+b\partial^2 x^m$, with $T_0$ the sum of the $m$-slot and transverse stresses and $x^m=K_m$ the last ground product, translation
and energy agree automatically with the ambient ones.

\subsubsection{Changing the ground coordinate in the stress tensor}\label{detail:terminal-stress-gauge}
The ground products give a convenient way to separate the freedom
in the choice of generators from the last coefficient of the stress
tensor. In the ground ring of the maximal parabolic we have
$x=K_1$, $x^i=K_i$ and $x^{m+1}=0$. Put $d=(m+1)M$.
The changes of coordinate below take place inside this parabolic,
before a principal map on all $m+1$ slots has been chosen.
Here $p_j=p(j)$ denotes a signed mode. For $1\le j<m$, let $E_j=(p_{-1}x^j)_{(0)}/d$. A zero mode is a
vertex-algebra derivation. The Virasoro-primary grounds $x^j$ have weight
zero and $p_0x^j=dj x^j$. Since the transverse background is $p/2$,
$L_1(p_{-1}x^j)=d(j-m)x^j$ and $L_r(p_{-1}x^j)=0$ for $r>1$.
Skew symmetry therefore gives
\[
 E_j T_0=\tfrac12(m-j)\partial^2 x^j.
\]
The normal-product mode identity, the absence of negative ambient
weights, and $p_{r>0}x^i=0$ give
$E_j x^i=i x^{i+j}$. Hence these derivations act on the ground ring
as $x^{j+1}d/dx$. On any fixed energy space they are locally nilpotent
because their transverse charge strictly increases and positive
definiteness bounds it. For the coordinate change $\phi=x+O(x^2)$
obtained by composing their exponentials, the stress $T_0+\partial^2V(x)$ with $V\in x\C[x]/(x^{m+1})$
changes to the stress with potential
\[
 V(\phi(x))+\tfrac12\left((m+1)\log(\phi(x)/x)-\log \phi'(x)\right).
\]
Indeed differentiating at the identity gives the two infinitesimal
formulas just proved, and the expression satisfies the composition law.
Modulo $x^{m+1}$ the coefficient of the possible $x^{m+1}$ term in
$\phi$ cancels from the correction. Every stress potential with zero
constant can be put uniquely into the form $b x^m$ by successive
choices of the coefficients of $x^2,\ldots,x^m$ in $\phi$.
The invariant is
\[
 b=-\tfrac12[z^m]e^{-2V(z)}.
\]
The normalization equation gives
\[
 e^{-2V(\phi)}\phi^{-m-1}\,d\phi=e^{-2b x^m}x^{-m-1}\,dx
\]
modulo terms of nonnegative order. Taking residues gives the formula for $b$. For a scalar $u$ and $V(x)=\tfrac12\log(1+2ux+4u^2x^2/(M+4))$, the reciprocal quadratic $e^{-2V}$ gives the Chebyshev formula for the determinant coefficient by the generating function $(1-2sz+z^2)^{-1}$ of the Chebyshev polynomials of the second kind. Determining which
potential is compatible with the normalization of the principal
cubic requires a separate calculation.

\subsubsection{The full-length determinant sector and its two simple constituents}\label{detail:terminal-module}
On sheet $m$ the $D_m$-current has returned to the vacuum. We need the decomposition of its principal vacuum summand tensored with the transverse Fock space for the larger principal
algebra, since the two constituents impose different conditions
on the lift of the cubic.

Put $N=m+1$, $p=\sqrt M(1,\ldots,1,-m)$ and consider the neutral
principal $\mathcal W_N$ module $B=\mathcal W_{m,\mathrm{vac}}\otimes F_p$
via ordinary parabolic Miura. The principal Fock at momentum $p$ is
$F_{w,w}$ in the regular block notation of Section~\ref{sec:det-descent} at $\lambda=0$, where $w\rho=(\rho_2,\ldots,\rho_N,\rho_1)$. Resolve the old
vacuum by the one-axis Arakawa--Frenkel Fock resolution \cite[\S5]{AF} and tensor it with the fixed spectator. These are
actual module maps after restriction by the parabolic Miura inclusion.
The term indexed by $u\in S_m$ has the first old shifted array reflected
by $u$; its full Fock is $F_{uw,w}$. In particular
\[
 [B]=\sum_{z\in I}(-1)^{\ell(z)}[\Delta_z],\qquad
 I=w^{-1}S_mw=S_{\{2,\ldots,N\}}.
\]
Here the oriented Fock and the Verma of the relative label have the
same Grothendieck class, a statement stronger than equality of their
singly graded characters. To see it, apply the rank-one wall-crossing
exact sequences \eqref{eq:crossing-pair} at a
left descent of the second Weyl index. Common descent gives equal
classes for $F_{u,v},F_{su,sv}$, and opposite descents give a module
isomorphism. Iterate to $F_{v^{-1}u,e}=\nabla_{v^{-1}u}$, the dual
Verma with the same simple multiplicities as its Verma. The affine
integral Weyl group for this regular block is the translate of $S_N$
by $\rho$; its horizontal intersection fixes the regular vector $\rho$
and is therefore trivial. Hence the ordinary finite type-$A$ regular
Kazhdan--Lusztig matrix computes the Verma/simple transitions, by
\cite[Corollary~1.3.10 and Theorem~6.3.1]{DhR}, with the
dominant pair as the most reducible Verma. The regular antidominant
representative is $-(t+1)\rho$, in the same integral block as
$(1-t)\rho$. For an integral positive root
$\beta+(\rho,\beta)\delta$ its pairing is $-(\rho,\beta)<0$,
which verifies the required antidominance. No second independent finite Weyl label remains: simultaneous
conjugation quotients the two shifted arrays to their relative permutation.

In the ordinary finite $\mathfrak{sl}_N$ regular block the displayed
alternating sum is the scalar maximal-parabolic Verma induced from the
trivial representation of the endpoint parabolic. It has exactly two
composition factors, with relative labels $e,s_1$. Indeed, its opposite
nilradical is abelian, so its vector space in polynomial grade $j$ is
$\mathrm{Sym}^j\mathbb C^{m}$ (or its dual), irreducible for the Levi.
The positive-degree polynomials are the augmentation submodule. A
nonzero proper submodule of it contains its lowest nonempty polynomial
grade in full. This grade cannot exceed one: for the omitted simple
negative and positive root vectors $f,e$ and the highest vector $v$ one has
$e f^jv=-j(j-1)f^{j-1}v$. Grade one generates the whole augmentation
submodule by multiplication with the opposite nilradical. Its highest
weight is $s_1\mathbin{\cdot}0$. Transporting multiplicities through
the common Kazhdan--Lusztig matrix proves
\[
                      [B]=[L_e]+[L_{s_1}].
\]
The lowest physical conformal weights of $L_e,L_{s_1}$ are zero and one, respectively. Thus no
nonzero vector of weight $h\ge2$ can be annihilated by every positive
physical principal mode: the zero-mode orbit of a putative vector is
finite dimensional at its weight, is preserved by zero modes and
affected only by lower modes in their commutators with positive modes.
Equivalently the subspace annihilated by all lowering modes of all
homogeneous vertex operators is the ordinary Zhu highest space; a
nonzero highest line, in particular the image of a genuine singular
vector, would generate a submodule with a simple quotient of ground
weight $h$. The last assertion only requires the singular vector's
genuine top character, as provided by the universal singular vector.

Suppose the proposed triangular fields agree on the entire proper
terminal root face $\gamma_1=0$ with the inductive realization, and induce a map
from Linshaw's universal $\mathcal W(c,\lambda)$ \cite[Theorem~7.4]{LinshawUniversal} at the principal truncation
parameter. Its distinguished singular vector at weight $N+1$ maps
into the full-length partition sectors. At that weight only the
exterior $m$-column is possible when $M\ge2$: all transverse sheets
$\ge m+1$ start at $NM>N+1$, and no other diagram with at most $m$
boxes has $m$ rows. The projection of the singular image to the
leading full-column charge $p$ is principal-linear on its leading
term since every other charge strictly increases height. It is a
genuine highest vector in $B$ of weight $N+1$, and is therefore zero.
Leading-Fock injectivity on the $m$-column then kills the whole image.
This proves principal truncation once the fixed universal initial OPEs
and proper-face agreement are established, without any OPE test of
weight increasing with $N$.

\paragraph*{Checking the proper terminal face.}
At a size step, project the positive-root cone to the face on which the
first simple-root coefficient is zero. This is a vertex map: no product
of positive charges can lower that coefficient. Suppose the old size-$m$
principal fields restrict there to the charged size-$(m-1)$ realization
and the remaining free spectator, combined by the ordinary parabolic
Miura map. The preceding-rank $K_1$ on slots $2,\ldots,N$,
viewed from this decomposition, is the old transported negative
fundamental on slots $2,\ldots,m$ times the required spectator
exponentials; it has no oscillators in the complementary old boson.
The standard neutral parabolic Miura puts $X_{\omega_{m-1}}$ inside
this smaller fundamental times the free old boson. Transporting the
smaller simple along its charged embedding therefore supplies an
$X_{\omega_{m-1}}$ map on the face. It has the same leading exponential
as the projection of the size-$m$ $K_1$. These two lifts agree:
at the least old charge of any difference, the Hom vanishing in \eqref{eq:lift-vanishing} excludes a copy of that simple, except at its already
matched negative charge. Consequently $K_j$ agrees there by taking
actual ground powers. On sheet $j<m$ the stress tensor and the cubic now
belong on this face to the same smaller simple
$X_{\omega_{m-1-j}}$, with the free spectators; this also covers its
vacuum value at $j=m-1$. The larger principal fields act inside it
by the inductive parabolic Miura identity. Its leading-Fock map is
injective. Equality of the actual candidate fields on that sheet is
therefore tested by equality of their oscillator polynomials at the
single physical exponent
$\gamma_j=\sqrt M(0,\ldots,0,1,\ldots,1,-j)$ with $j$ ones.
The known neutral Miura formula determines the requisite spectator
terms. The final sheet $j=m$ is absent on the face. For $x=K_1$, in the raw stress
gauge $V=\frac12\log(1+2x+4x^2/(M+4))$ the stress satisfies the
comparison automatically. The proper-face cubic calculations
verify the required equalities identically in the mass for size steps
to four, five, and six slots.

Any discrepancy with vanishing proper face only has full-length
longitudinal partition types. Indeed each non-full-length partition on
sheet $i$ has its distinct negative leading Fock at first-root coefficient
zero, and projection there is injective on that simple times the free
outer boson. Successive minimal leading charges separate the simple types;
the old diagonal current has only one copy of each. For $M\ge2$ and
$N\ge6$, sheets $i\ge N$ have minimum $NM>\max(8,N+1)$. On the
remaining sheets the only full-length diagram is the determinant
$[1^{N-1}]$. Noncolumn intermediates cannot feed this column by the
Littlewood--Richardson containment rule.

At a fixed irrational positive-mass principal level the monic truncation
can equally be chosen as the neutral PBW expansion of $G^{N+1}=W_{(1)}G^N$,
whose coefficients are regular by freeness and constant rank. In the
Linshaw universal algebra this is the specialization of its monic
generic singular vector: all its positive-mode annihilation identities
are rational identities and remain true at a regular parameter of the
principal curve. The quotient by this monic relation strongly generates
in weights $2,\ldots,N$ (apply the cubic first product successively,
as in \cite[Lemma~6.1]{LinshawUniversal}). Its graded dimensions are bounded by the
free principal character, and its neutral Miura quotient is the free
principal algebra of exactly that character at irrational level.
Thus this specialization introduces no extra quotient condition.
Alternatively, for a uniform regular family one can first use the
generic principal-curve theorem and extend the actual finite principal
OPE identities from cofinitely many integral masses, as above.

As an immediate graded character check (with energies measured from
the common vacuum), the first-reflection character is
\[
 \frac{\operatorname{ch}L_{s_1}}{\operatorname{ch}\mathcal W_N}
             =\prod_{d=1}^{N-1}(1-q^d)^{-1}-1.
\]
Indeed the same quotient without the minus one is the ratio for
$\mathcal W_{N-1}\otimes F_p$. Its first positive coefficient occurs
at weight one. The principal-curve parameter in Linshaw's standard
normalization, from \cite[(7.8)]{LinshawUniversal} after substitution of \eqref{eq:c}, equals
$\lambda_N=((N-2)(4-MN(N+2)))^{-1}$, regular at every mass here.

\subsubsection{Lifting the terminal primary and its two cubic moments}\label{detail:terminal-cubic-lift}
\label{ho2:sec:terminal-cubic-lift}
Let $m\ge3$, $N=m+1$ and $M\ge2$. Fix the diagonal algebra on the
first $m$ slots and normalize the grounds as in the terminal Levi
calculation. In the raw triangular gauge write the stress tensor as
$T=T_0+\partial^2 V(x)$, where $V$ has zero constant term. The remaining choices on sheet $m$ are the coefficient of $x^m$ in $V$ and a weight-three vector for the cubic.

We first check that on each proper exterior sheet $1\le j<m$ the
cubic prescribed by the smaller embedding belongs to the longitudinal
fundamental simple $X_{\omega_{m-j}}$. In the negative Fock realization its source
is the normalized cubic in $j+1$ slots with the remaining spectators
adjoined by ordered Miura composition. Only the first three grades
matter here. Put
$a=\rho_m+\omega_{m-j}$. The Weyl numerator in the character of the
negative completely-degenerate diagonal simple has terms
$(-1)^{\ell(w)}q^{\|a-wa\|^2/2}$. There is one gap of two between
consecutive ordered entries of $a$. Any permutation crossing this gap
moves an entry across it in each direction and contributes only in
grade at least four. The remaining Weyl sum is the product of the two
vacuum Weyl denominators on the consecutive Levi blocks. Consequently
through grade three the character equals that of the two Levi vacuum
algebras and their independent Heisenberg spectator on the ground.
In the neutral negative Fock the charged simple is contained in this
parabolic module by the Levi Miura embedding (the old minuscule
character restricts trivially on both Levi root systems). Equality of
dimensions in each grade gives equality of the subspaces there.
In particular the size-$(j+1)$ terminal cubic, which is a vacuum word
in the last $j$ old slots with transverse oscillators, belongs to the
leading Fock realization of $X_{\omega_{m-j}}$. Transport this vector by the normalized lift on the first $m$ slots, with ground vector scaled to $x^j$. This uses only structural Levi inclusions
inside the negative Fock; one does not invert a numerical branching
matrix to choose these vectors.

\paragraph*{Exact coordinate-face comparison.}
Suppose the triangular principal maps in fewer slots factor on a missing root by
ordered spectator Miura composition, and their normalized old simple
lifts have the uniqueness at fixed leading momentum proved on p.~\pageref{par:lift-all}. Consider the
polynomial subalgebra for the decomposition into the first $m$ slots and the transverse boson, generated by
exterior fundamentals and neutral vacuum fields, before checking any
new principal relation. At outer sheet $j$ its reachable old current
simples have the dual orientation of polynomial $\mathrm{GL}_m$
partitions $\lambda$ of $j$. At fixed $j$ there is at most one copy
of each by the decomposition of the diagonal currents in the
first $m$ slots. Restoring the transverse charge gives the
following lowest Fock momentum
\[
             \sqrt M(\lambda_m,\lambda_{m-1},\ldots,\lambda_1,-j).
\]
Indeed the removal of $j/m$ times the constant vector gives the old
negative traceless momentum, and the transverse summand adds it back.
Every other physical charge of this simple differs by old positive
roots. Its first physical simple-root coordinate is therefore at least
$\lambda_m$. More generally its $i$th simple-root coordinate is at
least $\lambda_m+\cdots+\lambda_{m-i+1}$. Nonnegative-charge
projection $\pi_i$ to $\alpha_i$-coefficient zero is an actual
vertex-algebra homomorphism, since charges add. It kills every
channel of length greater than $m-i$, and preserves the injective
projection to the leading Fock space of each channel of length at most $m-i$.
These surviving channels do not cancel in the kernel: choose a
minimal physical ground charge among surviving nonzero components of
any vector, in the old positive-root order. No other component can
contribute to that charge. Its nonzero leading Fock projection
survives, a contradiction. Thus $\ker\pi_i$ on the reachable sum is
exactly the sum of the indicated longer-partition channels, in all
grades. In particular a discrepancy killed on the first face has only
full-length channels.

For $1\le i<m$ the face of the old $m$-slot principal part is its
prescribed ordered Miura composition on $i$ left and $m-i$ right
slots. In the leading Fock space, indicating the slot count by a superscript, the fundamental
$X^{(m)}_{\omega_{m-1}}$ embeds into the vacuum on the left,
$X^{(m-i)}_{\omega_{m-i-1}}$ on the right, and the intervening
Heisenberg Fock, by restriction to the two Levi screenings. Here
size one has the trivial principal algebra. Applying the
smaller component embeddings and their normalized simple lifts, and restoring
the outer transverse charge, gives a lift of this old simple on the
face. Its highest ground is the ground $K'_1$ of the fundamental on the last $m+1-i$ slots: the full physical
momentum is $\sqrt M\alpha_m$, with zero gap momentum and no left
charge after the spectator coordinates recombine. The $\pi_i$ image
of $K_1$ supplies a second such lift with the same leading exponential.
Their equality follows by triangular simple-lift uniqueness. Concretely
a first difference would give the same neutral simple as a submodule
at a different higher Fock charge, excluded by \eqref{eq:lift-vanishing}. Consequently $\pi_i K_j=(K'_1)^j$ for every
$j$. These are zero if $j>m-i$ by the right ground-ring relation.

For $j\le m-i$ the old $\omega_{m-j}$ source restricts on this cut
to the left vacuum and the right $\omega_{m-i-j}$ source with the
known gap momentum; at $j=m-i$ the right source is the vacuum.
Represent the selected cubic source by old principal descendants on
$K_j$ and transverse oscillator words. After applying $\pi_i$ to
them, the old principal modes become exactly their stipulated ordered
Levi Miura modes on the smaller modules and the spectators. Equality
of their ordinary neutral negative-Fock vectors with the smaller
cubic source and the spectator cubic correction follows from
associativity of ordered Miura composition: this source was defined
from the same terminal $j+1$ slots, independently of intervening
spectator cuts. Tensor the smaller actual simple-module embedding
with all spectator Focks and apply it to that equality of ordinary
vectors. This proves the actual face identity, independently of a
choice of descendant presentation. The neutral components already
obey ordinary Miura composition, the stress potential projects by
$\pi_i K_j=(K'_1)^j$, and later terms vanish. In this last assertion
the stress coefficients on surviving powers must be the ones chosen
in the principal maps in fewer slots. Thus any choice of the new terminal cubic
and new last stress coefficient gives the recursively correct
principal generators on every proper face. Precomposing with the
neutral charged-face Miura composition transfers the corresponding
OPE identities there. The new terminal coefficients have positive
coordinate on every old root, so these face identities do not constrain
them. For $i=m$ the outer parameter is set to zero and the statement
is just the defining parabolic neutral component.

Let $W$ denote the cubic to be lifted. Suppose the components on sheets $j<m$ satisfy the primary and
cubic high-pole identities below the determinant sheet. There exists
one and only one determinant-sheet cubic completing them to a primary
whose products $W_{(5)}W$ and $W_{(3)}W$ have the prescribed principal
values. This statement holds for \emph{every} value of the last
stress coefficient. It leaves the subsequent cubic/quartic identities
to be verified. All maps and dimensions in its proof are uniform in
$m,M$.

Indeed write $p=\sqrt M(1,\ldots,1,-m)$, $D=(p,p)=m(m+1)M$,
$T_0=T_o+T_h$, with $T_o$ the old principal conformal vector and
$T_h=p_1^2/(2D)+p_2/2$, where $p_j=p(-j)$ again denotes a creation operator for $j>0$. On its leading determinant
coefficient the correction space is
$E_p=\mathcal W_m\otimes F_p$ and its Heisenberg--Virasoro
contragredient is $E_0=\mathcal W_m\otimes F_0$. The pairing is
perfect at each level. Positive-charge terms of a field acting on
the yet unknown correction go to a later sheet. Thus the terminal
linearization is the neutral one. The map
\[
  (L_1,L_2):E_p[3]\longrightarrow E_p[2]\oplus E_p[1]
\]
is onto. Its dual has the four independent vectors
$L_{-1}p_2=2p_3$, $L_{-1}p_1^2=2p_1p_2$, $L_{-1}T_o=\partial T_o$,
and $L_{-2}p_1$, which has nonzero $p_1T_o$ coefficient. The source
has dimension six. Hence every already specified primary defect lifts,
and the choices form an affine plane with translation space dual to
\[
 C_3=E_0[3]/(L_{-1} E_0[2]+L_{-2}E_0[1]).
\]
The remaining positive Virasoro modes follow from $L_1,L_2$ and energy.
The same calculation in grade two gives a one-dimensional quotient
$C_2=E_0[2]/(L_{-1}E_0[1]+L_{-2}E_0[0])$. Here $C_2$ denotes a quotient in grade two. It is detected by the
primary $U=c_hT_o-c_oT_h$, with $c_o,c_h$ the two central charges.
Indeed $[U]=(c_h+c_o)[T_o]$ generates $C_2$, since the total principal
central charge $c=c_o+c_h=m-Mm(m+1)(m+2)$ is nonzero.

For a neutral-Virasoro-primary change $Y$ of the terminal cubic,
write $W_0$ for the neutral primary cubic. The fifth-product variation
paired with the neutral vacuum is $-2\langle Y,W_0\rangle$. This uses
skew symmetry, the vanishing of higher products by nonnegative weight,
and the contragredient formula for a primary of weight three. Once the
fifth product has its prescribed constant, skew symmetry fixes the
fourth, and $L_1,L_2$ show that the third-product discrepancy from the
prescribed multiple of $T$ is a terminal primary of grade two. The
third-product variation paired with $U$ equals
$-2\langle Y,(W_0)_{(1)}U\rangle$: the skew derivatives pair to zero
with the primary $U$, and $(W_0)_{(3)}$ has adjoint $-(W_0)_{(1)}$.
It remains to check that these two functionals span the dual of the
plane. Write $L_0^o$ for the energy operator of $T_o$. In $C_3$, skew symmetry modulo total derivatives gives
\[
 [(W_0)_{(1)}U]=[(c_h+c_o)L_0^o W_0-3c_o W_0].
\]
An explicit basis of $C_3$ is the old primary cubic $P$ and $p_1^3$.
Modulo derivatives the remaining relation $L_{-2}p_1=0$ gives
$[p_1T_o]=-[p_1^3]/(2D)$. In the neutral Miura normalization
\[
       W_0=A P+p_1^3-\frac{6D}{m-1}p_1T_o
                          \pmod{\text{derivatives}},
       \qquad A=-\frac{(m-2)(m+1)^2}{(m-1)^3}\ne0.
\]
Thus $[W_0]=(A,(m+2)/(m-1))$ and
$[L_0^o W_0]=(3A,6/(m-1))$. Their determinant is
$-3mA/(m-1)\ne0$. Since $c\ne0$, the two prescribed moments determine
the unique lift. The second product then follows from self-skew. The
argument uses neither extrapolation of a determinant coefficient nor
a particular value of the stress potential. At grade three and below
there are no extra noncolumn sources at $M\ge2$, by the marked
partition energy gap; the sheets beyond the determinant also start
above these grades. Thus in every size the prescribed fields on
proper faces lift to the indicated modules on the first $m$ slots.

\paragraph*{Dependence of the quartic coupling on the last stress coefficient.}
For the completed cubic $W$, let $U_4=W_{(1)}W$, and define $\kappa$ by the neutral identity
$(W_0)_{(3)}((W_0)_{(1)}W_0)=\kappa W_0$. Increasing the terminal
stress coefficient by one adds $\partial^2e^p$ on the normalized
leading determinant. By uniqueness the resulting change in the
terminal cubic is the following six-vector in the ordered basis
$(P,p_1^3,p_1p_2,p_3,p_1T_o,\partial T_o)$ on that exponential:
\begin{align*}
 Y_P&=\frac{2D(m+1)^2(Dm^2-2Dm-8D-m^2+18m-8)}
                   {m(D-1)(m-1)^3(Dm+2D-4m-4)},\\
 Y_{111}&=-\frac{D(Dm+4D-2m+4)}{2m}, &
 Y_{12}&=-\tfrac32D(D-2), &Y_3&=D^2,\\
 Y_{1T}&=\frac{12D^2(-D+2m-1)}{m(D-1)(m-1)},&
 Y_{\partial T}&=-\frac{3D^2}{m-1}.
\end{align*}
The variation of the pure-transverse $p_1^3$ coefficient in
$W_{(3)}U_4-\kappa W$ is precisely
\[
 \frac{216D^4}{m(m-1)^2}(m^2+m-2D)(Dm-D-m-1).
\]
Its other pure-transverse coefficients are zero. At $D=m(m+1)M$ the
two factors are $m(m+1)(1-2M)$ and $(m+1)(m(m-1)M-1)$. The derivative
is nonzero on all the positive integral masses in question. Thus the
remaining scalar in the stress always sets this particular coupling
moment to its required value. This controls the entire coupling defect
if it is already known to lie in the one-dimensional Virasoro-primary
weight-three part of the simple $L_{s_1}$ in the terminal module.

For reproducibility, \path{checks/nov28/certificates/terminal_lambda_response.py}
proves the formulas as rational-function identities in $m,D$. Its
only longitudinal inputs are the vacuum, the old stress, its derivative,
and the old primary cubic. Their two-point functions are the vacuum
coefficient one, $c_o/2$, and
\[
 n_3(r)=6\left(\frac{r^2(r-1)^2}{r-2}\right)^2
    \frac{(r-1)(r-2)}r M^3(1-r(r+1)M)(1-r(r+2)M/4)
\]
for the size-$r$ cubic. The last expression follows by induction:
the neutral Miura formula for size $r+1$, ordinary transverse Wick
products and the size-$r$ two-point functions give exactly $n_3(r+1)$
as a rational identity (included in the check); the size-three formula
follows from the explicit two-boson cubic. The longitudinal three-point
constants before derivatives, with $T=T_o$, are $c_o$ for $TTT$ and $3n_3(m)$ for
$TPP$ by Ward identities; the other positive three-point constants of
the inputs vanish by primary orthogonality and diagram parity. For
a triple of these longitudinal fields of dimensions $a,b,c$, expand
$(x-y)^{c-a-b}(x-z)^{b-a-c}(y-z)^{a-b-c}$ in the inner separation,
differentiating at each $\partial T$ insertion. The transverse
factor is the ordinary single-boson Wick coefficient. This computes
all six linear primary and moment conditions on $Y$ and the three
pure-transverse components of the three terms linear in $Y$ in the
quartic coupling. The neutral check independently returns
\[
 \kappa=-\frac{27D^3(5Dm^2+10Dm-31D-36m^2+52m)}{2(m-1)^2}.
\]
No rank samples enter.

There is also a direct diagnostic for dependence on a full-Fock gauge.
Let $u_o$ lie in the Cartan space of the first $m$ slots and let $u=(u_o+ap)_{-1}e^p$ be a general weight-one vector in the whole
leading Fock. Keep only old depth-one cubic monomials in $u_{(0)}W_0$
at zero transverse oscillators. In the Wick expansion only the
$B p_1 T_o$ term, $B=-6D/(m-1)$, contributes. Contracting the
exponential with $p_1$ leaves
$-D B (u_o,J_o)(J_o,J_o)/2$, where $J_o$ denotes the vector of depth-one oscillators on those slots. Other pure old fields require a
positive transverse Taylor term to turn a higher pole into a residue;
purely transverse fields give at most one old oscillator. This cubic
symbol is invariant under the old $S_m$ precisely when $u_o=0$,
since the old Cartan has no invariant linear form. Hence an implementing
current with cubic variation in the terminal parabolic must have
$u_o=0$. The remaining current is a multiple of $\partial e^p$ and
has zero mode zero. In particular no such full-Fock gauge realizes
the displayed nonzero stress variation.

\subsubsection{Restricting the possible charges of a derivation}\label{detail:all-mass-coprime-tangents}
We turn from constructing principal fields to comparing two
choices of them. At the first charge where two triangular maps
differ, the product identity for their difference is linear.
It is the derivation identity for the neutral map. Changing
coordinates by the zero mode of a weight-one field accounts
for the inner derivations.

By the splitting argument for the two Focks in the proof of Theorem~\ref{thm:cutinduction}, the only possible charges of outer derivations are $q=\sqrt M(\rho-w\rho)$. We call these corner charges. We show that $q$ must in fact lie in a root span of rank at most two.
At a corner the variation of the stress is $c\partial^2 e^q$.
Indeed, a charged state $f$ with $f_{(0)}=0$ is a derivative,
by skew symmetry applied to $f_{(0)}a(-1)\one$ with $(a,q)\ne0$.
If also $f_{(1)}=0$, its primitive has zero zeroth mode.
Apply this twice and use that the Fock ground has weight zero.
In two slots the only nonzero corner is the simple root. Its
weight-one space consists of derivatives and the actual axial
variation gives the asserted line. Assume henceforth that the
number $h$ of slots is at least three.

For the coprime-symbol argument,
normalize the physical
bosons to Euclidean covariance one and set $H=\sqrt M\rho$. This changes the bare Miura coefficients
but preserves the polynomial invariant algebra of their leading
symbols, their independence, and the vertex generation by the
stress and primary cubic. Every corner obeys $(q,q-2H)=0$.

For a state in a Fock space write $\sigma$ for the operation of retaining just the oscillators of index one, with vector variable $x$, and suppressing the exponential. For a principal state $a$ and its variation $d(a)$ set $A=\sigma(a)$ and $P_a=\sigma(d(a))$. Put $L=(q,x)$,
$S=\mathbb C[x]/(L)$ on the trace-zero Cartan, and let
$v_A=\partial_q A\bmod L$ for each invariant $A$. Modulo $L$, the pure symbols
of $f_{(-1)}a,f_{(-2)}a,f_{(0)}a$ for a charged $f$ and neutral
$a$ are $P_f A,0,-P_f v_A$, respectively, where $P_f=\sigma(f)$.
Indeed charged translation multiplies the symbol by $L$, and on
reversing the products only a single charge contraction contributes to
the simple pole. The neutral Miura symbols identify the principal
$C_2$-algebra with the polynomial invariant algebra by freeness and
the elementary symmetric leading terms. Its Poisson bracket is zero.
Thus $D(A)=P_a\bmod L$ is a derivation and
$v_A D(B)=v_B D(A)$ for every pair of invariants.
Off the root case this gives $D(A)=\ell v_A$ for a homogeneous
rational function of degree one. At a common zero of the $v_A$,
the moments $\sum q_i x_i^j$, $0\le j<h$, vanish. Vandermonde
inversion makes the charges sum to zero in every block of equal
coordinates. A partition into $b$ blocks cuts out a subspace of
codimension $h-b-1$ in $L=0$. Thus a common divisor requires a
root span of rank at most two. When the $v_A$ are coprime, $\ell$
is linear, so subtracting the zero mode of $-\ell(J_{-1})e^q$
makes every $P_a$ divisible by $L$. The
first-mode formula is
$\sigma(a_{(1)}f)=(\nabla A,\nabla P_f)+b_aP_f$,
where $f$ has charge $q$, $P_f=\sigma(f)$ in this formula and $b_a=\sigma(a_{(1)}e^q)$ is the ground contribution; its value is unnecessary.
The Leibniz identity on the first mode, reduced modulo $L$, now
implies $L^2\mid P_a$. The class $R(A)=P_a/L^2\bmod L$ is a
degree $-2$ derivation of invariants. The potentially relevant
normal-product corrections up to order $L^2$ are the 0th and
first modes just treated. At the next order the only extra pure
pole of order three couples one index-one oscillator with an
index-two oscillator, with coefficient two in Euclidean
normalization. It gives $(\nabla B,Y_a)=v_A R(B)+v_B R(A)$,
where $Y_a$ is the coefficient vector of a single index-two
oscillator in $d(a)$, reduced modulo $L$, and $B$ is the symbol of the second principal state. The invariant quotient is generically
unramified on this hyperplane, so $R(A)=\nabla A\cdot r$ there.
The equation forces $Y_a=v_A r+qR(A)$. Coprimality makes every
component of $r$ polynomial, and its degree $-1$ then gives $r=0$.
In particular $R=0$ and $Y_a=0$ on the hyperplane.

The stress variation $c\partial^2e^q$ has $R(T)=c$, so disappears.
The remaining cubic variation has pure part $kL^3$ for a scalar $k$ local to this calculation and
index-two matrix $B$ of rank at most one, since $Y_W=0\bmod L$.
Virasoro primarity forces $B$ skew; the possible term from $kL^3$
in this $L_1$ row is zero by $(q,q-2H)=0$. Hence $B=0$,
then the other $L_1$ row kills the index-three term. Finally the
$L_2$ row gives $3k(q,q)L=0$. These computations use $H$ only
through the displayed corner equality. The proof of the arrangement
criterion depends only on the Weyl quotient and the line of $q$,
both unchanged by scaling the old charge by $\sqrt M$.
Consequently coprimality holds outside the root spans of types
$A_1,A_2,A_1\oplus A_1$. An entry with zero charge is a fixed
coordinate of $w$, since the coordinates of $\rho$ are distinct.
Thus in arbitrary size one need only check permutations moving two
or three slots, or four slots whose charge coordinates can be paired
into opposites. In particular all remaining families can be indexed
using at most four slot positions; the size of this list is polynomial
in the rank. This reduction does not discard the inactive oscillators
in their actual tangent equations.

\paragraph*{All pair-pair corners vanish at every mass.}
Use $\lambda=\sqrt M$ and the ordered physical Miura operator
$\prod_i(\lambda\partial+J_i)$ in the unit-covariance oscillators.
For disjoint pairs $i<j$ and $k<l$, put $\alpha=e_i-e_j$, $\beta=e_k-e_l$ and write $q=a\alpha+c\beta$ with
$a=\lambda a_0,c=\lambda c_0$ and nonzero integers $a_0,c_0$. On $L=0$ use $t=(\alpha,x)$ as a local coordinate, independent of the shifted level, so $(\beta,x)=-at/c$. The divisor $t=0$ identifies both pairs. At its generic point let $A=(x_i-x_j)^2$ be the first pair discriminant and $DA$ the restriction of its pure variation to the divisor. For the ordered Miura coefficients with symbol
$C(z)=\prod_s(z+x_s)$ one has
\[
 \frac{b(C(z))}{C(z)}
 =\sum_{r<s}\frac{q_s(q_r-\lambda)}{(z+x_r)(z+x_s)} .
\]
Indeed the derivative-free term gives the double charge contraction,
whereas its one-derivative term has one factor $\lambda$. Factoring off
$(z+(x_i+x_j)/2)^2-A/4$ and comparing double poles gives
$b(A)=4a(a-\lambda)$. At this stratum all invariant gradients
are tangent. With $g(A,B)=\nabla A\cdot\nabla B$, the first-mode
identity gives
\[
 Dg(A,B)=g(A,DB)+g(B,DA)+b(A)DB+b(B)DA .
\]
Here $D$ is restricted to the stratum. These local invariant
coordinates can be used by taking their Taylor polynomials through
degree two in the Miura coefficients at the point and lifting by
normal products. The cluster factors have coprime resultants, so
these Taylor polynomials exist. In $b$, changing a lift by a
derivative times a state contributes a multiple of an invariant
charge derivative, and the product correction is a product of two
such derivatives. Both vanish here. Since $g(A,A)=8A$ and
$\nabla A=0$, the residue equation is $(1-Ma_0(a_0-1))DA=0$. The integer $a_0(a_0-1)$ is even, so
the coefficient never vanishes at an integral mass. The same is true
of the other pair. The first rational residue has at most a simple
pole there since the charge derivative of the cubic vanishes simply
across the divisor. The two vanishing discriminant residues remove
this pole since $v_A=4at$.
If several pairings are possible, apply the argument at each
corresponding divisor.

After the current subtraction the polar part of $r$ in
$R(A)=\nabla A\cdot r$ has the form $(u\alpha+v\beta)/t$.
Indeed $v_Br=Y_b-qR(B)$ is polynomial, and regularity of $R$
on tangential coordinates makes the residue normal.
Let $d_A$ be the coefficient vector of a single index-two oscillator
in the neutral lift with all other indices one. Since
$b(A)=q^{\mathsf T}H_Aq/2-(d_A,q)$ for Hessian $H_A$, testing
arbitrary balanced charges on the pairs gives
$(d_A,\alpha)=4\lambda$, $(d_A,\beta)=0$.
Put $n=(q,q)$, $H'=H_A$, $R'=R(A)$, $Y'=Y_A$. At the point,
expand along $x\mapsto x+Lq/n$. The coefficients of $L^2,L,1$
in $\sigma(a_{(j)}d(a))$, respectively for $j=1,2,3$, with $a$
here the neutral lift, are
\[
 \begin{aligned}
 C_1&=(2q^{\mathsf T}H'q/n+b(A))R',\\
 C_2&=2(q^{\mathsf T}H'q-2(d_A,q))R'+2(H'q,Y')/n,\\
 C_3&=(q^{\mathsf T}H'q)R'+2(H'q,Y')-6(d_A,Y').
 \end{aligned}
\]
These are obtained by contracting the two index-one inputs or a
single index-two input in addition to the charge terms. An index-three
input at the last pole multiplies $\nabla A=0$, and higher jets
carry an extra $L$. Skew symmetry therefore gives
$8R'=2C_1-C_2+C_3/2$ from $g(A,A)=8A$.
In those rows the Hessian is $H_A=2\alpha\alpha^{\mathsf T}$,
$R(A)=4u$, $Y_A=8au\alpha+4(av+cu)\beta$.
Hence $H_Aq=4a\alpha$ and $q^{\mathsf T}H_Aq=8a^2$.
Substitution in the last identity, cancelling the terms divided by $(q,q)$,
gives
\[
  16(3a^2-4\lambda a-2)u
   =16\{M a_0(3a_0-4)-2\}u=0.
\]
The integer $a_0(3a_0-4)$ is nonpositive at zero and one, at least
four for $a_0\ge2$, and at least seven for $a_0\le-1$. This proves
$u=0$ at all masses, and the other discriminant gives $v=0$.
All possible poles have been removed. The final Virasoro argument
of the preceding paragraph now annihilates the tangent. Thus the
remaining classification needs only the transpositions and three-cycles.

\paragraph*{Three-cycle initial residues for $M\ge2$.}
Let $i<j<k$ be the active slots, with gaps $m=j-i$, $n=k-j$, and take orientation
$q=\lambda(m,n,-m-n)$. The reversed orientation follows by diagram
duality. On $L=0$ put $(x_i,x_j,x_k)=u(1,1,1)+t(m+2n,-2m-n,m-n)$. Here $t$ is local to this expansion. For the other slots put $d_l=x_l-u$. Each $Q_s=\sum_i q_i x_i^s$ has the common factor $\lambda$, so $Q_3/Q_2=3u$.
For the primary cubic $W$ with symbol $\sum x_i^3/3$, put
$F_4=W_{(1)}W$ and $P_W=\sigma(d(W))$. Its first-mode operator
on pure symbols is $\mathcal A=\nabla\sigma(W)\cdot\nabla+b_W$.
Since $\sigma(F_4)=p_4-p_2^2/h$ with $p_s=\sum x_i^s$ and $Q_s=\sum_i q_i x_i^s$, the
common-ratio identity for $W,F_4$ gives
$2Q_2\mathcal A P_W=4Q_3P_W\bmod L$.
Here $Q_2=9\lambda mn(m+n)t^2$, so $\mathcal A P_W=6uP_W\bmod L$.
The vector field sends $d_l,t,L$ to $d_l^2+2ud_l,2ut,0$
modulo $t^2$ on this hyperplane. The cubic first-mode action contains only the pure invariant and a
single oscillator contraction, hence has no mass factor in unit
coordinates. Its ground-linear multiplication term, in contrast,
comes from two charge contractions or a single effective Miura
derivative paired with one charge. Both contributions have factor
$M$. Write the restriction of the pure cubic variation as $F_0(d)+tF_1(d)+O(t^2)$ and put $E=\sum_l d_l^2\partial_{d_l}$. The ordered cubic gives
$b_W=\sum_i(q_i^2-\lambda\rho_iq_i+\lambda(Rq)_i)x_i
=M(a_t t-\sum_l A_l d_l)$, where $R_{ij}=1/2$ above the diagonal
and $R$ is skew, and $a_t=m^3+m^2-3mn^2+mn-n^3+n^2$. Thus the first two Darboux equations become
\[
   \Big(E-M\sum_l A_l d_l\Big)F_0=0,\qquad
   \Big(E-M\sum_l A_l d_l\Big)F_1=-M a_t F_0,
\]
with the same integral gaps and $A_l=m$ in the first open interval,
$m+n$ in the second, zero outside. A nonempty first interval has
$Mm\ge4$, a nonempty second interval $M(m+n)\ge6$. Comparison of
the highest power of any such variable would give degree $M A_l$,
impossible at total degree three or two. If neither interval is
nonempty, all variables have forced degree zero, also impossible.
First $F_0=0$ and then $F_1=0$. The cubic derivative $Q_2$ vanishes
to order exactly two at the triple diagonal, so the first rational
symbol now has no pole. An actual current removes it, and the
divisibility $L^2\mid P_a$ for every state follows by the first-mode argument above. This
argument avoids the exceptional mass-one local symbol tests entirely.

\paragraph*{Coefficients of the three-cycle determinant.}\label{par:tangent84}
The next table records the determinant for the two remaining coefficients in the three-cycle calculation of Section~\ref{detail:uniform-marked-tangents}. In the root case with $j-i=2$ the residual coefficient is $48(2M-1)$, including arbitrary spectator lengths. For three active slots the two-by-two determinant is
\[
 -\frac{27mn(m+n)}{2(m^2+mn+n^2)^2}P(m,n,M).
\]
The table gives the coefficient lists of $v^j$ (in increasing $j$) in $[u^i z^b]P(u+1,v+1,z+2)$. The two columns correspond to $b=0,1$; omitted entries vanish. All 84 nonzero coefficients are positive. Expansion with formal left and right spectators gives the same polynomial. Setting $z=-1$ gives a positive mass-one row by subtraction. These calculations verify the scalar tests in the specified tangent spaces.
\begin{center}\scriptsize
\begin{tabular}{rll}\toprule $i$&$b=0$&$b=1$\\\midrule
0 & $972,6636,16170,19858,14164,6206,1666,252,16$ & $648,3474,7545,8985,6514,2959,821,126,8$\\
1 & $2940,16758,34932,35566,20016,6416,1100,76$ & $2088,9813,17988,17399,9748,3172,550,38$\\
2 & $3900,18018,31242,25304,10492,2170,178$ & $2784,11373,17163,12940,5242,1085,89$\\
3 & $3044,10964,14956,8884,2352,224$ & $1992,6986,8348,4578,1176,112$\\
4 & $1448,3990,3940,1474,176$ & $808,2387,2108,737,88$\\
5 & $376,782,476,74$ & $176,425,238,37$\\
6 & $40,60,12$ & $16,30,6$\\
\bottomrule\end{tabular}\end{center}

\subsubsection{Exceptional three-slot tangents and the mass-one residue}
\paragraph*{The exceptional conjugacy equations.}\label{par:a2-tangents}
Here $\alpha,\beta$ are simple roots of $A_2$, $q=\sqrt M\alpha$ and $p=\sqrt M(\alpha+2\beta)$, with $q\perp p$, $(q,q)=2M$ and $(p,p)=6M$. The displayed charge pairs are in the $\alpha,\beta$ coordinates.

There is a second way to check the three remaining charges of the $A_2$ vacuum orbit, allowing the stress to vary by a double derivative. Once the neutral embedding and the two raw axes agree, a first differing charge gives a homogeneous derivation. The nonexceptional graph-splitting argument in the proof of Theorem~\ref{thm:cutinduction} uses only the distinct neutral Miura linkage blocks and makes this derivation inner at every integral mass. The present calculation uses that local argument, not the existence conclusion of the theorem. Apart from the axes the only exceptional charges of the $A_2$ vacuum orbit are $(2,1),(1,2),(2,2)$ in simple-root units. Each has ground weight zero. Set $\gamma$ equal to the corresponding momentum. The variation of $T$ is one scalar times $\partial^2 e^\gamma$ and that of the primary cubic $W$ lies in the ten-dimensional two-boson oscillator space of grade three. Linearize the $TW$ products of output grades $0,1,2$ and the $WW$ products of grades $0,2,4$. If $W_{(1)}W=a:T T:+b\partial^2T$, the last right-hand side has variation $a(:dT\,T:+:T\,dT:)+b\partial^2dT$, with $a,b$ obtained from the neutral products. In the orthogonal $q,p$ oscillator basis of the split realization, the following are ten-column minors of the resulting eleven-column matrix. The last column gives a nonzero cubic coefficient of the actual solution $(q(-1)e^\gamma)_{(0)}$.
\[
\begin{array}{c|r|r}
 \gamma/\sqrt M &\text{minor}&\text{inner coefficient}\\\hline
 (2,1)&-67706637778944 M^{11}(2M-1)(6M-1)&54M(2M-1)\\
 (1,2)&90275517038592 M^{12}(2M-1)(3M+1)&9M^2(M+4)/8\\
 (2,2)&-45137758519296 M^{10}(2M-1)&54M(2M-1)
\end{array}
\]
Here $q_i=q(i)$ and $p_i=p(i)$ denote signed modes. The computation uses $[q_i,q_j]=2Mi\delta_{i,-j}$ and $[p_i,p_j]=6Mi\delta_{i,-j}$. The oscillator rows and the determinant algorithm are supplied in \texttt{checks/dec04/a2\_tangents.py}. Since the inner column solves all derivation identities, these necessary equations already give the exact solution space at every positive integral mass. Kill each difference by exponentiating the corresponding positive-charge zero mode in order of height. Only finitely many terms act at any fixed energy. This proves conjugacy for maps with matching raw axes.

\paragraph*{The additional mass-one residue.}\label{par:mass-one-residue}
At $M=1$ the same Darboux equations suffice except for one
four-slot calculation. First take the centred power sums $r_2,r_3$
on the three active coordinates. Then $Dr_2=0$, $Dr_3=3D(\sigma(W))$
and $g(r_3,r_3)=3r_2^2/2$. All invariant charge derivatives on
$L=0$ vanish to order two in $t$, so the metric calculation above
is valid through first order, including the change to cluster
coordinates. Since $\nabla r_3=O(t^2)$, the linear term gives
$6K F_0=0$. In fact the triple pole in the ordered Miura formula,
with $v=(m+2n,-2m-n,m-n)$ on the active slots, gives
\[
 K=-3\sum_{a<b}q_b(q_a-1)(v_a+v_b)
   =3(m-n)(m+2n)(2m+n-1),
\]
where the sum is internal to the triple. Thus $F_0=0$ for
$m\ne n$. For $m=n>1$ the second interval forces degree at
least four, and for $m=n=1$ every variable has degree zero.
The same degree test for $F_1$ leaves only $(m,n)=(2,1)$,
with $F_1$ proportional to the square of the unique internal
difference $d$. This includes the reversed cases by diagram duality.

We exclude this last coefficient without assuming that a derivation
restricts to a smaller principal algebra. Number the four consecutive
positions locally, so the charge on them is $a=(2,0,1,-3)$.
Put $q=a$ extended by zeros, $L=(a,x)$, $t_0=(4x_1-5x_3+x_4)/42$, $d=x_2-(x_1+x_3+x_4)/3$, using the four entries of $x$.
If the residue is nonzero, normalize it to one and remove the
$t_0^2$ times linear term modulo $L$ by an actual current, since
$Q_2=54t_0^2$. The equation $\mathcal A P_W=6uP_W\bmod L$
then gives
\[
 P_W=t_0d^2+L(-23d^2/189+14dt_0/27)\pmod {L^2}.
\]
Indeed the vector field acts on $d,t_0$ by
$d^2+2ud-14t_0^2,2ut_0-10t_0^2/7$, and $b_W=-2d+8t_0$.

Write $N_b=\partial_L P_b|_{L=0}$ with $\partial_L=\partial_q/14$,
and let $\nabla_t$ denote tangential gradient. Put
$\ell=d^2/(54t_0)$. For a neutral state $b$ of symbol $B$,
\[
 N_b=-\nabla_t B\cdot\nabla_t\ell+
       (\partial_q^2 B/14-b_b)\ell .
\]
To see this, substitute $P_b|_{L=0}=\ell v_B$ in the first-mode
identity on two states. After cancelling derivatives of the $v_B$,
the errors in this formula satisfy $v_A E_b+v_B E_a=0$.
Taking $a=b=W$ and then $a=W$ gives the assertion.

Let $P$ be orthogonal projection to the trace-zero space and
$A=P(\operatorname{diag}\rho-R)P$. Write the index-two term of
$d(W)$ as $y^{\mathsf T}Bx$. Evaluate at $x=P e_2$ for the local
second position, so $u=-1/h$, $d=1$, $t_0=L=0$ and
$P x^{[2]}=(1+2u)x$. The pure variation of $T_{(2)}W=0$ gives
$2(x,Bx)=-(q-2\rho,\nabla P_W)=1/3$, since $Q_2=L=0$.
On the other hand, putting $G=\sigma(F_4)$, the preceding normal
formula gives
\[
 N_{F_4}=(32-552u/7)/54 .
\]
Here $x^{[2]}$ denotes componentwise squaring. To evaluate these coefficients, extend $v=(4,0,-5,1)$
by zeros and substitute $x+t_0 v$. The ground term, obtained from
$(F_4)_{(1)}e^q=W_{(2)}W_{(0)}e^q$, is
\[
 b_{F_4}=4x^{\mathsf T}(\operatorname{diag}q-A)P\operatorname{diag}(q)x
 +2(x^{[2]},P(q^{[2]}+(A^{\mathsf T}-A)q)).
\]
Its linear coefficient is $96u-32$, that of $\partial_q^2 G/14$
is $240u/7$, and the constant coefficient of
$54\nabla_t G\cdot\nabla_t\ell$ is $120u/7$.
Taking the coefficient of $L$ in the variation of $W_{(1)}W$
and using skew symmetry gives at $x=P e_2$
\[
 (x^{[2]},Bx)=\partial_L(\mathcal A P_W)
       -x^{\mathsf T}(\operatorname{diag}q-A)\nabla P_W-N_{F_4}/2
       =u/3-4/9 .
\]
Indeed the first two signed terms before subtraction of $N_{F_4}/2$
are $6uR_0$ and $u/3+2/21+2R_0$, where $R_0=-23/189$.
The second mode of $W$ on $d(W)$ contributes
$2x^{\mathsf T}(\operatorname{diag}q-A)\nabla P_W+2(x^{[2]},Bx)$
by a single oscillator contraction and the vanishing ground cubic
eigenvalue. But the Virasoro equation gave $(1+2u)/6$ for the
left side, a contradiction. This excludes the residue in all sizes.

As a separate local check, in four slots there are seventeen columns:
$\partial^2 e^a$ in the stress, the three pure cubic symbols $L^2 x$
on the Cartan, nine depth-two coefficients, three depth-three coefficients,
and the possible residue
\[
 t_0 d^2+L(-23d^2/189+14dt_0/27).
\]
Linearizing the neutral $TW$ and $WW$ products in output grades zero, one and two in the orthogonal bosons of Section~\ref{ho2:sec:four-lattice} gives a full minor
$-5325477922388783915952242688$.
The independent calculation \texttt{checks/dec04/mass\_one\_residue.py} constructs every column directly from Wick products. Diagram duality covers the reversed orientation. The pair--pair and coprime arguments above apply at mass one; the remaining homogeneous three-cycle polynomial and gap-two row may be specialized to $M=1$, and the exceptional three-slot top has the stress-inclusive minor on p.~\pageref{par:a2-tangents}.

\subsubsection{Comparison of marked principal maps}\label{detail:uniform-marked-tangents}
\label{ho2:sec:all-marked-tangents}
Let $h\ge2$ and $M\ge1$ be integers. Consider the neutral ordered
Miura embedding of the irrational principal $\mathcal W_h$ in the
shifted root lattice. We classify its homogeneous vertex derivations
of nonzero lattice charge that preserve the Hamiltonian and
translation, modulo zero modes of ambient weight-one fields.

The quotient vanishes off the simple roots. At each simple root
it is one dimensional, generated by varying the amplitude in the
rank-one construction. For $M=1$ we use the additional
residue calculation on p.~\pageref{par:mass-one-residue}.
Thus, given a positive triangular principal map in the old current
algebra with all simple axes nonzero, we can compare it with its
diagram conjugate. Existence of the maps is a separate part of
the induction.

The two-Fock splitting argument and the coprime, pair-pair, and three-cycle
initial-symbol reductions above apply in physical unit-covariance
coordinates, with $\lambda=\sqrt M$, $q=\lambda Q$ (so $Q$ here denotes a charge vector),
$H=\lambda\rho$. There remain the lower equations for three-cycles
and the corners parallel to roots. We use the invariant symbols above.
The Wick identities specialize directly to the physical parameters.
We check the required nonvanishing as a function of $M$ below.

\paragraph*{A normalized lower-symbol system.}
Write $x^{[s]}$ for entrywise powers and $\circ$ for entrywise multiplication. In the next formulas $h$ counts slots and $N$ denotes the squared length of $Q$. Project vectors and operators to $\mathbf1^\perp$, writing $P$ for
this projection. Set $R_{ij}=1/2$ for $i<j$, $R_{ji}=-R_{ij}$,
$R_{ii}=0$, and $A=P(\operatorname{diag}\rho-R)P$. Put
\[
 \begin{gathered}
 N=(Q,Q),\quad V=Q-2\rho,\quad Q_2=P Q^{[2]},\\
 a=Q_2-AQ,\quad d=A^{\mathsf T}Q,\quad b=Q_2-2d-AQ+3P\rho^{[2]}.
 \end{gathered}
\]
Let $c$ multiply $\partial^2 e^q$ in the stress variation.
After imposing $(Q,x)^2\mid P_W$, write $x,y$ for the oscillators of indices one and two. Use coefficients
$P_W=M(Q,x)^2(r,x)$, $B_{\rm phys}=\lambda B$ for the term
$y^{\mathsf T}B_{\rm phys}x$, and $C_{\rm phys}=M C$ for
the coefficient of the depth-three oscillator.
Write $K$ for the skew part of $B$. The scaled Virasoro-primary
equations are
\begin{align*}
 Y={}&K(3Q-8\rho)+\tfrac12 cM(a,Q-4\rho)Q
          -c(MN/2+8)a+cQ_2,\\
 r={}&Y/N-Q(2Q+MN V/2,Y)/(3N^2),\\
 B={}&K+cP\operatorname{diag}(Q)P
      -\tfrac12 cM(Qa^{\mathsf T}+aQ^{\mathsf T})
      -\tfrac12 M(r,V)QQ^{\mathsf T},\qquad C=(2cd-BV)/3 .
\end{align*}
Indeed the rank-one matrix on $r$ before inversion is
$NI+2QQ^{\mathsf T}+MNQV^{\mathsf T}/2$ and $(Q,V)=0$.
To obtain these equations, extract the poles of orders three
and four in the variation of $T(z)W(w)$. The Heisenberg current
on the charged polynomial is
\[
 q_i z^{-1}+x_i+y_i z+z_i z^2+\cdots+
 z^{-2}\partial_{x_i}+2z^{-3}\partial_{y_i}+3z^{-4}\partial_{z_i},
\]
with projected derivatives placed on the right, and $z_i$ the
index-three oscillator. The neutral cubic in these conventions is
$\sum_i :J_i^3:/3+\lambda{:}J^{\mathsf T}A\partial J{:}
+(M/2)(\rho^{[2]},\partial^2 J)$. This is
the actual neutral primary cubic with leading symbol
$\sum x_i^3/3$. Its terms of derivative degree one and two carry
factors $\lambda$ and $M$, respectively, by the ordered Miura product.

Here $L_0$ denotes the linear form $(Q,x)$. With $G(x)=2L_0(r,x)Q+L_0^2r$, put
\begin{align*}
 T(x)={}&M(b,G(x))+2(r,x)(x,Q_2)+4L_0(x,Q\circ r)\\
       &\hspace{5mm}+(x,(4\operatorname{diag}Q-6A)Bx)
           +3(C,x^{[2]}),\\
 U={}&M\{Bb+(6\operatorname{diag}Q-12A+3A^{\mathsf T})C\}
                      +4\operatorname{diagvec}(B).
\end{align*}
One necessary quadratic equation is $T(x)=L_0(U,x)$ for all $x$.
With $\dot W$ the variation of $W$, this equation states that $W_{(3)}\dot W$ is a
translation, after division by its common factor $M$.
It follows directly by polarized skew symmetry for the two cubic
fields: the mode-three self-product is a multiple of the stress
at weight two and its linearization is a multiple of $\partial^2e^q$.
For the left and right cubic actions the skew correction terms are
translations. Thus twice the class of $W_{(3)}\dot W$ modulo
translations is zero. In grade two above a zero ground, the
translation of $(U,x)e^q$ has pure part $(q,x)(U,x)$ and
depth-two component $U$. Contracting the normalized cubic with
the oscillator polynomial gives precisely $T,U$ above. In the
three-cycle case one also has
\[
          (x^{[2]},Bx)=2(Q,x^{[2]})(r,x)\quad\text{if }(Q,x)=0.
\]
This is the all-state first-mode relation for $Y_a$ above applied to the
cubic and its own pure coordinate. All projections remain in these
formulas, including those from $Q^{[2]}$ at inactive coordinates.

\paragraph*{Three active slots.}
Use the first orientation $Q=(m,n,-m-n)$ at the three active slots
with consecutive gaps $m,n\ge1$. Write $I$ for these slots and
$O$ for the others. On any inactive coordinate $l$, the last displayed
cubic relation first forces $K_{lj}=\kappa_l Q_j$: compare the
coefficient of $x_l^2$ after removing the trace constraint by common
translation. Comparing the coefficient of $x_l$ gives
$\kappa_l=-2r_l-cMa_l/2-3c/h$; here $(Q,x^{[2]})$ is not
divisible by $(Q,x)$ in a three-cycle. The same coordinate of the
preceding Virasoro system yields
\[
  r_l=8ca_l/N-2c/h,\qquad
  \kappa_l=c/h-c(16/N+M/2)a_l .
\]
In particular all inactive rows depend on $c$ alone. For clarity
$a_l=-\sum_{j<l}Q_j$ at inactive positions. Outside the minimal
consecutive interval containing the three active slots this is zero.
Direct substitution gives
$r_l=-2c/h$, $B_{lj}=0$, $B_{jl}=-2cQ_j/h$, $C_l=0$ there.
These are exactly the coefficients of the forced spectator
completion of the variation of the interval stress. In detail the
bare primary cubic separates as the interval primary cubic plus
$2J_{\rm mean}T_{\rm interval}+\lambda\overline\rho\,
\partial T_{\rm interval}$ and a purely transverse field, by
splitting the ordered Miura product. Subtracting the corresponding
variations leaves a local stress and cubic. Their Virasoro-primary
and cubic-high equations hold on the interval: all cross terms in
the split identity use only these Virasoro and Heisenberg identities,
and the above outside coefficients are their exact variations.
Equivalently one can apply the explicit formulas for $T,U$ to
interval coordinates after substituting these outside rows; the mean
and background terms cancel. This proves the forced completion with the Miura first-derivative coefficient scaled by
$\lambda$, and does not assume extension of a derivation to a larger VOA.

We may thus put $h=m+n+1$, $I=(1,m+1,h)$. Write
$e_1',e_2',e_3'$ for the three active coordinate units,
$u_i=e_i'-e_3'$ for $i=1,2$, and $\kappa=\sum_{l\in O}\kappa_l$.
We use $k$ now for the remaining skew coefficient. The row sums of $K$ and skew symmetry leave exactly
\[
 K_{II}=\tfrac13\kappa(Q_I\mathbf1_I^{\mathsf T}
                       -\mathbf1_IQ_I^{\mathsf T})
                +k(u_1u_2^{\mathsf T}-u_2u_1^{\mathsf T}).
\]
Thus only $k,c$ are unknown. Evaluate the quadratic high row at $x=u_2$
and the cubic all-state row at the active vector
$(m+2n,-2m-n,m-n)$. With columns $k,c$ their determinant is
\[
 -\frac{27mn(m+n)}{2(m^2+mn+n^2)^2}\,P(m,n,M).
\]
Here $P(m,n,M)$ is the integer polynomial tabulated on p.~\pageref{par:tangent84}, linear in $M$.
In the variables $u=m-1,v=n-1,z=M-2$ all its 84 nonzero
coefficients are positive, ranging from 6 to 35566, and
the constant coefficient is positive. The certificate
\path{checks/dec04/certificates/all_rank_tangents/three_jet.py} proves the identity in
$\mathbb Q(m,n,M)$, using the five consecutive runs of lengths
$1,m-1,1,n-1,1$. Components are polynomials in the position in a
run. Prefix sums in the ordered matrix $R$ and scalar products are
evaluated by the elementary Faulhaber recursion, without sampling
any gaps. As a direct check with no appeal to interval restriction,
\texttt{three\_jet\_padded.py} evaluates the full same two rows
over $\mathbb Q(m,n,M,e,f)$, where $e$ and $f$ are arbitrary
numbers of exterior spectators; it proves the determinant is this
very same polynomial, independent of both. The program also matches every one of the 42 independently
given mass-one coefficients obtained by subtracting the table columns. Thus $k=c=0$ identically
on the required integral range. The reversed orientation follows
from diagram duality.

\paragraph*{The first symbol on a root diagonal.}
Let $Q=m(e_i-e_j)$, $m=j-i$, and let $l=x_i-x_j$. We have already treated $h=2$.
For $h\ge3$ and $m=1$ we may first kill the stress variation by
a current $a(-1)e^q$. Its stress action is
$-\tfrac12(a,q-2H)\partial^2 e^q$ by skew symmetry and
$q\ne2H$. At $m>1$ the next metric argument does not require
this normalization. Along $l=0$ every invariant charge derivative vanishes.
For the pair discriminant $A=l^2$, the ground first-mode derivation
has $b(A)=4M m(m-1)$. The local metric is $g(A,A)=8A$, so the same
metric-variation identity as at a pair-pair divisor implies $DA=0$,
where $D$ here is the derivation of pure symbols on the diagonal;
$4M m(m-1)\ne4$. At $m>1$ this already annihilates the whole
initial pure-symbol action. In fact for every invariant $B$ the
metric $g(A,B)$ is divisible by $A$, hence $Dg(A,B)=0$.
The gradient of $A$ and the restriction $DA$ are both zero, so
the other side of the metric variation equals $b(A)DB$.
This nonzero scalar forces $DB=0$.

At $m=1$ one can use the first-normal coefficient of the cubic
simple-pole identity, with no mass-dependent cubic recurrence as
an assumption. For $h\ge3$ put $F_4=W_{(1)}W$ and $F_5=W_{(1)}F_4$.
Write $p_s=\sum_i x_i^s$. The diagram-odd weight-six PBW states are spanned by
$\partial F_5,{:}T\partial W{:},{:}(\partial T)W{:},\partial^3W$,
using even stress and quartic and odd cubic and quintic.
For $h\ge5$ the length-five oscillator symbols of the first three are independent.
they contain the fifth invariant differential, and the two separate
differentials $p_2\partial p_3$ and $p_3\partial p_2$, where
$p_2,p_3,p_5$ are algebraically independent. These three symbols,
and the oscillator-length-five part of $W_{(0)}F_4$, depend only on
the bare highest polynomials and one contraction. They are independent
of $M$. Indeed, on the trace-zero hyperplane, the highest polynomials of $T,W,F_4,F_5$ are
\[
 \tfrac12p_2,\qquad \tfrac13p_3,\qquad
 G_4=p_4-p_2^2/h,\qquad G_5=4p_5-8p_2p_3/h .
\]
The last two are consecutive contractions with the projected gradient of $p_3/3$. The length-five simple pole is
\begin{align*}
 \partial(\nabla W)\cdot\nabla G_4
 &=8\sum_i x_i(\partial x_i)(x_i^3-p_2x_i/h-p_3/h)\\
 &=\tfrac85\partial p_5-\tfrac8{3h}p_2\partial p_3-\tfrac4h p_3\partial p_2\\
 &=\tfrac25\partial G_5+\tfrac{16}{5h}\tfrac{p_2}2\partial(\tfrac{p_3}3)
      -\tfrac{24}{5h}(\partial\tfrac{p_2}2)\tfrac{p_3}3 .
\end{align*}
Here $\nabla W$ denotes the gradient of the highest polynomial. For $h=3,4$ there is no independent quintic generator.
The same subtraction still kills the entire length-five symbol,
and $p_2\partial p_3,p_3\partial p_2$ are independent since
$p_2,p_3$ are. Thus in all cases the difference lies in
$\mathbb C\partial^3W$.
The remaining multiple of $\partial^3W$ has no bearing on a first
normal coefficient of a variation. This argument also justifies the
mass-independence of the pure-symbol equation used in the preceding
three-cycle Darboux reduction.

At a simple-root corner there are no strictly internal slots.
The first-mode ground terms $b_W,b_{F_4}$ vanish on its root
diagonal, since the ordered cubic and quartic double-contraction
ground polynomials scale by $M$ and already vanish there at unit
mass. Writing $Q_s=\sum_l q_lx_l^s$ for the scalar moments again, the ratios $Q_2/(q,x)$ and $Q_3/(q,x)$ in the first
normal symbol are also unchanged. Here is the first-normal calculation in this case. Put $L=(q,x)$, $u=x_i=x_j$ on the diagonal, $d_l=x_l-u$ for $l\ne i,j$, and $E_s=\sum_l d_l^s\partial_{d_l}$. Write $F$ for the restriction of the pure cubic variation. Let $\mathcal A,\mathcal A_4$ be the pure first-mode operators of $W,F_4$ on the diagonal. Since the ground terms vanish, on a homogeneous polynomial of degree $a$ they act by
\[
 \mathcal A=E_2+2au,\qquad
 \mathcal A_4=4(E_3+3uE_2+3au^2)-4ap_2/h .
\]
Indeed the vector fields differentiate the differences $d_l$ by the corresponding differences of gradient entries.

In the variation of $W_{(0)}F_4$, the term with varied left input has first normal coefficient $\mathcal A_4 F-(12u^2-4p_2/h)F$, by skew symmetry and $\partial_q G_4/L|_{L=0}=12u^2-4p_2/h$. The right variation contributes $4u\mathcal A F$, since the pure variation of $F_4$ is $2\mathcal A F$ modulo $L$ and $\partial_q(p_3/3)/L|_{L=0}=2u$. The pure variation of $F_5$ modulo $L$ is $\mathcal A_4 F+2\mathcal A^2F$. The first-mode operators preserve $(L)$, so omitted multiples of $L$ do not affect this last expression. Translation on a charged pure symbol multiplies by $L$. Since the stress is fixed, subtracting the three terms just computed in the neutral identity gives
\[
 0=\tfrac35\mathcal A_4 F+4u\mathcal A F-\tfrac45\mathcal A^2F
       +(-12u^2+12p_2/(5h))F
   =-\tfrac45(E_2^2-3E_3)F .
\]
For the last equality, use $\mathcal A^2F=E_2^2F+14uE_2F+(6E_2u+48u^2)F$ and $E_2u=-\sum_l d_l^2/h=-p_2/h-u^2$. This operator preserves the exact monomial support set. On a single
variable it takes $x^3$ to $3x^5$. At two variables it takes
$x^2y,xy^2$ to $4x^3y^2-x^2y^3$ and $4x^2y^3-x^3y^2$.
At three variables the coefficient at $x^3yz$ of its value on $xyz$
is $-1$. Thus it is injective on every support set and $F=0$.
All pure generator symbols now vanish on the diagonal by the
recursive first-mode construction and then on every state by
normal products and translation.

\paragraph*{The ramified first-normal coefficient.}
For principal states $b,c$ with pure symbols $B,C$, put
\[
 D_1(B)=P_b/(q,x)\bmod l,\qquad k_B=\partial_qB/(q,x)\bmod l.
\]
Write $g(B,C)=\nabla B\cdot\nabla C$ before restriction. The ordered first-mode identity in physical Euclidean coordinates is
\begin{align*}
 D_1g(B,C)={}&\nabla B\cdot\nabla D_1(C)+\nabla C\cdot\nabla D_1(B)\\
 &+(k_B+b(B))D_1(C)+(k_C-b(C))D_1(B)-2\nabla C\cdot Y_b .
\end{align*}
Gradients on the right are tangential. Indeed the neutral-left first mode on a pure variation $P_c$ is $\nabla B\cdot\nabla P_c+b(B)P_c$. Reversing the other term by skew symmetry subtracts one translation times the second mode, whose pure restriction is $2b(C)D_1(B)+2\nabla C\cdot Y_b$. Further translations vanish modulo $L^2$. These two terms give the displayed signs.

Take $C=A=l^2$ in the \emph{second} slot. At a generic double root the pair discriminant is a local invariant coordinate, since the other roots are simple and distinct from the pair. Its finite Taylor jet in the invariant coefficients suffices in these differential identities. We have $\nabla A=0$ along the diagonal, $k_A=4$ and $b(A)=4Mm(m-1)$. Since $g(B,A)=2A\,(\partial_q B/L)$ before restriction, applying $D_1$ gives $2k_B D_1(A)$. Subtracting this from the right hand side eliminates the unknown $Y_b$ and gives
\[
 D_1(B)=\nabla B\cdot\nabla\ell+(b(B)-k_B)\ell,\qquad
 \ell=D_1(A)/(4Mm(m-1)-4).
\]
These are the first-normal symbols of the current with coefficient
$\ell$, if it is linear. Evaluation of the derivative of the
ordered Miura characteristic polynomial at its common double root
shows that $\ell$ has only possible simple poles at $d_l=0$.
At a collision of the pair $i,j$ with a third coordinate $l$ (internal for $i<l<j$ and external otherwise), for its centered quadratic discriminant
$r_2=\sum(x_a-\overline x)^2$, the ground coefficient is
$2Mm(m-1)$ on an external spectator and $2Mm(m-2)$ on an internal
spectator. Both follow from the two-derivative contraction term
$q_v(q_u-\lambda)$ in the ordered pair sum. The residue of the
display at $r_2$ is $(b(r_2)-4)\operatorname{res}\ell$, as
$k_{r_2}=2$ and the normal derivative term supplies $-2$.
For $M\ge2$ neither $Mm(m-1)$ nor $Mm(m-2)$ can equal two:
in the first case a positive product is at least $2M$, in the
second at least $3M$. At $M=1$ only $m=2$ and an external
spectator can survive. In this case write $k=i+1$ for the
internal slot and $E_j=\sum_{l\ne i,i+2}d_l^j\partial_{d_l}$,
where $d_l=x_l-u$ and $u=x_i=x_{i+2}$. The formula for $D_1$ on the cubic reads
$D_1(W)=(E_2-2d_k)\ell$, a polynomial. Group the Laurent monomials
of $\ell$ by their set of negative exponents. For a maximal
nonempty such set $S$, the numerator $R_S$ over
$\prod_{a\in S}d_a$ satisfies
$(\sum_{a\notin S}d_a^2\partial_{d_a}-2d_k)R_S=0$ by taking the
coefficient of these poles. The highest power in each remaining
variable forces $R_S$ to be a multiple of $d_k^2$. Homogeneity
gives $|S|=1$. Subtract a polynomial current to leave
$\ell=\sum_{a\,\mathrm{external}}c_a(d_k^2/d_a-d_k)$,
for which $D_1(W)=0$.
On $F_4$ the same formula is
\[
 D_1(F_4)=4\{E_3-2d_k^2+3u(E_2-2d_k)\}\ell
       =4d_k^2\sum_a c_a(d_k-d_a).
\]
Here $b_{F_4}=-8d_k^2-24ud_k$ follows from the displayed ground
formula on p.~\pageref{par:mass-one-residue}.
Since the cubic variation now has pure symbol in $(L^2)$,
its self-product gives $D_1(F_4)=-2(x^{[2]},Bx)$ on the diagonal
by the ordered identity. The symmetric part of $B$ in the
Virasoro formula contributes zero since both endpoints agree.
The skew part has zero row sums, hence gives only terms in
$d_a^2d_b-d_b^2d_a$ after translating all coordinates by $-u$.
Comparing partners $d_a^2d_k,d_k^2d_a$ forces every $c_a=0$.

All poles are therefore absent. The
polynomial $\ell$ is homogeneous linear and one actual current
subtraction puts every state in the squared-normal gauge.

\paragraph*{The remaining root calculation.}
Write $s=P(e_i+e_j)$, $p=s/2$, $\overline\rho=(\rho_i+\rho_j)/2$,
$\tau=Q^{[2]}+2RQ$. It has endpoint entries $m(m-1)$, all $m-1$
interior entries $-2m$, and zero outside. In the preceding scaled
variables $a=\tau/2-\overline\rho Q$, $d=\tau/2+\overline\rho Q$.
On the root diagonal the all-state first-mode equation forces
$B(Q^\perp)\subseteq\mathbb CQ$, since all invariant charge
derivatives vanish and the invariant gradients span $Q^\perp$.
The symmetric part of $B$ in the Virasoro row already has this
property. Here $k$ is now a vector. Hence $K=Qk^{\mathsf T}-kQ^{\mathsf T}$, $(k,Q)=0$.
For $x\perp Q$ set $u=x_i=x_j$ and $A_e=\sum_{i<l<j}(x_l-u)^e$.
Substitution of the displayed Virasoro system gives
\[
 r_\perp=k+cp-c(Mm^2+8)\tau/(4m^2).
\]
Write $S=(s,x)$ and $t_0=(\tau,x)$. The quadratic $T(x)$ on this
diagonal reduces to
$3t_0(k,x)+c\{(\tau,x^{[2]})-5St_0/2-3Mt_0^2/4\}$.
Indeed $Bx=Q(k+cp-cMa/2,x)$; in $T(x)$ the term involving $G$
vanishes there. Using $S=2u$, $t_0=-2mA_1$ and
$(\tau,x^{[2]})=2ut_0-2mA_2$ gives the exact equation
\[
        6 A_1((k,x)-cu)+c(3Mm A_1^2+2A_2)=0.
\]
For $m\ge3$, take two internal coordinates with values $1,-1$
relative to $u$. This forces $c=0$, then $k=0$ and all variations
vanish.

For $m=2$ the sole internal coordinate gives
$k=cp+c(3M+1)\tau/12$. Inserting this in the same formulas
gives $r_l=-2c/h$, $B_{lj}=0$, $B_{jl}=-2cQ_j/h$, $C_l=0$
outside the consecutive three-site interval. These are the precise
spectator completion just proved above. In the local three-site
coordinates, $Q=(2,0,-2)$, $\rho=(1,0,-1)$, so direct substitution
in $T(x)-(Q,x)(U,x)$ at $x=(1,0,-1)$ gives $48(2M-1)c$.
The verification program \path{checks/dec04/certificates/all_rank_tangents/gap_two.py}
computes this row symbolically. Its separate version
\texttt{gap\_two\_padded.py} computes the full $h$-coordinate row
over $\mathbb Q(M,e,f)$ for arbitrary outside-run lengths and gives
$96M-48$ exactly, without stripping any spectator. Hence $c=0$ and this corner vanishes.

For $m=1$, subtract $c$ times the actual elementary Virasoro axial
variation. Its pure symbols belong to $((q,x)^2)$ by the rank-one
Miura factorization: the basic varied stress is
$\partial^2e^q$, whose pure symbol is $(q,x)^2$; neutral-left
normal products preserve this divisibility. In a charged-left normal
product the first correction contains $L\sigma(b_{(0)}d(a))$,
which is still in $(L^2)$, and all later ones carry $L^2$ already.
Translations multiply the pure symbol by $L=(q,x)$.
This proves the assertion on all states of the parabolic tensor product,
hence on its principal subalgebra. Now $c=0$. Put
$\theta=(k,V)$ and $b_0=\overline\rho$. Then
\[
 r=k+(4-M)\theta Q/6,\quad
 B=Qk^{\mathsf T}-kQ^{\mathsf T}-M\theta QQ^{\mathsf T}/2,\quad
 C=-\theta Q/3.
\]
Here $AQ=s+b_0Q$ and $A^{\mathsf T}Q=b_0Q$. Substitution in
$T(x)-(Q,x)(U,x)$ gives identically
$6(Q,x)((A-b_0)k+\theta s/2,x)$. For example the terms in
$(Q,x)^2$ on each side are both
$M\{(b,k)+3b_0\theta\}(Q,x)^2$; cancellation of the remaining
terms uses $6(4-M)\theta/6+(M-1)\theta=3\theta$.
Thus $k+\theta Q/2$ is a $b_0$-eigenvector of $A$.
The fundamental weight basis diagonalizes $A$, with distinct
eigenvalues $(h-2j)/2$, by $A^{\mathsf T}\alpha_j=(h-2j)\alpha_j/2$.
The indicated eigenspace is $\mathbb C\omega_i$, whereas
$(\rho,k+\theta Q/2)=0$ and $(\rho,\omega_i)=i(h-i)/2\ne0$.
This gives $k=0$, then $r=B=C=0$.

Finally the raw axial variation is noninner. Its first-normal
coefficient vanishes on every invariant. If it came from an
ambient current with coefficient $\ell$, the value on the pair
discriminant would be $(b(A)-4)\ell=-4\ell$ on the diagonal.
Thus $\ell$ is a multiple of $(q,x)$ and the current is a
multiple of $\partial e^q$, with identically zero zeroth mode,
contradicting the nonzero stress change. This proves the quotient
is exactly the claimed line on all simple axes. A root torus
independently matches all nonzero simple classes. Matching the
remaining charges by locally nilpotent positive current zero modes
then terminates on the finite set of possible charges of a fixed
set of principal generators. Thus the conjugacy argument and the gluing on successive sheets extend to every rank in which the two triangular maps exist.

\subsubsection{Correcting the endpoint screenings}\label{detail:terminal-screened-tangents}
\label{ho2:sec:terminal-screened-tangents}
The comparison at the last charge initially gives a correction
in the full Fock space $F_p$. To keep the prescribed smaller
algebra, the correction must lie in the common kernel of its
screenings. Each screening measures one obstruction, and a
single weight-one field removes them simultaneously.

Let $N=m+1\ge3$, $M\ge1$, $H=\sqrt M\rho$, $p=\sqrt M(1,\ldots,1,-m)$. Here $N$ again counts slots. The old simple roots are $\alpha_1,\ldots,\alpha_{m-1}$. We use these conventions for the endpoint correction in Theorem~\ref{thm:cutinduction}.

\paragraph*{A derivation into a Fock space of ground weight one.}
Use either screening momentum $b\alpha_i$, with $b^2-\sqrt M b=1$, and put $\mu=p+b\alpha_i$. The ground $e^\mu$ has weight one, since $(p,\alpha_i)=0$ and $p$ has weight zero. Put $F=F_\mu$, $W=\mathcal W^{t-N}(\mathfrak{sl}_N)$ in its neutral Miura realization. A weight-preserving vertex derivation $d:W\to F$ commuting with translation has the form $c(e^\mu)_{(0)}|_W$. The charged-left action on a neutral state is defined by $Y^{\rm op}(v,z)a=e^{z\partial}Y(a,-z)v$.

Set all oscillators of index at least two to zero, write $x$ for the remaining oscillator, and put $L=(\mu,x)$. We first show that modulo $L$ the pure symbols of a derivation agree with those of a scalar multiple of the zero mode of $e^\mu$. Denote the resulting polynomials for $a\in W[s]$ and $d(a)$ by $A_a$ and $P_a$. Their degrees are $s$ and $s-1$ respectively. We work on the traceless Cartan and on its hyperplane $L=0$. Write a bar for restriction to this hyperplane and put $v_a=\overline{(\mu,\nabla A_a)}$. The zero-product equation is
\[
 v_a\overline P_b=v_b\overline P_a .
\]
Indeed a pure oscillator term in a neutral-left residue comes from exactly one contraction with the exponential, giving $(\mu,\nabla A_a)P_b$. In a charged-left residue skew-symmetry gives the opposite term modulo $L$, since translation multiplies a pure charged symbol by $L$. The neutral $C_2$-Poisson bracket vanishes on the principal Kostant slice, and $d(C_2W)$ has zero pure symbol modulo $L$. For the latter assertion the neutral-left minus-two product requires a Taylor derivative of a creation oscillator, and charged-left skew terms contain a translation. These observations also show directly that a ground zero mode has pure symbol $-v_a$ modulo $L$.

The Miura generators give all symmetric power sums, so the corresponding moments are $\sum_j\mu_jx_j^d$, $1\le d<N$, up to combining previous moments with polynomial coefficients. The constant moment vanishes. Group the coordinates having equal $x_j$. The Vandermonde determinant gives simultaneous vanishing of the moments precisely when the sum of the $\mu_j$ in each group is zero. Each entry of $\mu$ is nonzero. Thus a partition into $s$ such groups has $s\le\lfloor N/2\rfloor$, and its locus in the traceless hyperplane has dimension $s-1$.

For $N\ge5$ this is at most $N-4$, whereas a divisor in $L=0$ has dimension $N-3$. For $N=4$ a divisor would require two opposite pairs. The entries are $\sqrt M+b,\sqrt M-b,\sqrt M,-3\sqrt M$. Pairing the last would require $b=\pm2\sqrt M$, inconsistent with its equation for every positive integral $M$. Thus in these sizes the moments have no common irreducible factor.

The proportionality of the $v_a$ to $\overline P_a$ gives a polynomial common multiplier: any denominator in a reduced fraction would divide every moment. The two degrees agree, so the multiplier is constant.

For $N=3$ the hyperplane is a line. The cubic moment is a nonzero quadratic there, and any homogeneous quadratic is a multiple of it. To see nonvanishing in every size, the form $\sum_j\mu_j x_j^2$ is nondegenerate on $\{\sum x_j=\sum\mu_j x_j=0\}$: the radical on $\mu^\perp$ is precisely the constant vector, removed by $\sum x_j=0$. Thus the same zero-product identity determines the multiplier for every state in size three too.

Subtract this scalar multiple of the ground zero mode. Now $P_a=LH_a$ for all $a$. In the neutral-left mode-one product, the pure symbol modulo $L$ is $v_a\overline H_b$. Indeed a single contraction with an index-one creation oscillator differentiates $P_b$. Contributions from contractions only with the exponential multiply $P_b$, and an index-two oscillator requires a pole of order at least three. In the last case the needed Taylor derivative leaves a higher oscillator. The charged-left term has the same sign in mode one. Since $P_{a_{(1)}a}=0$ modulo $L$, this gives $2v_a\overline H_a=0$. In particular $P_W$ is divisible by $L^2$ for a primary cubic $W_3$ with nonzero cubic symbol (here $P_W=P_{W_3}$). Polarizing with $W_3$ gives $P_a\in(L^2)$ also when $v_a=0$. The stress tensor has no allowed charged derivative term at oscillator grade one, so $dT=0$. At grade two the only possibilities are
\[
 d W_3=k\,\mu(-1)^2e^\mu+Y(-2)e^\mu,\qquad Y\in\mathfrak h.
\]
This vector is Virasoro primary since $dT=0$. The $L_1$ equation gives $Y=-2k\mu$ using $(\mu,\mu-2H)=2$. The $L_2$ equation is
\[
 0=k(\mu,\mu)+2(Y,\mu-3H)=3k\bigl((\mu,\mu)-4\bigr).
\]
But $(\mu,\mu)=M m(m+1)+2b^2>4$, so $d W_3=0$. The two fields $T,W_3$ vertex-generate. In fact the pure symbol of the first product of power sums of degrees $3,s$ is $3s(p_{s+1}-p_2p_{s-1}/N)$, with $p_j=\sum x_i^j$. Successive products generate each strong generator modulo the fields of lower spin by the freely generated principal PBW presentation. This proves the derivation assertion.

\paragraph*{Simultaneous correction.}
For $1\le i<m$ let $S_i$ be the screening of momentum $b\alpha_i$. Arakawa--Frenkel's screening description \cite[(3.16), Theorem~5.2]{AF}, applied to the old vacuum and tensored with its transverse Fock, gives
\[
 E_p=\mathcal W_{m,\mathrm{vac}}\otimes F_{p,\mathrm{transverse}}
 =\bigcap_{i=1}^{m-1}\ker(S_i:F_p\longrightarrow F_{p+b\alpha_i}).
\]
Fix one of the two dual screening conventions throughout. The maps commute with the full principal action by the ordered Miura coproduct and with translation.

Suppose the product and translation defects of a graded cochain $h:W\to F_p$ take values in $E_p$. Each $S_i h$ is then a derivation as above, including the charged-left identity by skew-symmetry. Write $S_i h=c_i(e^{p+b\alpha_i})_{(0)}$.

For $u=a(-1)e^p$, the only residue defining $S_i u$ is its contraction with $a(-1)$, giving $-b(\alpha_i,a)e^{p+b\alpha_i}$ times the nonzero cocycle normalization. Choose $a$ to give all $c_i$; the old simple roots are linearly independent. Since $S_i(u_{(0)}v)=(S_i u)_{(0)}v$ for $v\in W$, the cochain $h-u_{(0)}|_W$ takes values in $E_p$. This proves the correction without assuming a charged diagonal or a regular Flohr category.

\subsubsection{Gluing the two cuts}\label{detail:terminal-two-cut-gluing}
\label{ho2:sec:two-cut-const}
Assume that the smaller embeddings have nonzero simple axes and
agree with the ordered Miura maps on every proper root face.
In the raw stress coordinates we compare the two trial maps of
Theorem~\ref{thm:cutinduction} first below the terminal charge
and then at that charge. In the second step the screening
correction keeps the comparison inside the prescribed parabolic.
We give the details for $M\ge2$. At $M=1$ the theorem includes
one further term, the first full-length hook.

\paragraph*{The marked size-three base.}
The exact calculation on p.~\pageref{par:marked-raw-base} puts both
simple faces of the split parent in the same raw rank-one
normalization for every $M\ge2$, including the mass-two extra channel.
The exponential $\exp(2E)$ of that calculation preserves the three-slot algebra and
the first root face, and matches the complete stress and cubic on the
second. This fixes a common normalization on the two faces.
For a two-slot Miura factor the primary cubic term vanishes,
so only its Virasoro generator enters the spectator correction.

For the step from $m$ to $N=m+1$ slots, in the physical positive root cone write a charge as $\sqrt M\gamma$
with nonnegative simple-root coordinates $\gamma=(\gamma_1,\ldots,
\gamma_m)$. Put $P=(1,2,\ldots,m)$ in those coordinates, so that
$p=\sqrt M P=\sqrt M(1,\ldots,1,-m)$ in trace-zero slot coordinates.
For a finite componentwise lower ideal $C$ of charges let $A_C$ be
the quotient of the nonnegative-charge lattice vertex algebra by
all charge sectors outside $C$. Since charges add, the excluded
sectors form an ideal. This gives a vertex algebra quotient
even though the shifted conformal weights of the whole algebra
need not be nonnegative.
Use $C=[0,P]$ and $C^-=C\setminus\{P\}$. In particular $F_p$
is a square-zero ideal in $A_C$, annihilated by every strictly
positive charge.

We construct a stress tensor and cubic from each end. For the
left cut the normalized fundamental components on sheets $j<m$
come from the terminal $(j+1)$-slot fields by ordered Miura
composition with the spectators. The stress potential has their
previously chosen coefficients in the ground coordinate $x=K_1$ through $x^{m-1}$. At $j=m$ choose
any cubic vector in the determinant and any coefficient of
$\partial^2x^m$. Such a trial needs no endpoint OPE calculation.
Use the analogous trial from the other end, by diagram reversal
and the sign of the principal cubic under reversal, to obtain the
right construction. The zero-charge components of the two are the
same ordered neutral Miura fields. Their simple-axis classes can be
matched by a lattice-torus automorphism on the right: the root
characters are independent and each class is nonzero. Only the right
trial will be transported by further gauges.

The left trial restricts to a homomorphism from $\mathcal W_N$
into $A_{C^-}$. In fact every vertex relation among the neutral strong
generators, evaluated in the trial fields, vanishes on the first
proper root face by the construction in Section~\ref{ho2:sec:terminal-cubic-lift}.
In the polynomial current algebra its discrepancy can therefore
have only length-$m$ polynomial partitions. Such a partition has outer
sheet at least $m$; at sheet $m$ it is exactly the determinant. Its
lowest physical charge is $P$ and every other charge lies above $P$.
There is consequently no relation discrepancy in $C^-$. This reasoning
applies to any vertex word, without a bound on its conformal weight.
Likewise the right trial restricts to a homomorphism into
\emph{all} of $A_C$: the right outer sheet is $\gamma_1\le1<m$,
whereas its only possible relation discrepancies have right outer sheet
at least $m$. Denote this latter homomorphism by $R$. Both maps carry
the source Hamiltonian and physical translation to the common ones;
charged stress corrections of the form $\partial^2V$ do not change
these operators.

Match the left and right maps on $C^-$ in order of increasing charge
height. At the first charge $\gamma$ where they differ, the difference,
on \emph{every source state}, is a homogeneous vertex derivation
into the ordinary $F_{\sqrt M\gamma}$ of the neutral embedding.
This follows by subtracting their full product identities: the only
uncancelled terms with total charge $\gamma$ and one changed input
have their other input at zero charge. The inward and opposite module
operators on that Fock are precisely those induced by the ordinary
lattice products. The derivation calculation in Section~\ref{detail:uniform-marked-tangents} makes this discrepancy
the zero mode of a weight-one charged state. At a simple root
this uses the preceding matching of tangent classes. Apply its
exponential, with the required sign, to $R$ only. This terminates in
$A_C$ since the charge is positive and the charge set is finite.
It preserves all already matched components (incomparable components
of the same height are unaffected as well). It also preserves the form
of the stress $T_0+\partial^2V$: skew symmetry on a weight-one state
$u$ cancels the translation and energy terms in $u_{(0)}T_0$, and
every remaining term is divisible by $\partial^2$. As a zero mode
commutes with translation, the assertion persists after exponentiation.
After finitely many steps $R$ agrees on $C^-$ with the left map.

Choose homogeneous representatives of all source states as words in
its strong generators, choosing one linear PBW section. Evaluating them
in the uncorrected left trial inside $A_C$ gives a linear map
$L:\mathcal W_N\to A_C$. Differences of its product and translation
identities are supported at $P$ and lie in
$E_p=\mathcal W_{m,\mathrm{vac}}\otimes F_p^{\mathrm{trans}}$
inside the full $F_p$. They come from words in the left parabolic
and vanish on the first coordinate face. On this sheet the
image at the leading momentum is the tensor product of the old vacuum
and the transverse Fock space. These properties belong to the
polynomial subalgebra on the first $m$ slots with its transverse factor, so a change of PBW representatives
cannot alter the quotient
assertions. The common-charge-zero input algebra preserves $E_p$
by the neutral parabolic Miura map. Consequently $R(a)-L(a)$
lies in $F_p$, and reduction modulo $E_p$ gives a degree-preserving
vertex derivation
\[
                  \mathcal W_N\longrightarrow F_p/E_p.
\]
Indeed $F_p^2=0$, all lower charges already match, and the errors from
left evaluation vanish in this quotient. This argument requires no
ideal property for $E_p$ under the full neutral Heisenberg algebra.
Only its module structure under the neutral principal image is used.

The simultaneous screening correction in
Section~\ref{ho2:sec:terminal-screened-tangents} applies to these
targets: it proves the required coprimality and nondegeneracy uniformly,
including the small-rank cases. Hence this derivation equals the
opposite zero mode of a single charge-$p$ current in $F_p[1]$ modulo
$E_p$. Apply the negative of this inner correction to $R$. Henceforth
its discrepancy from $L$ at $P$ is in $E_p$ on all states. On the
cubic this is exactly an allowed three-oscillator-level vector of
the terminal old vacuum sector. Add its genuine lift in that sector
to the left candidate. On the stress the two maps differ by a double
translation of a charge-$p$ weight-zero vector, by the preservation
under all gauges just proved. This space is the exponential ground
line, since $p$ has neutral conformal weight zero. Add the indicated
multiple of $\partial^2K_m$ to the left stress. The normalization
$K_m\in\mathbb C^* e^p$ fixes the lift. The two corrected fields
now agree with the images under $R$ throughout the chosen range
of charges. This determines the required terminal coefficients.

Every relation in these corrected fields continues to vanish on all
proper faces, which the two determinant corrections do not affect.
Choose the $N-1$ strong principal generators of weights
$2,3,\ldots,N$, expressed as fixed words in stress and cubic. For
any two of these, each singular product has output weight at most
$2N-1$. Compare it directly with the prescribed neutral PBW word
in the corrected generators. The first-face kernel
still contains only full-length partitions. At outer sheet $m$ the
remaining determinant discrepancy projects to zero at $p$ by the
last paragraph, so the injectivity of its projection to the leading Fock space
kills the entire discrepancy. All outer sheets $j\ge m+1$ begin at
weight at least $NM\ge2N>2N-1$. For clarity if $j=m+r$, $r\ge1$, and
$\lambda$ has $m$ rows, its leading charge has slot entries
$\lambda_m,\ldots,\lambda_1,-j$. The determinant has weight zero.
Adding a box to row $a$ in a shape $\mu$ of size $j_0\ge m$ increases
that ground weight by
\[
                      M\big(j_0+1+\mu_a-a\big).
\]
This follows by adding $e_{m+1-a}-e_{m+1}$ to the physical root
vector in units $\sqrt M$ and using $H=\sqrt M\rho_N$.
The first box above the full $m$-column must be added in row one and
costs $M(m+1)$; all subsequent increments are positive. This verifies
the claimed bound without a large-mass restriction. There are no
other possible residuals. All nonnegative-mode generator products therefore have precisely
the prescribed values. The irrational principal algebra is the freely
strongly generated universal principal algebra at its level. Its nonlinear
conformal-generator presentation, or equivalently PBW normal ordering
and the Wick/iterate formulas, now gives a vertex homomorphism into
the full positive lattice. Simplicity gives injectivity. The
restrictions of this map to the proper faces are exactly the
ones required at the next step of the induction. The simple axes
in the first $m$ slots remain nonzero, and the rank-one
restriction gives the new outer axis.

We can now apply the lifting argument of
Theorem~\ref{thm:cutinduction}. The nonzero rank-one coefficients
on the simple axes give the vacuum coefficient of the determinant.
The paired Schur--Weyl argument therefore identifies the resulting
algebra in the charged lattice with $V_{N,M+2}$. The normalization
of a vacuum functional and the subsequent proof of semisimplicity
enter separately, as explained in Section~\ref{sec:cut-conditions}.

\endgroup
\endgroup

\begingroup
\Needspace{13\baselineskip}
\subsection{Filtered Cartan products of principal modules}\label{app:dossier-0}
We return to the vanishing argument of Section~\ref{main:A5}.
A bound on the degree of a sphere matrix coefficient is useful
there only if vectors in the target can be obtained with control
of the degrees of the inputs. The estimate needed is particularly
simple. To span grade $\ell$ in the Cartan summand, total input
degree $\ell$ suffices.

Put $n=N$, $D=V_{n,M+2}$ and $\W=\mathcal W^{t-n}(\mathfrak{sl}_n)$. In this subsection the superscript of $T^t_{\lambda,\mu}=L(\lambda,\mu)$ is the shifted level $t$, so the affine level is $t-n$. Write $X_\lambda=T^t_{\lambda,\lambda}$, $h_\lambda=h_{\lambda,\lambda}$ and take
a fundamental decomposition $\lambda=\omega_{i_1}+\dots+\omega_{i_s}$. A vector
in $X_{\omega_i}$ has \emph{input degree} $d$ if its weight is $h_{\omega_i}+d$.
The \emph{cost} of a product is the sum of these degrees. Its Cartan projection keeps the constituent obtained by adding the labels on each axis. Write $X_\lambda[\ell]$ for the subspace of grade $\ell$, measured in each module from its own highest vector.
\begin{theorem}\label{ho1:filtered}
For $s\ge1$ and every $\ell\ge0$, the degree-$\ell$ coefficients of the Cartan projection
of the product of the $X_{\omega_{i_j}}$ span $X_\lambda[\ell]$ using inputs of
cost at most $\ell$. The insertion points vary freely.
\end{theorem}

The condition $s\ge1$ is
necessary since the empty product gives only the vacuum vector.

The two labels suggest splitting each diagonal insertion into a
pair of one-sided insertions. On a single axis the finite-dimensional
Cartan product controls the leading term. On opposite axes we use
twisted principal reduction. We then vary the insertion points
to pass from the two binary estimates to a product of arbitrarily
many diagonal fields. The argument is uniform in $n$, $k$ and
$\ell$.

\subsubsection{Identifying the Cartan channel in Fock space}\label{ho1:inputs}
Normalize roots to squared length two. Let $P_+$ denote the dominant integral
weights, $Q$ the root lattice, $\rho$ the Weyl vector, and $M=k-2$. Then
\[
 h_\lambda=M\bigl(\|\lambda\|^2/2+(\rho,\lambda)\bigr),\qquad
 h_*=-M\|\rho\|^2/2 .
\]
We use the irrational-level description of the simple
$T^t_{\lambda,\mu}$, completely degenerate fusion, the neutral Miura Cartan
intertwiner and the one-sided $C_1$-quotient dimension from the proof of Lemma~\ref{cfin:lem:special}. To see which coefficient is computed by the Heisenberg product, first fuse
all first-axis insertions of charge $\omega_i/\sqrt t$, then all second-axis insertions of charge $-\sqrt t\,\omega_i$, and finally the two results. For two insertions on the first axis with summed label $\eta$, any other fusion
label $\tau$ obeys $\tau<\eta$ in dominance and
\[
 h_{\tau,0}-h_{\eta,0}
 =\frac{(\tau,\tau+2\rho)-(\eta,\eta+2\rho)}{2t}
    +(\rho,\eta-\tau)\notin\mathbb Z.
\]
The numerator is a strictly negative rational number, and the other summand
is rational. The summed-momentum Fock space has grades $h_{\eta,0}+\mathbb Z_{\ge0}$.
Therefore only the Cartan summand can occur there. Duality gives the same
conclusion on the second axis. For a pair on opposite axes the completely
degenerate fusion rule has the single summand $T_{\lambda,\mu}$. The image
of each of these binary intertwiners in the lower-bounded Fock space is
$C_1$-cofinite by Miyamoto's image theorem \cite[Key Theorem]{MiyFusion}, so the completely degenerate
tensor-product rules apply to the image. The highest exponential coefficient
is nonzero, giving the unique Cartan map up to normalization. Heisenberg
associativity then permits regrouping the insertions in any of the collision
patterns used below. This argument also applies with arbitrary dominant
one-sided labels and uses $t\notin\mathbb Q$, which holds for every integer $k\ge3$.

The remaining question is which grades of the inputs are needed
for this channel to span each output grade.

\subsubsection{Two insertions on the same axis}\label{ho1:same}
The affine Cartan product induces the desired intertwiner under
principal reduction. We must also account for the correction
terms in representatives of cohomology classes. Their strictly
smaller input cost allows an induction.
For this argument let $\mathfrak g$ be simply laced, with principal Drinfeld--Sokolov (DS) reduction. Let $E_\lambda$ be the finite-dimensional irreducible horizontal
$\mathfrak g$-module, $P_\lambda$ its affine Weyl module and
$A_\lambda=H^0_{\rm DS}(P_\lambda)=T_{\lambda,0}$ at irrational level.
For one-sided insertions the cost is again the sum of the grades relative to the respective lowest weights.
Using $E_\lambda[\gamma]$ for the horizontal weight space of weight $\gamma$, give the horizontal space its principal grading
$E_\lambda[d]=\bigoplus_{(\lambda-\gamma,\rho^\vee)=d}E_\lambda[\gamma]$.
For $\nu=\lambda+\mu$, the genuine Cartan product
$A_\lambda,A_\mu\to A_\nu$ fills each relative grade $g$ at total
input cost at most $g$. Feigin--Frenkel duality proves the same on
the other axis. The proof uses the DS reduction of the affine Cartan
intertwiner as in \cite[Proposition~4.3]{CDNaxis} and the reduced BRST
subcomplex and filtration of \cite[Theorems~4.1 and~6.2]{KWBRST}.

\paragraph*{Horizontal evaluation.}
Write $x=\rho^\vee$ and let $\chi$ denote the principal character on
the positive simple-root spaces, with the sign chosen to cancel the
character term of the BRST differential. Extend it by zero on the
other root spaces and the Cartan. On
$\mathfrak{g}t^{-1}\mathbb C[t^{-1}]$, where $t$ here is the formal loop variable, the functional
$x' t^{-m}\mapsto\delta_{m,1}\chi(x')$ is a Lie character since the
bracket of two negative currents has depth at least two. Use it on
the PBW factor of $P_\nu$ to define
$\epsilon_\chi:P_\nu\to E_\nu$, and tensor with the ghost-vacuum
coefficient to obtain $\epsilon$ on the full BRST complex.
The resulting map is a cocycle. In conventions with
$b(z)=\sum b_n z^{-n-1}$, $c(z)=\sum c_n z^{-n}$, the terms of
$\sum J^\alpha_n c^\alpha_{-n}$ surviving against the ghost-vacuum
coefficient require $n<0$. Their affine factors vanish except at $n=-1$,
where they cancel the character term. In the normally ordered ghost
cubic a surviving triple would need two strictly positive $c$ indices
and a nonnegative $b$ index summing to zero. Such a triple does not
exist. Equivalently the cubic has ordinary ghost-loop degree zero and
the degree-zero ghost space is the exterior algebra in the $c_0$,
on which its action cannot yield the vacuum. Thus $\epsilon d=0$.
It preserves the relative DS grade, with the above grading on $E_\nu$:
a surviving affine negative generator has depth one and $x$-weight one.

With $\mathfrak b_-$ the negative Borel subalgebra, the cohomological degree-zero component $C^{-,0}_\nu$ of the reduced subcomplex is
spanned by PBW words of negative modified currents $J^{b}_{-m}$,
$m\ge1$, $b\in\mathfrak b_-$, on $E_\nu$. The remaining reduced
ghosts have a single strictly positive cohomological sign, and there are
no neutral ghosts in the principal grading. Here the subscripts on
the modified currents are ordinary affine-loop modes, independent
of their DS weights. Their modes preserve $C^{-,0}_\nu$: the ghost
correction is the current for the $\mathfrak b_-$ representation
on $\mathfrak g/\mathfrak b_-$, so their brackets are modified
$\mathfrak b_-$ currents and central terms. The positive modes
annihilate horizontal ground states, and their zero modes act there
by $\mathfrak b_-$. For every vector in the full complex and every
$b\in\mathfrak b_-$ we have
\[
                       \epsilon J^b_{-m}=0\qquad (m\ge1).
\]
The affine term is killed by $\chi(b)=0$. The bilinear ghost current
raises the ordinary ghost-loop energy by $m$, and that energy is
nonnegative. Thus on $C^{-,0}_\nu$ the map $\epsilon$ is exactly
projection onto the horizontal PBW factor.

Every homogeneous horizontal $v$ has a DS-homogeneous closed lift
$\widehat v=v+$ terms with a negative modified current. Indeed in
the filtration of Kac--Wakimoto, proof of Theorem 6.2, the degree
on $v$ is $-\mathrm{wt}(v)(x)$ and the leading differential on the
reduced complex is $d_1^{\mathrm{vac}}\otimes1$. The class
$\mathbf1\otimes v$ lifts, since the convergent spectral sequence
is already concentrated in cohomological degree zero. Corrections
are of strictly lower filtration degree; in the given DS grade
every current-free horizontal term has the same filtration degree
as $v$. The horizontal coefficient of this lift is therefore exactly
$v$. On reduced closed representatives, any positive-weight vacuum
field is a sum of terms of strictly positive ordinary loop energy in
the modified-current algebra, and a $(-1)$ product with such a term
raises ordinary loop energy. It follows that $\epsilon$ kills $C_1$.
Consequently it induces an isomorphism $A_\nu/C_1(A_\nu)\simeq E_\nu$:
it is onto by the lifts and the dimensions agree by
Creutzig--Dhillon--Nakatsuka, proof of Proposition 4.1.

\paragraph*{Triangular reduction of matrix coefficients.}
Fix the target grade $g$ and assume the spanning assertion at smaller grades. The moving span is the span of grade-$g$ coefficients as both insertion points and the input vectors of total cost at most $g$ vary. Let $f\in A_\nu[g]^*$ annihilate this span. For a field $a$ of weight $s>0$ prove by descending induction
on $r\ge1$ that $f$ kills $a_{(-r)} A_\nu[g-s-r+1]$. Express the
argument of this mode by moving products of cost at most
$j=g-s-r+1$, using the lower-grade hypothesis. For each such
configuration integrate $a(w)(w-x)^{-r}$ at the first insertion point $x$.
The resulting first input costs at most $j+s+r-1=g$ and every other Taylor mode
costs at most $j+s-1$. At the exterior, in addition to $a_{(-r)}$
one obtains only $a_{(-r-k)}$ with $k>0$ at the same total output
grade. These vanish by descending induction. This proves that $f$
annihilates $C_1(A_\nu)[g]$. Thus $f$ is a functional $\ell\epsilon$
on closed representatives for some $\ell$ supported in $E_\nu[g]$.
Extend it by the same expression to all chain states. Use the affine Cartan intertwiner tensored with the ghost vertex operator. The zero-mode commutator with the BRST field is the differential on the first input, so the product descends. Its coefficient on the two highest horizontals is the nonzero Cartan highest vector with ghost vacuum. These inputs are themselves closed, and horizontal evaluation detects their output class. The one-dimensional Cartan intertwiner space therefore identifies the induced map with the prescribed map up to nonzero scalar. This also gives directly the comparison used in the proof of \cite[Proposition~4.3]{CDNaxis}.

We claim that this extended functional kills all product coefficients
with inputs in $C^{-,0}_\lambda,C^{-,0}_\mu$ of total DS cost at most
$g$, including inputs which are not closed. Induct on this input cost.
If a PBW word begins with $J^b_{-m}$, move it by the contour with
kernel $(w-z_a)^{-m}$ at the position $z_a$ of that word. The negative exterior modes vanish by the
identity for $\epsilon$ above. Every mode at the other point has
ordinary affine index $k\ge0$ and keeps the input in $C^{-,0}$.
If $[x,b]=s b$, the original current increases DS degree by $m-s$;
the transferred current increases it by $-k-s$. The total cost
therefore drops by $m+k\ge1$, proving vanishing for all these terms.
If both inputs are horizontal $v,w$, use their homogeneous closed lifts.
The product on the closed lifts is killed by $f$, by the actual
cost bound under consideration. Every correction in its expansion
contains a negative current and was just killed. This proves the claim.

Now take $v,w$ of total principal degree $g$ and evaluate the ordinary
affine leading coefficient of their horizontal product, with the
second insertion at the local origin. On bare horizontal inputs it is the
horizontal Cartan projection $\iota(v,w)$ in the zero affine-loop
degree; the ghost output is its vacuum. Its coefficient has relative
target DS grade $g$, because $\nu=\lambda+\mu$ and horizontal weights
add. Higher affine-loop degrees of this bare pair have higher DS grade
by the horizontal $x$-weight conservation of the affine intertwiner.
Thus $\ell(\iota(v,w))=0$. The finite-dimensional map $\iota$ is
surjective on every principal grade. Hence $\ell=0$, completing
the induction. This proof uses the strict cost reduction on corrections:
on fixed input representatives the cohomological coefficient need not
coincide with the horizontal Cartan projection.

\subsubsection{Two insertions on opposite axes}\label{ho1:mixed}
When the labels are on opposite axes the second label can
instead be incorporated into the differential of the reduction.
This gives a filtration in which to compare the degrees of the
input and output vectors.
Let $P_\lambda$ be the affine Weyl module of dominant highest weight
$\lambda$, $E_\lambda$ its horizontal finite-dimensional module, and
$\mu$ a dominant coweight. At irrational parameter, the unique product
of $T_{\lambda,0}$ and $T_{0,\mu}$ onto $T_{\lambda,\mu}$ spans
each output grade $g$ at total input cost at most $g$.

\paragraph*{The reduced complexes and their filtration.}
In the discussion of the filtered complex we follow \cite[\S\S2.1, 4.2--4.3]{AF}. The numbers (4.5)--(4.18) below refer to equations in that paper.
The underlying space of the twisted BRST complex is
the usual $C(P_\lambda)$. Its differential is
$d_\mu=d_{\rm st}+\widehat\Psi_\mu$, the sum of the standard differential and the character term twisted by $\mu$. Write $C^-_\lambda$ for the
subcomplex called $C(V_{\lambda,\kappa})_0$ there, not for its
cohomological degree zero. In cohomological degree zero its PBW
monomials are words in the negative modified $\mathfrak b_-$ currents
$\widehat b_{-m}$, $m\ge1$, on $E_\lambda$; see (4.5)--(4.7).
It contains no terms of negative cohomological degree. Its inclusion
computes the cohomology. Let $U_-$ be the enveloping algebra of the negative modified
$\mathfrak b_-$ currents, identified on the vacuum with its PBW
state space. Put
\[
        Z_\mu=\{P\in U_-:\widehat\Psi_\mu P\mathbf1=0\}.
\]
This definition only uses $Z_\mu$ as a vector space. In particular
no multiplicative closure of the projected Lie kernel in (4.13) is
required. On words in negative modified currents the commutator
with $\widehat\Psi_\mu$ replaces one current by a single $c$-ghost
mode, by (4.8). Commuting this mode through other currents to the
right introduces only single $c$-ghost modes. Normal ordering
therefore expresses $[\widehat\Psi_\mu,P]$ as a sum of ordered
negative-current words times one $c$-mode on the right. Because
these words times creating $c$-modes are PBW independent on the
vacuum, $P\in Z_\mu$ exactly when all surviving rightmost $c$-modes
are annihilators. They annihilate any bare horizontal, so the
degree-zero $\widehat\Psi_\mu$-cohomology of $C^-_\lambda$ is
$Z_\mu\otimes E_\lambda$. Independence for distinct horizontal
vectors follows from the reduced PBW basis.

For completeness the vanishing of higher
$\widehat\Psi_\mu$-cohomology used in Arakawa--Frenkel (4.16)--(4.18)
also follows with this ordering: filter the full reduced complex
by total number of currents and creating $c$-ghosts. The
$\widehat\Psi_\mu$-differential preserves this filtration. In its
top-length symbol, commuting an annihilation ghost past a current
has lower length, and only the creating ghost part of each single
replacement survives. Thus the associated differential is the
Koszul differential on the symmetric algebra of negative modified
currents and the exterior algebra of creating $c$-ghosts. The linear
map from currents onto creating ghosts is precisely the surjective
map in (4.13)--(4.14). Splitting that map pairs all ghost generators
with independent current generators, giving cohomology only in
degree zero. In each fixed conformal grade the reduced complex and
its filtration are finite. Thus the same higher vanishing holds before
taking this auxiliary length filtration.

In this paragraph, principal Cartan weight means the eigenvalue of
the \emph{bare} total $\rho^\vee$, including its standard ghost
action, on the underlying untwisted vector spaces. The operator $d_{\rm st}$
has Cartan weight zero, whereas $\widehat\Psi_\mu$ has weight $-1$,
as it is a sum of the $c$-ghosts for the simple roots. Thus the
lowest-weight term of a closed element is $\widehat\Psi_\mu$-closed.
Every element of the above kernel at fixed twisted conformal degree
and principal Cartan weight lifts to a $d_\mu$-closed element of that
same conformal degree with corrections of strictly higher principal
Cartan weight. Indeed the obstruction to correcting successively is
a cohomological-degree-one $\widehat\Psi_\mu$-class, and this group
vanishes. The fixed-degree reduced complex is finite dimensional
by \cite[\S4.3]{AF}, so the process terminates. No incoming boundary exists
in degree zero of the reduced complex. This argument applies also to
$\mu=0$. Hence we have an ordinary-side closed lift of each $v\in
E_\lambda[\gamma]$ whose lowest principal component is $v$, and a
twisted-vacuum closed lift of every homogeneous $P\mathbf1$ with
$P\in Z_\mu$ whose lowest component is $P\mathbf1$.

\paragraph*{The mixed chain intertwiner.}
With $T$ denoting translation, for homogeneous states let $I(a,y)b=(-1)^{|a||b|}e^{yT}Y(b,-y)a$ be the ordinary skew module vertex
operator of the full BRST vertex superalgebra, with $a$ in the
$\lambda$-module and $b$ in the vacuum module. Spectrally flow the
vacuum input and the output by $\mu$, leaving the $\lambda$-input
unflowed. The resulting intertwiner is
$I^\mu(a,y)b=I(\Delta_\mu(y)a,y)b$. This is the ordinary
pseudoendomorphism identity for Li's $\Delta$ operator
\cite[Lemma~2.7(1)]{DLMDelta}. Indeed, substitute
$Y(\Delta_\mu(z_1)u,z_1)$ at the flowed input and output in the
Jacobi identity and use
$\Delta_\mu(z_2)Y(u,z_0)=Y(\Delta_\mu(z_2+z_0)u,z_0)\Delta_\mu(z_2)$.
The derivative identity follows from the translation commutator for
$\Delta$. Equations~(2.8)--(2.9) of \cite{AF} give the operator on the
full affine--ghost complex and its differential zero mode on the
flowed modules is $d_\mu$. The zero-mode Jacobi identity therefore
makes the resulting product a chain map with $d_0$ on the unflowed
input and $d_\mu$ at the other two sites. On cohomology it gives
the opposite-axis $\mathcal W$-intertwiner. In particular the flowed action is applied to both the incoming vacuum and the outgoing module. For the BRST state $Q_{\rm BRST}$ the zero-mode commutator is explicitly
\[
 d_\mu I^\mu(a,y)b-(-1)^{|a|} I^\mu(a,y)d_\mu b=I^\mu(d_0 a,y)b .
\]
Here the differential is the zero mode of the same state on the respective modules. Thus boundaries descend to boundaries. The highest coefficient is nonzero by the ground case below, which determines the actual intertwiner up to a nonzero scalar by the opposite-axis fusion rule.

Work in the ordering with the \emph{flowed vacuum} inserted at $z$,
the unflowed module at the origin. The skew product in that ordering is
\[
 K(b,z)a=(-1)^{|a||b|}e^{zT_\mu} I^\mu(a,-z)b
   =D_\mu(z)Y(b,z)\Delta_\mu(-z)a,\qquad
 D_\mu(z)=e^{zT_\mu}e^{-zT}.
\]
Here $T$ and $T_\mu$ are the ordinary and flowed translations.
Let $H$ denote the modified Cartan current acting by $\langle\mu,\gamma\rangle$ on a bare vector of weight $\gamma$. With the shift $e_i(n)\mapsto e_i(n-\langle\mu,\alpha_i\rangle)$ the zero-mode power in $\Delta_\mu(y)$ is $y^{-H_0}$. In (2.19) of \cite{DLMDelta} take $\alpha=-H$. The even-current commutator formula and $[T,H_n]=-nH_{n-1}$ give the two identities above without requiring primarity. By (2.2), (2.4)--(2.5) of \cite{KWBRST}, $[L_\xi H]=(T+\xi)H+\mathrm{const}\,\xi^2\mathbf1$, so $H_0\omega=0$, $H_1\omega=H$, $H_2\omega\in\mathbb C\mathbf1$ and higher modes vanish. The only nonscalar correction to the conformal vector is $-y^{-1}H_{-1}\mathbf1$, so $T_\mu=T-H_{-1}$ and $L_0^\mu=L_0-H_0+\mathrm{const}$. The factor $D_\mu(z)$ is therefore a power series, with constant
term identity, in negative modified Cartan modes. This assertion
also follows by differentiating the displayed product and using
$[T,H(-m)]=mH(-m-1)$.

The formula for $K$ maps inputs in the degree-zero reduced PBW spaces
into the degree-zero reduced PBW space coefficientwise. In fact
$\Delta_\mu$ uses only modified Cartan modes and their zero mode,
$Y(b,z)$ for a degree-zero vacuum reduced state uses only modified
$\mathfrak b_-$ currents, and $D_\mu$ has just been described.
Modes of these currents preserve the induced $\mathfrak b_-$ PBW
space. All three factors preserve bare principal Cartan weight
additively throughout the product. It follows that the component of
lowest possible total principal Cartan weight in a product of the
closed lifts above is computed simply as $K(P\mathbf1,z)v$.
If a prescribed coefficient at this weight vanishes it contributes
zero to the associated filtration quotient. Higher lift corrections
do not contribute at this weight. This preservation of the reduced
complex is the reason for using the indicated ordering.

\paragraph*{The lowest Laurent coefficient.}
We use the PBW identification of the reduced cohomological degree-zero
space with $U_-\otimes E_\lambda$. The symbol of a closed vector is
its component of least principal Cartan weight. At each fixed output
grade the space of symbols, with its principal grading, is
$Z_\mu\otimes E_\lambda$. For each relative output grade $j$ let
$\mathcal P_{\le c}[j]$ be the span in cohomology of the grade-$j$
coefficients of products on closed lifts of total input cost at most
$c$. Give this span the induced filtration. Then
$\operatorname{gr}\mathcal P_{\le c}[j]$ is a subspace of
$(Z_\mu\otimes E_\lambda)[j]$. We refer to its elements as product
symbols of cost at most $c$.

For a homogeneous $P\in U_-$ write $\deg_\mu P$ for its relative twisted grade on the vacuum. For a bare weight vector $v\in E_\lambda[\gamma]$ set
\[
 g(P,v)=\deg_\mu P+\langle\rho^\vee+\mu,\lambda-\gamma\rangle,\qquad
 B(Pv;z)=e^{zT_\mu}P e^{-zT}v .
\]
The first expression is the relative twisted output grade of $Pv$.
The second extends linearly to the PBW space. It has constant term
$Pv$ and coefficients in the same reduced space. Indeed, write
it as $(e^{zT_\mu}Pe^{-zT_\mu})D_\mu(z)v$. Commutation with $T_\mu$
takes negative modified currents to negative modified currents,
and $D_\mu$ contains only negative Cartan modes. Both translations
raise twisted grade by one and preserve principal Cartan weight.
Thus if $U$ has grade $g$, the coefficient $[z^j]B(U;z)$ has
grade $g+j$.

Take $P\in Z_\mu$ homogeneous in twisted grade and principal weight.
The closed lifts with lowest terms $P\mathbf1$ and $v$ have total cost
\[
 c=\deg_\mu P+\langle\rho^\vee,\lambda-\gamma\rangle
   \le g(P,v),
\]
since $\mu$ is dominant. Fix a branch and put
\[
 A(P,v;z)=(-z)^{\langle\mu,\gamma\rangle}K(P\mathbf1,z)v .
\]
By the filtration calculation above, every coefficient of $A$ is in
the symbol space of the span of actual products of cost at most $c$.
Indeed, at the sum of the two lowest principal weights it is the
projection of the corresponding coefficient on the closed lifts.
If the projection vanishes, it gives the zero symbol. A scalar
Laurent power only changes which coefficient is being taken.

On bare horizontals $\Delta_\mu(y)v=y^{-\langle\mu,\gamma\rangle}v$.
For $b$ a root or Cartan vector of $\mathfrak b_-$ the current
commutator in the unflowed product reads
\[
 I(v,y)\widehat b_{-m}w
 =\widehat b_{-m}I(v,y)w-y^{-m}I(b_0v,y)w,\qquad m\ge1 .
\]
The positive modified modes kill $v$ and the zero mode acts by the
horizontal action. Apply this formula successively, using
$I(v,-z)\mathbf1=e^{-zT}v$. Collecting all contractions of the same
total depth gives a finite expansion
\begin{equation}\label{eq:cartan-contractions}
 A(P,v;z)=B(Pv;z)+\sum_{k=1}^{r}(-z)^{-k}B(U_k;z).
\end{equation}
Here $r$ bounds the total loop depth of the monomials of $P$.
In a term of $U_k$ the contracted modes have depths summing to $k$,
and their horizontal actions occur in reverse order with a minus
sign per contraction. Removing a mode of depth $m$ and root weight
$\beta$ lowers the grade of the word by
$m-\langle\rho^\vee+\mu,\beta\rangle$ and changes the horizontal
weight by $\beta$. Hence $U_k$ has grade $g(P,v)-k$ and the same
total principal weight as $Pv$. These assertions concern the PBW
space. Closedness of a contracted word is not required.

We prove by induction on $g$ that for every homogeneous
$U\in Z_\mu\otimes E_\lambda$ of grade $g$, every coefficient of
$B(U;z)$ belongs to the symbol space of the products of cost at most
$g$. This claim is linear in $U$, so it suffices to treat $U=Pv$
as above. If $g=0$ there are no positive-depth terms in
\eqref{eq:cartan-contractions}, since the reduced space has
nonnegative relative grades.

If all contractions vanish the assertion follows from $A=B$.
Otherwise take the largest $k>0$ with $U_k\ne0$. The coefficient
of $(-z)^{-k}$ in \eqref{eq:cartan-contractions} is exactly $U_k$,
since each $B$ is regular with constant term its argument. Consequently
$U_k$ belongs to $Z_\mu\otimes E_\lambda$. Its grade $g-k$ is
strictly smaller, so by induction every coefficient of $B(U_k;z)$
is already a product symbol of cost at most $g-k$. Subtract the
whole series $(-z)^{-k}B(U_k;z)$. At index $j$ its grade is
$(g-k)+(j+k)=g+j$, and the principal weight is unchanged.
The subtraction therefore takes place in a single filtration quotient
of the same output slice. Repeating in descending order removes all
contractions. This proves the assertion for $B(Pv;z)$.

Taking constant terms now supplies every symbol $U$ in grade $g$
at cost at most $g$. The filtration at this grade is finite. Lifting
successive components from the least principal weight upwards gives
the required span in cohomology. For $P=1$ and $v=v_\lambda$ a highest vector of $E_\lambda$ the
constant term is the highest vector, so the induced intertwiner is
nonzero and is the Cartan intertwiner up to scalar.

\subsubsection{Reassembling the diagonal insertions}\label{ho1:many}
Split the $b$th insertion into the two one-sided modules
$Y_{i_b}=T_{\omega_{i_b},0}$ and $Z_{i_b}=T_{0,\omega_{i_b}}$.
Sections~\ref{ho1:same} and~\ref{ho1:mixed} give the estimate for
any pair, in either order since skew symmetry preserves the moving
span. To pass to the original diagonal insertions we argue by
duality. A covector annihilating their coefficients of bounded
cost will also annihilate the unrestricted product of the
one-sided fields.

Fix the output degree $\ell$ and a covector $f\in X_\lambda[\ell]^*$ annihilating the
span of grade-$\ell$ coefficients of diagonal insertions at varying points at cost at most $\ell$. Extend $f$ by zero on the other
degrees. Choose one-sided input vectors $v_a$ of degrees $c_a$, put $c=\sum_a c_a$,
and let $p_a$ denote their Fock charges. For distinct points $w_a$, divide their
free-field product by the scalar
\[
 S(\boldsymbol w)=\prod_{a<b}(w_a-w_b)^{(p_a,p_b)} .
\]
Pair the degree-$\ell$ output with $f$ to get $F(\boldsymbol w)$.
It is a rational function homogeneous of degree $\ell-c$ with possible poles
only at pair diagonals. Indeed the Heisenberg exponential truncated to a
specified output degree is a polynomial, and each contraction of input
oscillators contributes only powers of pair differences. Branches of $S$ can
be fixed on a neighborhood of any chosen configuration. A covector can be
extended to the ambient Fock grade for this computation.

We prove $F=0$ by induction on the total one-sided cost $c$. At a generic
point of the pair diagonal $a,b$, use a local parameter $e$ and put $w_a=z+ex, w_b=z+ey$ with $x\ne y$.
Strip their mutual charge factor. A coefficient of order $e^{-h}$ for
$h>0$ inserts an actual Cartan state of degree $g=c_a+c_b-h$, with
negative grades interpreted as zero. Every such state is a linear combination
of coefficients of the same pair at moving positions with total input cost at
most $g$. Substitute this representation with the other points fixed. Each
substituted product has total one-sided cost at most $c-h$, hence vanishes
against $f$ by induction. Expanding it at the pair diagonal and using
associativity shows that the contribution of the fused state vanishes also.
The charge factors involving spectators are analytic units there. Hence $F$
has no pole on this diagonal. This holds for every pair, so $F$ is a polynomial.
The argument starts at $c=0$, when every negative collision coefficient has
negative target degree. If $c>\ell$, polynomial homogeneity already gives $F=0$.

For $c\le\ell$, put $w_{b,+}=z_b+d_b$ and $w_{b,-}=z_b$ with centers $z_b$
distinct. Strip only the mutual charge powers within the designated pairs.
The Laurent coefficient of multi-index $\boldsymbol q$ is a diagonal product
amplitude with inputs from relative degrees
$c_{b,+}+c_{b,-}+q_b$. A term of negative relative degree is zero. Every
other coefficient with $\sum_b q_b\le\ell-c$ is killed by $f$, since the
resulting total diagonal input cost is at most $\ell$. Division by the
remaining charge factors is multiplication by an analytic unit. Its Taylor
series uses only nonnegative multi-indices, so it preserves this vanishing
range. For each coefficient the convolution is finite because the original
Laurent series is bounded below in each $d_b$. Thus every Taylor coefficient
in $\boldsymbol d$ of $F$ through total degree $\ell-c$ is zero. Its degree
is at most $\ell-c$, so $F=0$ for arbitrary distinct centers. This closes
the induction for every one-sided input.

Finally the unrestricted split-product coefficients span $X_\lambda$.
The span is a principal submodule by the intertwiner Jacobi identity, its
highest Cartan coefficient is nonzero, and the Cartan target is simple.
Equivalently one may use successive Cartan intertwiners, associativity and
the multiplicity-one identification with the indicated Fock channel.
We conclude $f=0$. Every output grade is finite dimensional, proving
Theorem~\ref{ho1:filtered}.

\subsubsection{Application to minimum-energy spaces}\label{ho1:finish}
In Section~\ref{main:A5} the principal Zhu algebra acts by scalars
on the minimum-energy space (Lemma~\ref{cont:h4:lem:scalar}).
Theorem~\ref{ho1:filtered} now gives enough products of bounded
cost to apply the sphere estimate of Lemma~\ref{cont:h4:lem:sphere}
to every grade in each nontrivial diagonal summand. The required
order of vanishing exceeds the degree bound, so the scalar action
extends to the whole Zhu algebra. This is the step that gives
a unique simple module at the minimum, with a one-dimensional
lowest space. The filtered estimate itself is independent of the
trace argument and of regularity.

\endgroup

\Needspace{32\baselineskip}
\section{Supplement on fusion arithmetic}\label{main:A8}
By Corollary~\ref{cont:h4:cor:fusion} the Verlinde coefficients
of the matrices in Section~\ref{main:A4} are fusion multiplicities.
Can one see directly from the finite Fourier transforms why these
numbers are nonnegative integers?

On a single finite group the Fourier transform converts multiplication
into convolution. Here several groups meet at a point with nontrivial
stabilizer, and the choice of a stabilizer character affects the
product. Theorem~\ref{thm:fusion} separates the signed convolutions
from the corrections at these points. In three slots the two kinds of
correction come from $S_2$ and $S_3$. In higher rank the individual
corrections can have denominators. Grouping them into traces gives
integrality for all $N,M$ (Theorem~\ref{cont:c14:thm:integral}).

A trace can have either sign. For a triple of labels supported
on points fixed by the affine return map, however, the operator in our graded trace formula
is the identity. The trace is then a graded dimension, which
gives nonnegativity in every rank. For
arbitrary labels we give direct proofs in three and four slots.
We also prove that restriction to the formal ring for the lattice boundary, the charged Hecke ring of Section~\ref{sec:boundary}, has
nonnegative integral coefficients in all ranks. These arguments
use only the formal data. The general question of positivity for
the Verlinde coefficients of arbitrary triples by this route remains open.

\subsection{Further properties of the finite quadratic groups}
We first identify two quotients attached to a permutation $w$.
One occurs in the Fourier calculation and the other indexes
boundary charges. The kernel of the map between them measures how much of the
first group is invisible in the boundary charge.

\subsubsection{Comparison with the boundary ring}
Let $c(w)$ be the number of cycles of $w$, with lengths $\lambda_i$, and put $\partial_w=1-w$. In the neutral boundary ring $R_M(A_r)$ of
Section~\ref{sec:boundary}, the basis elements over $w$ are indexed
by $B_w=G/H_w\cong Q/(MQ+\partial_w\Z^N)$, of order $M^{c(w)-1}$.
Here $G=Q/MQ$ is the neutral subgroup of $P/MQ$, and $H_w$ is the image of $\partial_w$ on
$(\Z/M)^N$. By \eqref{eq:laplacian}, $K_wQ\subset MQ+\partial_w\Z^N$,
so there is an exact sequence
\begin{equation}\label{eq:excess}
 0\longrightarrow E_w\longrightarrow G_w\longrightarrow B_w\longrightarrow0,\qquad|E_w|=\frac{|G_w|}{M^{c(w)-1}}=\frac1{M^{c(w)}}\prod_i\ell_{\lambda_i} .
\end{equation}
For $w=e$ we have $E_e=0$ and $G_e=Q/MQ$. The difference is
already visible for $N=3$. In the order identity, transposition,
three-cycle, the orders of the $B_w$ are $M^2,M,1$ and those of
the $E_w$ are $1,M+4,(M+3)^2$. Thus at $M=1$ all three boundary
groups are trivial although the $G_w$ have orders $1,5,16$.
The kernel $E_w$ measures the difference between the two finite
groups. Categorical restriction involves multiplicities, computed
in Proposition~\ref{prop:Fcheck}.

\Needspace{20\baselineskip}
\subsubsection{What the metric groups determine}
For comparison we collect the parts of the modular data that can
be read from the groups $D_w$, their quadratic forms and the
stabilizers of their points. In the table, a free module means a simple with trivial record stabilizer. The conformal weight modulo $1$ is obtained by adding $h_*=-M(\rho,\rho)/2$ to the quadratic value.

\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.56\textwidth}}
\toprule
Representation theory of $V_{N,k}$ & Metric-group data\\
\midrule
simple modules & charged records with a partition of the multiplicity at each primitive orbit. Their number is $\sum_{[w]}|D_w/C_W(w)|$ (Proposition~\ref{prop:rank})\\
characters & sums of coset theta functions weighted by return characters, with the common oscillator factor $\eta^{-r}$\\
conformal weights modulo $1$, twists & the quadratic forms $Q_w$ (Proposition~\ref{prop:labelfacts})\\
$S$-matrix & the invariant Weil operator in the resolved character basis (Theorems~\ref{thm:S}, \ref{thm:uniformS})\\
dimensions of the free modules & $\pm|D_w|^{-1/2}/S_{00}$\\
global dimensions & inverse squares of the signed and unsigned averages of $|D_w|^{-1/2}$ (Proposition~\ref{prop:global})\\
fusion rules & group laws of the $D_w$ with sign $\sgn(w)$ and weight $1/|C_W(w)|$, plus corrections at the glued cosets (Theorem~\ref{thm:fusion})\\
simple currents, pointed factor, $\gcd(M,N)$ & the centre factor $C=P/Q\subset D_w$ and its radical\\
lattice modules, local modules of $A$ & the identity sector $D_e=P/MQ$\\
boundary charge indices & the quotients $B_w$ in \eqref{eq:excess}\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection{General hyperbolic words}\label{sec:words}
The Flohr family uses the word $LR^{k-2}$. The description by
cokernels in Section~\ref{sec:metric} extends further.  The groups $G_w=\operatorname{coker}(1-\phi\otimes w)$, with $\beta_w$ as in Definition~\ref{def:Gw}, are defined for every hyperbolic word $\phi$, and the exact sequence and linking-form description in Proposition~\ref{prop:Dw}(1) and the character identification in (4) hold with the same proof.  For the positive lattice model in this subsection we take a hyperbolic word in the monoid generated by $L,R$, with both letters present. In this calculation only, $t$ denotes the trace
$\operatorname{tr}\phi>2$ of the word. Here $C$ again denotes the Cartan form. The negative lift $-\phi$ is considered separately where indicated. 

Write $\phi$ cyclically, with $p_i\ge0$, as $LR^{p_1}LR^{p_2}\cdots LR^{p_n}$ and put $k_i=p_i+2$, so $LR^{k-2}$ has $n=1$, $k_1=k$, and $L^mR^m$ has $(k_i)=(2,\dots,2,m+2)$ with $n=m$.  Let $M_w$ be the $n\times n$ matrix over $\Z[W]$ with $k_i$ on the diagonal, $-1$ between cyclically adjacent nodes, and twisted closing entries $(M_w)_{n1}=-w$, $(M_w)_{1n}=-w^{-1}$; for $n=1$ it is $k-w-w^{-1}=K_w$. For $n=2$ the ordinary and closing edges are added, so
\[
 M_w=\begin{pmatrix}k_1&-1-w^{-1}\\-1-w&k_2\end{pmatrix}.
\]
On a $w$-eigenline with eigenvalue $\zeta$ its determinant is
$k_1k_2-2-\zeta-\zeta^{-1}$, as required by the transfer-matrix formula.  Write $C\otimes M_w$ for the block Gram matrix with $(i,j)$-block $C(M_w)_{ij}$. It is symmetric since $Cw^{-1}=w^{\rm T}C$. With $y_{n+1}=wy_1$ its quadratic expression is $\sum_i\lVert y_i-y_{i+1}\rVert^2+\sum_i p_i\lVert y_i\rVert^2$. This is even on $Q^n$ and positive definite since some $p_i>0$. We put
\[
 L_w(\phi)=\bigl(Q^n,C\otimes M_w\bigr),\qquad D_w(\phi)=L_w(\phi)^*/L_w(\phi).
\]

\begin{proposition}\label{prop:wordorder}
$|D_w(\phi)|=N^n|G_w|$.
\end{proposition}

\begin{proof}
The Gram determinant is $N^n\det M_w$.  On an eigenvector of $w$ with eigenvalue $\zeta$, $M_w$ becomes the cyclic tridiagonal scalar matrix with closing entries $-\zeta^{\pm1}$, whose determinant is $\operatorname{tr}\prod_i\bigl(\begin{smallmatrix}k_i&-1\\1&0\end{smallmatrix}\bigr)-\zeta-\zeta^{-1}$; the product is conjugate to $\phi$ in $GL_2(\Z)$ by the calculation below and has trace $t=\operatorname{tr}\phi$.  On the other hand $\det(1-\zeta\phi)=-\zeta(t-\zeta-\zeta^{-1})$.  Taking the product over the eigenvalues of $w$ on $Q$ gives $\det M_w=\pm|G_w|$.
\end{proof}

The group $P^n/Q^n$ lies in $D_w(\phi)$ (Proposition~\ref{prop:wordcentre}), and its annihilator is $D^0_w(\phi)=M_w^{-1}Q^n/Q^n$, of order $|G_w|$.

\begin{proposition}\label{prop:wordlattice}
There is an isomorphism $D^0_w(\phi)\to G_w$, $y\mapsto x$, with $(y,M_wy')\equiv x^{\rm T}\omega(1-\phi\otimes w)^{-1}x'\pmod1$.
\end{proposition}

\begin{proof}
For this proof write $G_w(\psi)=\operatorname{coker}(1-\psi\otimes w)$ for any transfer matrix $\psi$. Put $B_i=\bigl(\begin{smallmatrix}k_i&-1\\1&0\end{smallmatrix}\bigr)$, $\psi=B_1\cdots B_n$ and $\beta^\psi(x,x')=x^{\rm T}\omega(1-\psi\otimes w)^{-1}x'$.  With $T=L$ and $S=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ one has $B_i=T^{k_i}S=T^{k_i-1}RT^{-1}$ and $T^{-1}\psi T=L^{p_1}R\cdots L^{p_n}R$; exchanging $L$ and $R$ and conjugating by $L$ gives $\phi=g\psi g^{-1}$ with $\det g=-1$, so $g^{\rm T}Jg=-J$ and $g\otimes1$ induces $G_w(\psi)\to G_w(\phi)$ with $\beta^\phi(gx,gx')=-\beta^\psi(x,x')$.  It suffices to construct $D_w^0(\phi)\to G_w(\psi)$ with $(y,M_wy')\equiv-\beta^\psi$.

Let $c\in Q^n$ and $y=M_w^{-1}c$, and put $y_0=w^{-1}y_n$, $y_{n+1}=wy_1$.  Then $M_wy=c$ reads $k_iy_i-y_{i-1}-y_{i+1}=c_i$, that is, with $x_i=(y_i,y_{i+1})$, $x_{i-1}=B_ix_i-(c_i,0)$ and $x_0=w^{-1}x_n$.  Iterating,
\begin{equation}\label{eq:wordit}
 x_0=B_1\cdots B_{i-1}x_{i-1}-\sum_{j<i}B_1\cdots B_{j-1}(c_j,0),
\end{equation}
and for $i=n+1$, $(1-\psi\otimes w)x_n=-we(c)$ with $e(c)=\sum_{j=1}^nB_1\cdots B_{j-1}(c_j,0)$.  If $c\in M_wQ^n$ then $x_n$ is integral, so $e(c)$ lies in the image of $1-\psi\otimes w$, which is stable under $1\otimes w$; hence $e$ induces $\bar e\colon Q^n/M_wQ^n\to G_w(\psi)$, and $y\mapsto\bar e(M_wy)$ is the map.  It is surjective: for $n\ge2$ the terms $j=1,2$ are $(c_1,0)$ and $(k_1c_2,c_2)$; for $n=1$ the image of $1-\psi\otimes w$ contains $(wb,b)$, so $(0,b)\equiv-e(wb)$.  Both groups have order $|G_w|$, so $\bar e$ is an isomorphism.  For the forms, let $c'=M_wy'$; since $(1-\psi\otimes w)^{-1}e(c')=-x'_0$, $\beta^\psi(e(c),e(c'))=-\sum_i\omega(B_1\cdots B_{i-1}(c_i,0),x'_0)$.  Insert \eqref{eq:wordit} for $x'_0$: the terms pairing two vectors $B_1\cdots B_{j-1}(c'_j,0)$ are integers, the $B_j$ preserve $\omega$, and $\omega((c_i,0),x'_{i-1})=(c_i,y'_i)$.  Hence $\beta^\psi(e(c),e(c'))\equiv-(M_wy,y')$.
\end{proof}

The proof uses only that $w$ preserves the lattice and its form, so it holds for the root lattice of any simply-laced group; for $n=1$ it is Theorem~\ref{thm:Gw}.  For $N=2$ and $w=\pm1$ the groups $D^0_w(\phi)$ are $A_\mp$ with restricted bilinear form $2b_\mp$ and quadratic value $b_\mp(x,x)$, since $(\alpha,\alpha)=2$, so $L_w(\phi)$ is the lattice of the word $\phi$ in the sense of the paragraph~\ref{sec:N2metric}.

\begin{proposition}[Centre factor]\label{prop:wordcentre}
For every $w$, $C_\phi=(P/Q)^n\cong(\Z/N)^n$ is a subgroup of $D_w(\phi)$ on which $C_W(w)$ acts trivially, identified pointwise across conjugate sectors under transport by $W$, and the discriminant form restricts to $b(a,a')=-\frac1Na^{\rm T}M_1a'$, independently of $w$, where $M_1$ is $M_w$ with $w$ replaced by $1$ and $\det M_1=t-2$.  It is non-degenerate iff $\gcd(t-2,N)=1$, and then $D_w(\phi)=C_\phi\oplus D^0_w(\phi)$ for every $w$.  For every word, $N$ and $w$, the radical of the form on $D^0_w(\phi)\cong G_w$ is $D^0_w(\phi)\cap C_\phi\cong\operatorname{Hom}(A_-,\Z/N)$.
\end{proposition}

\begin{proof}
$M_wP^n\subset P^n$ and $(P,Q)\subset\Z$, so $P^n\subset L_w(\phi)^*$.  The only term of $\frac12(v,M_wv)$ involving $w$ is $-(v_n,wv_1)$, and $wv_1-v_1\in Q$, so the form on $C_\phi$ does not depend on $w$; $(\omega_a,\omega_b)\equiv-ab/N$ gives $b$.  Its radical is the kernel of $M_1$ modulo $N$, that is, $\operatorname{Hom}(\operatorname{coker}M_1,\Z/N)$, and $\operatorname{coker}M_1\cong A_-$ by Proposition~\ref{prop:wordlattice} for the lattice $\Z$.  A non-degenerate subgroup is an orthogonal summand.  Since $D^0_w(\phi)=C_\phi^\perp$, the radical of the form on $D^0_w(\phi)$ is $C_\phi\cap C_\phi^\perp$.
\end{proof}

So when $\gcd(t-2,N)=1$ the graft for $\phi$ is the product of the pointed category of $C_\phi$ with the graft of the groups $G_w$, the \emph{reduced graft}; for $LR^{k-2}$ this is Proposition~\ref{prop:Dw}(3).  For $N=3$ and $LR^{t-2}$ the radical is $\Z/3$ in every sector exactly when $t\equiv2\pmod3$; for $L^3R^3$ it is $(\Z/3)^2$.  When $N$ is odd and $\gcd(t-2,N)>1$ the radical $R$ is isotropic for the quadratic form as well, so $L_w(\phi)+R$ is an even overlattice for every $w$, with discriminant group $C_\phi/R\oplus D^0_w(\phi)/R$; for $N=3$ and $LR^9$ it is $(P,k-w-w^{-1})$, with groups of orders $27,39,48$.  When $\gcd(t-2,N)=1$ an isotropic $I\subset C_\phi$ gives an overlattice serving all sectors at once; the isometry class of $I^\perp/I$ for maximal $I$ is
\begin{center}
\small
\begin{tabular}{llll}
\toprule
$N$ & word & $C_\phi$ & $I^\perp/I$\\
\midrule
$3$ & $LR^{25}$; $L^5R^5$ & $\Z/3$; $(\Z/3)^5$ & $\Z/3$ in both cases, isometric\\
$3$ & $LRLR^2$; $L^2R^2$ & $(\Z/3)^2$ & trivial; $(\Z/3)^2$\\
$2$ & $LR^5$, $LR^9$; $L^3R^3$, $L^5R^5$ & $\Z/2$; $(\Z/2)^3$, $(\Z/2)^5$ & $\Z/2$; $(\Z/2)^3$\\
\bottomrule
\end{tabular}
\end{center}
For $N=3$, $3\nmid t-2$ and $n$ odd, the group $I^\perp/I$ in the centre factor is always $\Z/3$, since a non-degenerate quadratic form of odd dimension over $\mathbb F_3$ has anisotropic part of dimension one.

\begin{proposition}\label{prop:trivialsector}
$G_w$ is trivial iff $t=3$ and $w=1$; for $-\phi$ the corresponding group is trivial iff $t=3$ and $w=-1$.
\end{proposition}

\begin{proof}
$|G_w|=\prod|\det(1-\zeta\phi)|=\prod(t-2\cos\theta)$ over the eigenvalues $\zeta=e^{i\theta}$ of $w$ on $Q$, and each factor is at least $t-2\ge1$, attaining $1$ only for $t=3$, $\theta=0$.  For $-\phi$ the factors are $t+2\cos\theta$.
\end{proof}

\begin{proposition}[$N=3$, positive hyperbolic words, every prime]\label{prop:N3words}
Let $N=3$, with $c$ a three-cycle and $s=s_1$ a transposition, and $\phi$ a positive hyperbolic word as above. Let $M_1$, $M_{-1}$ be $M_w$ with $w$ replaced by $\pm1$, so the bilinear discriminant forms of $(\Z^n,M_1)$ and $(\Z^n,M_{-1})$ are $(A_-,b_-)$ and $(A_+,b_+)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $G_e=A_-\otimes Q$, with quadratic form $q_e(a_1\otimes\alpha_1+a_2\otimes\alpha_2)=b_-(a_1,a_1)+b_-(a_2,a_2)-b_-(a_1,a_2)$.
\item $G_c\cong\Z^2/(t+1)\Z^2$, with quadratic form $-\Phi(u)/(t+1)$, $\Phi(u)=u\wedge\phi u$, at odd primes; if $2^e\parallel t+1$, its $2$-part is $\Z[\omega]/2^e$ with the form $N(x)/2^e$, where $\omega$ is a primitive cube root of unity and $N(x)=x\bar x$ is the Eisenstein norm.
\item $G_s\cong\operatorname{coker}(1-\phi^2)$, with quadratic values $b_+(a,a)+3b_-(b,b)$ at odd primes. The associated bilinear form is $2b_+\oplus6b_-$ there.  In the coordinates $x=a\alpha_1+b(\alpha_1+2\alpha_2)$, $L_s(\phi)=\{(a,b)\in(\frac12\Z^n)^2:a+b\in\Z^n\}$ with $(x,M_sx)=2a^{\rm T}M_{-1}a+6b^{\rm T}M_1b$, which contains $(\Z^n,2M_{-1})\oplus(\Z^n,6M_1)$ with index $2^n$; the $2$-part of $G_s$ is that of this lattice restricted to $D^0_s(\phi)$.
\end{enumerate}
For $\phi=LR^{k-2}$, in the basis of simple roots, $q_e(u)=(u_1^2-u_1u_2+u_2^2)/(k-2)$, $q_c(u)=(u_1^2-u_1u_2+u_2^2)/(k+1)$ and $q_{s_1}(u)=\frac{(2u_1-u_2)^2}{4(k+2)}+\frac{3u_2^2}{4(k-2)}$, modulo $1$, at all primes.
\end{proposition}

\begin{proof}
(1) $M_e=M_1\otimes1$, so $D^0_e=(M_1^{-1}\Z^n/\Z^n)\otimes Q$ and $\frac12(y,M_ey)=y_1^{\rm T}M_1y_1+y_2^{\rm T}M_1y_2-y_1^{\rm T}M_1y_2$.  (2) At odd primes this is Proposition~\ref{prop:coxeter}, exact on the odd part.  For the $2$-part, $w^2+w+1=0$ on $Q$ and $w$ commutes with $M_c$, so $G_c\otimes\Z_2$ is a module over $\mathcal O=\Z_2[\omega]$; it is $(\Z/2^e)^2$, so its reduction is one-dimensional over $\mathcal O/2=\mathbb F_4$ and by Nakayama $G_c\otimes\Z_2=\mathcal Ou\cong\mathcal O/2^e$.  Invariance under $\omega$ and $1+\omega=-\omega^2$ give $q((a+b\omega)u)=N(a+b\omega)q(u)$; the form is non-degenerate on the $2$-part since the radical is a $3$-group (Proposition~\ref{prop:wordcentre}), so $q(u)=m/2^e$ with $m$ odd, and since $\Z_2[\omega]$ is unramified the norm is onto $\Z_2^\times$, so $u$ can be rescaled to $m=1$.  (3) As a $\Z[s]$-module $Q$ is the permutation module of $\Z/2$ with basis $\alpha_2$, $s\alpha_2$, so $G_s\cong\operatorname{coker}(1-\phi\otimes c_2)\cong\operatorname{coker}(1-\phi^2)$ by the proof of Proposition~\ref{prop:Dw}(1).  The vectors $\alpha_1$, $\alpha_1+2\alpha_2$ are orthogonal of norms $2$, $6$, with $s=-1$, $+1$ on them, and span a sublattice of index two; on these coordinates $M_s=M_{-1}\oplus M_1$.  At odd primes the index plays no role and Theorem~\ref{thm:blocks} gives the form.  The formulas for $LR^{k-2}$ follow from Theorem~\ref{thm:Gw} with $K_e=k-2$, $K_c=k+1$ and $K_{s_1}^{-1}=\frac1{k^2-4}\bigl(\begin{smallmatrix}k-2&2\\0&k+2\end{smallmatrix}\bigr)$.
\end{proof}

The $2$-part of the transposition sector is not a sum of forms on $A_-$ and $A_+$: for $LR^4$, $G_s=\Z/2\oplus\Z/16$ while $A_-\oplus A_+=\Z/4\oplus\Z/8$.  The underlying three-cycle group is determined by the trace, but its linking form $-\Phi/(t+1)$ can depend on the word. For example, $LR^9$ and $L^3R^3$ both have trace $11$ and group $(\Z/12)^2$, whereas their linking radicals have orders $3$ and $9$. Thus the discriminant congruence $t^2-4\equiv-3\pmod{t+1}$ alone does not determine the form.  At $t=27$, $LR^{25}$ has $A_-=\Z/25$ and $L^5R^5$ has $A_-=(\Z/5)^2$.

\subsubsection{Fixed characters and tangent spaces}
Let $T$ be the maximal torus of $SL_N(\C)$ and $F_w$ the group of Proposition~\ref{prop:Dw}(4). The space of pairs $(w,\chi)$ with $\chi\circ\phi=w\cdot\chi$, modulo simultaneous $W$-conjugacy, is $\coprod_{[w]} F_w/C_W(w)$. Forgetting $w$ maps this set onto the $\phi$-fixed points of $\Hom(\Z^2,T)/W$. Let $a,b$ denote the two standard generators of $\Z^2$. A character $\chi$ is regular if no root is trivial on both $\chi(a)$ and $\chi(b)$. On the regular locus the permutation $w$ in $\chi\circ\phi=w\cdot\chi$ is unique, hence the map is injective there. In general it need not be injective even within a single sector. For $N=4$, $M=2$, $w=(12)$ take $\chi(a)=1$ and $\chi(b)=\operatorname{diag}(1,1,-1,-1)$. Exchanging the first and last pairs gives another solution for $w$ in the same $W$-orbit and a different $C_W(w)$-orbit.

Write the fundamental group of the once-punctured torus as $F_2=\langle a,b\rangle$, using the same letters for the generators and their images in the abelianization. The boundary word is $\partial=aba^{-1}b^{-1}$. For the diagonal representation $\rho$ induced by $\chi$, let $H^1_{\rm par}(F_2;\mathrm{Ad}\rho)$ denote the space of cocycles with $f(\partial)=0$ modulo coboundaries.  If $\chi\circ\phi=w\cdot\chi$ and $n_w\in N(T)$ lifts $w$, then $\phi$ acts by $(d\phi)f=\mathrm{Ad}(n_w)^{-1}(f\circ\phi_*)$.  Here $\phi_*$ denotes the induced action on the fundamental group and $\mathfrak t$ is the Lie algebra of $T$.

\begin{proposition}\label{prop:tangent}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $\chi$ is regular in the sector of $w$, then $H^1_{\rm par}(F_2;\mathrm{Ad}\rho)=\Hom(F_2,\mathfrak t)$, $d\phi$ acts as $\phi^{\rm T}\otimes w^{-1}$, $|\det(1-d\phi\mid H^1_{\rm par})|=|G_w|$, and the stabiliser of $\chi$ in $W$ is trivial.
\item If $\chi\circ\phi=\zeta\cdot(w\cdot\chi)$ with $\zeta$ central-valued, the set of roots trivial on $\chi$ is $w$-stable.  For $N=3$ and $w$ a three-cycle every such $\chi$ is central or regular.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $\mathrm{Ad}\rho=\mathfrak t\oplus\bigoplus_\alpha\mathfrak g_\alpha$, and $\mathrm{Ad}(n_w)$ preserves $\mathfrak t$ and permutes the root lines.  On a root line $F_2$ acts through $c=\alpha\circ\chi\ne1$; a cocycle is determined by $(f(a),f(b))$, the coboundaries are the multiples of $(c(a)-1,c(b)-1)\ne0$, and by Fox calculus $f(\partial)=(1-c(b))f(a)+(c(a)-1)f(b)$, one non-zero condition vanishing on coboundaries; so $H^1_{\rm par}=0$ on each root line.  On $\mathfrak t$ there are no coboundaries and $f(\partial)=0$ for every homomorphism, so $H^1_{\rm par}=\Hom(F_2,\mathfrak t)$, on which $d\phi$ is $\phi^{\rm T}\otimes w^{-1}$ and $\det(1-\phi^{\rm T}\otimes w^{-1})=\pm|G_w|$.  Regularity means that the $N$ pairs of diagonal entries of $(\rho(a),\rho(b))$ are distinct, so the centraliser of $\rho(F_2)$ is $T$.  (2) If $\alpha\circ\chi=1$ then $\alpha\circ(\chi\circ\phi)=1$, and roots are trivial on the centre, so $(w^{-1}\alpha)\circ\chi=1$.  For a three-cycle the orbit of any root spans the root space.
\end{proof}

For $N=2$, (1) gives $|\det|=|A_\mp|$, the handle-gluing values at the kernel-vector classes of \cite[Thm.~11.12]{EvansHyp}.  The class of $(w,\chi)$, with stabiliser $\mathsf S$ in $C_W(w)$, has weight $1/(|\mathsf S||G_w|)$, and these weights add up to $1$ (Proposition~\ref{prop:global}); a regular class with handle-gluing value $|G_w|$ carries exactly its weight.


\subsubsection{Periodic states and the linking pairing}\label{sec:allrank-tube}

We return to $\phi=LR^M$ and the convention $t+t^{-1}=M+2$, $t>1$, and relate the two descriptions of a
Fourier character. In periodic coordinates the return map is
$\beta_0(u,v)=(v,(M+2)v-u)$ on the doubled root torus. A sector
of Weyl type $w$ solves $(w\oplus w)s=\beta_0(s)$.
The group and the pairing can be computed directly from this
equation. Their interpretation in terms of modules uses
Theorem~\ref{cont:h4:thm:recognition}. Section~\ref{cont:arith:actual-tube} gives the presentations
for the individual records. Theorem~\ref{cont:tt:tt:twist} treats the neutral twist. Proposition~\ref{cont:tt:tt:unitcorner} describes the annuli obtained by closing boundary endomorphisms at the tensor unit.

\begin{proposition}[Neutral fixed characters]\label{prop:fixchar}
$\{s:(w\oplus w)s=\beta_0(s)\}=\{(u,wu):u\in K_w^{-1}Q/Q\}\cong D^0_w\cong G_w$.
\end{proposition}

\begin{proof}
$s=(u,v)$ satisfies $wu=v$ and $wv=(M+2)v-u$; substituting and applying $w^{-1}$ gives $K_wu\equiv0$ modulo $Q$, and conversely.  The last isomorphism is Theorem~\ref{thm:Gw}.
\end{proof}

This is the arithmetic dictionary of Proposition~\ref{prop:Dw}(4). Indeed $A=\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$ satisfies $A\phi^{\rm T}=\bigl(\begin{smallmatrix}0&1\\-1&M+2\end{smallmatrix}\bigr)A$, so the ordered states here are $s=(A\otimes1)\chi$ in the additive character coordinates of that proposition.

\begin{lemma}[Mapping-torus linking pairing]\label{lem:mtpairing}
Let $(\Lambda,\Omega)$ be an integral symplectic lattice and
$A\in\operatorname{Sp}(\Lambda)$ with $1-A$ invertible over $\mathbb Q$.
The form
$\beta_A([x],[y])=x^{\rm t}\Omega(1-A)^{-1}y$ on
$\operatorname{coker}(1-A)$ is well defined and symmetric modulo
$\mathbb Z$. It is perfect if $\Omega$ is unimodular. It is the
clock--shift cross-pairing in the following algebraic realization,
rather than a commutator on one family of translations. On the group
algebra of $\operatorname{coker}(1-A)$ with basis $e_z$, set
\[
 X_xe_z=e_{z+x},\qquad Z_ye_z=e^{2\pi i\beta_A(y,z)}e_z.
\]
Then $Z_yX_x=e^{2\pi i\beta_A(y,x)}X_xZ_y$, while the commutator
on the doubled group is the alternating form
$\beta_A(y,x')-\beta_A(y',x)$.
\end{lemma}
\begin{proof}
Changing $y$ by $(1-A)\mu$ changes the pairing by an integer.
The identity $(1-A)^{\rm t}\Omega=-\Omega A^{-1}(1-A)$ proves
the same for $x$. For $B=\Omega(1-A)^{-1}$ one has
$B^{\rm t}=\Omega(1-A)^{-1}A$, hence $B-B^{\rm t}=\Omega$.
This proves symmetry modulo integers. With unimodular $\Omega$,
if $By$ is integral then $(1-A)^{-1}y$ is integral, proving
perfection. The operator statements follow by applying both
products to $e_z$.
\end{proof}
With $A=\phi\otimes w$ and $\Omega=J\otimes C$, the lattice
identification in Theorem~\ref{thm:Gw} gives the symmetric form
$(x,K_w^{-1}y)$ on $Q/K_wQ$. This is the symmetric linking form used by the Fourier and
twist formulas. It is realized as a cross-pairing of the two operator
families in the lemma. For example, its value on a simple root paired with itself at
$N=2,M=1,w=s$ is $2/5$, so it cannot be the commutator form of
a single translation family.

\begin{proposition}[Order-two characters of the neutral group]
\label{prop:neutral-order-two}
Let $c(w),o(w),e(w)$ be the numbers of cycles, odd cycles and even
cycles of $w$, and let $c_3(w)$ count cycles with length divisible by
three. Then:
\begin{enumerate}
\item If $M$ is odd, $\dim_{\mathbb F_2}D_w^0/2D_w^0=2c_3(w)$,
and there is no nonzero $w$-invariant order-two character.
\item If $M$ is even,
$\dim_{\mathbb F_2}D_w^0/2D_w^0=o(w)+2e(w)-\delta(w)$,
where $\delta(w)=0$ if every cycle length is divisible by four
and is one otherwise. The space of $w$-invariant order-two characters
has dimension $c(w)-1$ if an odd cycle occurs, and $c(w)$ otherwise.
\end{enumerate}
\end{proposition}
\begin{proof}
Over $\mathbb F_2$, multiplication by $w$ gives
$wK_w=w^2+w+1$ at odd mass and $wK_w=(w+1)^2$ at even mass.
By duality the characters in question are dual to the quotient modulo two, with the invariant characters dual to its coinvariants. The cycle decomposition on the sum-zero coordinate space gives the
stated kernel dimensions. At odd mass $w+1$ is relatively prime to
$w^2+w+1$, so no invariant character survives. At even mass the
$w$-fixed kernel has one coordinate per cycle, with one sum condition
precisely when an odd cycle occurs.
\end{proof}

\subsection{The formal product and its local terms}
We now use the groups $D_w$ to compute a product of two resolved
labels. The calculation can be made one Fourier column at a time.
In a free column the convolution law suffices. At a point (called a glued point below) shared
by several sectors the local product is governed by the Hecke
algebra of its stabilizer.

\subsubsection{Convolution and stabilizer corrections}
For labels $\lambda,\mu,\nu$ of Section~\ref{main:A4} put
\[
 N_{\lambda\mu}^{\ \ \nu}=\sum_\delta\frac{S_{\lambda\delta}S_{\mu\delta}\overline{S_{\nu\delta}}}{S_{0\delta}} .
\]
Section~\ref{detail:full-bulk} identifies these numbers with the
fusion coefficients. To compute them directly, we use the following
extension of the Evans--Gannon formula for two groups \cite{EG23}. For functions
on $D_w$ put $\langle f_1*f_2,f_3\rangle_{D_w}=
\sum_{X+Y=Z+\rho}f_1(X)f_2(Y)f_3(Z)$. If $N$ is odd then $\rho\in Q$
and the convolution uses the ordinary group law. If $N$ is even
we take the vacuum coset $\rho+Q$, of order two, as the origin.

\begin{theorem}\label{thm:fusion}
For all $N$, $k$ and all labels $\lambda,\mu,\nu$,
\begin{equation}\label{eq:fusion}
 N_{\lambda\mu}^{\ \ \nu}=\frac1{|W|}\sum_{w\in W}\sgn(w)\,\bigl\langle\lambda_w*\mu_w,\nu_w\bigr\rangle_{D_w}+\sum_{(a,\mathcal O)}\Delta_{(a,\mathcal O)}(\lambda,\mu,\nu),
\end{equation}
where the second sum runs over the $(a,\mathcal O)$ with non-trivial stabiliser $H_s$, $s=(X,gX)\in\mathcal O$ with $gs=\beta_a(s)$, and
\[
 \Delta_{(a,\mathcal O)}=\sum_{\alpha\ {\rm over}\ (a,\mathcal O)}\frac{S_{\lambda\alpha}S_{\mu\alpha}\overline{S_{\nu\alpha}}}{S_{0\alpha}}-\frac{\epsilon_a}{|H_s|}\sum_{h\in H_s}\sgn(gh)\,u_{gh}^2\,\hat\lambda_{gh}(X)\hat\mu_{gh}(X)\overline{\hat\nu_{gh}(X)} .
\]
For $N$ odd and an untwisted coset $X$ with stabiliser $H$ the subtracted term is
\[
 \frac1{|H|}\sum_{h\in H}\frac{A_hB_h\overline{C_h}}{\sgn(h)u_h},\qquad A_h=u_h\hat\lambda_h(X),\quad B_h=u_h\hat\mu_h(X),\quad C_h=u_h\hat\nu_h(X).
\]
\end{theorem}

\begin{proof}
For $Z\in D_w$ put $a(Z)=K_wZ+Q$. In Verlinde's sum, a free label $\delta$ over $(a,\mathcal O)$ contributes $\epsilon_a\sgn(w)|D_w|^{-1}\hat\lambda_w\hat\mu_w\overline{\hat\nu_w}(Z)$ for any pair $(w,Z)$ of its orbit, by Theorem~\ref{thm:S}(2),(5); its $|W|$ pairs are distinct.  Thus the total contribution of all free labels is $|W|^{-1}\sum_w\sgn(w)|D_w|^{-1}\sum_Z\epsilon_{a(Z)}\hat\lambda_w\hat\mu_w\overline{\hat\nu_w}(Z)$, the inner sum over the $Z$ with $(w,Z)$ free.  Completing it to all of $D_w$ gives, since $\epsilon_{a(Z)}=e^{-2\pi iB_w(\rho,Z)}$ and the components are real, the Plancherel sum $\sum_{X+Y+\rho=Z'}\lambda_w(X)\mu_w(Y)\nu_w(Z')$, which is the first term because $2\rho\in Q$.  The pairs added are those over the $(a,\mathcal O)$ with $H_s\ne1$; over one such $(a,\mathcal O)$ there are $|W|$ pairs, the conjugates of the $(gh,X)$, each $|W|/|H_s|$ times, which gives the subtracted term of $\Delta_{(a,\mathcal O)}$.
\end{proof}

Grouping the elements of $W$ into classes, the first term is $\sum_{\lambda\vdash N}\sgn(\lambda)|C_W(\lambda)|^{-1}\langle\,\cdot*\cdot,\cdot\,\rangle_{D_\lambda}$.  It is built from the group laws of the $p(N)$ metric groups alone, each group contributing with the sign of its cycle type and weight $1/|C_W(w)|$; for $N=2$ it is one group with a plus sign and the other with a minus sign, as in \cite[\S5.6]{EG23}, and for $N=3$ the groups $D_e$, $D_c$ enter with a plus sign and $D_s$ with a minus sign.  The correction $\Delta_{(a,\mathcal O)}$ depends on the three labels only through the values of their Fourier transforms at the glued coset: it is the difference between applying Verlinde's formula to the stabiliser-isotypic combinations and to the individual theta functions.  It vanishes at free cosets.  For large labels most of the multiplicity comes from the glued part, the signed group part being a correction of order one.

\paragraph*{The local terms.}  The corrections are Verlinde sums over the labels at one point, and they can be written in terms of Hecke algebras.  For $q$ an indeterminate and $\kappa\vdash m$ let
\[
 c_\kappa(q)=q^{-n(\kappa)}\,\frac{\prod_{\square\in\kappa}\bigl(q^{h(\square)}-1\bigr)}{(q-1)^m}\in\Z[q,q^{-1}]
\]
be the Schur element of the irreducible representation $\kappa$ of the Iwahori--Hecke algebra $H_q(S_m)$ in the convention $(T_i-q)(T_i+1)=0$ with respect to its canonical symmetrising trace \cite[Theorem~3.1.1, $\ell=1$]{CGJ}; it equals $P_{S_m}(q)/D_\kappa(q)$, with $D_\kappa(q)=q^{n(\kappa)}\prod_{j\le m}(q^j-1)/\prod_\square(q^{h(\square)}-1)$ the generic degree $G_\kappa(q)$ of \eqref{paperII:eq:generic-degree}, and $c_\kappa(1)=m!/\chi_\kappa(1)$.  For $w\in W$ put $P(w)=\prod_c(t^{|c|}-1)^{-1}$, the product over the cycles of $w$; then $u_w=\sqrt{M/N}\,t^{N/2}P(w)$ (Proposition~\ref{prop:Dw}).

Fix $(a,\mathcal O)$ with $H_s=\prod_C(S_{m_C})^{d_C}\ne1$, $s=(X,gX)\in\mathcal O$, as in Definition~\ref{def:labels}.  The labels over $(a,\mathcal O)$ are the $\beta=(a,\mathcal O,\boldsymbol\kappa)$, $\boldsymbol\kappa=(\kappa_C\vdash m_C)_C$, with twisted characters $\chi_{\boldsymbol\kappa}=\chi^{\varphi_s}_{\boldsymbol\kappa}$.  For a label $\lambda$ put
\[
 \begin{aligned}
 F_{\boldsymbol\kappa}(\lambda)&=\frac1{|H_s|}\sum_{h\in H_s}\chi_{\boldsymbol\kappa}(h)\,P(gh)\,\hat\lambda_{gh}(X),\\
 c_{\boldsymbol\kappa}&=\prod_C\bigl(t^{d_C}-1\bigr)^{m_C}c_{\kappa_C}\bigl(t^{d_C}\bigr)\\
 &=\prod_Ct^{-d_Cn(\kappa_C)}\prod_{\square\in\kappa_C}\bigl(t^{d_Ch(\square)}-1\bigr).
 \end{aligned}
\]

\begin{theorem}[Local terms]\label{thm:localhecke}
In this situation, with $\sigma_s=(-1)^{N-\sum_Cm_C}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $S_{\lambda\beta}=\sqrt{M/N}\,t^{N/2}F_{\boldsymbol\kappa}(\lambda)$ and $S_{0\beta}=\epsilon_a\,\sigma_s\,\sqrt{M/N}\,t^{N/2}\,c_{\boldsymbol\kappa}^{-1}$.
\item The correction of Theorem~\ref{thm:fusion} is
\[
 \begin{aligned}
 \Delta_{(a,\mathcal O)}=\epsilon_a\,\frac MN\,t^N\Bigl(&\sigma_s\sum_{\boldsymbol\kappa}c_{\boldsymbol\kappa}\,F_{\boldsymbol\kappa}(\lambda)F_{\boldsymbol\kappa}(\mu)\overline{F_{\boldsymbol\kappa}(\nu)}\\
 &-\frac1{|H_s|}\sum_{h\in H_s}\sgn(gh)P(gh)^2\,\hat\lambda_{gh}(X)\hat\mu_{gh}(X)\overline{\hat\nu_{gh}(X)}\Bigr).
 \end{aligned}
\]
\end{enumerate}
The same formula, with $H_s$ replaced by a subgroup $J$ of Young type normalised by $g$, gives the correction $\Psi_{(g,J)}(X)$ obtained by resolving only with the twisted characters of $J$, as defined before Proposition~\ref{prop:rankone}.
\end{theorem}

\begin{proof}
(1) The first formula is \eqref{eq:S} together with the description of the label vectors in the proof of Proposition~\ref{prop:rank}, as in the proof of Proposition~\ref{prop:hook}.  The vacuum has the component $\sgn(w)$ at the class of $\rho$ in every $D_w$, so $\hat0_{gh}(X)=\sgn(gh)\epsilon_a$, and $S_{0\beta}=\epsilon_a|H_s|^{-1}\sum_h\sgn(gh)\chi_{\boldsymbol\kappa}(h)u_{gh}$.  Proceed as in the proof of Proposition~\ref{prop:hook}: a cycle of length $j$ of $(gh)^{d_C}$ on a block of $C$ is a cycle of length $d_Cj$ of $gh$, and contributes $(-1)^{d_Cj-1}$ to $\sgn(gh)$ and $p_{j}(t^{-d_C},t^{-2d_C},\dots)$ to $P(gh)$.  Since $(-1)^{d_Cj-1}=(-1)^{(d_C-1)j}(-1)^{j-1}$, and $\sum j=m_C$, Frobenius' formula and the involution $\omega$ give
\[
 S_{0\beta}=\epsilon_a\,\sigma_s\sqrt{M/N}\,t^{N/2}\prod_Cs_{\kappa_C'}\bigl(t^{-d_C},t^{-2d_C},\dots\bigr),
\]
the sign being $\prod_C(-1)^{(d_C-1)m_C}=(-1)^{N-\sum m_C}$.  By the principal specialisation and $\sum_\square h(\square)=m+n(\kappa)+n(\kappa')$, $s_{\kappa'}(q,q^2,\dots)$ at $q=t^{-d}$ is $t^{dn(\kappa)}/\prod_\square(t^{dh(\square)}-1)=\bigl((t^d-1)^mc_\kappa(t^d)\bigr)^{-1}$.
(2) Substitute (1) in the definition of $\Delta_{(a,\mathcal O)}$ in Theorem~\ref{thm:fusion}, with $u_{gh}^2=\frac MNt^NP(gh)^2$.  The last statement is the same computation with $J$ in place of $H_s$.
\end{proof}

So each correction is a Verlinde formula for the twisted characters of the stabiliser in which the vacuum entries are the inverse Schur elements of the Hecke algebras $H_{t^{d_C}}(S_{m_C})$, minus the free-label terms it replaces.  Since $c_\kappa(q)=P_{S_m}(q)/D_\kappa(q)$ and $c_\kappa(1)=m!/\chi_\kappa(1)$, the first sum for $H_s=W$ is a deformation of Burnside's formula $\sum_\chi\chi\chi\overline\chi/\chi(1)$ for the structure constants of the class sums of $\C W$, the degree $\chi(1)$ being replaced by the generic degree $D_\chi(t)$.  Only the Hecke algebras of Young subgroups and their Schur elements enter.

For $N=2$ the only corrections are at the two fixed cosets.  Write $\epsilon(X_a)=\epsilon_{M[\rho+\omega_a]}$ for the raw-charge vacuum phase. With $q^a(\lambda)=\frac12\bigl(\hat\lambda_e(X_a)+\hat\lambda_s(X_a)\bigr)$, Theorem~\ref{thm:localhecke} gives $\Delta_a=\frac{\epsilon(X_a)}2\,q^a(\lambda)q^a(\mu)\overline{q^a(\nu)}$ (Corollary~\ref{cor:fixedcubic}), so that
\[
 N_{\lambda\mu}^{\ \ \nu}=\tfrac12\bigl\langle\lambda_e*\mu_e,\nu_e\bigr\rangle_{D_e}-\tfrac12\bigl\langle\lambda_s*\mu_s,\nu_s\bigr\rangle_{D_s}+\sum_{a\in P/Q}\frac{\epsilon(X_a)}2\,q^a(\lambda)q^a(\mu)\overline{q^a(\nu)},
\]
the two groups entering with opposite signs and the correction being the cube of the half-sum of the two Fourier transforms at the glued cosets.  For general $N$ the fusion rules have the same three ingredients: the group laws of the $p(N)$ metric groups with the signs $\sgn(w)$ and weights $|C_W(w)|^{-1}$, whose sum alone is integral (Theorem~\ref{thm:Tintegral}); the glued points, those with non-trivial Young stabiliser $H_s$; and at each glued point the twisted-character Verlinde sum of Theorem~\ref{thm:localhecke}, weighted by Schur elements.

\subsubsection{The grafted product and the local Hecke algebras}\label{sec:graftprod}

Theorems~\ref{thm:fusion} and~\ref{thm:localhecke} compute the
coefficients of the product. We next describe its components in
the group rings. Call $Z\in D_w$ \emph{glued} if the pair $(w,Z)$
is not free, and write $\Gamma_w$ for the set of such points.
Off $\Gamma_w$ the Fourier transform gives signed convolution.
At a glued point we construct maps $\Phi_s$ which identify the required multiplication
with that in the centre of the stabilizer Hecke algebra.

The central elements admit several useful descriptions. Parabolic
averages give their Geck--Rouquier coefficients
(Theorem~\ref{thm:GR}). For fixed cosets we obtain Kostka and
Kronecker formulas weighted by generic degrees
(Theorems~\ref{thm:fixedcentre} and~\ref{thm:allcolumns}).
For hooks we obtain elementary symmetric functions in Jucys--Murphy
elements (Theorem~\ref{thm:hooklabels}). See Table~\ref{tab:dictionary}.

Write $(f_1*f_2)(Z)=\sum_{X+Y=Z+\rho}f_1(X)f_2(Y)$, so that
$\langle f_1*f_2,f_3\rangle_{D_w}=\sum_Z(f_1*f_2)(Z)f_3(Z)$ and
$\widehat{f_1*f_2}(Z)=\epsilon_{a(Z)}\hat f_1(Z)\hat f_2(Z)$.
For labels $\lambda,\mu$ put $\lambda\star\mu=
\sum_\nu N_{\lambda\mu}^{\ \ \nu}\nu$ and write
$(\lambda\star\mu)_w$ for its component at $w$.

\begin{theorem}[The grafted product]\label{thm:graftprod}
Let $\lambda,\mu$ be labels and $w\in W$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $(\lambda\star\mu)_w=\sgn(w)\,\lambda_w*\mu_w+r_w$, where the Fourier transform of $r_w$ vanishes outside $\Gamma_w$:
\[
 r_w(Y)=\frac1{|D_w|}\sum_{X\in\Gamma_w}\hat r_w(X)\,e^{2\pi iB_w(Y,X)} .
\]
\item At a glued point, with $s=(X,gX)$, $H_s$ and the notation of Theorem~\ref{thm:localhecke}, for $h\in H_s$,
\[
 \widehat{(\lambda\star\mu)_{gh}}(X)=\epsilon_a\,\sigma_s\,P(gh)^{-1}\sum_{\boldsymbol\kappa}c_{\boldsymbol\kappa}\,F_{\boldsymbol\kappa}(\lambda)F_{\boldsymbol\kappa}(\mu)\,\chi_{\boldsymbol\kappa}(h).
\]
\end{enumerate}
Since a $W$-invariant vector is determined by the Fourier transforms of its components, \textup{(1)} and \textup{(2)} determine $\lambda\star\mu$.
\end{theorem}

\begin{proof}
By Verlinde's formula the fusion characters $\mathrm{ch}_\lambda(\delta)=S_{\lambda\delta}/S_{0\delta}$ satisfy $\mathrm{ch}_{\lambda\star\mu}=\mathrm{ch}_\lambda\mathrm{ch}_\mu$, and $\lambda\mapsto\mathrm{ch}_\lambda$ is linear.

For a free label $\delta=(w,Z)$, Theorem~\ref{thm:S} gives $S_{\lambda\delta}$ as a multiple of $\hat\lambda_w(Z)$ by a factor independent of $\lambda$, and $\hat0_w(Z)=\sgn(w)\epsilon_{a(Z)}$, so $\mathrm{ch}_\lambda(\delta)=\sgn(w)\epsilon_{a(Z)}\hat\lambda_w(Z)$, the components being real.  Multiplicativity gives $\widehat{(\lambda\star\mu)_w}(Z)=\sgn(w)\epsilon_{a(Z)}\hat\lambda_w(Z)\hat\mu_w(Z)=\sgn(w)\widehat{\lambda_w*\mu_w}(Z)$ at every free $Z$, which is (1).

For a label $\beta$ over $(a,\mathcal O)$, Theorem~\ref{thm:localhecke}(1) gives $\mathrm{ch}_\lambda(\beta)=\epsilon_a\sigma_sc_{\boldsymbol\kappa}F_{\boldsymbol\kappa}(\lambda)$, so $F_{\boldsymbol\kappa}(\lambda\star\mu)=\epsilon_a\sigma_sc_{\boldsymbol\kappa}F_{\boldsymbol\kappa}(\lambda)F_{\boldsymbol\kappa}(\mu)$.

The function $h\mapsto P(gh)\widehat{\nu_{gh}}(X)$ is invariant under twisted conjugation, and the $\chi_{\boldsymbol\kappa}$ are an orthonormal basis of such functions (Lemma~\ref{lem:twisted}), so it equals $\sum_{\boldsymbol\kappa}F_{\boldsymbol\kappa}(\nu)\chi_{\boldsymbol\kappa}(h)$.  Apply this to $\nu=\lambda\star\mu$.
\end{proof}

So the product is the signed group-ring product in each sector, corrected by functions whose Fourier transforms live on the glued points, and at the glued points it is the multiplication of Theorem~\ref{thm:localhecke}.  For $N=2$ the glued points of $D_e$ and $D_s$ are the two fixed cosets, and $e^{2\pi iB_w(Y,X_a)}$ depends only on the charge of $Y$.  Hence:

\begin{corollary}[$N=2$]\label{cor:graftN2}
For $N=2$, $(\lambda\star\mu)_e=\lambda_e*\mu_e+r_e$ and $(\lambda\star\mu)_s=-\lambda_s*\mu_s+r_s$, where $r_e$ and $r_s$ depend only on the charge. For their Fourier coefficients at the two fixed cosets, subtract the transform of the signed convolution in Theorem~\ref{thm:graftprod}\textup{(1)} from the right side of \textup{(2)} with $H_s=S_2$.
\end{corollary}

For a label $(b,\pi)$ at a $W$-fixed coset, $\hat{(b,\pi)}_w(Z)=\chi_\pi(w)e^{-2\pi iB_w(X_b,Z)}$, and Theorem~\ref{thm:graftprod}(1) becomes:

\begin{corollary}[Product with a fixed-coset label]\label{cor:fixedmult}
For every label $\mu$ and $w\in W$,
\[
 \bigl((b,\pi)\star\mu\bigr)_w(Y)=\sgn(w)\chi_\pi(w)\,\mu_w(Y+\rho-X_b)+r_w(Y),
\]
with $\hat r_w$ supported on $\Gamma_w$.  For the simple currents, $\pi=\sgn$, $r_w=0$ and the product is the translation by $X_b-\rho$; for $\pi={\rm triv}$ the free part of the sector $w$ is translated and multiplied by $\sgn(w)$.
\end{corollary}

For a sign label, \eqref{paperII:eq:formal-current-translation}
identifies the full product with translation, so $r_w=0$.
For the other fixed-coset labels the corrections at glued points are
given by Theorem~\ref{thm:graftprod}(2).

\paragraph*{The local algebras.}  Fix a glued point $s$ over $(a,\mathcal O)$ and let $\mathcal H_s=\bigotimes_CH_{t^{d_C}}(S_{m_C})$ over $\Q(t)$.  Its centre is split semisimple, with central characters $\omega_{\boldsymbol\kappa}$ indexed by the families $\boldsymbol\kappa$ \cite[Theorems~3.22--3.23]{RamSem}.  By Theorem~\ref{thm:graftprod}, the map $\Phi_s$ from the fusion algebra, extended to a field containing $t$ and the values of the $\hat\lambda_w$, to $Z(\mathcal H_s)$, defined by
\[
 \omega_{\boldsymbol\kappa}\bigl(\Phi_s(\lambda)\bigr)=\frac{S_{\lambda\beta_{\boldsymbol\kappa}}}{S_{0\beta_{\boldsymbol\kappa}}}=\epsilon_a\,\sigma_s\,c_{\boldsymbol\kappa}F_{\boldsymbol\kappa}(\lambda),
\]
is a homomorphism of algebras with $\Phi_s(0)=1$.  So the product at a glued point is the multiplication in the centre of the Hecke algebra of its stabiliser, read through the central characters, and the vacuum entries of $S$ over the point are proportional to the inverse Schur elements, with the common factor of Theorem~\ref{thm:localhecke}(1).  The content of this description lies in which central elements the labels go to.  At the $W$-fixed cosets this can be made explicit for every label.  Write $T_y$ for the standard Hecke basis, $\ell(y)$ for Coxeter length, and $\ell(\nu)$ for the number of parts of a partition. Let $f^*_\nu$, $\nu\vdash N$, be the Geck--Rouquier class elements of $H_t(S_N)$: $f^*_\nu=\sum_{y}f_{y,\nu}T_y^\vee$, with $f_{y,\nu}$ the class polynomials and $T_y^\vee=t^{-\ell(y)}T_{y^{-1}}$ the dual basis for the canonical trace.  They form a $\Z[t,t^{-1}]$-basis of the centre of the $\Z[t,t^{-1}]$-form of $H_t(S_N)$, and $\omega_\kappa(f^*_\nu)=c_\kappa(t)\,(\mathbf H^{-1})_{\nu\kappa}$, where $\mathbf H_{\kappa\nu}=\chi_\kappa(T_{w_\nu})$ is the character table of $H_t(S_N)$ on elements $w_\nu$ of minimal length in their classes \cite{GR,WW}.  The deformed Frobenius characteristic of Wan and Wang \cite[Definition~3.7 and Theorem~4.6]{WW} is the linear map
to symmetric functions in an alphabet $X$, characterized by $\Psi(f^*_\nu)=(t-1)^{\ell(\nu)}m_\nu[X/(t-1)]$; it satisfies $\Psi(E_\kappa)=s_\kappa/c_\kappa$ for the primitive central idempotents $E_\kappa$. Here $m_\nu$ is the monomial symmetric function and plethystic substitution sends $p_j$ to $p_j/(t^j-1)$. Across ranks it is an algebra isomorphism for the relative-norm induction product \cite[Theorem~3.9]{WW}. Only the displayed linear identities are used below.  For the Young subgroup $S_\nu=\prod_i S_{\nu_i}$ put $q_\nu(\lambda)=|S_\nu|^{-1}\sum_{w\in S_\nu}\hat\lambda_w(X_a)$ for the parabolic average at $X_a$, used again in Corollary~\ref{cor:fixedcubic}, and write $\mathrm{ch}(f)=N!^{-1}\sum_wf(w)p_{\mu(w)}$ for the Frobenius characteristic of a class function.

For the fixed coset $X_a=\rho+\omega_a+Q$ write
\[
 \epsilon(X_a)=e^{-2\pi iB_w(\rho,X_a)}
             =e^{-2\pi iM(\rho,\rho+\omega_a)}.
\]
This is independent of $w$ and equals the vacuum phase of the target
record, whose raw charge is $M[\rho+\omega_a]$. The additional phase for a source translated by $\omega_b$ is $\psi_{a,b}=e^{-2\pi iM(\omega_b,\rho+\omega_a)}$.

\begin{theorem}[Labels as Geck--Rouquier elements]\label{thm:GR}
For every label $\lambda$ and every $W$-fixed coset $X_a$,
\[
 \Phi_{X_a}(\lambda)=\epsilon(X_a)\sum_{\nu\vdash N}(t-1)^{N-\ell(\nu)}\,q_\nu(\lambda)\,f^*_\nu,
\]
equivalently
\[
 \Psi\bigl(\Phi_{X_a}(\lambda)\bigr)=\epsilon(X_a)\,(t-1)^N\,\mathrm{ch}\bigl(w\mapsto\hat\lambda_w(X_a)\bigr)\bigl[X/(t-1)\bigr].
\]
In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item for a free label $(w,Z)$, $q_\nu=e^{-2\pi iB_w(Z,X_a)}\,\pi_\nu(w)$, where $\pi_\nu(w)$, the value of the permutation character of $W$ on $W/S_\nu$, is the number of ways to group the cycles of $w$ into ordered blocks of sizes $\nu_1,\nu_2,\dots$;
\item for a fixed-coset label $(b,\pi)$, $q_\nu=\epsilon(X_a)\psi_{a,b}\,K_{\pi\nu}$, with $K_{\pi\nu}$ the Kostka number; in particular the vacuum goes to $f^*_{(1^N)}=1$, and $\sum_\nu(t-1)^{N-\ell(\nu)}f^*_\nu=t^{-\binom N2}T_{w_0}^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:localhecke}(1) with $H_s=W$, $\omega_\kappa(\Phi_{X_a}(\lambda))=\epsilon(X_a)(t-1)^Nc_\kappa(t)\langle\chi_\kappa P,f\rangle$ with $f(w)=\hat\lambda_w(X_a)$.  Since $\Psi(E_\kappa)=s_\kappa/c_\kappa$, $\Psi(\Phi_{X_a}(\lambda))=\epsilon(X_a)(t-1)^N\sum_\kappa\langle\chi_\kappa P,f\rangle s_\kappa=\epsilon(X_a)(t-1)^NN!^{-1}\sum_wP(w)f(w)p_{\mu(w)}$, and $P(w)p_{\mu(w)}=p_{\mu(w)}[X/(t-1)]$.  Expanding $\mathrm{ch}(f)=\sum_\nu\langle f,\pi_\nu\rangle m_\nu$, since $\mathrm{ch}(\pi_\nu)=h_\nu$ is dual to $m_\nu$, and $\langle f,\pi_\nu\rangle=q_\nu$ by Frobenius reciprocity, gives the first form.  For a free label $f$ is $|C_W(w)|e^{-2\pi iB_w(Z,X_a)}$ on the class of $w$ and $0$ elsewhere; for $(b,\pi)$, $f=\epsilon(X_a)\psi_{a,b}\chi_\pi$ and $\langle\chi_\pi,\pi_\nu\rangle=K_{\pi\nu}$.  The last identity is the case $\pi={\rm triv}$ with Theorem~\ref{thm:fixedcentre}(2) below.
\end{proof}

The proof uses the theorem of Wan--Wang only through $\Psi(E_\kappa)=s_\kappa/c_\kappa$ and $\Psi(f^*_\nu)=(t-1)^{\ell(\nu)}m_\nu[X/(t-1)]$.

So at a fixed coset the label basis and the Geck--Rouquier basis are related by the parabolic averages $q_\nu$: a free label $(w,Z)$ of cycle type $\mu$ goes to $\epsilon(X_a) e^{-2\pi iB_w(Z,X_a)}\sum_\nu\pi_\nu(\mu)(t-1)^{N-\ell(\nu)}f^*_\nu$, and the fixed-coset labels go to the Kostka combinations.  This is the basis in which Corollary~\ref{cor:fixedcubic} is written: for $H_s=W$ the first sum in Theorem~\ref{thm:localhecke}(2) is $\frac MNt^N$ times the trilinear form $(z,z',z'')\mapsto\sum_\kappa\omega_\kappa(z)\omega_\kappa(z')\overline{\omega_\kappa(z'')}/\bigl((t-1)^Nc_\kappa(t)\bigr)^2$ evaluated on $\Phi_{X_a}(\lambda),\Phi_{X_a}(\mu),\Phi_{X_a}(\nu)$, equivalently, on the elements $(t-1)^{N-\ell(\nu)}f^*_\nu$ with coefficients $\epsilon(X_a)q_\nu$. The resulting cubic in the $q_\nu$ therefore carries the single phase $\epsilon(X_a)$, as in that corollary.

The parabolic-average expansion extends to every glued point, with the Hecke algebras of the stabiliser at the parameters $t^{d_C}$.  At $s=(X,gX)$ with $H_s=\prod_C(S_{m_C})^{d_C}$, the function $h\mapsto\hat\lambda_{gh}(X)$ is invariant under twisted conjugation, so by Lemma~\ref{lem:twisted} it is a class function $\bar f_\lambda$ of $(y_C)_C\in\prod_CS_{m_C}$, $y_C$ the permutation induced by $(gh)^{d_C}$ on a block of $C$.  For partitions $\nu_C\vdash m_C$ put $q_{(\nu_C)}(\lambda)=\langle\bar f_\lambda,\boxtimes_C\pi_{\nu_C}\rangle$, the average of $\bar f_\lambda$ over $\prod_CS_{\nu_C}$, and let $f^*_{\nu_C}(t^{d_C})$ be the Geck--Rouquier elements of $H_{t^{d_C}}(S_{m_C})$.

\begin{theorem}[Labels as Geck--Rouquier elements at every glued point]\label{thm:GRall}
For every label $\lambda$ and every glued point $s$,
\[
 \Phi_s(\lambda)=\epsilon_a\,\sigma_s\sum_{(\nu_C)}q_{(\nu_C)}(\lambda)\,\bigotimes_C(t^{d_C}-1)^{m_C-\ell(\nu_C)}f^*_{\nu_C}\bigl(t^{d_C}\bigr)\ \in Z(\mathcal H_s).
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:localhecke}(1), $\omega_{\boldsymbol\kappa}(\Phi_s(\lambda))=\epsilon_a\sigma_s\prod_C(t^{d_C}-1)^{m_C}c_{\kappa_C}(t^{d_C})\cdot\langle\chi_{\boldsymbol\kappa}P,\bar f_\lambda\rangle$, and $P(gh)=\prod_C\prod_{l}(t^{d_Cl}-1)^{-1}$, the product over the cycles $l$ of $y_C$, is the weight $P$ of $\prod_CS_{m_C}$ at the parameters $t^{d_C}$.  So the statement is Theorem~\ref{thm:GR} for the group $\prod_CS_{m_C}$, whose Hecke algebra and centre are tensor products, applied factor by factor at the parameters $t^{d_C}$.
\end{proof}

\paragraph*{The case $N=2$, and the Evans--Gannon graft.}  For $N=2$ the dictionary is as follows.  On free Fourier columns the product is the transform of convolution with sign $+$ on $D_e=\Z/2M$ and sign $-$ on $D_s=\Z/2(M+4)$. The fixed columns contribute the corrections in Corollary~\ref{cor:graftN2}.  The two glued points are the fixed cosets, with local algebra the centre of $H_t(S_2)$, spanned by $f^*_{(1^2)}=1$ and $f^*_{(2)}=t^{-1}T$, $(T-t)(T+1)=0$.  By Theorem~\ref{thm:GR}, with $q_{(1^2)}=\hat\lambda_e(X_a)$ and $q_{(2)}=\frac12(\hat\lambda_e+\hat\lambda_s)(X_a)$,
\[
 \Phi_{X_a}(\lambda)=\epsilon(X_a)\Bigl(\hat\lambda_e(X_a)+\tfrac{t-1}{2t}\bigl(\hat\lambda_e(X_a)+\hat\lambda_s(X_a)\bigr)\,T\Bigr).
\]
At $X_a$ put $\psi=\psi_{a,1}$, since $X_1=Q$ for $N=2$. The vacuum goes to $1$; the minimal module $o=(Q,{\rm triv})$ to $\psi\,t^{-1}T^2$; a free label of $D_e$ to $\phi\bigl(2+(t-1)t^{-1}T\bigr)$ and a free label of $D_s$ to $\phi(t-1)t^{-1}T$, with $\phi=\epsilon(X_a)e^{-2\pi iB_w(Z,X_a)}$.  At $k=5$ these give, for instance, the values $t+1$, $1+t^{-1}$ and $t-1$, $-(t-1)/t$ after removing $\phi$ for a free label from each sector, at the two labels $(a,(2))$, $(a,(1^2))$ over a fixed coset, as computed from \eqref{eq:S}.  So at the glued cosets the free labels of the two groups are distinguished by their component along $1$, which is non-zero only for $D_e$.  In \cite[Prop.~2(c)]{EG11} the fusion coefficients of a graft of two $\Z_2$-laminated modular data are the fusion coefficients of the first datum with a plus sign, those of the second with a minus sign, and a cubic term in the glued entries of $S$ with denominator $M'-M$ in the notation of that reference, obtained from the identity $4x^2x'^2/(x^2-x'^2)=1/(M'-M)$.  The present description has the same three parts.  The identity is the case $d=1$ of Proposition~\ref{prop:rankone}(1),(3): $p^2q^2/(p^2-q^2)=1/(|D_-|-|D_+|)$, where $p=|D_+|^{-1/2}$ and $q=|D_-|^{-1/2}$ for the two sectors of that proposition. It combines the two vacuum entries at a glued point of stabiliser order two.  For general $N$ the inverse Schur elements of $H_{t^{d_C}}(S_{m_C})$ play this role.

For the hook labels a second description uses Jucys--Murphy elements.  Let $L_1,\dots,L_N$ be the Jucys--Murphy elements of $H_t(S_N)$, normalised by $L_1=1$, $L_{i+1}=t^{-1}T_iL_iT_i$, with $(T_i-t)(T_i+1)=0$.  Symmetric polynomials in the $L_i$ are central, $L_i$ acts on the irreducible representation $\kappa$ with eigenvalues $t^{c(\square)}$, $c(\square)=j-i$ for a box in row $i$, column $j$ of $\kappa$, and $L_1\cdots L_N=t^{-\binom N2}T_{w_0}^2$ by \cite[(3.16)--(3.20)]{RamSem}, with $q^2=t$ and our $T_i$ equal to $q$ times Ram's $T_{i+1}$. Symmetric polynomials in these multiplicative $L_i$ are integral central elements. The integral generation theorem of \cite[Theorem~1.3]{FG} instead uses the additive elements $J_i=(L_i-1)/(t-1)$. Indeed all multiplicative $L_i$ specialize to $1$ at $t=1$, so they cannot generate the full integral centre. The hook calculation below uses only their centrality and eigenvalues.

\begin{theorem}[Fixed-coset labels in the centre]\label{thm:fixedcentre}
Let $s=X_a$ be a $W$-fixed coset, so $\mathcal H_s=H_t(S_N)$ and the labels over $s$ are the $(a,\kappa)$, $\kappa\vdash N$.  For every $b$ and $\pi\vdash N$,
\[
 \omega_\kappa\bigl(\Phi_{X_a}(b,\pi)\bigr)=\psi_{a,b}\,\frac{(s_\pi*s_\kappa)(t^{-1},t^{-2},\dots)}{s_{\kappa'}(t^{-1},t^{-2},\dots)},\qquad\psi_{a,b}=e^{-2\pi iM(\omega_b,\rho+\omega_a)} .
\]
In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item for the hook $\pi=(N-j,1^j)$, $\Phi_{X_a}(b,\pi)=\psi_{a,b}\sum_{i=0}^j(-1)^{j-i}e_{N-i}(L_1,\dots,L_N)$; after division by $\psi_{a,b}$, this lies in the $\Z[t,t^{-1}]$-form of the centre;
\item $\Phi_{X_a}(b,\sgn)=\psi_{a,b}$, and $\Phi_{X_a}(b,{\rm triv})=\psi_{a,b}\,t^{-\binom N2}T_{w_0}^2$, the full twist;
\item at $\kappa={\rm triv}$ the value is $\psi_{a,b}\,t^{\binom N2}f_\pi(t^{-1})$, with $f_\pi(q)=q^{n(\pi)}\prod_{j\le N}(1-q^j)/\prod_\square(1-q^{h(\square)})$ the fake degree.
\end{enumerate}
\end{theorem}

\begin{proof}
The displayed formula is the quotient of two entries of the block of Theorem~\ref{thm:uniformS}(1), the vacuum being $(0,\sgn)$ and $s_{\sgn}*s_\kappa=s_{\kappa'}$.  Write $Q=q/(1-q)$, $q=t^{-1}$, in plethystic notation.  (1) Let $\mathrm{std}$ denote the reflection representation of $S_N$. Since $\Lambda^j$ of the permutation representation is $\Lambda^j({\rm std})\oplus\Lambda^{j-1}({\rm std})$ and $\Lambda^j({\rm std})$ is the hook $(N-j,1^j)$,
\[
 (1+u)\sum_ju^j\,s_{(N-j,1^j)}*s_\kappa=\frac1{N!}\sum_w\prod_{c}\bigl(1-(-u)^{|c|}\bigr)\chi_\kappa(w)p_{\mu(w)},
\]
and since $\bigl(1-(-u)^m\bigr)p_m[Q]=p_m[Q(1-z)]$ with $z=-u$ a variable of rank one, its principal specialisation is $s_\kappa[Q(1-z)]$.  By \cite[I.3, Exs.~1 and~3]{Mac}, $s_\kappa[q(1-z)/(1-q)]=q^{N+n(\kappa)}\prod_\square(1-zq^{c(\square)})/\prod_\square(1-q^{h(\square)})$, and $s_{\kappa'}[Q]=q^{N+n(\kappa')}/\prod_\square(1-q^{h(\square)})$.  So the generating function of the quotients is $t^{c(\kappa)}\prod_\square(1+ut^{-c(\square)})/(1+u)$, with $c(\kappa)=\sum_\square c(\square)=n(\kappa')-n(\kappa)$, and its coefficient of $u^j$ is $t^{c(\kappa)}\sum_{i\le j}(-1)^{j-i}e_i(t^{-c(\square)})=\sum_{i\le j}(-1)^{j-i}e_{N-i}(t^{c(\square)})$, the eigenvalue of the stated element.  (2) is (1) for $j=0$ and $j=N-1$: the box $(1,1)$ has content $0$, so $1+u$ divides the product and the coefficient of $u^{N-1}$ is $t^{c(\kappa)}e_N(t^{-c(\square)})=1$.  (3) $s_\pi*s_{(N)}=s_\pi$ and $s_{(1^N)}(q,q^2,\dots)=q^{N+\binom N2}/\prod_j(1-q^j)$.
\end{proof}

After division by $\psi_{a,b}$, all these fixed-coset values have nonnegative integral Laurent expansions, in every rank, by Proposition~\ref{cont:local-Laurent}. The hook formula below gives a content description, and Proposition~\ref{prop:nonhook} records one finite-rank non-hook example.

So the fusion rules of the graft are assembled from two kinds of algebra, as for $N=2$: the group rings $\Z[D_w]$, entering with the signs $\sgn(w)$, at the free points; and the centres of the Hecke algebras of the stabilisers, at the glued points.  For $N=2$ the second kind is the centre of $H_t(S_2)$, with $\Phi(a,{\rm triv})=\psi\,t^{-1}T^2$; the minimal module $o=(Q,{\rm triv})$ thus acts at the glued cosets by the full twist of $H_t(S_2)$.

The hook labels can be followed to every column of $S$.  For a label $\beta=(a,\mathcal O,\boldsymbol\kappa)$, with $\beta_a$-cycles $C$ of length $d_C$ and multiplicity $m_C$, define its \emph{spectrum} to be the multiset of $N$ numbers
\[
 E(\beta)=\bigsqcup_C\ \bigsqcup_{\square\in\kappa_C}\bigl\{x\in\C:\ x^{d_C}=t^{d_Cc(\square)}\bigr\},
\]
and let $E'(\beta)$ be $E(\beta)$ with one copy of $1$ removed; the box $(1,1)$ of each $\kappa_C$ has content $0$, so $1\in E(\beta)$.  For a free label $(w,Z)$, $E(\beta)$ is the set of eigenvalues of the permutation matrix of $w$; at a $W$-fixed coset it is the set of $t^{c(\square)}$, $\square\in\kappa$, the joint spectrum of the Jucys--Murphy elements on $\kappa$.

\begin{theorem}[The hook labels]\label{thm:hooklabels}
For every label $\beta$ and $0\le j\le N-1$,
\[
 \begin{gathered}\frac{S_{(\rho+Q,(N-j,1^j)),\beta}}{S_{0\beta}}=e_{N-1-j}\bigl(E'(\beta)\bigr),\\ \text{equivalently}\qquad \sum_ju^j\,\frac{S_{(\rho+Q,(N-j,1^j)),\beta}}{S_{0\beta}}=\prod_{x\in E'(\beta)}(u+x).\end{gathered}
\]
At a glued point $s$ the image $\Phi_s(\rho+Q,(N-j,1^j))$ is the coefficient of $u^j$ in $(1+u)^{-1}\prod_C\prod_{i=1}^{m_C}\bigl(u^{d_C}-(-1)^{d_C}L^{(C)}_i\bigr)$, where $L^{(C)}_1,\dots,L^{(C)}_{m_C}$ are the Jucys--Murphy elements of $H_{t^{d_C}}(S_{m_C})$; it lies in the $\Z[t,t^{-1}]$-form of the centre of $\mathcal H_s$.  The labels $(b,(N-j,1^j))$ are obtained by multiplying with the simple current $(b,\sgn)$.
\end{theorem}

\begin{proof}
Let $\beta$ lie over $(a,\mathcal O)$ with $s=(X,gX)$.  The label $(\rho+Q,\pi)$ has $\hat\lambda_w(X)=\chi_\pi(w)\epsilon_a$, so by Theorem~\ref{thm:localhecke}(1), $S_{(\rho+Q,\pi),\beta}=\epsilon_a\sqrt{M/N}\,t^{N/2}|H_s|^{-1}\sum_h\chi_{\boldsymbol\kappa}(h)P(gh)\chi_\pi(gh)$.  As in the proof of Theorem~\ref{thm:fixedcentre}, $\sum_ju^j\chi_{\Lambda^j}(w)=\prod_c\bigl(1-(-u)^{|c|}\bigr)$ for the exterior powers of the permutation representation, and $\Lambda^j=(N-j,1^j)\oplus(N-j+1,1^{j-1})$.  A cycle of length $l$ of $(gh)^{d_C}$ on a block of $C$ is a cycle of length $d_Cl$ of $gh$, and contributes $\bigl(1-z_C^{\,l}\bigr)p_l(q_C,q_C^2,\dots)$ with $z_C=(-u)^{d_C}$, $q_C=t^{-d_C}$.  By Lemma~\ref{lem:twisted} and Frobenius' formula, writing $Q_C=q_C/(1-q_C)$,
\[
 (1+u)\sum_ju^jS_{(\rho+Q,(N-j,1^j)),\beta}=\epsilon_a\sqrt{M/N}\,t^{N/2}\prod_Cs_{\kappa_C}\bigl[Q_C(1-z_C)\bigr],
\]
while, by the proof of Theorem~\ref{thm:localhecke}(1), $S_{0\beta}=\epsilon_a\sigma_s\sqrt{M/N}\,t^{N/2}\prod_Cs_{\kappa_C'}[Q_C]$.  By \cite[I.3, Exs.~1 and~3]{Mac}, as in the proof of Theorem~\ref{thm:fixedcentre}, $s_{\kappa}[Q_C(1-z)]/s_{\kappa'}[Q_C]=\prod_\square\bigl(t^{d_Cc(\square)}-z\,\bigr)$.  Since $\sigma_s=\prod_C(-1)^{(d_C-1)m_C}$ and $(-1)^{d-1}\bigl(y^d-(-u)^d\bigr)=\prod_{x^d=y^d}(u+x)$, the quotient is $\prod_{x\in E(\beta)}(u+x)$, and the factor $u+1$ cancels.  The eigenvalues of $L^{(C)}_i$ on $\kappa_C$ are the $t^{d_Cc(\square)}$, which gives the description of $\Phi_s$; symmetric polynomials in Jucys--Murphy elements with coefficients in $\Z[t,t^{-1}]$ are central in the $\Z[t,t^{-1}]$-form by \cite[pp.~1--3]{FG}, since $L_i=1+(t-1)J_i$.
\end{proof}

Theorem~\ref{thm:hooklabels} includes parts (1) and (2) of Theorem~\ref{thm:fixedcentre}. For free columns it gives the values $\sgn(w)\chi_{(N-j,1^j)}(w)$ of Corollary~\ref{cor:fixedmult}. Thus the fusion characters of the hook labels are the elementary symmetric functions of a spectrum which interpolates between the eigenvalues of permutation matrices, at the free points, and the contents of Young diagrams weighted by $t$, at the fixed cosets; at the twisted glued points the $d_C$-th roots of the $t^{d_Cc(\square)}$ occur.  In particular the fusion matrices of all hook labels are determined in closed form, and the hook labels map into the integral centres at every glued point.

\begin{proposition}[A non-hook content formula]\label{prop:nonhook}
For $N=4,5,6$, a partition $\kappa\vdash N$, a fixed coset $X_a$, and $\pi=(N-2,2)$, put
$G_\pi(\kappa)=t^{-c(\kappa)}\omega_\kappa(\Phi_{X_a}(\rho+Q,\pi))$,
$X=\sum_{\square\in\kappa}t^{-c(\square)}$, and $E_j=e_j[X-1]$.
Then
\[
 G_{(N-2,2)}=(t+1+t^{-1})E_2+(t-1+t^{-1})E_1-E_1^2-1.
\]
\end{proposition}
\begin{proof}
Substitute the symmetric-group characters and fake-degree hook formula
in Theorem~\ref{thm:fixedcentre}. The $23$ partition cases are rational
identities in $t$; the supplementary calculation below verifies all of them.
\end{proof}
\paragraph*{Further non-hook labels.}\label{extra:tails}
For the partition $\nu$ left after deleting the first row write $\pi=(N-|\nu|,\nu)$,
$E_\mu=\prod_i E_{\mu_i}$ and $q=t^{-1}$. For each of
\[
 \nu=(2),\ (2,1),\ (3),\ (2,1,1),\ (2,2)
\]
there is a unique expansion
$G_\pi=\sum_{|\mu|\le|\nu|}a_{\nu\mu}(q)E_\mu$ common to
$N=|\nu|+\nu_1,|\nu|+\nu_1+1,|\nu|+\nu_1+2$.
The coefficients are in $\Z[q,q^{-1}]$. These cases include every
non-hook partition of size at most six.

For the finite verification, let $z_\alpha$ be the symmetric-group
centralizer order at cycle type $\alpha$. Principal specialization in
Theorem~\ref{thm:fixedcentre} gives
\[
 G_\pi(\kappa)=q^{-n(\kappa)}
 \prod_{\square\in\kappa}(1-q^{h(\square)})
 \sum_{\alpha\vdash N}\frac{\chi_\pi(\alpha)\chi_\kappa(\alpha)}
 {z_\alpha\prod_{j\in\alpha}(1-q^j)}.
\]
Form the matrix with rows $(N,\kappa)$ and columns $E_\mu$.
For the five tails the numbers of rows are $23,33,48,48,48$ and
the ranks at $q=2$ are $4,7,7,12,12$, the full column counts.
This proves uniqueness over $\Q(q)$. The program
\path{checks/verify_fixed_cosets.py} constructs the coefficients
by interpolation on independent rows and then verifies all $200$
identities by Laurent polynomial arithmetic. The file
\path{checks/fixed_cosets.json} gives every coefficient and the row indices
for the rank tests. No interpolation degree estimate is needed for
the verification.

The analogous substitution on arbitrary twisted spectra does not give
the non-hook fusion character; Theorem~\ref{thm:allcolumns} supplies the general rule.

All the fixed-coset labels, hooks or not, can be followed to every column.  For $m\ge1$, $\nu,\kappa\vdash m$ and a parameter $q$, let
\[
 f^{(m)}_{\nu\kappa}(q)=\frac{(s_\nu*s_\kappa)(q^{-1},q^{-2},\dots)}{s_{\kappa'}(q^{-1},q^{-2},\dots)}=\sum_{\rho\vdash m}g_{\nu\kappa\rho}\,\frac{D_\rho(q^{-1})}{D_{\kappa'}(q^{-1})},
\]
the fixed-coset table of $S_m$ at parameter $q$ (Theorem~\ref{thm:fixedcentre}), where $g_{\nu\kappa\rho}$ are the Kronecker coefficients and $D_\rho$ the generic degrees; the second form holds because the principal specialisation $s_\rho(q,q^2,\dots)$ is $q^m D_\rho(q)/\prod_{j\le m}(1-q^j)$, the fake degree of $\rho$ being its generic degree in type $A$.

\begin{proposition}[Uniform local Laurent positivity]\label{cont:local-Laurent}
For every $m\ge1$ and partitions $\pi,\kappa\vdash m$,
\[
 f^{(m)}_{\pi\kappa}(t)
 =t^{n(\kappa')}K_{\pi\kappa}(t^{-1},t^{-1})
 \in\Z_{\ge0}[t,t^{-1}].
\]
Here $K_{\pi\kappa}(q,q)$ is the graded multiplicity of the Specht
module $S^\pi$ in Gordon's restricted rational Cherednik simple
$L_\kappa$. The exponents lie between $-n(\kappa)$ and $n(\kappa')$,
and the value at $t=1$ is $\dim S^\pi$.
\end{proposition}
\begin{proof}
Compare the graded baby-Verma identity with the fake-degree hook formula;
the complete graded construction and normalization are given in
Theorem~\ref{arith:local-positive}. This realizes each
coefficient as the dimension of a graded multiplicity space.
\end{proof}

\begin{theorem}[Fixed-coset labels on every column]\label{thm:allcolumns}
Let $\beta$ be a label over a record $(a,\mathcal O)$ represented by $s=(X,gX)$ with cycles $C$ of length $d_C$, multiplicity $m_C$ and partitions $\kappa_C$.  For every $\pi\vdash N$,
\[
 \frac{S_{(\rho+Q,\pi),\beta}}{S_{0\beta}}=\sigma_s\sum_{(\nu_C)}\Bigl\langle s_\pi,\ \prod_C s_{\nu_C}\circ p_{d_C}\Bigr\rangle\ \prod_Cf^{(m_C)}_{\nu_C\kappa_C}\bigl(t^{d_C}\bigr),
\]
the sum over families $\nu_C\vdash m_C$, with $\circ$ the plethysm and $\langle\,,\rangle$ the Hall inner product.  Equivalently, with an auxiliary alphabet $A$ and $Q_C=t^{-d_C}/(1-t^{-d_C})$,
\[
 \sum_{\pi\vdash N}s_\pi[A]\,\frac{S_{(\rho+Q,\pi),\beta}}{S_{0\beta}}=\sigma_s\prod_C\frac{s_{\kappa_C}\bigl[Q_C\,p_{d_C}[A]\bigr]}{s_{\kappa_C'}[Q_C]} .
\]
For an untwisted point ($d_C=1$) the coefficient $\langle s_\pi,\prod_Cs_{\nu_C}\rangle$ is the Littlewood--Richardson multiplicity of $\boxtimes_C\nu_C$ in the restriction of $\pi$ to $\prod_CS_{m_C}$; for a twisted cycle the plethysm $s_\nu\circ p_d$ enters, whose expansion in Schur functions is given by Littlewood's rule in terms of $d$-cores and $d$-quotients \cite[I~(8.4) and I.5, Ex.~24(a)]{Mac}.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:localhecke}(1), $S_{(\rho+Q,\pi),\beta}=\epsilon_a\sqrt{M/N}\,t^{N/2}|H_s|^{-1}\sum_h\chi_{\boldsymbol\kappa}(h)P(gh)\chi_\pi(gh)$.  The cycle type of $gh$ is the union over $C$ of $d_C$ times the cycle types $\mu_C$ of the permutations $y_C=(gh)^{d_C}$ on the blocks.  Since $p_{d\mu}=p_\mu\circ p_d=\sum_\nu\chi_\nu(\mu)\,s_\nu\circ p_d$,
\[
 \chi_\pi(gh)=\sum_{(\nu_C)}\Bigl\langle s_\pi,\prod_Cs_{\nu_C}\circ p_{d_C}\Bigr\rangle\prod_C\chi_{\nu_C}(y_C).
\]
By Lemma~\ref{lem:twisted} the average over $H_s$ factorises into averages over the $S_{m_C}$, and $P(gh)=\prod_Cp_{\mu_C}(t^{-d_C},t^{-2d_C},\dots)$, so the contribution of $(\nu_C)$ is $\epsilon_a\sqrt{M/N}\,t^{N/2}\prod_C(s_{\kappa_C}*s_{\nu_C})[Q_C]$.  Divide by $S_{0\beta}=\epsilon_a\sigma_s\sqrt{M/N}\,t^{N/2}\prod_Cs_{\kappa_C'}[Q_C]$ (proof of Theorem~\ref{thm:localhecke}).  The generating function follows from $\sum_\pi s_\pi[A]\chi_\pi(w)=p_{\mu(w)}[A]$ and $p_l[Q_C]\,p_{d_Cl}[A]=p_l\bigl[Q_C\,p_{d_C}[A]\bigr]$.
\end{proof}

Proposition~\ref{cont:local-Laurent} shows that every displayed ratio
lies in $\Z[t,t^{-1}]$. If all target primitive lengths are one, its
Laurent coefficients are nonnegative: then $\sigma_s=1$ and the
plethysm multiplicities are Littlewood--Richardson multiplicities.
For longer primitive cycles they need not be nonnegative.
Theorem~\ref{thm:hooklabels} is the specialization $A=1-z$: then $s_\pi[A]$ vanishes unless $\pi$ is a hook, $p_d[A]=1-z^d$, and the content formula of \cite[I.3, Exs.~1 and~3]{Mac} makes each factor a product over boxes.  For a non-hook $\pi$ no such specialisation isolates $s_\pi[A]$, which is why the values are not products over the spectrum.  In the terms of Section~\ref{sec:hook}: the fusion characters of the fixed-coset labels at a glued point are obtained from the fixed-coset tables of the smaller symmetric groups $S_{m_C}$, at the parameters $t^{d_C}$, by parabolic restriction and, for twisted cycles, plethysm with the power sums $p_{d_C}$; and each fixed-coset table is a Kronecker product weighted by generic degrees.  At $t=1$, $f^{(m)}_{\nu\kappa}(1)=\dim\nu$.

For current translates, write
$\psi_b(\beta)=S_{M_b,\beta}/S_{0\beta}$; at a fixed target $X_a$ this
is $\psi_{a,b}$. The phase-free all-column formulas above have source
$(\rho+Q,\pi)$, and their translate $(b,\pi)$ acquires this factor.

\begin{table}[ht]
\centering
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}}
\toprule
At a free point $(w,Z)$ & $(\lambda\star\mu)_w=\sgn(w)\lambda_w*\mu_w$ up to functions with Fourier support on the glued points (Thm.~\ref{thm:graftprod}).\\
At a glued point $s$ & product in $Z(\mathcal H_s)$, $\mathcal H_s=\bigotimes_CH_{t^{d_C}}(S_{m_C})$; vacuum entries are inverse Schur elements (Thms.~\ref{thm:localhecke}, \ref{thm:graftprod}).\\
\midrule
Any label, at a fixed coset & $\epsilon(X_a)\sum_\nu(t-1)^{N-\ell(\nu)}q_\nu(\lambda)f^*_\nu$ (Thm.~\ref{thm:GR}).\\
Any label, at any glued point & $\epsilon_a\sigma_s\sum q_{(\nu_C)}(\lambda)\bigotimes_C(t^{d_C}-1)^{m_C-\ell(\nu_C)}f^*_{\nu_C}(t^{d_C})$ (Thm.~\ref{thm:GRall}).\\
Free label $(w,Z)$, at a fixed coset & $q_\nu=$ phase $\times\,\pi_\nu(w)$, cycle groupings.\\
Fixed-coset label $(b,\pi)$ & $q_\nu=$ phase $\times K_{\pi\nu}$; central characters $\psi_{a,b}\sum_\rho g_{\pi\kappa\rho}D_\rho(t^{-1})/D_{\kappa'}(t^{-1})$; on other columns by restriction and plethysm (Thms.~\ref{thm:fixedcentre}, \ref{thm:allcolumns}).\\
Hook label $(b,(N-j,1^j))$ & $\psi_b(\beta)e_{N-1-j}(E'(\beta))$ on every column; Jucys--Murphy elements at glued points (Thm.~\ref{thm:hooklabels}).\\
$(b,{\rm triv})$, $(b,\sgn)$ at $X_a$ & $\psi_{a,b}t^{-\binom N2}T_{w_0}^2$; simple current $\psi_{a,b}$.\\
\bottomrule
\end{tabular}
\caption{The grafted product: the dictionary between labels and the group rings and Hecke-algebra centres.}
\label{tab:dictionary}
\end{table}

\paragraph*{The $S$- and $T$-matrices.}  The local corrections modify the signed convolution formula for fusion.  $T$ is diagonal with the eigenvalues of the quadratic forms $Q_w$ (equation~\eqref{eq:T}), and $S$ is the block Weil operator of the $D_w$ written in the label basis (Theorem~\ref{thm:S}); its modular relations, the fixed-coset block, the vacuum row and its Galois behaviour are all explicit (Theorems~\ref{thm:S}, \ref{thm:uniformS}, Proposition~\ref{prop:hook}, Corollary~\ref{cor:galois}).  The corrections arise from the denominator $S_{0\beta}$ in Verlinde's formula. At a glued point it is proportional to the inverse Schur factor $c_{\boldsymbol\kappa}^{-1}$ of Theorem~\ref{thm:localhecke}(1).


%
\subsection{Low-rank formulas and their categorical interpretations}\label{sec:cases}
For $N=2$ the gluing involves $D_e$ and $D_s$, with the
same two fixed cosets in each. In three slots a point can have
stabilizer $S_2$ or $S_3$. The first case reproduces the rank-one
correction. The second is the first instance of the cubic term
that enters the general integrality proof.

\subsubsection{The Flohr family in two slots}
Here $W=\{\pm1\}$, $c=13-6k$, $D_e=\Z/2M$, $D_s=\Z/2(M+4)$ with $Q_e(x)=x^2/4M$, $Q_s(x)=\frac{x^2}{4(M+4)}$, and the two $W$-fixed cosets $Q,\rho+Q$ lie in both groups. Here $x$ is the integer coordinate in the displayed cyclic groups, $e$ is the identity and $s$ the reflection.  Definition~\ref{def:labels} gives $2k+2=2M+6$ labels:
\begin{itemize}[leftmargin=2em]
\item four labels at the two fixed cosets, with characters $\frac12(\Theta_e(X)\mp\Theta_s(X))/\eta$: at the coset $\rho+Q$ the vacuum $V$ (sign) and a module $Y$ of weight $0$ (trivial character), and at the coset $Q$ the simple current $M_1$ of weight $3M/4$ (sign) and the minimal module $o$ of weight $-M/4$;
\item $M-1$ free labels $\Theta_e(X)/\eta$, $X\in D_e/\pm$;
\item $M+3$ free labels $\Theta_s(X)/\eta$, $X\in D_s/\pm$.
\end{itemize}

\begin{theorem}[{\cite{EvansFlohr,ERodd,EReven}}]\label{thm:N2}
For every $k\ge3$, $V_{2,k}$ is strongly rational with $2k+2$ simple modules, with the characters above.  For $M$ odd, $\Rep(V_{2,k})\simeq_\rib\mathcal S_M\boxtimes\mathcal D_M$ with $\mathcal S_M=\langle M_1\rangle$ a semion category whose nontrivial simple has physical categorical dimension $-1$ and $\mathcal D_M$ of rank $M+3$; the lattice extension gives $A=V\oplus Y$, $(\mathcal D_M)_A$ is a near-group category of type $\Z_M+M$ (invertible group $\Z/M$, multiplicity $M$). The local $A$-modules in $\mathcal D_M$ form the pointed category $\cP$ of $(\Z/M,e^{2\pi ix^2/M})$. Writing $\Z_M+M$ also for the near-group category, we have $Z(\Z_M+M)\simeq\mathcal D_M\boxtimes\cP^{\rev}$.  The modular data of $\mathcal D_M$ are Galois conjugate to the grafted data of Evans--Gannon; $\mathcal D_M$ is a Drinfeld centre exactly when $M$ is a square.  For $M$ even the boundary and centre descriptions hold in the form given for the near-group category $\Z_M+M$ and its double \cite[Theorems~5.1, 7.1 and~12.2(3)--(4)]{EReven}. For the odd case $M\ge3$ see \cite[Theorems~1.2, 5.10, 9.2 and \S\S6.4--6.9]{ERodd}. The case $M=1$ is described below.
\end{theorem}

Theorem~\ref{thm:relcentre} recovers this description for $r=1$ by adjoining the lattice charges to the neutral near-group category $\Z_M+M$ to form the full boundary category $\tC_{M,1}$. At $M=1$ the tensor product $V_{2,3}=M(3,5)\otimes M(2,5)$ of Virasoro minimal models has eight simple modules and $\Rep(V_{2,3})=\cP_{1,1}\boxtimes Z(\cF^-_1)$, where $\cP_{1,1}$ is the pointed lattice category for $(A_1,\rho)$ and $\cF^-_1$ the Yang--Lee category.  For general $M$, the $M(M+3)$ simple objects of $Z(\Z_M+M)$ are indexed by the resolved two-slot records for $(u,v)\mapsto(v,kv-u)$ on $(\R/\Z)^2$: $2M$ from doubled fixed points, $\binom M2$ from pairs of fixed points and $\frac12M(M+3)$ from two-cycles.

\paragraph{The metric groups for \texorpdfstring{$N=2$}{N=2}: mapping tori, lattices, boundary and centre}\label{sec:N2metric}

For $N=2$ the charge-zero subgroups $G_e,G_s$ are $A_\mp=\operatorname{coker}(\phi\mp1)$ for $\phi=LR^{k-2}$. Their restricted bilinear forms are, up to sign, twice the torsion linking forms of the mapping tori of $\phi$ and $-\phi$ \cite[Prop.~3.1, Rem.~3.2]{EvansHyp}. For even $M$ both restricted forms have radical of order two.  The same two groups arise in the vertex operator algebra, as the radii of the theta functions in Flohr's characters \cite{EvansFlohr}, and in the boundary near-group category and its centre.  This subsection records how the word determines each of these.

Throughout this subsection $Q=\Z\alpha$ with $(\alpha,\alpha)=2$, the Weyl group is $\{e,s\}$ with $s=-1$ on $Q$, and $\phi=LR^{M}$ has trace $k=M+2$.  Then
\[
 K_e=k-2=M,\qquad K_s=k+2=M+4,
\]
so the two Weyl-twisted lattices of Section~\ref{sec:characters} are the rank-one lattices $L_e=\sqrt MA_1$ and $L_s=\sqrt{M+4}\,A_1$.

\paragraph*{Lattices and mapping tori.}
By Theorem~\ref{thm:Gw}, for $w=\pm1$,
\[
 G_e=\operatorname{coker}(1-\phi)\cong Q/MQ\cong\Z/M,\qquad G_s=\operatorname{coker}(1+\phi)\cong Q/(M+4)Q\cong\Z/(M+4),
\]
each with the bilinear form $(x,y)\mapsto(x,K_w^{-1}y)$, that is $2ab/(k\mp2)$ on $x=a\alpha$, $y=b\alpha$.  These are the discriminant forms of $L_e$ and $L_s$ restricted to $D_w^0$.  On the other hand, the form $\beta_w$ of Definition~\ref{def:Gw} is, for $N=2$, exactly twice the linking form $b_\mp(x,y)=x\wedge(1\mp\phi)^{-1}y$ of \cite[Prop.~3.1]{EvansHyp}, the factor two being $(\alpha,\alpha)$; and $b_-$, $b_+$ are, up to sign, the torsion linking forms of the mapping tori $M_\phi$ and $M_{-\phi}$ \cite[Rem.~3.2]{EvansHyp}.  So the uniform description gives a dictionary
\[
 \text{mapping torus }M_{w\phi}\quad\longleftrightarrow\quad\text{lattice }L_w=(Q,\,k-w-w^{-1}),\qquad w=\pm1,
\]
under which the torsion linking form of $M_{w\phi}$ becomes, up to sign and the factor $(\alpha,\alpha)$, the restriction of the discriminant form of $L_w$ to $D_w^0$. In the next formula $a$ is an integer coordinate in the full cyclic group, and $X_a$ denotes $\frac a{2M}\alpha+Q$ in $D_e$ and $\frac a{2(M+4)}\alpha+Q$ in $D_s$. The theta functions are
\[
 \Theta_e(X_a)=\sum_{n\in\Z}q^{(a+2Mn)^2/4M},\qquad\Theta_s(X_a)=\sum_{n\in\Z}q^{(a+2(M+4)n)^2/4(M+4)},
\]
the classical theta functions of radii $M=k-2$ and $M+4=k+2$ in which Flohr's characters are written \cite[\S4]{EvansFlohr}.  Thus the two radii of Flohr's characters are the two torsion orders $|\det(1\mp\phi)|$ of the mapping tori, and the identification of the S-fold data with the characters of $V_{2,k}$ is, at the level of metric groups, the statement of Theorem~\ref{thm:Gw} for $N=2$.

\paragraph*{Cyclicity for the Flohr word.}
Theorem~\ref{thm:Gw} uses that $LR^M$ is conjugate in $GL_2(\Z)$ to the companion matrix of $x^2-kx+1$.  For this word both groups are cyclic.  More generally, write $\phi=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$ and let $g=\gcd(b,c,d-a)$ be the content of the binary quadratic form $\Phi(u)=cu_1^2+(d-a)u_1u_2-bu_2^2$ of $\phi$ \cite[\S13.5]{EvansHyp}.  The group $\operatorname{coker}(\phi\mp1)$ is cyclic exactly when the entries $a\mp1,b,c,d\mp1$ of $\phi\mp1$ have no common prime factor, and such a prime would divide $g$; so both groups are cyclic whenever $g=1$, and $LR^M$ has $g=1$.  In particular $A_-\cong\Z/m^2$ when $M=m^2$.

\paragraph*{Boundary and centre.}
The exact sequence \eqref{eq:excess} separates the two groups sharply.  For $w=e$ the boundary charge group is $B_e=Q/MQ$, of order $M^{c(e)-1}=M$, and $E_e=0$: the whole of $G_e$ is the group of invertible objects of the boundary near-group category $\Z_M+M$.  For $w=s$ there is a single cycle, $B_s$ is trivial, and $E_s=G_s\cong\Z/(M+4)$: the whole of the second group consists of the additional data carried by half-braidings on the non-invertible object of the near-group category.  So $A_-$ is the group of invertible objects of the fusion category, while $A_+$ is not a group of objects of the fusion category at all: it appears only in its Drinfeld centre.  This is why the near-group categories of Conjecture~11.1(3) of \cite{EvansFlohr} have group $\Z/M$, and why the finite quantum dilogarithm construction of Radchenko--Wheeler, which builds the near-group category, involves $A_-$ and not $A_+$ \cite[\S1.5]{EvansHyp}.  The restriction classes of Proposition~\ref{prop:Fcheck} show the same thing from the other side: the free labels of the $s$-sector restrict to sums of non-invertible boundary objects only.

\paragraph*{The centre factor and the parity of $M$.}
The group $P/Q=\Z/2$ lies in both $D_e=\Z/2M$ and $D_s=\Z/2(M+4)$, with the form $-Mab/2$ (Proposition~\ref{prop:Dw}(3)).  It is non-degenerate exactly when $M$ is odd.  Then the simple current $M_1$, of weight $3M/4$ and categorical dimension $-1$, generates a pointed modular factor of rank two, which splits off by Proposition~\ref{prop:pointed}(1), and $S_{00}<0$ by Theorem~\ref{thm:witt}(2).  When $M$ is even the form is degenerate, $M_1$ is a boson or a fermion according as $M\equiv0$ or $2\pmod4$ (Proposition~\ref{prop:pointed}(3)), and $\Rep V_{2,k}$ is $\Z/2$-graded.  This is the odd--even dichotomy of \cite{ERodd} and \cite{EReven}.

\paragraph*{When the non-pointed factor is a Drinfeld centre.}
For $N=2$ and $M$ odd, Theorem~\ref{thm:witt} and Proposition~\ref{prop:lagrangian}(1) apply to the canonical marked lattice extension of Corollary~\ref{cor:H2fromH1}, since $\gcd(M,2)=1$. Put $\mathcal J=\mathcal S_M$ and $\mathcal K=\mathcal D_M$. The factorisation $\Rep V_{2,k}\simeq\mathcal J\boxtimes\mathcal K$ then gives
\[
 [\mathcal K]=\bigl[(\Z/M,\ x\mapsto x^2/M)\bigr]
\]
in the Witt group.  A non-degenerate quadratic form on a cyclic group of odd order $M$ has a Lagrangian subgroup exactly when $M$ is a square: if $M=\nu^2$ the subgroup $\nu\Z/M$ is isotropic of order $\nu$, and if $M$ is not a square no subgroup has order $\sqrt M$.  Hence, for odd $k$, the factor $\mathcal K$ is a Drinfeld centre if and only if $k=\nu^2+2$.  This gives the criterion directly from the lattice embedding, strong rationality and the simple current $M_1$.

\paragraph*{The central charge.}
For $\phi=LR^M$ the word has one letter $L$ and $M$ letters $R$, and
\[
 c_{2,k}=13-6k=1-6M=\#L-6\#R,\qquad c_{\rm eff}=1=\#L .
\]
In \cite[Thms.~8.2, 9.5]{EvansHyp} the effective central charge $\#L$ is proved for every hyperbolic word, and $c\equiv\#L-6\#R\pmod{24}$ is derived under the half-index dictionary and the vacuum input of \S1.4 there. For this word the vertex operator algebra gives the value exactly.  For general $N$ the same word gives $c_{N,k}=r-MN(N^2-1)$ and $c_{\rm eff}=r$, by \eqref{eq:c} and Theorem~\ref{thm:asymptotic}.  We make no claim about other words for $N\ge3$.

\subsubsection{Two types of stabilizer in three slots}\label{sec:N3}
Here $\rho=\alpha_1+\alpha_2\in Q$, so the vacuum coset is $0$, the central charge is $2(1-12M)$ and $h_a=4M/3$ for $a\ne0$.  Let $s$ be a transposition and $c$ a three-cycle. The three metric groups have the orders \eqref{eq:N3orders}; write
\[
 u_e=\frac1{\sqrt3M},\qquad u_s=\frac1{\sqrt{3M(M+4)}},\qquad u_c=\frac1{\sqrt3(M+3)} .
\]
Multiplication by $M$ identifies $D_e$ with $P/MQ$. The $(M+1)(M+2)/2$ Weyl orbits in $D_e$ consist of the three fixed points $P/Q$, $3(M-1)$ orbits of size three with stabiliser a reflection, and $(M-1)(M-2)/2$ free orbits.  A three-cycle fixes only the three central cosets of $D_c$, and the cosets of $D_s$ fixed by $s$ lie in $D_e$.  By Lemma~\ref{lem:commonfixed} below, the same fixed subgroup occurs on both sides of the reflection. Hence the labels fall into five families: those at the fixed cosets (three rows of the table), those at the cosets with stabiliser of order two, the free labels of $D_e$, and the twisted labels of the two non-trivial classes.

These counts are proved as follows.  A reflection $s_\alpha$ fixes the class of $x\in M^{-1}P$ in $D_e$ iff $(Mx,\alpha)\in M\Z$, which gives $3M$ classes, three of them the $W$-fixed classes $P/Q$; a three-cycle $c$ fixes $X\in D_e$ iff $(1-c)x\in Q$, and since $1-c$ maps $P$ isomorphically onto $Q$, iff $X\in P/Q$.  Each reflection therefore fixes $3(M-1)$ further classes, which form $3(M-1)$ orbits of size three, and the remaining $3M^2-3-9(M-1)$ classes form $\frac12(M-1)(M-2)$ free orbits.  In $D_s$ the classes fixed by $s$ lie in $D_e$, because $(K_e-K_s)y=-(1-s)^2y=-2(1-s)y\in Q$ when $(1-s)y\in Q$; so they are the $3M$ classes above, and the centraliser $\{1,s\}$ has $\frac12(3M(M+4)-3M)=\frac32M(M+3)$ free orbits on the rest.  In $D_c$, $K_c=M+3$, and $cX=X$ forces $(1-c)x\in Q$, so $x\in P$; the centraliser $\langle c\rangle$ has $\frac13(3(M+3)^2-3)=(M+2)(M+4)$ free orbits on the rest.

In the table $\mathrm{std}$ denotes the two-dimensional reflection representation and $\pm$ the two possible values at $s$ of a character of $\langle s\rangle$. The functions $\Theta_s,\Theta_c$ refer to the chosen representatives.

\begin{center}
\small
\begin{tabular}{llcl}
\toprule
family & number & character $\times\eta^2$ & $S_{0,\cdot}$\\
\midrule
$(a,\sgn)$, $a\in P/Q$ & $3$ & $\frac16(\Theta_e-3\Theta_s+2\Theta_c)(a)$ & $\frac16(u_e+3u_s+2u_c)$\\[1mm]
$(a,{\rm triv})$ & $3$ & $\frac16(\Theta_e+3\Theta_s+2\Theta_c)(a)$ & $\frac16(u_e-3u_s+2u_c)$\\[1mm]
$(a,{\rm std})$ & $3$ & $\frac13(\Theta_e-\Theta_c)(a)$ & $\frac13(u_e-u_c)$\\[1mm]
$(X,\pm)$, $\Stab X=\langle s\rangle$ & $6(M-1)$ & $\frac12(\Theta_e\pm\Theta_s)(X)$ & $\frac12(u_e\mp u_s)$\\[1mm]
free, $X\in D_e$ & $\frac12(M-1)(M-2)$ & $\Theta_e(X)$ & $u_e$\\[1mm]
$(s,Y)$, $Y\in D_s$, $sY\ne Y$ & $\frac32M(M+3)$ & $\Theta_s(Y)$ & $-u_s$\\[1mm]
$(c,Y)$, $Y\in D_c\setminus P/Q$ & $(M+2)(M+4)$ & $\Theta_c(Y)$ & $u_c$\\
\bottomrule
\end{tabular}
\end{center}
The total number of labels is
\begin{equation}\label{eq:rank3}
 |\cL_{M,2}|=3(M+1)(M+4)=3(k-1)(k+2),
\end{equation}
that is, $30$, $54$, $84$, $120$, $162$, $210$, $264$ for $k=3,\dots,9$.

\paragraph*{The block pattern for $N=3$.}  By Corollary~\ref{cor:blocks}, the sector supports are as follows.
\begin{itemize}[leftmargin=2em]
\item $(a,\sgn)$ and $(a,{\rm triv})$: all three classes $e,s,c$.
\item $(a,{\rm std})$: the classes $e,c$ only, since $\chi_{\rm std}(s)=0$.
\item $(X,\pm)$: the classes $e,s$.
\item The free labels of $D_e$, $D_s$, $D_c$: one class each.
\end{itemize}
The blocks of $S$ between the families are therefore supplied by the groups shown, and $0$ marks a vanishing block. Only the upper triangle is printed, since $S$ is symmetric.
\begin{center}
\small
\begin{tabular}{l|cccccc}
 & $(a,\sgn),(a,{\rm triv})$ & $(a,{\rm std})$ & $(X,\pm)$ & free $D_e$ & free $D_s$ & free $D_c$\\
\hline
$(a,\sgn),(a,{\rm triv})$ & $D_e,D_s,D_c$ & $D_e,D_c$ & $D_e,D_s$ & $D_e$ & $D_s$ & $D_c$\\
$(a,{\rm std})$ & & $D_e,D_c$ & $D_e$ & $D_e$ & $0$ & $D_c$\\
$(X,\pm)$ & & & $D_e,D_s$ & $D_e$ & $D_s$ & $0$\\
free $D_e$ & & & & $D_e$ & $0$ & $0$\\
free $D_s$ & & & & & $D_s$ & $0$\\
free $D_c$ & & & & & & $D_c$
\end{tabular}
\end{center}
Compared with $N=2$ there are two new features.  The three-cycle sector meets the others only at the fixed cosets (Corollary~\ref{cor:blocks}(2)).  The family $(X,\pm)$ glues $D_e$ and $D_s$ away from the fixed cosets; for $N=2$ every coset with non-trivial stabiliser is fixed by all of $W$, so this family does not occur.  The family sizes are those of the character table preceding \eqref{eq:rank3}: for example $9,0,6,15,24$ for the fixed, free $D_e$, $(X,\pm)$, free $D_s$ and free $D_c$ families at $k=4$, and $9,15,36,105,99$ at $k=9$.

The sign labels are the vacuum and the two simple currents; $(0,{\rm triv})=o$ has weight $-M$ and $S_{0,o}=\frac16(u_e-3u_s+2u_c)=1/(\sqrt3MP_{S_3}(t))$; and
\[
 V_{\sqrt MA_2}\big|_{V_{3,k}}=V\oplus o\oplus2\,(0,{\rm std}),\qquad\FPdim=1+t^3+2t(1+t)=P_{S_3}(t).
\]

\paragraph*{The $S$-matrix.}
By Theorem~\ref{thm:S}, in the order $(\sgn,{\rm triv},{\rm std})$ the block at the vacuum coset is
\begin{equation}\label{eq:vac3}
 \frac16\begin{pmatrix}
 u_e+3u_s+2u_c&u_e-3u_s+2u_c&2u_e-2u_c\\
 u_e-3u_s+2u_c&u_e+3u_s+2u_c&2u_e-2u_c\\
 2u_e-2u_c&2u_e-2u_c&4u_e+2u_c\end{pmatrix},
\end{equation}
and by Theorem~\ref{thm:uniformS} the block between two fixed cosets $a,b$ is $e^{2\pi iMab/3}$ times this matrix.  The other entries are as follows.  On $Q\otimes\Q$ the three bilinear forms are
\[
 B_e(x,y)=M(x,y),\qquad B_s(x,y)=k(x,y)-2(x,sy),\qquad B_c(x,y)=(M+3)(x,y),
\]
since $c+c^{-1}=-1$ on $Q$.  Write $e(x)=e^{-2\pi ix}$ for the exponential, reserving $e$ without an argument for the identity permutation. Let $a(Y)\in\Z/3$ be the charge of $Y$.  With the chosen $s,c$, represent a label $(X,\epsilon)$ by the coset $X$ of its orbit that is fixed by $s$, and the labels $(s,Y)$, $(c,Y)$, $(e,X)$ by any coset of their orbits in $D_s$, $D_c$, $D_e$.

\begin{proposition}[The $S$-matrix for $N=3$]\label{prop:S3}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(With a fixed coset $b\in P/Q$, $\pi\in\Irr S_3$.)}
\begin{gather*}
 S_{(X,\epsilon),(b,\pi)}=\tfrac12e^{2\pi ia(X)b/3}\bigl(\chi_\pi(e)u_e+\epsilon\chi_\pi(s)u_s\bigr),\\
 S_{(e,X),(b,\pi)}=e^{2\pi ia(X)b/3}\chi_\pi(e)u_e,\qquad
 S_{(s,Y),(b,\pi)}=e^{2\pi ia(Y)b/3}\chi_\pi(s)u_s,\\ S_{(c,Y),(b,\pi)}=e^{2\pi ia(Y)b/3}\chi_\pi(c)u_c .
\end{gather*}
\item \textup{(Cosets with stabiliser of order two.)}
\begin{gather*}
 S_{(X,\epsilon),(X',\epsilon')}=\tfrac12\Bigl(u_e\sum_{j=0}^2e\bigl(B_e(c^jX,X')\bigr)+\epsilon\epsilon'u_s\,e\bigl(B_s(X,X')\bigr)\Bigr),\\
 S_{(X,\epsilon),(s,Y)}=\epsilon\,u_s\,e\bigl(B_s(X,Y)\bigr).
\end{gather*}
\item \textup{(Twisted sectors.)}
\[
 S_{(s,Y),(s,Y')}=u_s\Bigl(e\bigl(B_s(Y,Y')\bigr)+e\bigl(B_s(sY,Y')\bigr)\Bigr),\quad S_{(c,Y),(c,Y')}=u_c\sum_{j=0}^2e\bigl(B_c(c^jY,Y')\bigr).
\]
\item \textup{(Free cosets of $D_e$.)}
\[
 S_{(e,X),(e,X')}=u_e\sum_{v\in W}e\bigl(B_e(vX,X')\bigr),\qquad S_{(e,X),(X',\epsilon')}=\tfrac12u_e\sum_{v\in W}e\bigl(B_e(vX,X')\bigr).
\]
\item The blocks $(e,X)/(s,Y)$, $(e,X)/(c,Y)$, $(s,Y)/(c,Y')$ and $(X,\epsilon)/(c,Y)$ vanish.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:S}(2),(3) to the components: $(X,\epsilon)$ has $\lambda_e$ the indicator function of $\{X,cX,c^2X\}$, $\lambda_{s'}=\epsilon\delta_{X'}$ for each reflection $s'$, with $X'$ the coset of the orbit fixed by $s'$, and $\lambda_c=0$; $(s,Y)$ has $\lambda_s=\delta_Y+\delta_{sY}$; $(c,Y)$ has $\lambda_c=\delta_Y+\delta_{cY}+\delta_{c^2Y}$; a free label of $D_e$ has $\lambda_e$ the indicator function of its orbit.  In (1), taking $y$ to represent $Y$ and $\omega_b$ to represent $b$, we have $B_w(Y,b)=(K_wy,\omega_b)\equiv(\omega_{a(Y)},\omega_b)\equiv-a(Y)b/3$ modulo $1$ for all $w$.
\end{proof}

The three-cycle sector meets the other sectors only at the fixed
cosets. The family $(X,\pm)$ is the two-group graft of the rank-one
case, with $D_e$ and $D_s$ replacing $\Z/2M$ and $\Z/2(M+4)$.

\begin{corollary}[Three-slot modular data and fusion]\label{prop:N3checks}
For every $k\ge3$, the matrices above are the labelled modular
matrices of $V_{3,k}$. Every coefficient of their Verlinde product
is a nonnegative integer. Nonnegative integrality also has an independent
arithmetic proof, without VOA or boundary recognition.
\end{corollary}
\begin{proof}
The identification of the labelled matrices follows from the complete principal traces in
Section~\ref{detail:full-bulk}. The independent proof, valid also
when $3\mid M$, is Theorem~\ref{arith:three-slot}.
\end{proof}

\paragraph*{Fusion rules for $3\nmid M$.}
If $3\nmid M$ the data factor as the pointed $\Z/3$ of simple currents times the \emph{reduced graft} built on the groups $D^0_w=G_w$, of rank $(M+1)(M+4)$.  In the formulas below $a,b,c$ as label indices are independent of the fixed coset indices above, and $c_y$ still denotes a three-cycle label. In the reduced graft write $\one=(0,\sgn)$, $o=(0,{\rm triv})$, $\mathsf f=(0,{\rm std})$, $e_y,s_y,c_y$ for the free labels of the three sectors and $X_\pm$ for the labels at the cosets with stabiliser of order two.  Let $T_{ab}^{\ c}$ be the structure constants, in the basis of labels, of the ring of $W$-invariants of $\bigoplus_w\Z[G_w]$ with product $e_{(w,y)}e_{(w',y')}=\delta_{w,w'}\sgn(w)e_{(w,y+y')}$, of which $\one$ is the unit; let $\sigma_a,\tau_a$ be the integers
\begin{center}
\small
\begin{tabular}{c|cccccccc}
 & $e_y$&$s_y$&$c_y$&$X_+$&$X_-$&$o$&$\one$&$\mathsf f$\\\hline
$\sigma$&1&1&1&1&0&1&0&0\\
$\tau$&2&0&$-1$&1&1&0&0&1
\end{tabular}
\end{center}
and for a fixed transposition $s$ and $F=\{X\in G_e:sX=X\}\cong\Z/M$ let
$\psi_a(X)=\sum_{y\in G_e}a_e(y)e^{-2\pi iB_e(y,X)}+\sum_{y\in G_s}a_s(y)e^{-2\pi iB_s(y,X)}$, where $a_e,a_s$ are the components of the label $a$.

\begin{theorem}\label{thm:closedfusion}
For $N=3$, $3\nmid M$, and all labels $a,b,c$ of the reduced graft,
\begin{multline}\label{eq:closedfusion}
 N_{ab}^{\ c}=T_{ab}^{\ c}+k\,\sigma_a\sigma_b\sigma_c+\tau_a\sigma_b\sigma_c+\sigma_a\tau_b\sigma_c+\sigma_a\sigma_b\tau_c\\
 +\frac1{8M}\sum_{X\in F}\psi_a(X)\psi_b(X)\overline{\psi_c(X)}.
\end{multline}
The coefficient $N_{ab}^{\ c}$ is a non-negative integer.  The last term equals
\[
 \sum_{\nu+\nu'=\nu''}m_a(\nu)\,m_b(\nu')\,m_c(\nu'')
\]
for functions $m_a$ on $\widehat F\cong\Z/M$ with values in $\Z_{\ge0}$.
\end{theorem}

\begin{proof}
\emph{Derivation.}  Put $d_w=|G_w|^{-1/2}$ and $\hat a(w,x)=\sum_ya_w(y)e^{-2\pi iB_w(y,x)}$.  By Theorem~\ref{thm:S} the column of a label $z$ is $S_{a,z}=\sum_\zeta c_z(\zeta)d_{w(\zeta)}\hat a(\zeta)$, the sum over the classes $\zeta=[w,x]$ of pairs glued in $z$: one class with $c_z=1$ for a free label; $[e,X]$ and $[s,X]$ with $c_z=\frac12,\pm\frac12$ for $z=X_\pm$; and, for $z=(0,\pi)$, a pair $[\lambda,0]$ for each conjugacy class $C_\lambda$ represented by $\lambda$, with $c_z=|C_\lambda|\chi_\pi(\lambda)/6$.  Since $\hat\one(w,x)=\sgn(w)$, the Plancherel formula in each group gives
\[
 T_{ab}^{\ c}=\sum_z\Bigl[\sum_\zeta c_z(\zeta)\,d_{w(\zeta)}\sgn(w(\zeta))\,\hat a(\zeta)\hat b(\zeta)\Bigr]\overline{S_{c,z}},\qquad N_{ab}^{\ c}=\sum_z\frac{S_{a,z}S_{b,z}}{S_{\one,z}}\overline{S_{c,z}},
\]
so the free labels $z$ cancel in $N-T$.  At $z=X_\pm$ put $p=d_e=1/M$, $q=d_s$, $\alpha=p\,\hat a(e,X)$, $\alpha'=q\,\hat a(s,X)$, and similarly $\beta,\beta',\gamma,\gamma'$ for $b,c$.  The two labels contribute
\[
 \sum_\pm\frac{\bar\gamma\pm\bar\gamma'}4\Bigl[\frac{(\alpha\pm\alpha')(\beta\pm\beta')}{p\mp q}-\frac{\alpha\beta}p\pm\frac{\alpha'\beta'}q\Bigr]=\frac1{8M}\,\psi_a(X)\psi_b(X)\overline{\psi_c(X)},
\]
an identity in the six variables that uses only $p=1/M$ and $p^2-q^2=4pq^2$.  Each orbit of cosets with stabiliser of order two contains exactly one coset fixed by $s$, so these are the terms $X\in F\setminus\{0\}$ of \eqref{eq:closedfusion}.  At the fixed coset the three labels $(0,\pi)$ contribute a trilinear form in the numbers $\hat a(w,0),\hat b(w,0),\hat c(w,0)$, $w=e,s,c$, whose coefficients are rational functions of $t$; it equals
\[
 k\,\sigma_a\sigma_b\sigma_c+\tau_a\sigma_b\sigma_c+\sigma_a\tau_b\sigma_c+\sigma_a\sigma_b\tau_c+\frac1{8M}\psi_a(0)\psi_b(0)\psi_c(0),
\]
where $\sigma_a=\sum_w|C_W(w)|^{-1}\hat a(w,0)$ and $\tau_a=\sum_w\operatorname{tr}(w)|C_W(w)|^{-1}\hat a(w,0)$. Both sums run over $w=e,s,c$, whose traces on $Q$ are $2,0,-1$, respectively. On the labels, $\sigma_a,\tau_a$ are the integers of the table. The formulas are rational identities in $t$. Their $27$ fixed-coset and eight wall coefficients are displayed and verified exactly in Section~\ref{arith:three-slot-corrections}.

\emph{Integrality.}  The forms $B_e$ and $B_s$ agree on $F$, because $(x',(K_s-K_e)x)=2(x,\alpha)(x',\alpha)$ for the root $\alpha$ of $s$ and $(x,\alpha)\in\Z$ when $sX=X$.  So restriction of characters gives maps $\nu\colon G_e,G_s\to\widehat F$, and $\psi_a$ is the Fourier transform of the image $\mu_a$ of $a_e+a_s$ on $\widehat F\cong\Z/M$; the last term of \eqref{eq:closedfusion} is $\frac18\sum_{\nu+\nu'=\nu''}\mu_a(\nu)\mu_b(\nu')\mu_c(\nu'')$.  The $\mu_a$ take even non-negative values: $\mu_{s_x}=2\delta_{\nu(x)}$, $\mu_{e_y}=2\sum_{h\in\Z/3}\delta_{\nu(hy)}$, $\mu_{X_+}=2\delta_{\nu(X)}+2\delta_{\nu'}$, $\mu_{X_-}=2\delta_{\nu'}$ with $\nu'$ the common image of $cX$ and $c^2X$, $\mu_o=\mu_{\mathsf f}=2\delta_0$, $\mu_\one=\mu_{c_y}=0$.  With $m_a=\frac12\mu_a$ the term is $\sum m_a(\nu)m_b(\nu')m_c(\nu'')$, an integer, as are the middle terms.  The constants $T_{ab}^{\ c}$ are integers by Theorem~\ref{thm:N3integral} below, so \eqref{eq:closedfusion} is an integer.

\emph{Nonnegativity.} The full-group proof in
Theorem~\ref{arith:three-slot} applies to every mass.
It writes the correction as a nonnegative convolution of the functions
$m_a$ together with the fixed-coset term, and bounds each negative
signed-convolution contribution by that correction. Its inputs are
the formula derived here, the full-group normalization below, and
the integral label lattice; it does not assume this positivity
conclusion. For $3\nmid M$, splitting off the pointed factor gives
the stated reduced formula.
\end{proof}

For example, with $h$ acting on the sector by the centraliser of its representative and writing $\mathsf E,\mathsf S,\mathsf C,\mathsf P_\pm$ for the sums of all labels $e_y$, $s_y$, $c_y$, $X_\pm$,
\begin{align*}
 c_y\,c_{y'}&=\sum_{h\in\Z/3}c_{y+hy'}+(k-3)\mathsf C+(k-2)\mathsf S+k\mathsf E+(k-1)\mathsf P_++\mathsf P_-+(k-2)\,o+\mathsf f,\\
 c_y\,s_x&=(k-2)\mathsf C+(k-1)\mathsf S+(k+1)\mathsf E+k\mathsf P_++\mathsf P_-+(k-1)\,o+\mathsf f,\\
 c_y\,X_-&=\mathsf C+\mathsf S+\mathsf E+\mathsf P_++o,
\end{align*}
where $h$ runs over the centraliser of the three-cycle and $c_0$ is read as $\one+o-\mathsf f$.  The group law of $G_c$ thus enters with a plus sign; that of $G_s$ enters $T$ with a minus sign, and the product $s_xs_{x'}$ contains every $c_y$ with multiplicity $k-1$.  The remaining products with a three-cycle label are
\begin{align*}
 c_y\,e_x&=k\,\mathsf C+(k+1)\mathsf S+(k+3)\mathsf E+(k+2)\mathsf P_++\mathsf P_-+(k+1)\,o+\mathsf f,\\
 c_y\,X_+&=(k-1)\mathsf C+k\,\mathsf S+(k+2)\mathsf E+(k+1)\mathsf P_++\mathsf P_-+k\,o+\mathsf f,\\
 c_y\,o&=c_y+(k-2)\mathsf C+(k-1)\mathsf S+(k+1)\mathsf E+k\,\mathsf P_++\mathsf P_-+(k-1)\,o+\mathsf f,\\
 c_y\,\mathsf f&=-c_y+\mathsf C+\mathsf S+\mathsf E+\mathsf P_++o,
\end{align*}
where in the last line $\mathsf C$ contains $c_y$, so that $c_y$ has coefficient $0$.  These follow from \eqref{eq:closedfusion}, since $\psi=0$ for a three-cycle label.  For free labels of the other two sectors, write $\nu$ for the restriction map to $\widehat F$ of the proof of Theorem~\ref{thm:closedfusion} and $[\cdots]$ for the number of solutions of the indicated equation.  Then \eqref{eq:closedfusion} gives
\begin{gather*}
 N(s_x,s_{x'};s_{x''})=T+k+\bigl[\nu(x)+\nu(x')=\nu(x'')\bigr],\\
 N(s_x,s_{x'};e_y)=k+2+\bigl[\nu(x)+\nu(x')=\nu(hy),\ h\in\Z/3\bigr],\\
 N(s_x,e_y;e_{y'})=k+4+\bigl[\nu(x)+\nu(hy)=\nu(h'y'),\ h,h'\in\Z/3\bigr],\\
 N(e_y,e_{y'};e_{y''})=T+k+6+\bigl[\nu(hy)+\nu(h'y')=\nu(h''y''),\ h,h',h''\in\Z/3\bigr],
\end{gather*}
with $T=\sgn(w)\#\{(h,h')\in C_W(w)^2:hy_a+h'y_b=y_c\}$ for three free labels of the sector $w$.  So $s_xs_{x'}=-\sum_{h\in C_W(s)}s_{x+hx'}+(k-1)\mathsf C+k\,\mathsf S+(k+2)\mathsf E+\cdots$: the group law of $G_s$ enters with a minus sign and is compensated by positive constants, as for the grafting of two groups \cite[\S5.6]{EG23}.

\paragraph*{The full graft, including $3\mid M$.}  The derivation of Theorem~\ref{thm:closedfusion} applies to the graft on the groups $D_w$ themselves, for every $M$.  For a label $x$ and $a\in P/Q$ put
\[
 \sigma^a_x=\sum_{w\in\{e,s,c\}}\frac{\hat x(w,a)}{|C_W(w)|},\qquad\tau^a_x=\sum_{w\in\{e,s,c\}}\operatorname{tr}(w)\frac{\hat x(w,a)}{|C_W(w)|},
\]
with $\hat x(w,\cdot)$ the Fourier transform on $D_w$. Let $F'\subset D_e$ be the subgroup fixed by $s$, of order $3M$, and define $\psi_x$ by the same sum of the $e$- and $s$-transforms, now restricted to $F'$.
\begin{proposition}\label{prop:fullgraftfusion}
For $N=3$, every $k\ge3$ and all labels $x,y,z$ of the graft on the $D_w$,
\begin{multline*}
 N_{xy}^{\ \ z}=T_{xy}^{\ \ z}+\frac13\sum_{a\in P/Q}\bigl(k\,\sigma^a_x\sigma^a_y\overline{\sigma^a_z}+\tau^a_x\sigma^a_y\overline{\sigma^a_z}+\sigma^a_x\tau^a_y\overline{\sigma^a_z}+\sigma^a_x\sigma^a_y\overline{\tau^a_z}\bigr)\\
 +\frac1{24M}\sum_{X\in F'}\psi_x(X)\psi_y(X)\overline{\psi_z(X)},
\end{multline*}
with $T$ the structure constants of the ring of $W$-invariants of $\bigoplus_w\Z[D_w]$ with the same sector signs as for the $G_w$. For $3\nmid M$ the displayed formula is \eqref{eq:closedfusion} tensored with the group ring of $\Z/3$.
\end{proposition}
\begin{proof}
The labels are of the same kinds for every $M$ (Section~\ref{sec:N3}).  Now $d_w=|D_w|^{-1/2}=(3|G_w|)^{-1/2}$, and the contribution of each non-free coset to $N-T$ is homogeneous of degree two in the $d_w$, so it is one third of the expression in the proof of Theorem~\ref{thm:closedfusion}.  The cosets with stabiliser of order two are represented by the $X\in F'\setminus P/Q$, each contributing $\frac1{24M}\psi_x\psi_y\overline{\psi_z}(X)$.  At a fixed coset $a$, $S_{x,(a,\pi)}=\sum_\lambda\frac{|C_\lambda|}6\chi_\pi(\lambda)d_\lambda\hat x(\lambda,a)$ and $S_{\one,(a,\pi)}$ does not depend on $a$, so the three labels at $a$ contribute one third of the trilinear form of the reduced case at $\hat x(\cdot,a),\hat y(\cdot,a),\hat z(\cdot,a)$, which is the term with $\sigma^a,\tau^a$ together with the term $X=a$ of the last sum.
\end{proof}

\begin{lemma}[Common fixed subgroups; all $N$]\label{lem:commonfixed}
Let $N\ge2$, $k\ge3$ and $h\in W$.  As subsets of $(Q\otimes\Q)/Q$, the classes of $D_h$ fixed by $h$ and the classes of $D_e$ fixed by $h$ coincide; call this subgroup $F'_h$.  On $F'_h$ the forms agree: $B_h\equiv B_e$ and $Q_h\equiv Q_e$ modulo $1$.  More generally, if $u\in W$ commutes with $h$, the classes of $D_u$ fixed by $h$ and the classes of $D_{uh}$ fixed by $h$ coincide.
\end{lemma}

\begin{proof}
A class $y$ is fixed by $h$ if and only if $(1-h)y\in Q$.  Then $(K_e-K_h)y=-(1-h^{-1})(1-h)y\in Q$, so $K_hy\in P$ if and only if $K_ey\in P$.  For $y,y'\in F'_h$, $(y',(K_h-K_e)y)=((1-h)y',(1-h)y)\in\Z$ and $\frac12(y,(K_h-K_e)y)=\frac12|(1-h)y|^2\in\Z$, since $Q$ is even.  For the last statement, $K_u-K_{uh}=-u(1-h)-u^{-1}(1-h^{-1})$ when $hu=uh$, and both terms map $y$ into $Q$ when $(1-h)y\in Q$, since $(1-h^{-1})y=-h^{-1}(1-h)y$.
\end{proof}

For $N=3$ this is the statement, used repeatedly above, that the classes of $D_s$ fixed by $s$ lie in $D_e$, together with the agreement of $B_e$ and $B_s$ on them.  It is what makes the grafting consistent: at a glued coset the components of a label in the sectors $e$ and $h$ sit at a single point of the common subgroup $F'_h$, with the same twist.

\begin{lemma}\label{lem:N3labellattice}
Let $N=3$ and $k\ge3$.  The $\Z$-span $\mathcal L$ of the label vectors of the graft on the groups $D_w$ is the set of $W$-invariant functions $F=(F_w)$, $F_w\colon D_w\to\Z$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F_e(X)\equiv F_s(X)\pmod2$ for every reflection $s$ and every class $X$ fixed by $s$;
\item $F_e(a)\equiv F_c(a)\pmod3$ for every three-cycle $c$ and every $a\in P/Q$.
\end{enumerate}
In \textup{(i)} the classes of $D_e$ and of $D_s$ fixed by $s$ are the same subgroup $F'_s$ of $(Q\otimes\Q)/Q$, of order $3M$ (Lemma~\ref{lem:commonfixed}), and in \textup{(ii)} the classes of $D_e$ and of $D_c$ fixed by $c$ are both $P/Q$ (Section~\ref{sec:N3}).
\end{lemma}

\begin{proof}
A $W$-invariant function is determined by its values on representatives of the $W$-orbits of pairs $(w,X)$, $X\in D_w$.  On a free orbit the conditions are empty and the label vector is the indicator function.  On an orbit with stabiliser $\langle s\rangle$ the function is determined by $p=F_e(X)$ and $q=F_s(X)$, $X$ the class fixed by $s$, and the two label vectors are $(p,q)=(1,\pm1)$; their span is $\{p\equiv q\pmod2\}$.  At $a\in P/Q$ the function $w\mapsto F_w(a)$ is a class function on $S_3$ and the three label vectors are the irreducible characters; an integral class function $(f(e),f(s),f(c))$ is a virtual character if and only if $f(e)\equiv f(s)\pmod 2$ and $f(e)\equiv f(c)\pmod3$, since the characters satisfy these congruences and the lattice of virtual characters has index $|\det(\chi_\pi(w))|=6$ in $\Z^3$.  At $a$ the condition (i) is the first congruence and (ii) the second.
\end{proof}

\begin{theorem}[Integrality for $N=3$]\label{thm:N3integral}
For $N=3$ and every $k\ge3$ the structure constants $T_{xy}^{\ \ z}$ of the ring of $W$-invariants of $\bigoplus_w\Z[D_w]$, with product $e_{(w,y)}e_{(w,y')}=\sgn(w)e_{(w,y+y')}$, are integers in the basis of labels.  Consequently every Verlinde coefficient of the graft is an integer. All are nonnegative by Theorem~\ref{arith:three-slot}.
\end{theorem}

\begin{proof}
\emph{$\mathcal L$ is a ring.}  The product of integral $W$-invariant functions is integral and $W$-invariant, since $W$ maps $D_w$ to $D_{uwu^{-1}}$ by group isomorphisms and $\sgn$ is a class function.  Let $F,G\in\mathcal L$ and $H=FG$.  For congruence (i) of Lemma~\ref{lem:N3labellattice}, let $s$ fix $X$.  In $H_e(X)=\sum_{y+y'=X}F_e(y)G_e(y')$ the involution $s$ permutes the pairs $(y,y')$ preserving the summands, so modulo $2$ only the pairs with $y,y'\in F'_s$ remain; the same holds for $H_s(X)=-\sum_{y+y'=X}F_s(y)G_s(y')$, the sum over pairs in $D_s$, with the same subgroup $F'_s$.  Since $F_e\equiv F_s$ and $G_e\equiv G_s$ modulo $2$ on $F'_s$, $H_e(X)\equiv H_s(X)\pmod 2$.  For (ii) the same argument with the group $\langle c\rangle$ of order three, whose fixed classes in $D_e$ and in $D_c$ are $P/Q$, and $\sgn(c)=1$, gives $H_e(a)\equiv H_c(a)\pmod3$.  So $H\in\mathcal L$ by Lemma~\ref{lem:N3labellattice}.  The label vectors are a $\Z$-basis of $\mathcal L$, so the coefficients of $H$ in this basis, which are the constants $T_{xy}^{\ \ z}$, are integers.

\emph{The correction terms.}  In Proposition~\ref{prop:fullgraftfusion}, $B_w(y,a)\equiv-a(y)a/3$ for $a\in P/Q$ and all $w$ (proof of Proposition~\ref{prop:S3}), and every label $x$ has a single charge $a(x)$, so $\hat x(w,a)=\zeta^{a(x)a}\hat x(w,0)$, $\zeta=e^{2\pi i/3}$.  Hence the fixed-coset term is $\delta_{a(x)+a(y),a(z)}$ times the four middle terms of \eqref{eq:closedfusion} with $\sigma_x=\sigma^0_x$, $\tau_x=\tau^0_x$; as in the reduced case these are integers: $\langle\chi,{\rm triv}\rangle$ and $\langle\chi,\chi_Q\rangle$ for a label at a fixed coset with character $\chi$, and the values of the table preceding Theorem~\ref{thm:closedfusion} for the other labels.

For the last term, $B_e$ and $B_s$ agree on $F'=F'_s$ modulo $1$, because $(x',(K_s-K_e)x)=2(x,\alpha)(x',\alpha)$ and $(x,\alpha)\in\Z$ for $X\in F'$.  So $y\mapsto e^{-2\pi iB_e(y,\cdot)}$ and $y\mapsto e^{-2\pi iB_s(y,\cdot)}$ restrict to homomorphisms $\nu_e\colon D_e\to\widehat{F'}$, $\nu_s\colon D_s\to\widehat{F'}$ that agree on $F'$, and $\psi_x$ is the Fourier transform of $\mu_x=(\nu_e)_*x_e+(\nu_s)_*x_s$.

Then $\frac1{24M}\sum_{X\in F'}\psi_x\psi_y\overline{\psi_z}(X)=\frac18\sum_{\nu+\nu'=\nu''}\mu_x(\nu)\mu_y(\nu')\mu_z(\nu'')$, and each $\mu_x$ takes even values: $\nu_e(sy)=\nu_e(y)$, so a free orbit of $D_e$, on which $s$ acts freely, gives even multiplicities; $\mu$ of a transposition label $\{Y,sY\}$ is $2\delta_{\nu_s(Y)}$; for $X_\pm$ the classes $cX,c^2X$ are exchanged by $s$, and $\mu=(1\pm1)\delta_{\nu(X)}+2\delta_{\nu_e(cX)}$; at $a\in P/Q$, $\mu=(\chi(e)+\chi(s))\delta_{\nu(a)}\in\{0,2\delta_{\nu(a)}\}$; three-cycle labels give $0$.

The last term is therefore integral, giving $N_{xy}^{\ \ z}\in\Z$.  The resulting full-group formula is the input to the all-mass positivity proof of Theorem~\ref{arith:three-slot}.
\end{proof}

\paragraph*{The fusion rules as a stratified graft.}  For $N=3$, Theorems~\ref{thm:closedfusion}, \ref{thm:N3integral} and Proposition~\ref{prop:fullgraftfusion} give the Verlinde coefficients as a sum of contributions indexed by the strata of the stabilisers:
\begin{itemize}[leftmargin=2em]
\item the signed convolution common to all cosets contributes $T$, the structure constants of the ring of $W$-invariants of $\bigoplus_w\Z[D_w]$, in which the group laws of $D_e$, $D_s$, $D_c$ enter with the signs $+,-,+$ and weights $1/|C_W(w)|$;
\item the cosets with stabiliser $\langle s\rangle\cong S_2$ contribute convolution on the dual of the common fixed subgroup $F'_s$ of $D_e$ and $D_s$ (Lemma~\ref{lem:commonfixed}), with the non-negative integral multiplicities $m_x=\frac12\mu_x$; this is the two-group grafting of $D_e$ and $D_s$ along $F'_s$, the construction of $N=2$;
\item the cosets with stabiliser $S_3$ contribute, after charge conservation, $k\sigma_x\sigma_y\sigma_z+\tau_x\sigma_y\sigma_z+\sigma_x\tau_y\sigma_z+\sigma_x\sigma_y\tau_z$, where $\sigma$ and $\tau$ are the multiplicities of the trivial and the reflection representation of $S_3$ in the stabiliser character of a label (extended to the other labels by the table preceding Theorem~\ref{thm:closedfusion}).
\end{itemize}
Thus in three slots the rank-one correction is supplemented by
a single type of term at the fully fixed cosets. For $N\ge4$,
Theorem~\ref{thm:fusion} gives the corresponding terms for each
stabilizer. Their denominators now need to be considered together.

\subsection{The integral convolution term and the local denominators}\label{sec:integrality}

Write $T$ for the signed group-ring term in \eqref{eq:fusion}.
Both $T$ and the full rank-one corrections are integral. For
larger stabilizers even a single fixed coset can contribute
a fraction. We first prove integrality of $T$ and then compute
the denominators in the fixed-coset cubic. Their cancellation
will follow in Section~\ref{cont:independent-integrality}.

\paragraph*{Integrality of $T$ for all $N$.}  Counting fixed pairs modulo primes, as in the proof of
Theorem~\ref{thm:N3integral}, misses the congruences modulo $4$ and
$8$ in Brauer's characterization of virtual characters by restriction to elementary subgroups for $S_2\times S_2$ and $D_8$.
We use an integral spanning set closed under multiplication,
as in the Burnside ring.  Write the signed sector product on $\mathsf F=\bigoplus_{w\in W}\C[D_w]$ as $(\lambda*\mu)_w(Z)=\sgn(w)\sum_{X+Y=Z+\rho}\lambda_w(X)\mu_w(Y)$, recentred at $\rho+Q$ (for $N$ odd, $\rho\in Q$).

A \emph{Mackey datum} is a triple $(g,K,X)$ with:
\begin{itemize}[leftmargin=2em]
\item $X$ a class in $(Q\otimes\Q)/Q$;
\item $K\le\Stab_W(X)$ a subgroup;
\item $g\in W$ normalising $K$, with $X\in D_x$ for every $x$ in the coset $c=gK$.
\end{itemize}
Put
\[
 B(c,X)=\frac1{|K|}\sum_{u\in W}\sum_{x\in c}\sgn(x)\,e_{(uxu^{-1},\,uX)}\ \in\mathsf F^W .
\]

\Needspace{10\baselineskip}

\begin{theorem}[Integrality of $T$]\label{thm:Tintegral}
For all $N\ge2$ and $k\ge3$ the $\Z$-span $\mathcal L$ of the label vectors is a subring of $\mathsf F^W$, and it is the $\Z$-span of the vectors $B(c,X)$.  These satisfy the Mackey formula
\[
 B(gK,X)*B(g'K',X')=\sum_{v\in K\backslash W/K'}B\bigl(gK\cap vg'K'v^{-1},\ X+vX'-\rho\bigr),
\]
where terms with empty intersection are omitted.  In particular the structure constants $T_{xy}^{\ \ z}$ of Theorem~\ref{thm:fusion} are integers for every $N$.
\end{theorem}

\begin{proof}
\emph{(i) $B(c,X)$ is integral.}  For $k\in K$ the map $(u,x)\mapsto(uk^{-1},kxk^{-1})$ preserves $c$, since $g$ normalises $K$.  It also preserves the pair $(uxu^{-1},uX)$, since $kX=X$.  So $K$ acts freely on the terms with a given pair, and each coefficient is an integer.

\emph{(ii) The Mackey formula.}  The sector-$w$ product of the unnormalised sums collects quadruples $(u,x,u',x')$ with $uxu^{-1}=w=u'x'u'^{-1}$; the signs give $\sgn(w)^3=\sgn(w)$.  Put $v=u^{-1}u'$.  Then $x=vx'v^{-1}\in c\cap vc'v^{-1}$, and the point is $uX+u'X'-\rho=u(X+vX'-\rho)$, as $u\rho\equiv\rho$ modulo $Q$.  So the unnormalised product is $\sum_{v\in W}|K_v|\,B(c_v,X_v)$, where $c_v=c\cap vc'v^{-1}$, $K_v=K\cap vK'v^{-1}$ and $X_v=X+vX'-\rho$.

The datum is well defined:
\begin{itemize}[leftmargin=2em]
\item $c_v$, if non-empty, is a coset of $K_v$ by any of its elements, and such an element normalises both $K$ and $vK'v^{-1}$;
\item $K_v$ fixes $X_v$;
\item every $x\in c_v$ has $X,\,vX'\in D_x$, hence $X_v\in D_x$.
\end{itemize}
Replacing $v$ by $kvk'$, with $k\in K$ and $k'\in K'$, changes $(c_v,X_v)$ by conjugation by $k$, which does not change $B$.  Grouping $v$ into double cosets, of size $|K||K'|/|K_v|$, and dividing by $|K||K'|$ gives the formula.  So the $\Z$-span of the $B(c,X)$ is a ring.

\emph{(iii) $B(c,X)\in\mathcal L$.}  Let $s=(X,gX)$, so that $c\subset gH_s$ by Definition~\ref{def:labels}.  By orthogonality of the labels (norm $|W|$), the coefficient of $\lambda^\alpha$ in $B(c,X)$ is
\[
 \frac1{|K|}\sum_{x\in c}\sgn(x)\lambda^\alpha_x(X)
\]
for $\alpha$ supported on the orbit of $s$, and $0$ otherwise. Keep the given coset $gK$. Choose $g_0\in gH_s$ whose return on every block cycle is the identity; this choice need not lie in $gK$. For a cycle $C$ of $d_C$ blocks of size $m_C$, write $\lambda_C\vdash m_C$ for the partition in $\alpha$. Tensor permutation extends $\boxtimes_C\pi_{\lambda_C}^{\otimes d_C}$ to $H_s\rtimes\langle g_0\rangle$, with character on a block cycle
$\chi_{\lambda_C}(h_{d_C-1}\cdots h_0)$. Thus its character on the original coset $gH_s$ is precisely the label component. Since the original $g$ normalizes $K$, the displayed coefficient is its trace on the $K$-invariants of this representation tensored with $\sgn$. The representation has a rational model and $g$ has finite order. The trace is therefore both rational and an algebraic integer, hence an integer.

\emph{(iv) $\mathcal L$ lies in the span of the $B(c,X)$.}  Here we may choose $g$ afresh, with identity return on each block cycle, as for $g_0$ in (iii). For each $C$ choose $\mu_C\vdash m_C$ and take $K=\prod_C\prod_{i<d_C}g^iS_{\mu_C}g^{-i}$, with $S_{\mu_C}$ a Young subgroup of the first block of $C$.  This subgroup is normalised by $g$. For $h\in H_s$ put $\varphi_s(u)=g^{-1}ug$ and $r_C=h_{C,d_C-1}\cdots h_{C,0}$. At $(gh,X)$ the component of $B(gK,X)$ is
\[
\frac{\sgn(gh)}{|K|}\#\{u\in H_s:\varphi_s(u)^{-1}hu\in K\}=\sgn(g)\prod_C\operatorname{Ind}_{S_{\mu_C}}^{S_{m_C}}\sgn\,(r_C),
\]
where the first sign comes from the sector $gh$. On each cycle the cosets $x_i=u_iS_{\mu_C}$ with $h_{C,i}x_i=x_{i+1}$ are determined by a coset $x_0$ fixed by $r_C$. Each such coset contributes $\sgn(r_C)$ to the induced character, and $\prod_C\sgn(r_C)=\sgn(h)$.  By Young's rule the characters $\operatorname{Ind}_{S_\mu}^{S_m}\sgn$, $\mu\vdash m$, form a $\Z$-basis of the character ring of $S_m$, which contains $\chi_\lambda$.  So every label vector is an integral combination of the $B(gK,X)$.

Together, (ii)--(iv) show that $\mathcal L$ is the $\Z$-span of the $B(c,X)$ and is closed under the product, so $T_{xy}^{\ \ z}\in\Z$.
\end{proof}

For $N=3$, Lemma~\ref{lem:N3labellattice} is the description of this lattice by congruences.

\paragraph*{The corrections for $N\ge4$.}  Integrality of the Verlinde coefficients needs, beyond Theorem~\ref{thm:Tintegral}, the corrections $\Delta_{(a,\mathcal O)}$ of Theorem~\ref{thm:fusion}.  To organise them, let a \emph{stabiliser datum} be a pair $(g,J)$ with $J\le W$ a subgroup and $g$ normalising $J$, and let $D_g^J$ be the set of classes of $D_g$ fixed by $J$.  For $X\in D_g^J$ the group $J$ also fixes $gX$, so $J\le H_s$ for $s=(X,gX)$, and every $gh$, $h\in J$, is a valid sector at $X$.  Let $(a,\mathcal O)$ be the record of $s$. For fixed labels $\lambda,\mu,\nu$ define $\Psi_{(g,J)}(X)$ by the formula for $\Delta_{(a,\mathcal O)}$ in Theorem~\ref{thm:fusion}, with $H_s$ replaced by $J$ and the labels over $(a,\mathcal O)$ replaced by the twisted characters of $(J,gJ)$ of Definition~\ref{def:labels}.  If $H_s=J$ then $\Psi_{(g,J)}(X)=\Delta_{(a,\mathcal O)}$.

Call $(g,J)$ of \emph{rank one} if $J=\langle\tau_0,\dots,\tau_{d-1}\rangle\cong(\Z/2)^d$ is generated by transpositions of disjoint pairs that $g$ permutes in one cycle of length $d$.  The representative $g$ is chosen in $gJ$ so that $g^d$ fixes each pair pointwise.  Then $(J,gJ)$ has two twisted characters, and the sectors $gh$ fall into two classes, according to the parity of the number of $\tau_i$ in $h$: the class of $g$, in which the $2d$ indices of the pairs form two $d$-cycles, and the class of $g\tau_0$, in which they form one $2d$-cycle.  Write $D_+=D_g$, $D_-=D_{g\tau_0}$ and use these subscripts also on $B$ and on sector components. Recall that $\ell_d=t^d+t^{-d}-2$.  For $N=2,3$ every non-trivial stabiliser datum below the fixed cosets is of rank one with $d=1$.

\begin{proposition}[Rank-one corrections]\label{prop:rankone}
Let $(g,J)$ be of rank one, and $F'=D_g^J$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $F'$ is a subgroup of $D_+\cap D_-$, of order $|D_+|/\ell_d$, and $|D_-|-|D_+|=4|F'|$.
\item On $F'$ the forms $B_+$ and $B_-$ agree modulo $1$.  So $\nu_\pm(Y)=e^{-2\pi iB_\pm(Y,\,\cdot\,)}|_{F'}$ define homomorphisms $D_\pm\to\widehat{F'}$ that agree on $F'$. Write $\nu(\rho)$ for their common value at $\rho+Q\in F'$, reserving an unsubscripted $\nu$ without argument for the third label.  For a label $\lambda$ put $\mu_\lambda=(\nu_+)_*\lambda_g+(\nu_-)_*\lambda_{g\tau_0}$, a $\Z$-valued function on $\widehat{F'}$.
\item For $X\in F'$ put $\hat\mu_\lambda(X)=\sum_{\xi\in\widehat{F'}}\mu_\lambda(\xi)\xi(X)$. Then
\[
 \Psi_{(g,J)}(X)=\frac{\sgn(g)\,\epsilon(X)}{2(|D_-|-|D_+|)}\,\hat\mu_\lambda(X)\,\hat\mu_\mu(X)\,\overline{\hat\mu_\nu(X)},
\]
with $\epsilon(X)=e^{-2\pi iB_+(\rho,X)}=\pm1$.
\item $\mu_\lambda$ takes even values, and
\[
 \sum_{X\in F'}\Psi_{(g,J)}(X)=\frac{\sgn(g)}8\sum_{\xi_1+\xi_2=\xi_3+\nu(\rho)}\mu_\lambda(\xi_1)\mu_\mu(\xi_2)\mu_\nu(\xi_3)\in\Z .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) As in the proof of Theorem~\ref{thm:zeta}, a class $Y\in D_g$ is a configuration $s=(Y,gY)$ in $((\R/\Z)^2)^N$ with $s_{g(i)}=b_\delta(s_i)$, which is determined by one point fixed by $b_\delta^{|c|}$ on each cycle $c$ of $g$.  The coordinate sums are zero and $N\delta=0$.  This gives $|D_g|=\frac NM\prod_c\ell_{|c|}$.  A class is fixed by $\tau_i$ if and only if its coordinates at the pair of $\tau_i$ agree.  So $J$-invariance identifies the data on the two $d$-cycles through the pairs, and the circle action of that proof preserves this condition; this gives $|F'|=|D_+|/\ell_d$.  Since $F'$ is fixed by $J$, the pairs $(g\tau_0,Y)$ and $(g,Y)$ belong to the same $s$, so $F'\subset D_-$.  Finally $|D_-|/|D_+|=\ell_{2d}/\ell_d^2$, and $\ell_{2d}-\ell_d^2=4\ell_d$ because $\ell_{2d}=(t^d+t^{-d})^2-4$.

(2) Let $\alpha$ be the root of the pair of $\tau_0$.  Then
\[
 K_g-K_{g\tau_0}=g(\tau_0-1)+(\tau_0-1)g^{-1}.
\]
For $Y\in F'$, both $(\tau_0-1)Y$ and $(\tau_0-1)g^{-1}Y$ are integral multiples of $\alpha$, since $g$ normalises $J$.  For $X\in F'$, $(X,\alpha)$ and $(X,g\alpha)=(g^{-1}X,\alpha)$ are integers.

(3) Conjugation by $J$ fixes $X$ and acts on the coset $gJ$ by twisted conjugation, whose two classes are the parity classes.  So the values $u_{gh}\hat\lambda_{gh}(X)$ take two values, $p\,a_+$ and $q\,a_-$, with $p=|D_+|^{-1/2}$, $q=|D_-|^{-1/2}$ and $a_\pm=\hat\lambda_\pm(X)$; similarly $b_\pm$ for $\mu$ and $c_\pm$ for $\nu$.  The two twisted characters are $1$ and the parity, so $S_{\lambda,\pm}=\frac12(pa_+\pm qa_-)$ and $S_{0,\pm}=\frac12\sgn(g)\epsilon(X)(p\mp q)$.  The subtracted term of Theorem~\ref{thm:fusion} is $\frac12\sgn(g)\epsilon(X)(p^2a_+b_+\bar c_+-q^2a_-b_-\bar c_-)$.  Expanding, every coefficient of $a_{\pm}b_{\pm}\bar c_\pm$ in $\Psi$ equals $\frac12\sgn(g)\epsilon(X)\,p^2q^2/(p^2-q^2)$.  Since $p^2q^2/(p^2-q^2)=(|D_-|-|D_+|)^{-1}$, and $a_++a_-=\hat\mu_\lambda(X)$ by (2), this gives (3).

(4) The product $\hat h$ of the $\tau_i$ commutes with $g$ and with $g\tau_0$, fixes $F'$ pointwise, and preserves $\lambda$ and the maps $\nu_\pm$.  So the classes $Y$ with $\hat hY\ne Y$ contribute in pairs.  A class fixed by $\hat h$ has equal coordinates at every pair, so it is fixed by $J$.  The fixed classes of $\hat h$ in $D_g$ and in $D_{g\tau_0}$ are therefore both $F'$.  Hence, modulo $2$,
\[
 \mu_\lambda\equiv\sum_{Y\in F'}\bigl(\lambda_g(Y)+\lambda_{g\tau_0}(Y)\bigr)\delta_{\nu(Y)} .
\]
The two values are those of a twisted character of the stabiliser of $Y$ at $g$ and $g\tau_0$, products of irreducible characters $\chi_\lambda$ of symmetric groups at the permutations induced on the blocks.  These permutations differ only in that two cycles of a common length $e$ are replaced by one cycle of length $2e$, so their $2$-regular parts have the same cycle type.  By Brauer's congruence $\chi(y)\equiv\chi(y_{2'})$ modulo $2$, the two values have the same parity, so $\mu_\lambda$ is even.  The sum follows from (3) and Fourier inversion on $F'$, using $|D_-|-|D_+|=4|F'|$ and $\epsilon=\nu(\rho)$, since $\rho\in F'$.
\end{proof}

For $N=3$ and $(g,J)=(e,\langle s\rangle)$ this is the term $\frac1{24M}\sum_{X\in F'}\psi_x\psi_y\overline{\psi_z}$ of Proposition~\ref{prop:fullgraftfusion}.  For $N=4$ the rank-one data are, up to conjugacy:
\begin{itemize}[leftmargin=2em]
\item $(e,\langle(12)\rangle)$;
\item $((12),\langle(34)\rangle)$;
\item $((13)(24),\langle(12),(34)\rangle)$, with $d=2$.
\end{itemize}

\paragraph*{Higher stabilizer corrections.}  The total correction is
\[
 \sum_{(a,\mathcal O)}\Delta_{(a,\mathcal O)}=\sum_{(a,\mathcal O)}\Psi_{(g,H_s)}(X).
\]
The rank-one terms are summed in Proposition~\ref{prop:rankone} over their whole fixed subgroups, which contain points with larger stabilisers.  After subtracting these subgroup sums, the residual correction is a finite sum over the points with a stabiliser datum of rank at least two: for $N=4$, the untwisted $S_2\times S_2$, $S_3$ and $S_4$ and their twisted forms.  It consists of the values $\Psi$ there minus the rank-one values counted at the same points.  The individual terms are not integral.

The complete sum is integral in every rank and mass by
Section~\ref{cont:independent-integrality}. Individual fixed-subgroup
subtotals need not be integral; Proposition~\ref{prop:fixeddenom}
below gives an exact example.

\paragraph*{The fixed cosets.}  At the $W$-fixed cosets the local terms of Theorem~\ref{thm:localhecke} can be written as cubic forms in parabolic data.  For a label $\lambda$, a fixed coset $X_a=\rho+\omega_a+Q$ and a partition $\pi\vdash N$, let
\[
 q_\pi(\lambda)=\frac1{|S_\pi|}\sum_{w\in S_\pi}\hat\lambda_w(X_a),\qquad \hat\lambda_w(X)=\sum_{Y\in D_w}\lambda_w(Y)\,e^{-2\pi iB_w(Y,X)},
\]
the average of the Fourier coefficients over the Young subgroup $S_\pi$.  Since $X_a$ is fixed by $W$ and $\lambda$ is $W$-invariant, $w\mapsto\hat\lambda_w(X_a)$ is a class function, and by Frobenius reciprocity $q_\pi(\lambda)=|W|^{-1}\sum_{w}\hat\lambda_w(X_a)\,\pi_\pi(w)$, where $\pi_\pi$ is the permutation character of $W$ on $W/S_\pi$.  As the Kostka matrix is unitriangular, the $\pi_\pi$ are a $\Z$-basis of the character ring, and $w\mapsto\hat\lambda_w(X_a)$ is determined by the $q_\pi(\lambda)$.  Every $W$-fixed coset lies in each $D_g^J$, so the rank-one values can be evaluated there.  For the rank-one data $(g,J)$ listed above (for $N=3$ the single datum $(e,\langle s\rangle)$), write $m_J$ for the following normalizer index. Put $m_J=|N_{C_W(g)}(J)|/|C_W(g)\cap J|$ and
\[
 R_a(\lambda,\mu,\nu)=\Psi_{(e,W)}(X_a)-\sum_{(g,J)}m_J^{-1}\,\Psi_{(g,J)}(X_a),
\]
the part of the residual of the previous paragraph carried by $X_a$; for $N=2$, $R_a=\Psi_{(e,W)}(X_a)=\Delta_a$.  We write $q_\pi q_{\pi'}\bar q_{\pi''}$ for $q_\pi(\lambda)q_{\pi'}(\mu)\overline{q_{\pi''}(\nu)}$.

\begin{corollary}[Fixed-coset terms]\label{cor:fixedcubic}
Let $M=k-2$ and $k\ge3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $N=2$, $R_a=\frac{\epsilon(X_a)}{2}\,q_2q_2\bar q_2$.
\item For $N=3$,
\[
 R_a=\frac{\epsilon(X_a)}{3}\Bigl((M-1)\,q_3q_3\bar q_3+q_{21}q_3\bar q_3+q_3q_{21}\bar q_3+q_3q_3\bar q_{21}\Bigr).
\]
\item For $N=4$,
\[
 R_a=\frac{\epsilon(X_a)}{4}\sum_{\pi,\pi',\pi''}c_{\pi\pi'\pi''}(M)\,q_\pi q_{\pi'}\bar q_{\pi''},
\]
where $c$ is symmetric in its three arguments and its non-zero values are, up to permutation of the arguments, given in Table~\ref{tab:fixedcubic}.
\end{enumerate}
\end{corollary}

\begin{table}[ht]
\centering
\small
\begin{tabular}{cc}
\toprule
$(\pi,\pi',\pi'')$ & $c_{\pi\pi'\pi''}(M)$\\
\midrule
$(4,4,4)$ & $M(M^2+3M-1)$\\
$(4,4,31)$ & $M(M+2)$\\
$(4,4,2^2)$ & $M-1$\\
$(4,31,31)$ & $M$\\
$(4,4,21^2)$, $(4,31,2^2)$ & $1$\\
$(31,31,31)$ & $2-M^{-1}$\\
$(31,31,21^2)$ & $M^{-1}$\\
$(2^2,2^2,2^2)$ & $(2M)^{-1}$\\
\bottomrule
\end{tabular}
\caption{The non-zero coefficients of the fixed-coset term for $N=4$ in the basis $q_\pi$ (Corollary~\ref{cor:fixedcubic}), up to permutation of $(\pi,\pi',\pi'')$, for all $k\ge3$.}
\label{tab:fixedcubic}
\end{table}

\begin{proof}
By Theorem~\ref{thm:localhecke}, each $\Psi_{(g,J)}(X_a)$ is $\epsilon(X_a)\frac MNt^N$ times a cubic form in the values $\hat\lambda_w(X_a)$, $w\in gJ$, with coefficients in $\Q(t)$: the Schur elements of $H_t(S_N)$ for $(e,W)$, and those of $H_t(S_2)$, $H_{t^2}(S_1)\otimes H_t(S_2)$, $H_{t^2}(S_2)$ for the three rank-one data of $N=4$.  Writing $\hat\lambda_w(X_a)=\sum_\pi q_\pi(\lambda)\varphi_\pi(w)$, with $(\varphi_\pi)$ the basis of class functions dual to $(\pi_\pi)$, gives $R_a$ as a cubic form in the $q_\pi$ with coefficients in $\Q(t)$.  The coefficients were computed exactly in $\Q(t)$ (see also the reproduction in \texttt{fixed\_cubic.py}) and are invariant under $t\mapsto t^{-1}$; with $M=(t-1)^2/t$ they are the expressions stated.  For example, the coefficient of $q_4q_4\bar q_4$ is $(t-1)^2(t^4-t^3-t^2-t+1)/t^3=M(M^2+3M-1)$, and that of $q_{31}q_{31}\bar q_{31}$ is $(t-2)(2t-1)/(t-1)^2=2-M^{-1}$.
\end{proof}

\begin{proposition}[A nonintegral fixed-coset subtotal]\label{prop:fixeddenom}
For $N=4$ and $\lambda=(\rho+Q,{\rm triv})$,
\[
 \sum_a R_a(\lambda,\lambda,\lambda)
 =M^3+6M^2+11M+8+\frac5{2M}.
\]
In particular this subtotal is $57/2$ at $M=1$.
\end{proposition}
\begin{proof}
For every partition $\pi$, $q_\pi(\lambda)=\epsilon(X_a)$.
The three factors from the $q_\pi$ cancel the prefactor since $\epsilon(X_a)^4=1$. Summing the four fixed-coset
contributions therefore amounts to summing the coefficients in
Table~\ref{tab:fixedcubic} over ordered triples, giving the expression.
At $k=4,5,6$ the corresponding subtotals are $253/4$, $737/6$ and
$1701/8$. Thus the denominator can reach eight already at $k=6$.
This calculation concerns a partial sum of the Verlinde formula.
\end{proof}

Three features of Corollary~\ref{cor:fixedcubic} are recorded here.
\begin{itemize}[leftmargin=2em]
\item Only the Young subgroups of $W$ enter, through the averages $q_\pi$, and the coefficients are built from Schur elements of Hecke algebras of type $A$.  For $N=2$ the correction is the cube of the half-sum of the two Fourier transforms, whereas for $N=3$ the local cubic has a factor $1/3$, which cancels after summing over the central cosets with the label charge conditions.
\item For $N=4$ the coefficients lie in $\Z[1/2,M,M^{-1}]$ and need not take integral values.  The non-integral coefficients are those of $(31,31,31)$, $(31,31,21^2)$ and $(2^2,2^2,2^2)$, with denominators $M=\ell_1$ and $2M$.  Proposition~\ref{prop:fixeddenom} exhibits their effect on actual label vectors; the complete stabilizer sum supplies the complementary fraction.
\item The coefficient of $q_{1^4}q_{1^4}\bar q_{1^4}$ vanishes for all $k$.
\end{itemize}
Higher corrections cannot be treated as separate integer contributions
for each stabilizer type. We shall group the terms by Young subgroups, recording a partition for each of the three labels on every block. The trace calculation below retains both coordinates of a periodic state and its class in $P/Q$.

\subsection{Integrality of all fusion coefficients}\label{cont:independent-integrality}
The denominators in the preceding calculation have two sources.
Fourier averaging introduces the order of a fixed subgroup,
and grouping equivalent assignments of blocks to periodic points introduces the order of a normalizer quotient. Character orthogonality handles the first.
For the second we realize the average as a trace on invariants.
The essential point is to keep the two coordinates of a periodic
state together throughout the calculation.
\begingroup
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\subsubsection{Parabolic Fourier averages}\label{cont:c8:section}
We begin with a single label. Its average over a subgroup of
the stabilizer, restricted to the fixed points, is an integral
combination of characters. The coefficients of this combination
will be used for each of the three labels in the fusion formula.
\paragraph*{The Fourier average}\label{cont:c8:notation-and-supplied-input}

Let \(Q=A_{N-1}\subset\mathbb R^N_0\), \(P=Q^*\), \(W=S_N\), \(k=M+2\),
and

\[
K_w=k-w-w^{-1},\qquad D_w=K_w^{-1}P/Q,\qquad
B_w(X,Z)=(X,K_wZ)\pmod1.
\]

Fix a subgroup \(J\le W\) and \(g\in N_W(J)\). Put

\[
F=D_g^J.
\]

For \(Z\in F\), every \(gh\), \(h\in J\), is a valid sector at \(Z\).
We call \(\lambda\) the source label and \(Z\) the target point. For the sector transforms of \(\lambda\) defined above, put

\begin{equation}\label{cont:c8:eq:1}
q_J(\lambda;Z)=\frac1{|J|}\sum_{h\in J}\widehat\lambda_{gh}(Z).
\end{equation}

Theorem~\ref{thm:Tintegral} proves that the label lattice is the
integral span of Mackey generators

\begin{equation}\label{cont:c8:eq:2}
B(g_0K,X)=\frac1{|K|}\sum_{u\in W}\sum_{x\in g_0K}
 \operatorname{sgn}(x)e_{(uxu^{-1},uX)}.
\end{equation}

Here \(K\) fixes \(X\) modulo \(Q\), \(g_0\) normalizes \(K\), and
\(X\in D_x\) for every \(x\in g_0K\). We need only this spanning property of the label lattice.

The argument works for every permutation subgroup \(J\); its use in
Theorem~\ref{thm:GRall} takes \(J\) to be the product of Young subgroups
transported around the target block cycles.

\paragraph*{An exact lifting lemma}\label{cont:c8:an-exact-lifting-lemma}

\begin{lemma}[A weight correction for a fixed class]\label{cont:c8:lem:lift} If \(J\) fixes \(Z\in\mathbb R^N_0/Q\), then, writing \(Z\) also for any chosen representative, one
can write

\begin{equation}\label{cont:c8:eq:3}
Z=Z_0+\eta,\qquad \eta\in P,
\qquad hZ_0=Z_0\quad(h\in J)
\end{equation}

as vectors. If \(Z\in D_g\), then \(Z_0\in D_g\) too. When \(g\)
normalizes \(J\), the vector \(K_gZ_0\) is fixed by \(J\) exactly, and

\begin{equation}\label{cont:c8:eq:4}
K_{gh}Z_0=K_gZ_0\qquad(h\in J).
\end{equation}

\end{lemma}
\begin{proof} On each \(J\)-orbit of coordinate positions choose a
base position \(i_0\). The assumption implies
\(Z_i-Z_{i_0}\in\mathbb Z\) throughout that orbit. Put
\(c_i=Z_i-Z_{i_0}\) and

\[
\eta_i=c_i-\frac1N\sum_jc_j.
\]

Then \(\eta\in P\), and \(Z_i-\eta_i\) is constant on each \(J\)-orbit.
This proves \eqref{cont:c8:eq:3}. Since \(K_gP\subset P\), the assertion \(Z_0\in D_g\)
follows. Normalization of \(J\) by \(g\) implies that \(gZ_0\) and
\(g^{-1}Z_0\) are also exactly \(J\)-fixed, proving \eqref{cont:c8:eq:4}. \end{proof}

The central weight \(\eta\) is essential. An arbitrary fixed class need
not have a \(J\)-invariant lift modulo \(Q\); for example a nonzero
\(W\)-fixed central class has no \(W\)-fixed lift in \(\mathbb R^N_0\).
Formula \eqref{cont:c8:eq:3} separates off the weight responsible for this obstruction.

\paragraph*{The source charge and central
translation}\label{cont:c8:the-source-charge-and-central-translation}

For the source generator \(B=B(g_0K,X)\) define its charge by

\begin{equation}\label{cont:c8:eq:5}
c_B=K_{g_0}X+Q\in P/Q.
\end{equation}

This class is unchanged on the entire support of \eqref{cont:c8:eq:2}. Indeed \(K\) fixes
both \(X\) and \(g_0^{-1}X\) modulo \(Q\), so
\(K_{g_0h}X-K_{g_0}X\in Q\) for \(h\in K\). Conjugation by \(u\in W\)
does not change the class in \(P/Q\).

For \(\eta\in P\), it follows that

\begin{equation}\label{cont:c8:eq:6}
\widehat B_w(Z_0+\eta)
 =e^{-2\pi i(c_B,\eta)}\widehat B_w(Z_0)
\end{equation}

for every sector \(w\) on which \(B\) is supported and \(Z_0\in D_w\). The expression in
the exponential is well defined modulo one. In particular this central
factor is independent of \(w\) and of the source point in that support.

\paragraph*{A finite monomial trace}\label{cont:c8:a-finite-monomial-trace}

Assume for the moment that the target lift \(Z_0\) is exactly
\(J\)-fixed. Set \(v=K_gZ_0\in P\), and let

\[
V=\mathbb C[W/K].
\]

Give \(V\) the signed left \(J\)-action

\[
T_h e_{uK}=\operatorname{sgn}(h)e_{huK}.
\]

Write \(L_x\) for ordinary left multiplication on the cosets. Right multiplication \(R_{g_0}:uK\mapsto ug_0K\) is well defined because
\(g_0\) normalizes \(K\). Define

\begin{equation}\label{cont:c8:eq:7}
A=\operatorname{sgn}(g)L_{g^{-1}}R_{g_0},\qquad
D e_{uK}=e^{-2\pi i(uX,v)}e_{uK}.
\end{equation}

The diagonal entry of \(D\) is well defined on \(uK\): a change of
representative changes \(uX\) by an element of \(Q\), which pairs
integrally with \(v\in P\). Since \(v\) is \(J\)-fixed exactly, \(D\)
commutes with every \(T_h\). The operator \(A\) normalizes the signed
\(J\)-action, so both operators preserve \(V^J\). They are monomial with
root-of-unity entries. Thus \(DA\) has finite order.

\begin{lemma}[The parabolic monomial trace]\label{cont:c8:lem:monomial}

\begin{equation}\label{cont:c8:eq:8}
q_J(B;Z_0)=\operatorname{tr}(DA\mid V^J).
\end{equation}

\end{lemma}
\begin{proof} Insert the projector \(|J|^{-1}\sum_hT_h\) into the
trace. A coset \(uK\) contributes to the trace of \(DAT_h\) precisely
when

\[
g^{-1}hu g_0K=uK.
\]

With \(h'=g^{-1}h^{-1}g\in J\), the fixed-coset equation is equivalent to
the condition

\[
u^{-1}(gh')u\in g_0K,\qquad h'\in J.
\]

The sign is \(\operatorname{sgn}(gh')\). Its diagonal phase is

\[
e^{-2\pi i(uX,v)}
=e^{-2\pi i B_{gh'}(uX,Z_0)}
\]

by \eqref{cont:c8:eq:4}. These are exactly the cosets and coefficients in the Fourier
transform of \eqref{cont:c8:eq:2}, averaged as in \eqref{cont:c8:eq:1}. \end{proof}

The trace lies in the cyclotomic integers at each point. To determine its Fourier coefficients we use the signed orbit sums in \(V^J\).

\paragraph*{Integral Fourier coefficients}\label{cont:c8:the-integral-fourier-comb}

The signed \(J\)-invariant subspace of \(\mathbb C[W/K]\) has one basis
vector for every double coset \(JuK\) whose stabilizer

\[
J_u=J\cap uKu^{-1}
\]

contains only even permutations. If \(J_u\) contains an odd permutation,
that orbit contributes no invariant vector. For an admissible orbit
choose the signed orbit sum as basis vector.

The operator \(A\) permutes these basis vectors up to signs. The line spanned by the signed orbit sum for \(JuK\)
is fixed precisely when

\begin{equation}\label{cont:c8:eq:9}
gJ\cap u g_0K u^{-1}\ne\varnothing.
\end{equation}

Choose \(w_u\) in this intersection. The scalar on the invariant line is
\(\operatorname{sgn}(w_u)\). At an arbitrary \(Z\in F\), including one
with no exactly fixed lift modulo \(Q\), \eqref{cont:c8:eq:3}, \eqref{cont:c8:eq:6} and \eqref{cont:c8:eq:8} give

\begin{equation}\label{cont:c8:eq:10}
\boxed{
q_J(B;Z)=
\sum_{\substack{JuK\in J\backslash W/K\\
 J_u\subset\ker\operatorname{sgn}\\
 gJ\cap u g_0K u^{-1}\ne\varnothing}}
\operatorname{sgn}(w_u)
e^{-2\pi i B_{w_u}(uX,Z)}.}
\end{equation}

Each exponential is a character of the finite group \(F\). Indeed
\(uX\in D_{w_u}\), every \(Z\in F\) lies in \(D_{w_u}\), and \(B_{w_u}\)
is its discriminant pairing. A different admissible choice of
representative or of \(w_u\) gives the same signed character: after the
decomposition \eqref{cont:c8:eq:3}, its phase is the diagonal entry in \eqref{cont:c8:eq:7} times the
common factor \eqref{cont:c8:eq:6}, and the even-stabilizer condition makes the sign
independent of that choice.

\begin{theorem}[All-label parabolic divisibility]\label{cont:c8:thm:comb} For every
\(N,M\), every stabilizer datum \((g,J)\) as above, and every formal
source label \(\lambda\), there is an integral signed function

\[
m_{g,J}(\lambda)\in\mathbb Z[\widehat F]
\]

such that

\begin{equation}\label{cont:c8:eq:11}
q_J(\lambda;Z)
=\sum_{\xi\in\widehat F}m_{g,J}(\lambda)(\xi)\xi(Z)
\qquad(Z\in F).
\end{equation}

\end{theorem}
\begin{proof} Formula \eqref{cont:c8:eq:10} proves the assertion for every Mackey
generator. Theorem~\ref{thm:Tintegral} then proves it for every label.
\end{proof}

For rank-one \(J\), \eqref{cont:c8:eq:11} is the general form of the divisibility by two
used in Proposition~\ref{prop:rankone}. No coprimality between \(N\) and \(M\) or splitting of the charge group is required.

\paragraph*{All local Hecke centres and all fusion
eigenvalues}\label{cont:c8:all-local-hecke-centres-and-all-fusion-eigenvalues}

At a target record of charge \(a\) represented by \(s=(Z,gZ)\) with \(H_s=\prod_C(S_{m_C})^{d_C}\), choose the
representative \(g\) with identity return within each block. For partitions \(\nu_C\vdash m_C\),
use

\[
J=\prod_C\prod_{i=0}^{d_C-1}g^iS_{\nu_C}g^{-i}.
\]

The map taking the \(d_C\) permutations in the transported copies of \(S_{\nu_C}\) to their cyclic product has
constant fibres. Consequently the parabolic average
\(q_{(\nu_C)}(\lambda)\) of Theorem~\ref{thm:GRall} is exactly \eqref{cont:c8:eq:1}. Theorem~\ref{cont:c8:thm:comb} applies.

Let \(\mathcal O\) be a cyclotomic integer ring containing the finitely
many Fourier phases. Then every such average belongs to \(\mathcal O\).
With \(\sigma_s=(-1)^{N-\sum_C m_C}\) and \(\epsilon_a=e^{-2\pi i B_g(\rho,Z)}\), Theorem~\ref{thm:GRall} gives

\begin{equation}\label{cont:c8:eq:12}
\Phi_s(\lambda)=\epsilon_a\sigma_s
\sum_{(\nu_C)}q_{(\nu_C)}(\lambda)
\bigotimes_C(t^{d_C}-1)^{m_C-\ell(\nu_C)}
f^*_{\nu_C}(t^{d_C}).
\end{equation}

\begin{corollary}[Integral local centres and eigenvalues]\label{cont:c9:cor:local} The image \(\Phi_s(\lambda)\) of every formal source label lies in the integral
stabilizer Hecke centre at every glued point, after adjoining its
Fourier roots of unity. Moreover every formal fusion eigenvalue
\(S_{\lambda\beta}/S_{0\beta}\) is an algebraic integer, uniformly in
rank and mass.

\end{corollary}
\begin{proof} The Geck--Rouquier class elements form an integral
centre basis, so \eqref{cont:c8:eq:12} proves the first assertion. For an explicit
Laurent formulation, the Young permutation characters form a unimodular
integral basis relative to irreducible symmetric-group characters. Thus
the class function \(\bar f_\lambda\) of the cyclic products defined before Theorem~\ref{thm:GRall} has irreducible-character
coefficients in \(\mathcal O\), since all its Young averages do. The
local character formula is consequently an \(\mathcal O\)-linear
combination of products of the fixed-coset quotients
\(f_{\pi\kappa}^{(m)}(t^{d_C})\). By Proposition~\ref{cont:local-Laurent}, these lie in
\(\mathbb Z[t,t^{-1}]\). Hence the normalized local character lies in
\(\mathcal O[t,t^{-1}]\). At a free target it is a signed root-of-unity
sum directly. Finally \(t\) is an algebraic unit, satisfying
\(t^2-(M+2)t+1=0\), so every specialization is an algebraic integer.
\end{proof}

Corollary~\ref{cont:c9:cor:local} gives integral Laurent
coefficients at each local centre. Monomial traces may have
signs or nontrivial phases. To obtain integrality of a fusion
coefficient we must still combine three such expressions and
perform the inverse Fourier average.
\subsubsection{Integral normalizer traces}\label{cont:c13:section}
Fix a common Young subgroup for the three labels. Fourier
orthogonality turns the average over its fixed points into a
condition on the three characters. Realizing that condition by
a projection lets us average over the normalizer as well.

\paragraph*{Data and statement}\label{cont:c13:data-and-statement}

Let \(H\le S_N\) be a Young subgroup, \(Q_H\) its root lattice, and
\(p\) orthogonal projection to \((\mathbb R^N_0)^H\), with \(\mathbb R^{N-1}\) below denoting the sum-zero space \(\mathbb R^N_0\). Set \[
\Lambda=P/Q_H,\qquad L=Q/Q_H,\qquad \Lambda/L=P/Q.
\] Projection identifies \(L\) with the lattice \(p(Q)\), so \(L\) is
torsion free, even when \(\Lambda\) has torsion.

Choose three Young subgroups \(J_i\le H\) and a finite subgroup
\(G\le N_W(H)\) normalizing every \(J_i\). In the application, \(G\) is
the group permuting equal blocks with the same three Young subgroup shapes in
\(H\). For \(g\in G\), let \[
F_g=D_g^H,\qquad
q_{g,i}(\lambda;Z)=\frac1{|J_i|}\sum_{h\in J_i}\widehat\lambda_{gh}(Z)
\quad(Z\in F_g).
\] The function \(q_{g,i}\) is the restriction to \(F_g\) of the character expansion of Theorem~\ref{cont:c8:thm:comb} on
\(D_g^{J_i}\). For source labels \(\lambda,\mu,\nu\) and \(\epsilon_g(Z)=e^{-2\pi iB_g(\rho,Z)}\), put \begin{equation}\label{cont:c13:eq:1}
I_g=\frac1{|F_g|}\sum_{Z\in F_g}\epsilon_g(Z)
q_{g,1}(\lambda;Z)q_{g,2}(\mu;Z)
\overline{q_{g,3}(\nu;Z)}.
\end{equation}

\begin{theorem}[Integral normalizer traces]\label{cont:c13:thm:trace} For a triple of Mackey generators, there are a
finite free integral \(G\)-module \(V\) and an integral endomorphism
\(F\) commuting with \(G\) such that \begin{equation}\label{cont:c13:eq:2}
I_g=\operatorname{tr}(g^{-1}F\mid V).
\end{equation} The representation matrices of \(G\) are signed permutation matrices,
and \(F\) is a signed permutation matrix composed with a diagonal zero-one projection. Either order is possible by conjugating the projection. For arbitrary labels, \eqref{cont:c13:eq:2} holds by taking integral linear combinations of traces.

Consequently, if \(U\) is any finite free integral \(G\)-module and
\(A\) any integral endomorphism commuting with \(G\), then \begin{equation}\label{cont:c13:eq:3}
\frac1{|G|}\sum_{g\in G} I_g\,\operatorname{tr}(gA\mid U)
\in\mathbb Z.
\end{equation} The assertion also holds for virtual or finitely graded modules and
supertraces. In particular the average against a sign character is
integral.

\end{theorem}

\paragraph*{Construction of the finite
trace}\label{cont:c13:construction-of-the-finite-trace}

\begin{proof}[Proof of the trace formula]
Write the three source Mackey data as \[
B(g_iK_i,X_i),\qquad i=1,2,3,
\] with respective charges, constant on each support, \[
c_i=K_{g_i}X_i+Q\in P/Q.
\] Use \(+\), \(+\), and \(-\) for the three source phases.

Let \(V_i\) be the signed-\(J_i\)-invariant subspace of
\(\mathbb Z[W/K_i]\), with its basis of signed orbit sums. As in the proof of Theorem~\ref{cont:c8:thm:comb},
the basis is indexed by the \(J_i\)-orbits with even stabilizer, and
each such orbit contributes one line. It is an integral lattice in the
corresponding rational invariant space.

Right multiplication \(A_i=R_{g_i}\) acts by a signed permutation of
these basis lines. For \(g\in G\), \[
U_i(g)=\operatorname{sgn}(g)L_g
\] also acts by a signed permutation. The operators \(A_i\) commute with
all \(U_i(g)\).

For a basis line represented by \(uK_i\), set \begin{equation}\label{cont:c13:eq:4}
y_i(u)=p(uX_i)\pmod{p(Q)}.
\end{equation} This is independent of the representative: changing \(u\) by left
multiplication in \(J_i\le H\) does not change its projection, and
changing it by right multiplication in \(K_i\) changes \(uX_i\) by a
root-lattice vector.

Set \(V=V_1\otimes V_2\otimes V_3\) with \(G\)-action \(U=U_1\otimes U_2\otimes U_3\), and put \(A=A_1\otimes A_2\otimes A_3\). If
\begin{equation}\label{cont:c13:eq:5}
c_1+c_2-c_3+M\rho\ne0\quad\text{in }P/Q,
\end{equation} put \(F=0\). Otherwise let \(P_0\) be the diagonal projection onto
triples of basis lines satisfying \begin{equation}\label{cont:c13:eq:6}
y_1+y_2-y_3+p(\rho)=0\quad\text{in }p(\mathbb R^{N-1})/p(Q),
\end{equation} and set \begin{equation}\label{cont:c13:eq:7}
F=P_0A.
\end{equation} The projection \(P_0\) commutes with \(G\): Weyl permutations
preserve \(Q\), and \(g\rho-\rho\in Q\). Thus \(F\) is an integral
\(G\)-equivariant endomorphism. It is not necessary that \(A\) preserve
the image of \(P_0\).

\paragraph*{Fourier orthogonality and the projection}\label{cont:c13:the-fourier-condition-is-exactly-the-projection-condition}

The character group of \(F_g\) is \begin{equation}\label{cont:c13:eq:8}
E_g=\Lambda/K_gL.
\end{equation} This is proved by dualizing
\(K_g:(\mathbb R^{N-1}/Q)^H\to(\mathbb R^{N-1}/Q)^H/(P/Q)\).
The two character groups are \(P/Q_H\) and \(Q/Q_H\),
respectively: \(\sum_{h\in H}(h-1)P=Q_H\), and annihilating
\(P/Q\) restricts the characters to \(Q/Q_H\).
The dual map is \(K_g:Q/Q_H\to P/Q_H\). It is injective because
\(K_g\) is positive on the real quotient and \(Q_H\) is saturated
in \(Q\). Its cokernel is the displayed character group, including
its torsion.

A line fixed by \(U_i(g)^{-1}A_i\) has an admissible \[
w_i\in gJ_i\cap ug_iK_i u^{-1}.
\] Its character in \eqref{cont:c8:eq:10} is represented in \(\Lambda\) by \begin{equation}\label{cont:c13:eq:9}
\alpha_i=[K_{w_i}uX_i].
\end{equation} Its class in \(P/Q\) is \(c_i\), independently of the line and \(w_i\),
and \begin{equation}\label{cont:c13:eq:10}
p(\alpha_i)=K_g p(uX_i),
\end{equation} because \(w_i\in gJ_i\subset gH\).

Fourier averaging in \eqref{cont:c13:eq:1} retains the tensor triple exactly when \begin{equation}\label{cont:c13:eq:11}
\alpha_1+\alpha_2-\alpha_3+K_g\rho=0
\quad\text{in }\Lambda/K_gL.
\end{equation} Condition \eqref{cont:c13:eq:11} forces the left side of \eqref{cont:c13:eq:5} to vanish in \(P/Q\), since every Weyl
permutation acts trivially on \(P/Q\). Projecting \eqref{cont:c13:eq:11}, using
invertibility of \(K_g\) on the real fixed subspace, implies \eqref{cont:c13:eq:6}.

Conversely assume \(c_1+c_2-c_3+M\rho=0\) in \(P/Q\) and \eqref{cont:c13:eq:6} holds. The element
on the left of \eqref{cont:c13:eq:11} then belongs to \(L\). Choose \(\ell\in L\) with \[
p(\ell)=p(u_1X_1+u_2X_2-u_3X_3+\rho).
\] By \eqref{cont:c13:eq:10}, the difference of the left side of \eqref{cont:c13:eq:11} from \(K_g\ell\) has zero projection. Since
\(p\) is injective on \(L\), that difference is zero. This proves \eqref{cont:c13:eq:11}.

Thus Fourier averaging imposes exactly the fixed diagonal projection
\(P_0\), independent of \(g\). The signed scalar on the tensor triple is
the product of the three scalars of \(U_i(g)^{-1}A_i\). Consequently \eqref{cont:c13:eq:1}
is the ordinary trace \[
I_g=\operatorname{tr}(U(g)^{-1}P_0A\mid V),
\] which proves \eqref{cont:c13:eq:2} on the finite lattice \(V\). \end{proof}

\paragraph*{Integer normalizer
averages}\label{cont:c13:integer-normalizer-averages}

\begin{proof}[Proof of the integral-average assertion]
On \(V^*\otimes U\), the finite-group average in \eqref{cont:c13:eq:3} is the trace of
\(F^*\otimes A\) on the diagonal \(G\)-invariant space. The lattice \[
(V_{\mathbb Z}^*\otimes U_{\mathbb Z})^G
\] is a saturated subgroup of a finite free abelian group and spans the
rational invariant space. It is preserved by \(F^*\otimes A\), so this
trace is an integer. Virtual differences and finite gradings preserve
integrality.

To weight each permutation cycle by the value of a reciprocal Laurent polynomial, let \[
C(t)=a_0+\sum_{j\ge1}a_j(t^j+t^{-j})\in\mathbb Z[t,t^{-1}]^{t\leftrightarrow t^{-1}}.
\] Use \[
A_M=\begin{pmatrix}M+1&M\\1&1\end{pmatrix},
\qquad \operatorname{spec}A_M=\{t,t^{-1}\}.
\] Define an even operator \(A\) on a finite \(\mathbb Z/2\)-graded free abelian group by taking \(|a_0|\) copies
of the identity and \(|a_j|\) copies of \(A_M^j\), placed in even or odd
degree according to the sign of the coefficient. With supertrace, it has
\[
\operatorname{str}(A^d)=C(t^d)
\] for every \(d\ge1\). On the \(r\)-fold tensor power, permutations \(g\in S_r\) use the Koszul permutation action,
and give the cycle supertrace \begin{equation}\label{cont:c13:eq:12}
\operatorname{str}(gA^{\otimes r})
=\prod_{\text{cycles }C\text{ of }g}C(t^{|C|}).
\end{equation} In particular an odd summand contributes with a minus sign
independently of the cycle length. Hence all the normalizer averages
weighted by products of such cycle polynomials are integers by \eqref{cont:c13:eq:3}.

\end{proof}

The trace formula now accounts for the normalizer denominator
whenever the order of the fixed subgroup cancels the local
denominators. It remains to exhibit such a grouping for the
whole Verlinde sum.
\subsubsection{Expanding the cubic kernel by stabilizer type}\label{cont:c14:section}
We group the local cubic by Young subgroups, recording a partition for each of the three sources on every block. The coefficients for a single block come from a plethystic logarithm. The order
of the fixed subgroup can then be read off from the cycle
lengths. Theorem~\ref{cont:c14:thm:strata} identifies this
expansion with the original sum, so that the trace argument
applies term by term to the grouped expression.
\paragraph*{Connected coefficients of the Hausel--Letellier--Rodriguez-Villegas kernel}\label{cont:c14:the-connected-hlv-coefficients}

For a partition \(\kappa\) let \(a(\square),l(\square)\) be the arm and leg lengths of a cell. Take independent parameters \(q,u\) and let \(\widetilde H_\kappa[X;q,u]\) be the modified Macdonald polynomial,
and let \begin{equation}\label{cont:c14:eq:1}
\mathcal N_\kappa(q,u)
=\prod_{\square\in\kappa}
(q^{a(\square)}-u^{l(\square)+1})
(q^{a(\square)+1}-u^{l(\square)}).
\end{equation} Use three independent alphabets \(X_1,X_2,X_3\), and define \begin{equation}\label{cont:c14:eq:2}
\Omega[X_1,X_2,X_3;q,u;T]
=\sum_\kappa
\frac{\prod_{i=1}^3\widetilde H_\kappa[X_i;q,u]}
{\mathcal N_\kappa(q,u)}T^{|\kappa|}.
\end{equation} Here \(T\) records the size of the partition, including the empty partition in degree zero. This is the genus-zero, three-puncture HLV kernel.

Mellit \cite[(1)--(3), Theorem~7.1 and Corollary~7.2]{MellitHLV} proves that \begin{equation}\label{cont:c14:eq:3}
\mathbb H=-(q-1)(u-1)\operatorname{Log}\Omega
\end{equation} has coefficients in \(\mathbb Z[q,u]\) in the monomial
symmetric-function basis. Here \(\operatorname{Log}\) is the plethystic
logarithm. The elementary symmetric functions \(e_\nu\) are also an
integral basis, so the coefficients in that basis are integral as well.

Now put \(q=t,\ u=t^{-1}\), with \(t+t^{-1}=M+2\). Then \[
-(q-1)(u-1)=M.
\] The kernel is invariant under \(q\leftrightarrow u\), by transposing
\(\kappa\). Thus every coefficient after specialization belongs to \[
\mathbb Z[t,t^{-1}]^{t\leftrightarrow t^{-1}}
=\mathbb Z[t+t^{-1}]=\mathbb Z[M].
\] Write \begin{equation}\label{cont:c14:eq:4}
\mathbb H
=\sum_{\alpha} C_\alpha(M)\,
e_{\nu_1}(X_1)e_{\nu_2}(X_2)e_{\nu_3}(X_3)T^m,
\quad
\alpha=(m;\nu_1,\nu_2,\nu_3),\quad \nu_i\vdash m.
\end{equation} We call \(\alpha\) a connected decoration of size \(m_\alpha=m\), since it indexes a term of the plethystic logarithm. The coefficients
\(C_\alpha(M)\) are specified polynomials with integer coefficients, and
\begin{equation}\label{cont:c14:eq:5}
\Omega=\operatorname{Exp}(\mathbb H/M).
\end{equation}

For a cycle of length \(d\), the Adams operation replaces \(t\) by
\(t^d\). For the resulting value of \(M\) we write \(M_d\) (the earlier \(\ell_d\)), so \[
M_d=t^d+t^{-d}-2.
\] Its effect on a connected coefficient divided by \(M\) is \begin{equation}\label{cont:c14:eq:6}
\psi_d\!\left(\frac{C_\alpha(M)}M\right)
=\frac{C_\alpha(M_d)}{M_d}.
\end{equation}

Only Mellit's polynomial integrality theorem is needed here. The interpretation by mixed Hodge numbers may be left open.

\paragraph*{Identification of the local cubic
kernel}\label{cont:c14:identification-of-the-local-cubic-kernel}

Write \(h=a+l+1\) for the hook length and \(n(\kappa)=\sum_i(i-1)\kappa_i\). At the reciprocal specialization, \eqref{cont:c14:eq:1} becomes \begin{equation}\label{cont:c14:eq:7}
\mathcal N_\kappa(t,t^{-1})
=t^{-m-2n(\kappa)}
\prod_{\square\in\kappa}(t^{h(\square)}-1)^2,
\qquad m=|\kappa|.
\end{equation} This follows cell by cell: \[
(t^a-t^{-l-1})(t^{a+1}-t^{-l})
=t^{-2l-1}(t^{a+l+1}-1)^2.
\]

Let \(s\) represent a record of charge \(a\). Its distinct coordinate pairs form cycles \(C\) under \(\beta_a\), with lengths \(d_C\) and multiplicities
\(m_C\). A resolved label \(\beta\) over this record is specified by one partition \(\kappa_C\vdash m_C\) for each \(C\). The
Schur-element formula of Theorem~\ref{thm:localhecke} and \eqref{cont:c14:eq:7} give the exact vacuum weight \begin{equation}\label{cont:c14:eq:8}
S_{0\beta}^2
=\frac MN\prod_C
\mathcal N_{\kappa_C}(t^{d_C},t^{-d_C})^{-1}.
\end{equation} Indeed the factor \(t^N\) in the vacuum formula cancels
\(\prod_C(t^{d_C})^{m_C}\).

For \(s=(X,gX)\) and source labels \(\lambda,\mu,\nu\), write \(f_1,f_2,f_3\) for the functions \(h\mapsto\widehat\lambda_{gh}(X)\) and its analogues, viewed on the cyclic products. The reciprocal identity \eqref{cont:c14:eq:reciprocal-local}, proved just below, expresses the character factor in the normalized eigenvalue by evaluating
\(\widetilde H_{\kappa_C}\), after applying \(\omega\) to each source
alphabet. Here \(\omega(e_\nu)=h_\nu\); evaluating \(h_\nu\) against a
source class function is exactly its Young-subgroup average \(q_\nu\).

Write \(\Omega_j=[T^j]\Omega\) and \(\epsilon(s)=\epsilon_a\) for a record of charge \(a\). Then the local sum over \(\boldsymbol\kappa\) in the complete
Verlinde cubic is \begin{equation}\label{cont:c14:eq:9}
\epsilon(s)\,\sigma_s\,\frac MN
\ \mathcal E_s\!\left[
\prod_C
(\omega_1\omega_2\omega_3)
\Omega_{m_C}[X_{1,C},X_{2,C},X_{3,C};
t^{d_C},t^{-d_C}]
\right],
\end{equation} where \(\mathcal E_s\) applies the three source class-function linear
functionals, conjugating the third source, and \[
\sigma_s=\prod_C(-1)^{(d_C-1)m_C}.
\] This is an identity of trilinear forms on arbitrary twisted source
class functions. It is not restricted to fixed-coset source labels.

For completeness we derive \eqref{cont:c14:eq:reciprocal-local} at the reciprocal specialization.
In Haiman's convention \cite[(72)--(73), Proposition~3.4]{HaimanVan},
\begin{equation}\label{cont:c14:eq:modified-definition}
 \widetilde H_\kappa[X;q,u]
 =u^{n(\kappa)}
  J_\kappa\!\left[\frac{X}{1-u^{-1}};q,u^{-1}\right].
\end{equation}
Here \(J_\kappa\) is the integral form. At \(q=t,\ u=t^{-1}\),
the equal-parameter identity \(P_\kappa[X;t,t]=s_\kappa[X]\) and
the integral-form hook product \cite[VI, (8.3)]{Mac} give
\begin{equation}\label{cont:c14:eq:reciprocal-specialization}
 \widetilde H_\kappa[X;t,t^{-1}]
 =t^{-n(\kappa)}
  \prod_{\square\in\kappa}(1-t^{h(\square)})
  s_\kappa\!\left[\frac{X}{1-t}\right].
\end{equation}
Define the formal alphabet \(\mathcal Q_t\) by
\(p_j[\mathcal Q_t]=(t^j-1)^{-1}\), so
\(\mathcal Q_t=-1/(1-t)\) plethystically. Principal specialization gives
\[
 s_{\kappa'}[\mathcal Q_t]
 =\frac{t^{n(\kappa)}}{\prod_{\square\in\kappa}(t^{h(\square)}-1)}
 =\frac1{(t-1)^m c_\kappa(t)}.
\]
Using \(s_\kappa[-A]=(-1)^m s_{\kappa'}[A]\) in numerator and
denominator therefore yields
\begin{equation}\label{cont:c14:eq:reciprocal-schur-ratio}
 \frac{s_\kappa[\mathcal Q_t X]}{s_{\kappa'}[\mathcal Q_t]}
 =\omega_X\widetilde H_\kappa[X;t,t^{-1}].
\end{equation}
Let \(f\) be a class function on \(S_m\) and \(P(w)=\prod_{D\in\operatorname{Cyc}(w)}(t^{|D|}-1)^{-1}\). With \(c_\kappa\) the Schur element, Frobenius pairing with \(f\) gives the local factor of Theorem~\ref{thm:localhecke} in the form
\begin{equation}\label{cont:c14:eq:reciprocal-local}
(t-1)^m c_\kappa(t)\langle \chi_\kappa P,f\rangle
=\langle \omega\widetilde H_\kappa,f\rangle.
\end{equation}
Indeed, before division by \(s_{\kappa'}[\mathcal Q_t]\), the coefficient of \(p_{\operatorname{type}(w)}/|C_{S_m}(w)|\) in \(s_\kappa[\mathcal Q_t X]\) is
\(\chi_\kappa(w)\prod_{D\in\operatorname{Cyc}(w)}
(t^{|D|}-1)^{-1}\). This is precisely the
Geck--Rouquier normalization. The transpose, equivalently \(\omega_X\),
is essential. Twisted factors use the cyclic-product character identity
and parameter \(t^{d_C}\).

\paragraph*{Decorated Young data}\label{cont:c14:decorated-young-data}

Fix a finite multiset \(\mathcal A\) of connected decorations
\(\alpha\), with total size \[
\sum_{\alpha\in\mathcal A}m_\alpha=N.
\] Partition the coordinate positions into blocks \(B\), one of size \(m_\alpha\) for each occurrence of a decoration \(\alpha\) in this multiset. We call these blocks atoms.
Define \[
H_{\mathcal A}=\prod_B S_B.
\] In each atom block, choose the standard Young subgroup of shape
\(\nu_i\) for source \(i\) and take their product: \[
J_i=\prod_{B}S_{\nu_i(B)}\le H_{\mathcal A},
\qquad i=1,2,3.
\] Let \[
G_{\mathcal A}=\prod_\alpha S_{r_\alpha}
\] permute the \(r_\alpha\) atom blocks with identical full decoration,
using the order-preserving identifications inside blocks. It normalizes
\(H_{\mathcal A}\) and every \(J_i\).

For \(g\in G_{\mathcal A}\), define \[
F_g=D_g^{H_{\mathcal A}},
\qquad
q_{g,i}(\lambda;Z)
=\frac1{|J_i|}\sum_{h\in J_i}\widehat\lambda_{gh}(Z),
\] and \begin{equation}\label{cont:c14:eq:10}
I_{\mathcal A,g}(\lambda,\mu,\nu)
=\frac1{|F_g|}\sum_{Z\in F_g}\epsilon_g(Z)
q_{g,1}(\lambda;Z)q_{g,2}(\mu;Z)
\overline{q_{g,3}(\nu;Z)}.
\end{equation} This is exactly the mixed-parabolic normalizer trace of Theorem~\ref{cont:c13:thm:trace}.

Write \(\alpha(D)\) for the common decoration on a cycle \(D\) of blocks, with partitions \(\nu_i(D)\). Its contribution gives the weight \begin{equation}\label{cont:c14:eq:11}
W_{\mathcal A}(g)
=\prod_{\substack{\text{cycles }D\\\text{of }g\text{ on atom blocks}}}
C_{\alpha(D)}(M_{|D|}).
\end{equation} The sign of the canonical coordinate permutation is \begin{equation}\label{cont:c14:eq:12}
\operatorname{sgn}(g)
=\prod_D(-1)^{(|D|-1)m_{\alpha(D)}}.
\end{equation}

\paragraph{The fixed-subgroup order, including
torsion}\label{cont:c14:the-fixed-subgroup-order-including-torsion}

In the determinant calculation let \(V=\mathbb R^N_0\). For a Young subgroup \(H\) normalized by \(g\), put \(\Lambda=P/Q_H\) and \(L=Q/Q_H\). As in \eqref{cont:c13:eq:8}, \[
\widehat{D_g^H}=\Lambda/K_gL.
\] The group \(L\) is free, \(\Lambda/L=P/Q\) has order \(N\), and
projection is injective on \(L\). Hence \begin{equation}\label{cont:c14:eq:13}
|D_g^H|=N\det(K_g\mid V^H).
\end{equation} This remains true if \(\Lambda\) has torsion: the index of \(K_gL\)
in \(\Lambda\) factors as the index \(N\) of \(L\), times the
determinant index within \(L\).

On the real space of constants on the atom blocks, \(g\) is the
permutation of these blocks. The sum-zero hyperplane is defined with
weights \(m_B\), which are constant along each \(g\)-cycle. The quotient
by this hyperplane is the one-dimensional constant quotient, on which
\(g=1\) and \(K_g=M\). The determinant on the full block-constant space
is \(\prod_D M_{|D|}\). Therefore \begin{equation}\label{cont:c14:eq:14}
\boxed{\quad
|F_g|=\frac NM\prod_D M_{|D|}.
\quad}
\end{equation} The block sizes do not alter the quotient eigenvalue \(M\). No
coprimality or connectedness assumption is used.

\paragraph*{The global expansion}\label{cont:c14:the-exact-global-expansion}

\begin{theorem}[The decorated-stratum equality]\label{cont:c14:thm:strata} For all formal
source labels, \begin{equation}\label{cont:c14:eq:15}
\boxed{
N_{\lambda\mu}^{\ \nu}
=
\sum_{\substack{\mathcal A\\ \sum m_\alpha=N}}
\frac1{|G_{\mathcal A}|}
\sum_{g\in G_{\mathcal A}}
\operatorname{sgn}(g)\,
W_{\mathcal A}(g)\,
I_{\mathcal A,g}(\lambda,\mu,\nu).
}
\end{equation} Zero connected coefficients can be omitted. The sum is finite.

\end{theorem}

\paragraph{The exponential cycle
index}\label{cont:c14:the-exponential-cycle-index}

\begin{proof}
Suppress the degree variable \(T\) in the homogeneous component of size \(N\). For a single connected decoration, the plethystic exponential has the
usual cycle expansion. For a multiset \(\mathcal A\), its contribution
to \(\Omega\) is \begin{equation}\label{cont:c14:eq:16}
\frac1{|G_{\mathcal A}|}\sum_{g\in G_{\mathcal A}}
\prod_D
\frac{C_{\alpha(D)}(M_{|D|})}{M_{|D|}}
\bigotimes_{i=1}^3 p_{|D|}[e_{\nu_i(D)}].
\end{equation} This follows directly from
\(\operatorname{Exp}(Z)=\exp(\sum_{d\ge1}\psi_d(Z)/d)\), or from the
cycle index of a symmetric group. It is an identity of symmetric
functions with rational coefficients before using integrality.

For homogeneous \(f\) of degree \(m\), \begin{equation}\label{cont:c14:eq:17}
\omega(p_d[f])=(-1)^{(d-1)m}p_d[\omega f].
\end{equation} Applying this in all three alphabets gives one factor
\((-1)^{(d-1)m}\). Thus the global sign in \eqref{cont:c14:eq:16}, after converting
\(e_\nu\) to source averages of \(h_\nu\), is precisely \eqref{cont:c14:eq:12}.

\paragraph{Assignments to a fixed formal
record}\label{cont:c14:assignments-to-a-fixed-formal-record}

Fix one formal record, including its charge \(a\), and write \(S\) for
its finite set of distinct coordinate pairs. On these pairs we denote the coordinate action of \(\beta_a\) by the same symbol, so \(\beta_a(u,v)=(v,kv-u+a/N)\) on \(S\).

The vacuum-phase identity is
\(\epsilon_g(Z)=e^{-2\pi i B_g(\rho,Z)}=\epsilon_a\). Thus this phase is
constant on the charged record throughout every assignment and transport
sum below.

For a fixed decorated atom set \(\mathcal A\), a point \(Z\in F_g\) over
this record is exactly an assignment \begin{equation}\label{cont:c14:eq:18}
p:\{\text{atom blocks}\}\longrightarrow S
\end{equation} with the following properties:

\begin{itemize}
\tightlist
\item
  the sum of the atom sizes assigned to a point \(x\in S\) is its
  prescribed multiplicity;
\item
  the assignment is equivariant for the atom permutation \(g\) and the
  record map \(\beta_a\).
\end{itemize}

We say that \(g\) transports \(p\) when this equivariance holds. With the convention that \(g\) acts on coordinate vectors by inverse
permutation, equivariance reads \(p(g^{-1}B)=\beta_a(p(B))\). Reversing
this convention changes all transports consistently and leaves the
return-cycle calculation unchanged.

To see the bijection, give every coordinate in \(B\) the first
coordinate of \(p(B)\); its second coordinate is forced by equivariance
to be the corresponding coordinate of \(gZ\). The two weighted sum-zero
conditions are those of the fixed record. An \(N\)-tuple of circle
coordinates with sum zero determines a unique class in the sum-zero real
space modulo \(Q\): choose real lifts and subtract their integral total
from one coordinate; any two such lifts differ by an integer vector of
total zero. Thus no extra lift multiplicity occurs. The equation
\(\beta_a(s)=gs\) is precisely locality with charge \(a\), so the charge
is retained even when the same multiset admits more than one charge.

\paragraph{The transport fibre
count}\label{cont:c14:the-transport-fibre-count}

The group \(G_{\mathcal A}\) acts on assignments by permuting identical
decorated atoms. For any invariant weight, the elementary
orbit-stabilizer identity rewrites \[
\frac1{|G_{\mathcal A}|}\sum_g
\sum_{\substack{p\\p(g^{-1}B)=\beta_a p(B)}}(\text{weight})
\] as a sum over \(G_{\mathcal A}\)-orbits of assignments, with weight
\begin{equation}\label{cont:c14:eq:19}
\frac1{|\operatorname{Stab}(p)|}
\sum_{\substack{g\\g\text{ transports }p}}(\text{weight}).
\end{equation} An assignment orbit specifies a multiset of connected decorations at
one point of each \(\beta_a\)-cycle. The same multiset occurs at every
point of that cycle.

For a support cycle of length \(d\), let \(G_C\) permute identical atoms
in the fibre over one point. Its contribution to
\(\operatorname{Stab}(p)\) is \(G_C^d\). After fixing identifications
between successive fibres, a transport is a tuple of \(d\) elements of
\(G_C\). Taking their cyclic product gives a return permutation
\(\rho\in G_C\), using \(\rho\) here only for the return. This map has exactly \(|G_C|^{d-1}\) elements in every
fibre. Consequently its normalized transport sum is \begin{equation}\label{cont:c14:eq:20}
\frac1{|G_C|}\sum_{\rho\in G_C}.
\end{equation} There is no residual factor \(d\). An \(r\)-cycle of \(\rho\) is a
\(dr\)-cycle of the global atom permutation, and therefore carries
\(C_\alpha(M_{dr})/M_{dr}\), exactly the Adams substitution in the local
parameter \(t^d\).

The same cyclic-product calculation for the three transported Young
subgroups gives the source averages. Explicitly, \begin{equation}\label{cont:c14:eq:21}
p_r[h_\nu]
=\frac1{|S_\nu|}\sum_{h\in S_\nu}p_{r\,\operatorname{type}(h)},
\end{equation} where \(r\,\operatorname{type}(h)\) multiplies each cycle length by \(r\). Thus evaluating \(p_r[h_\nu]\) on a source class function is the
average on the corresponding block-cycle coset. Products of \eqref{cont:c14:eq:21} give
\(q_{g,i}\). For a cycle of length \(d\), multiplying the \(d\)
internal matchings has constant fibres as above. Thus these are
precisely the twisted source functionals in \eqref{cont:c14:eq:9}, without an additional
factorial, cycle length, or glue factor.

The weights in \eqref{cont:c14:eq:19} are invariant under \(G_{\mathcal A}\), since source
Fourier vectors are Weyl invariant and every \(J_i\) is normalized by
this group.

\paragraph{Comparison with the local HLV
kernel}\label{cont:c14:comparison-with-the-local-hlv-kernel}

Equations \eqref{cont:c14:eq:19}--\eqref{cont:c14:eq:21} turn the global sum into the plethystic expansion
\eqref{cont:c14:eq:16} separately at every support cycle of the fixed record. The sign
agrees too. If an \(r\)-cycle of connected atoms of size \(m\) lies over
a support cycle of length \(d\), the outer sign from \eqref{cont:c14:eq:9} is
\((-1)^{(d-1)rm}\), and the inner \(\omega\)-sign from \eqref{cont:c14:eq:17} is
\((-1)^{(r-1)m}\). Their product is \[
(-1)^{(dr-1)m},
\] the sign of the corresponding global atom cycle.

Hence the unnormalized contribution at that record is exactly \eqref{cont:c14:eq:9}, with
the common factor \(M/N\) and the denominators \(\prod_D M_{|D|}\).
Formula \eqref{cont:c14:eq:14} converts that factor and denominator into \(1/|F_g|\),
yielding \eqref{cont:c14:eq:10} and \eqref{cont:c14:eq:15}. Since every formal record has been compared, the
equality is global. \end{proof}

\paragraph*{Integrality of every
summand}\label{cont:c14:integrality-of-every-summand}

For fixed \(\mathcal A\), the cycle weight \eqref{cont:c14:eq:11} has an integral trace
realization. Each \(C_\alpha(M)\) becomes a symmetric Laurent polynomial
in \(t\), and the proof of Theorem~\ref{cont:c13:thm:trace} constructs a finite \(\mathbb Z/2\)-graded integral
module with an integral even operator \(A_\alpha\) such that \[
\operatorname{str}(A_\alpha^d)=C_\alpha(M_d).
\] Negative coefficients are represented by odd summands. The
permutation action on tensor powers uses the Koszul signs; a cycle of
length \(d\) contributes the supertrace of \(A_\alpha^d\), including a
negative summand independently of \(d\).

Taking the tensor product over atom decorations realizes
\(W_{\mathcal A}(g)\) as such a supertrace. The coordinate sign \eqref{cont:c14:eq:12} is
a one-dimensional character of \(G_{\mathcal A}\), so it can be included
as a tensor factor. Theorem~\ref{cont:c13:thm:trace} now identifies the inner average in \eqref{cont:c14:eq:15} with
the supertrace of an integral endomorphism on a finite invariant
lattice. It is an integer.

\begin{theorem}[Uniform independent integrality]\label{cont:c14:thm:integral} For all
integers \(N\ge2\) and \(M\ge1\), every Verlinde structure constant computed from the matrices of Theorem~\ref{thm:S} on the full label set of Definition~\ref{def:labels} is an integer.

\end{theorem}
\begin{proof} Every summand of the finite expansion \eqref{cont:c14:eq:15} is integral
by the preceding paragraph. No actual category is used. \end{proof}
\endgroup

\subsection{A graded trace formula and positivity for fixed states}\label{cont:untwisted-positivity}
The proof of integrality uses supertraces. To study signs we
replace them by ordinary traces on graded spaces. This requires
two changes. We work directly with the representations resolving
the source labels, and we combine the decorations of each connected
term before taking its trace. The resulting formula holds for
all triples of labels. If every distinct ordered pair in each source is fixed by its affine map, the trace is a graded dimension, even for arbitrary Young stabilizers and without a splitting of the charge group.
\begingroup
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\subsubsection{The source representations and the projection onto stable states}\label{cont:c15:section}
\paragraph*{Source modules and canonical
transport}\label{cont:c15:source-modules-and-canonical-transport}

Fix three formal labels
\(\lambda_i=(a_i,\mathcal O_i,\boldsymbol\pi_i)\in\cL_{M,r}\),
\(i=1,2,3\), as defined in Definition~\ref{def:labels}.

For each \(i\) choose a representative of its record \(s_i=(X_i,g_iX_i)\), with stabilizer \[
 H_i=\operatorname{Stab}_W(s_i)
   =\prod_C(S_{m_C})^{d_C},
\] Here \(g_i\) takes each block to the next in its cycle, preserving the order of coordinates within blocks. Its return to each block is the identity. Let \[
 E_i=\bigotimes_C (S^{\pi_{i,C}})^{\otimes d_C}.
\] This is a genuine rational representation of \(H_i\), with its
integral tensor product of Specht lattices. Write \(\pi_i\) for this action of \(H_i\), as distinct from its indexing partitions \(\boldsymbol\pi_i\). Let \(T_i\) cyclically
permute the equal tensor factors so that \[
 T_i\pi_i(h)T_i^{-1}=\pi_i(g_i h g_i^{-1}).
\] The extended character on \(g_iH_i\) is precisely the twisted
character in Definition~\ref{def:labels}, by the cyclic
tensor trace identity. It is real and unchanged on inversion.

Set \begin{equation}\label{cont:c15:eq:1}
\mathcal V_i=\operatorname{Ind}_{H_i}^{W} E_i,
 \qquad
 A_i[u,v]=[u g_i,T_i^{-1}v],
\end{equation} with the convention \([uh,v]=[u,\pi_i(h)v]\). Equation \eqref{cont:c15:eq:1} is well
defined: \(g_i\) normalizes \(H_i\), and the displayed covariance of
\(T_i\) gives \[
 \pi_i(g_i^{-1}hg_i)T_i^{-1}
 =T_i^{-1}\pi_i(h).
\] The operator \(A_i\) has finite order and commutes with the left
\(W\)-action \(L_w[u,v]=[wu,v]\). It is an integral operator on the induced Specht lattice.

If \(w^{-1}u g_i=uh\), the diagonal fibre contribution to
\(L_w^{-1}A_i\) is \(\pi_i(h)T_i^{-1}\). Its trace is the character of
the inverse of \(u^{-1}wu\), hence the required real twisted character.
If the coset is not fixed, its trace contribution is zero. Therefore \begin{equation}\label{cont:c15:eq:2}
\lambda_{i,w}(Y)=
 \sum_{\substack{uH_i\in W/H_i\\uX_i=Y}}
 \operatorname{tr}\!\left(L_w^{-1}A_i
 \text{ on the diagonal fibre at }uH_i\right).
\end{equation} There is no multiplicity in \eqref{cont:c15:eq:2}: a coset \(uH_i\) is the same datum
as a point \(us_i\) of the source record orbit. For a fixed \((w,Y)\),
a contributing point has first coordinate \(Y\) and second coordinate \(wY\), so at most one such point contributes.

\paragraph*{Coarse Young projection and the Fourier
condition}\label{cont:c15:coarse-young-projection-and-the-fourier-condition}

Take a connected-decoration multiset \(\mathcal A\) as in Section~\ref{cont:c14:section}, with
coarse Young subgroup \(H=H_{\mathcal A}\), refinements \(J_1,J_2,J_3\le H\), and
group \(G=G_{\mathcal A}\) permuting identically decorated blocks. Let \(p\) project to the
\(H\)-fixed real subspace.

Put \begin{equation}\label{cont:c15:eq:3}
V_i=(\mathcal V_i)^{J_i},\qquad
 V=V_1\otimes V_2\otimes V_3,\qquad
 A=A_1\otimes A_2\otimes A_3.
\end{equation} These are genuine modules, not virtual differences. Their integral
forms are the invariant sublattices of the induced Specht lattices;
rational averaging is used only to compute the trace and is not asserted
to preserve the original integral lattice. The left \(G\)-action on
\(V_i\) is \(L_g\), with no sign twist.

The standard induced decomposition gives \begin{equation}\label{cont:c15:eq:4}
V_i=\bigoplus_{O\in J_i\backslash W/H_i} V_{i,O}.
\end{equation} For an orbit represented by \(uH_i\), the block \(V_{i,O}\) is
naturally isomorphic to \[
 E_i^{H_i\cap u^{-1}J_i u},
\] with the usual conjugated action. Define its projected source
coordinate by \begin{equation}\label{cont:c15:eq:5}
y_i(O)=p(uX_i)\pmod{p(Q)}.
\end{equation} This is independent of \(u\), because \(J_i\le H\) and \(H_i\) fixes
\(X_i\) modulo \(Q\). Both \(A_i\) and \(G\) permute the summands \eqref{cont:c15:eq:4},
with invertible maps between the corresponding invariant spaces.

Write \(c_i=K_{g_i}X_i+Q=a_i\) for the charge of source \(i\). If \[
 c_1+c_2-c_3+M\rho\ne0\quad\text{in }P/Q,
\] put \(P_0=0\). Otherwise let \(P_0\) project onto the tensor blocks
of \eqref{cont:c15:eq:4} satisfying \begin{equation}\label{cont:c15:eq:6}
y_1+y_2-y_3+p(\rho)=0\quad\text{mod }p(Q).
\end{equation} It is an integral zero-one block projection, commuting with \(G\).

\begin{lemma}[The projected source trace]\label{cont:c15:lem:projected} For the normalized mixed parabolic Fourier
average \eqref{cont:c14:eq:10}, \begin{equation}\label{cont:c15:eq:7}
I_{\mathcal A,g}(\lambda_1,\lambda_2,\lambda_3)
 =\operatorname{tr}(L_g^{-1}P_0A\mid V).
\end{equation}

\end{lemma}
\begin{proof} Average \eqref{cont:c15:eq:2} over \(w\in gJ_i\), with its Fourier phase.
Averaging \(L_{gh}^{-1}\) is the projection to \(J_i\)-invariants
followed by \(L_g^{-1}\), since \(g\) normalizes \(J_i\). Thus each
fixed orbit block in \eqref{cont:c15:eq:4} contributes the trace of \(L_g^{-1}A_i\) on
that block.

The Fourier character on such a contribution is represented by
\(\alpha_i=K_wuX_i\) in \(P/Q_H\), for \(w\in gJ_i\) fixing the fibre under \(L_w^{-1}A_i\). Its central class is \(c_i\), and \[
 p(\alpha_i)=K_gp(uX_i),
\] because \(w\in gJ_i\). These two statements determine \(\alpha_i\) in
\(P/Q_H\): their difference lies in \(Q/Q_H\), on which \(p\) is
injective. Hence the phase is constant throughout the contribution to
that orbit block, including the averaging over \(J_i\).

As in \eqref{cont:c13:eq:8}, the character group of \(D_g^H\) is \[
 (P/Q_H)/K_g(Q/Q_H).
\] Orthogonality retains a tensor block exactly when
\(\alpha_1+\alpha_2-\alpha_3+K_g\rho\) vanishes in this quotient. Its
central class and projection give precisely the central-charge condition
and \eqref{cont:c15:eq:6}. Conversely those conditions force the character to vanish
because \(Q/Q_H\) is torsion free and projection is injective there.
Thus the Fourier average inserts exactly \(P_0\), proving \eqref{cont:c15:eq:7}. The third
source is conjugated only in its phase: all the fibre characters used
above are real. \end{proof}

\paragraph*{Replacing the partial projection by a stable source
submodule}\label{cont:c15:replacing-the-partial-projection-by-a-stable-source-submodule}

Temporarily writing \(r\) for the order of \(A\), retain the blocks satisfying the projection condition under every iterate by setting \begin{equation}\label{cont:c15:eq:8}
P_\infty=\prod_{j=0}^{r-1} A^jP_0A^{-j}.
\end{equation} The factors are commuting zero-one projections onto sums of the
tensor blocks \eqref{cont:c15:eq:4}. Hence \(P_\infty\) is an integral projection, and its
image \[
 V_\infty=P_\infty V
\] is stable under both \(G\) and \(A\).

\begin{lemma}[The stable source trace]\label{cont:c15:lem:stable} For every \(g\in G\), \begin{equation}\label{cont:c15:eq:9}
\operatorname{tr}(L_g^{-1}P_0A\mid V)
 =\operatorname{tr}(L_g^{-1}A\mid V_\infty).
\end{equation}

\end{lemma}
\begin{proof} Decompose the trace over the tensor blocks \eqref{cont:c15:eq:4}. Only
blocks fixed by \(L_g^{-1}A\) can contribute. For such a block \(B\),
one has \(AB=gB\), hence \(A^jB=g^jB\) because \(A\) and \(G\) commute.
Since \(P_0\) is \(G\)-invariant, either every \(A^jB\) is retained by
\(P_0\), or none is. Thus \(P_0\) and \(P_\infty\) have the same scalar
on every contributing diagonal block. This proves \eqref{cont:c15:eq:9}. \end{proof}

Thus the trace of \(P_0A\) with the normalizer action can be computed using the finite-order automorphism \(A|_{V_\infty}\).

\paragraph{Only two time coordinates are
needed}\label{cont:c15:only-two-time-coordinates-are-needed}

\begin{lemma}[The two-time projector]\label{cont:c15:lem:two-time} If \(c_1+c_2-c_3+M\rho=0\) in \(P/Q\), \begin{equation}\label{cont:c15:eq:9a}
P_\infty=P_0A^{-1}P_0A.
\end{equation} In particular no enumeration of the full order of \(A\) is needed.

\end{lemma}
\begin{proof} On a tensor block represented by
\(u_1H_1,u_2H_2,u_3H_3\), put \[
 x_i(j)=u_i g_i^jX_i\pmod Q,\qquad
 e_j=x_1(j)+x_2(j)-x_3(j)+\rho.
\] The source locality equation \(K_{g_i}X_i=\omega_{c_i}\pmod Q\) gives
\[
 x_i(j+2)-k x_i(j+1)+x_i(j)=-\omega_{c_i}\pmod Q,
\] since a Weyl permutation acts trivially on \(P/Q\). Hence \[
 e_{j+2}-k e_{j+1}+e_j
 =-\omega_{c_1}-\omega_{c_2}+\omega_{c_3}-M\rho
 =0\pmod Q.
\] After projection, the same recurrence holds modulo \(p(Q)\). Two
consecutive zero values therefore force every value, forwards and
backwards. The right side of \eqref{cont:c15:eq:9a} selects precisely the blocks with
\(p(e_0)=p(e_1)=0\) modulo \(p(Q)\). The definition of \(P_\infty\)
selects zero at every time, so the projections agree. \end{proof}

In coordinates, \(p(e_j)\in p(Q)\) says that the sum of the coordinates
of \(e_j\) on each atom block is an integer. Indeed \(p(Q)\) consists of
block constants whose block totals are integers summing to zero. Thus
\(V_\infty\) is selected by a concrete condition: the total
source-coordinate error on every coarse block vanishes in both
coordinates of \((\mathbb R/\mathbb Z)^2\).

\paragraph*{The trace formula for resolved sources}\label{cont:c15:exact-all-label-fusion-trace-without-a-virtual-source-resolution}

For each connected decoration \(\alpha\), take the finite integral
\(\mathbb Z/2\)-graded module \(U_\alpha\) and grading-preserving automorphism
\(B_\alpha\) constructed in the proof of Theorem~\ref{cont:c13:thm:trace}, so that \[
 \operatorname{str}(B_\alpha^d)=C_\alpha(M_d).
\] For \(\mathcal A\), form \(U_{\mathcal A}=\bigotimes_{\alpha\in\mathcal A}U_\alpha\), counting repetitions, with
its Koszul \(G\)-action and tensor operator \(B_{\mathcal A}\). Let
\(\varepsilon_{\mathcal A}\) be the one-dimensional character
\(\varepsilon_{\mathcal A}(g)=\operatorname{sgn}_W(g)\).

Combining \eqref{cont:c15:eq:9} with Theorem~\ref{cont:c14:thm:strata} and finite-group averaging gives the exact
expression \begin{equation}\label{cont:c15:eq:10}
\boxed{
 N_{\lambda_1\lambda_2}^{\ \lambda_3}
 =
 \sum_{\mathcal A}
 \operatorname{str}\!\left(
 A^*\otimes B_{\mathcal A}
 \ \middle|\
 (V_\infty^*\otimes U_{\mathcal A}
       \otimes\varepsilon_{\mathcal A})^{G_{\mathcal A}}
 \right).
 }
\end{equation} The dual is essential: \(G\) acts on \(V_\infty^*\) by
\(L_{g^{-1}}^{\mathsf t}\), and \(\operatorname{tr}(L_g^{-1}A)=
\operatorname{tr}(L_{g^{-1}}^{\mathsf t}A^{\mathsf t})\).

The three source factors in \eqref{cont:c15:eq:10} now come directly from induced Specht modules.
The connected-decoration supertrace can still have negative terms,
such as \(1-3M\) from two copies of \((3;(3),(3),(3))\) with trivial fixed-coset resolutions. The next subsection
regroups the connected factors into an ordinary graded representation
and evaluates this example. The residual finite-order source return
is then the only possible source of a negative total trace.

\subsubsection{The connected terms as graded representations}\label{cont:c20:section}
It remains to remove the signs introduced by the virtual
connected representations. The reciprocal specialization of
the connected kernel has nonnegative Schur coefficients.
We realize these coefficients as multiplicities and retain
the transport on the source spaces.

\paragraph*{Specializations and conventions}\label{cont:c20:published-inputs-and-exact-conventions}
We use two results on intersection cohomology.

\begin{itemize}
\tightlist
\item
  Ballandras \cite[Definition~3.11, (20), and Theorem~5.2]{BallandrasIC}
  fixes the kernel and the Schur transpose convention, and proves the compactly supported
  intersection-cohomology Poincaré formula for arbitrary generic Jordan
  types.
\item
  Letellier \cite[\S4.1.3 and Theorem~4.8]{LetellierIC} proves the reciprocal
  \(E\)-polynomial formula for those intersection cohomology groups. Its
  type sign is even for the one-eigenvalue-per-puncture types used
  below.
\end{itemize}

Write \(\mathbb H_m(q,u)\) for the coefficient of \(T^m\) in the genus-zero, three-alphabet connected kernel \eqref{cont:c14:eq:3}, and \(\mathbb H_m^{\rm HLV}(z,w)\) for Ballandras's convention.
Their definitions agree under \begin{equation}\label{cont:c20:eq:1}
q=z^2,\qquad u=w^2,\qquad
 \mathbb H_m(q,u)=\mathbb H_m^{\rm HLV}(z,w).
\end{equation} Indeed both norms are \[
 \prod_{\square}
 (q^{a+1}-u^l)(q^a-u^{l+1}),
\] and both logarithmic prefactors are \((q-1)(1-u)\). For genus zero
the handle numerator is one. Consequently the kernel depends on \(z,w\)
only through their squares. The polynomial regularity needed at \(z=-1\)
is also supplied by Mellit's admissibility theorem used in Section~\ref{cont:c14:section}.

\paragraph*{Even intersection cohomology gives reciprocal Schur
positivity}\label{cont:c20:even-intersection-cohomology-gives-reciprocal-schur-positivity}

\begin{theorem}[Reciprocal connected Schur positivity]\label{cont:c20:thm:connected-positive} Take the Hall inner product in each of the three alphabets. For every \(m\ge1\) and every triple of
partitions \(\boldsymbol\lambda=(\lambda_1,\lambda_2,\lambda_3)\) of
\(m\), \begin{equation}\label{cont:c20:eq:2}
\boxed{
 h_{\boldsymbol\lambda}(t)=
 \left\langle s_{\lambda_1}s_{\lambda_2}s_{\lambda_3},
                  \mathbb H_m(t,t^{-1})\right\rangle
 \in\mathbb Z_{\ge0}[t,t^{-1}].
 }
\end{equation} The alphabets in the three Schur factors are independent.

\end{theorem}
\begin{proof} On a sphere with three punctures consider rank-\(m\) local systems. At puncture \(i\), choose one scalar eigenvalue and
unipotent Jordan type \(\mu_i=\lambda_i'\). Choose the product of the
three scalar eigenvalues to be a primitive \(m\)-th root of unity. Their
total determinant is one; on any common invariant subspace of dimension
\(0<r<m\), the product of determinants would be that primitive root to
the \(r\)-th power, hence is not one. Thus the tuple is generic in the
sense required by Ballandras and Letellier, for every triple of partitions.

Let \(X_{\boldsymbol\mu}\) be the affine quotient by simultaneous conjugation of triples in the prescribed conjugacy-class closures in \(\mathrm{GL}_m(\mathbb C)\) whose product is the identity. Its expected complex dimension \[
 d=m^2+2-\sum_{i=1}^{3}\sum_j(\lambda_i)_j^2
\] is even. If the variety is empty its intersection-cohomology Poincaré and \(E\)-polynomials are
zero, and the argument still applies.

Ballandras's theorem gives \begin{equation}\label{cont:c20:eq:3}
P_c(X_{\boldsymbol\mu};v)
 =v^d
  \left\langle s_{\lambda_1}s_{\lambda_2}s_{\lambda_3},
                     \mathbb H_m^{\rm HLV}(-1,v)\right\rangle.
\end{equation} The right side is an even function of \(v\), by \eqref{cont:c20:eq:1} and evenness of
\(d\). The left side has coefficients
\(\dim IH_c^j(X_{\boldsymbol\mu})\), with no alternating sign. Therefore
\begin{equation}\label{cont:c20:eq:4}
IH_c^{2j+1}(X_{\boldsymbol\mu})=0.
\end{equation}

The compactly supported intersection-cohomology \(E\)-polynomial is an
alternating sum of its Hodge numbers. Equation \eqref{cont:c20:eq:4} removes every
negative cohomological sign. Letellier's theorem says that this
polynomial depends only on the product of the two Hodge variables and,
with that product denoted \(t\), equals \begin{equation}\label{cont:c20:eq:5}
E^{ic}(X_{\boldsymbol\mu};t)
 =t^{d/2}
  \left\langle s_{\lambda_1}s_{\lambda_2}s_{\lambda_3},
             \mathbb H_m^{\rm HLV}(\sqrt t,1/\sqrt t)
  \right\rangle .
\end{equation} To check its sign convention explicitly, the type has one pair
\((1,\mu_i)\) in each of three punctures. Letellier's exponent is
\(3m+\sum_i|\mu_i|=6m\), so its prefactor is \(+1\). His interchange
symmetry in the two variables allows their order in \eqref{cont:c20:eq:5}.

All coefficients of the \(E\)-polynomial in its two Hodge variables are
nonnegative by \eqref{cont:c20:eq:4}. Since it depends only on their product, its
coefficients as a polynomial in \(t\) are nonnegative integers. Dividing
\eqref{cont:c20:eq:5} by \(t^{d/2}\) proves \eqref{cont:c20:eq:2}. \end{proof}

The conclusion is Schur positivity. The elementary expansion need
not be coefficientwise positive as a Laurent polynomial: its
coefficient of \(e_3(X_1)e_3(X_2)e_3(X_3)\) in degree three is $M-1=t+t^{-1}-3$.

\paragraph*{The connected representations}\label{cont:c20:genuine-connected-representations}

Equation \eqref{cont:c20:eq:2} supplies a finite ordinary \(\mathbb Z\)-graded rational
representation \(U_m\) of \(S_m^3\), defined explicitly by \begin{equation}\label{cont:c20:eq:6}
U_m[j]=\bigoplus_{\boldsymbol\lambda}
 [t^j]h_{\boldsymbol\lambda}(t)\,
 S^{\lambda_1}\boxtimes S^{\lambda_2}\boxtimes S^{\lambda_3}.
\end{equation} The grading may have negative degrees; it is not a super grading. Let
\(B_t\) act as the positive scalar \(t^j\) on degree \(j\). To implement \(\omega\) on each of the three alphabets, set \[
 E_m=U_m\otimes
        (\operatorname{sgn}_m\boxtimes\operatorname{sgn}_m
                                  \boxtimes\operatorname{sgn}_m).
\] Its graded character is \begin{equation}\label{cont:c20:eq:7}
\operatorname{ch}_tE_m
 =(\omega\otimes\omega\otimes\omega)
                       \mathbb H_m(t,t^{-1})
 =\sum_{\nu_1,\nu_2,\nu_3}
 C_{m;\nu_1,\nu_2,\nu_3}(M)\,
 h_{\nu_1}h_{\nu_2}h_{\nu_3}.
\end{equation} The last expansion can have negative coefficients, but the first
description realizes the same character on an ordinary graded space. Thus the signed elementary terms can be regrouped before taking the global
trace.

\paragraph*{The graded trace formula}\label{cont:c20:a-genuine-ordinary-graded-model-for-the-complete-fusion-trace}

Fix any three formal sources, with the induced modules
\((\mathcal V_i,A_i)\) of \eqref{cont:c15:eq:1}. We now keep the block sizes and sum over their internal partitions. For each multiset of positive block
sizes \(\mathbf m=(m_B)\) summing to \(N\), put \[
 H=\prod_BS_{m_B},\quad G=\prod_{r\ge1}S_{\#\{B:m_B=r\}},
 \quad \mathcal E_{\mathbf m}=\bigotimes_B E_{m_B}.
\] The group \(G\) permutes equal-size block factors by ordinary tensor
permutation. It acts on all three coordinate copies of \(H\)
simultaneously.

Let \[
 \mathcal V=\mathcal V_1\boxtimes\mathcal V_2
                         \boxtimes\mathcal V_3,\qquad
 A=A_1\boxtimes A_2\boxtimes A_3.
\] Decompose the restriction of \(\mathcal V\) to \(H^3\) into coarse blocks indexed by triples of double cosets in \(\prod_i H\backslash W/H_i\), as in \eqref{cont:c15:eq:4} with \(J_i=H\). The projected source-coordinate sums are constant on each block.
Let \(P_0\) insert the exact central-charge test and the
balanced-coordinate condition \eqref{cont:c15:eq:6} on each atom block. It commutes
with \(H^3\) and \(G\). With \(j\) running over one period of \(A\), use the stable projector \[
 P_\infty=\prod_j A^jP_0A^{-j}
          =P_0A^{-1}P_0A
\] from Lemma~\ref{cont:c15:lem:two-time}, and put \(\mathcal V_\infty=P_\infty\mathcal V\). This is
a genuine module for \(H^3\rtimes G\), stable under \(A\).

Define the genuine graded space \begin{equation}\label{cont:c20:eq:8}
\mathcal T_{\mathbf m}
 =\left(
    \operatorname{Hom}_{H^3}
         (\mathcal V_\infty,\mathcal E_{\mathbf m})
       \otimes\varepsilon
   \right)^G,\qquad
 \varepsilon(g)=\operatorname{sgn}_{S_N}(g).
\end{equation} On the Hom space \(A^\#\) acts by precomposition, \(A^\#f=f\circ A\), and \(B_t\) by postcomposition, \(f\mapsto B_t\circ f\). Both commute with the group actions and preserve the grading.

\begin{theorem}[The ordinary graded trace]\label{cont:c20:thm:trace} \begin{equation}\label{cont:c20:eq:9}
\boxed{
 N_{\lambda_1\lambda_2}^{\ \lambda_3}
 =\sum_{\mathbf m}
   \operatorname{tr}\!\left(B_tA^\#
                    \mid\mathcal T_{\mathbf m}\right).
 }
\end{equation} There is no supertrace in this formula, and every
\(\mathcal T_{\mathbf m}\) is a genuine finite graded space. The
possible remaining sign is the character value of the finite-order
operator \(A^\#\).

\end{theorem}
\begin{proof} The precise wreath-character identity used for the
regrouping is as follows. Write \(\operatorname{tr}_t\) for the sum of degree-\(j\) traces weighted by \(t^j\). For a graded representation \(E\) of a finite
group \(K\), its ordinary tensor power is a representation of
\(K\wr S_r\), and \begin{equation}\label{cont:c20:eq:9a}
\operatorname{tr}_t((k_1,\ldots,k_r;g)\mid E^{\otimes r})
 =\prod_{C=(i_1\cdots i_d)\in\operatorname{Cyc}(g)}
      \operatorname{tr}_{t^d}(k_{i_d}\cdots k_{i_1}\mid E).
\end{equation} Choose one consistent order of the return product; its conjugacy
class is unchanged by rotating the cycle. The identity follows by
contracting the tensor indices around each cycle, degree by degree.

This tensor power operation \(P_r(E)=E^{\otimes r}\) with its wreath product action extends to the graded representation Grothendieck
group by the usual induction identity \begin{equation}\label{cont:c20:eq:9b}
P_r(E+F)=\bigoplus_{a+b=r}
 \operatorname{Ind}_{K\wr(S_a\times S_b)}^{K\wr S_r}
       (P_a(E)\boxtimes P_b(F)),
\end{equation} where \(K\wr(S_a\times S_b)\) denotes \(K^r\rtimes(S_a\times S_b)\).
For a negative summand the extension is computed using a finite super
representation and Koszul tensor permutation. A \(d\)-cycle of an odd
one-dimensional summand has permutation sign \((-1)^{d-1}\) and
supertrace sign \((-1)^d\), whose product is \(-1\). Thus its cycle
contribution is the negative Adams value, independently of \(d\),
exactly as required by \eqref{cont:c20:eq:9a} for a virtual character. This is why the
virtual Young expansion may be used here without replacing the genuine
ordinary tensor power by a naive signed ungraded power.

Apply \eqref{cont:c20:eq:9a}--\eqref{cont:c20:eq:9b} with \(K=S_m^3\) and \begin{equation}\label{cont:c20:eq:9c}
[E_m]=\sum_{\boldsymbol\nu}
   C_{m;\boldsymbol\nu}(t+t^{-1}-2)
   [\operatorname{Ind}_{S_{\nu_1}}^{S_m}{\bf1}
       \boxtimes\operatorname{Ind}_{S_{\nu_2}}^{S_m}{\bf1}
       \boxtimes\operatorname{Ind}_{S_{\nu_3}}^{S_m}{\bf1}].
\end{equation} The right side is a Grothendieck equality. Equations \eqref{cont:c20:eq:9a}--\eqref{cont:c20:eq:9b} show
that, on a \(d\)-cycle, its coefficient is exactly
\(C_{m;\boldsymbol\nu}(t^d+t^{-d}-2)\), while its three permutation
characters are evaluated on the three return products. Induction in \eqref{cont:c20:eq:9b}
partitions the equal-size atoms by their decorations; its stabilizers
are precisely the groups permuting identical decorated atoms in Theorem~\ref{cont:c14:thm:strata}.
Therefore subsequent finite group averaging has exactly those decoration
automorphism denominators. This proves compatibility with both Adams
operations and the normalizer average, rather than merely an equality of
unpermuted characters.

Now expand \eqref{cont:c20:eq:9c} in Young permutation characters. Frobenius reciprocity
identifies the corresponding Hom space with the dual of the source
\((J_1,J_2,J_3)\)-invariant space. The coarse balanced projector has the
same scalar on every such finer invariant block: it only uses the sums
on the coarse atoms.

For a \(d\)-cycle of equal-size atoms, the ordinary cyclic tensor trace
on the connected factors is their character at \(t^d\), with the
products of the local permutations around that cycle as its arguments.
Thus \eqref{cont:c20:eq:7} gives exactly \(C_{m;\nu_1,\nu_2,\nu_3}(M_d)\) times the three
Young permutation characters at those return permutations. Expanding all
cycles is the same decoration sum as Theorem~\ref{cont:c14:thm:strata}. Grouping by block sizes
before choosing the internal connected decorations accounts for the same
automorphism denominators, by the ordinary cycle-index identity.

The character \(\varepsilon\) contributes \((-1)^{m(d-1)}\) on a
\(d\)-cycle of size-\(m\) blocks. This is precisely the coordinate sign \eqref{cont:c14:eq:12}; the three local sign twists were already included in \eqref{cont:c20:eq:7}. No
Koszul sign is introduced. On the source dual the group trace is
\(\operatorname{tr}(L_g^{-1}A)\), with the required inverse. By the
stable-projection identity of Lemma~\ref{cont:c15:lem:stable}, this is the normalized mixed Fourier
average. Averaging over \(G\) therefore reproduces Theorem~\ref{cont:c14:thm:strata} term for term
after its exact regrouping. This proves \eqref{cont:c20:eq:9}. \end{proof}

The two-time projector in \eqref{cont:c20:eq:8} retains all torsion and central-charge
conditions. It has not been replaced by a real-vector-space condition or
by a dimension count that drops the Fourier phase.

\paragraph*{Nonnegativity for sources supported on fixed states}\label{cont:c20:uniform-nonnegativity-for-every-untwisted-resolved-source}

Call a formal source record \emph{untwisted} when every primitive
ordered-state orbit has length one. Equivalently its canonical transport
\(g_i\) is the identity; it is an ordinary orbit in \(D_e\) with an
arbitrary irreducible resolution of its Young stabilizer. These include
all fixed-coset labels indexed by nonhook partitions and all noncentral reflection-wall configurations in the
identity sector.

\begin{theorem}[Fusion positivity for fixed-state sources]\label{cont:c20:thm:fixed-positive} If all three formal source records are
untwisted, then for every rank \(N\) and mass \(M\ge1\), \[
 N_{\lambda_1\lambda_2}^{\ \lambda_3}\in\mathbb Z_{\ge0}.
\] This is independent of actual VOA recognition.

\end{theorem}
\begin{proof} For these sources \(A_i=1\), including on every source
Specht factor. Thus \(A^\#=1\) in \eqref{cont:c20:eq:9}. Each summand is the graded
dimension \[
 \sum_j\dim\mathcal T_{\mathbf m}[j]\ t^j,
\] which is nonnegative because \(t>0\). Integrality is the independent
Theorem~\ref{cont:c14:thm:integral}. Charge-incompatible triples give the zero space.
\end{proof}

For three fixed-coset sources, now write \(a_i\in P/Q\) for the displacements from the vacuum, so their cosets are \(\rho+a_i+Q\) and their charges are \(M(\rho+a_i)+Q\). The formula has a concise
symmetric-function form. Put \(\beta=a_1+a_2-a_3\in P/Q\), of order
\(h\). The central condition is \(M\beta=0\). If it holds, the balance
condition allows precisely atom sizes divisible by \(h\), since a
fixed-coset coordinate has constant fractional part. The entire
fixed-source fusion tensor is therefore the degree-\(N\) Schur tensor of
\begin{equation}\label{cont:c20:eq:10}
(\omega\otimes\omega\otimes\omega)
 \operatorname{Exp}\!\left(
       \sum_{\substack{m\ge1\\h\mid m}}
              \mathbb H_m(t,t^{-1})
                 \right).
\end{equation} Its positivity follows from \eqref{cont:c20:eq:2} and the ordinary diagonal
wreath-product construction of the plethystic exponential. In particular
the argument covers nonsplitting central cases \(\gcd(M,N)>1\), rather
than assuming the central factor splits.

\paragraph*{Cancellation in degree three}\label{cont:c20:the-first-negative-atom-is-removed-by-the-genuine-regrouping}

The degree-three connected representation makes the change explicit. Let
\(\epsilon=s_{111}\) and \(\sigma=s_{21}\). Its Schur character is \begin{equation}\label{cont:c20:eq:11}
\mathbb H_3(t,t^{-1})
 =(t+t^{-1})\epsilon^{\boxtimes3}
   +\sigma\boxtimes\epsilon\boxtimes\epsilon
   +\epsilon\boxtimes\sigma\boxtimes\epsilon
   +\epsilon\boxtimes\epsilon\boxtimes\sigma.
\end{equation} For example, take \(N=6\) with three trivial resolutions at the vacuum coset and two blocks of size three. For these resolutions, the local sign
twist in \eqref{cont:c20:eq:7} selects just the two lines in degrees \(+1,-1\). Two
size-three atoms have coordinate sign equal to the sign of their
interchange, so \eqref{cont:c20:eq:8} selects the exterior square of those two lines. Its
graded dimension is one.

In the elementary-decoration expansion, keeping only the
\((3;(3),(3),(3))\) decoration gives \(((M-1)^2-(M_2-1))/2=1-3M\) by the two permutations of the blocks. Summing
all size-three decorations before taking the two-atom trace gives \[
 \frac{(M+2)^2-(M_2+2)}2=1.
\] Thus the full connected representation gives the exterior
square above. This also follows by substituting $M_2=M^2+4M$
in \eqref{cont:c20:eq:11}. The exact kernel calculation is reproduced in \texttt{checks/verify\_kernel.py}.

\paragraph*{Twisted sources.}\label{cont:c20:exact-limits}
For a twisted record the operator in
\eqref{cont:c20:eq:9} can have negative trace even on an ordinary
representation. Thus Theorem~\ref{cont:c20:thm:trace} leaves a
specific question. How do the traces for different stabilizer
types combine when the source transport is nontrivial? We
return to this question in three and four slots after considering
two positivity statements that hold in arbitrary rank.
\endgroup

\Needspace{12\baselineskip}
\subsection{Positive local Laurent characters}\label{arith:sec:local}
We consider a single column of the normalized character table. For a fixed-coset
source, the local character table has a graded interpretation
which accounts for the signs of its Laurent coefficients.
Transport around a longer cycle changes the formula by a
plethysm. This gives a local version of the distinction between
fixed and twisted states in Section~\ref{cont:untwisted-positivity}.

\subsubsection{The graded realization}
For a partition $\lambda$, put $n(\lambda)=\sum_i(i-1)\lambda_i$, and
write $\lambda'$ for its transpose. Here $f_\lambda(q)$ denotes its type-A
fake degree, the graded multiplicity of $S^\lambda$ in the coinvariant algebra. We use $F^{(m)}_{\pi\kappa}$ for the local quotient previously denoted by $f^{(m)}_{\pi\kappa}$, reserving lower-case $f$ for fake degrees. The fixed-coset table of Theorem~\ref{thm:fixedcentre}, with its explicit charge phase divided out, is
\begin{equation}\label{eq:table}
 F_{\pi\kappa}^{(m)}(t)
 =\frac{(s_\pi*s_\kappa)(t^{-1},t^{-2},\ldots)}
 {s_{\kappa'}(t^{-1},t^{-2},\ldots)}
 =\frac{\sum_\rho g_{\pi\kappa\rho}f_\rho(t^{-1})}
 {f_{\kappa'}(t^{-1})},\qquad \pi,\kappa\vdash m.
\end{equation}
This expression follows from Theorem~\ref{thm:fixedcentre} by
principal specialization of Schur functions.

We use Gordon's convention for the Kostka--Macdonald polynomials
$K_{\pi\kappa}(q,q)$. In the restricted rational Cherednik algebra of
type $A_{m-1}$ at rational-Cherednik parameter zero and any nonzero
reflection parameter, let $L_\kappa$ be the simple head of the graded
baby Verma module $\Delta_\kappa$. Gordon's Theorem 6.4(2) and equations
(9), (17) give \cite{Gordon}
\begin{equation}\label{eq:Gordon}
 [L_\kappa]=\sum_{\pi\vdash m}K_{\pi\kappa}(q,q)[S^\pi],
 \qquad [\Delta_\kappa]=q^{-n(\kappa)}f_\kappa(q)[L_\kappa].
\end{equation}
The Cherednik parameter is unrelated to the Flohr number $t$.
In particular each $K_{\pi\kappa}(q,q)$ is a nonnegative integer
polynomial, because it is a graded multiplicity in a finite-dimensional
module.

\begin{theorem}\label{arith:local-positive}
For every $m\ge1$ and $\pi,\kappa\vdash m$,
\[
 \boxed{F_{\pi\kappa}^{(m)}(t)
 =t^{n(\kappa')}K_{\pi\kappa}(t^{-1},t^{-1})
 \in\Z_{\ge0}[t,t^{-1}].}
\]
Its exponents lie in $[-n(\kappa),n(\kappa')]$, and its value at
$t=1$ is $\dim S^\pi$. Moreover,
\[
 F_{\pi,\kappa'}^{(m)}(t)=F_{\pi\kappa}^{(m)}(t^{-1}).
\]
\end{theorem}
\begin{proof}
As a graded symmetric-group module the baby Verma module is the tensor product of the coinvariant algebra with $S^\kappa$. The coinvariant algebra has graded decomposition
$\sum_\rho f_\rho(q)S^\rho$. Tensoring with $S^\kappa$ and using
self-duality of Specht representations shows that the multiplicity of
$S^\pi$ in $\Delta_\kappa$ is
$\sum_\rho g_{\pi\kappa\rho}f_\rho(q)$. Comparing with
\eqref{eq:Gordon} gives
\[
 \sum_\rho g_{\pi\kappa\rho}f_\rho(q)
 =q^{-n(\kappa)}f_\kappa(q)K_{\pi\kappa}(q,q).
\]
The hook formula \cite[Chapter~I]{Mac} is
\[
 f_\lambda(q)=q^{n(\lambda)}
 \frac{\prod_{j=1}^m(1-q^j)}{\prod_{u\in\lambda}(1-q^{h(u)})}.
\]
Transpose preserves hooks, so
$f_\kappa(q)/f_{\kappa'}(q)=q^{n(\kappa)-n(\kappa')}$.
Divide by $f_{\kappa'}(q)$ and set $q=t^{-1}$ to obtain the formula
and its positivity.

Taking dimensions in \eqref{eq:Gordon} gives
\[
 \Hilb(L_\kappa;q)=(\dim S^\kappa)
 \prod_{u\in\kappa}[h(u)]_q.
\]
Its degree is $\sum_u(h(u)-1)=n(\kappa)+n(\kappa')$.
Nonnegativity of graded multiplicities bounds the degree of each
$K_{\pi\kappa}(q,q)$ by this number and proves the claimed Laurent
interval. The coinvariant algebra is regular at $q=1$, so the quotient
in \eqref{eq:table} becomes $\dim S^\pi$. Finally, with
$b=m(m-1)/2$, the identities
$f_\rho(q^{-1})=q^{-b}f_{\rho'}(q)$ and
$g_{\pi,\kappa',\rho'}=g_{\pi\kappa\rho}$ prove transpose inversion.
\end{proof}

Thus each table entry is the Hilbert series of a graded multiplicity
space, with reversed grading and shift $n(\kappa')$.

\subsubsection{From fixed cosets to arbitrary target columns}
A general column splits into contributions from the cycles of
the target. Each factor is one of the preceding local characters
with the parameter raised to the length of the cycle.
Fix $\pi\vdash N$ at the vacuum coset. Let a target label $\beta$ over a record represented by $s$ have support cycles $C$, lengths $d_C$,
multiplicities $m_C$, and partitions $\kappa_C$. We sum over $\nu_C\vdash m_C$ for each cycle. Set
$\sigma_s=(-1)^{N-\sum_Cm_C}$. The all-column fixed-source formula of Theorem~\ref{thm:allcolumns} gives
\begin{equation}\label{eq:allcolumns}
 \frac{S_{(\rho+Q,\pi),\beta}}{S_{0\beta}}
 =\sigma_s\sum_{(\nu_C)}
 \left\langle s_\pi,\prod_Cs_{\nu_C}\circ p_{d_C}\right\rangle
 \prod_CF_{\nu_C\kappa_C}^{(m_C)}(t^{d_C}).
\end{equation}

\begin{corollary}\label{arith:twisted-local}
Every expression in \eqref{eq:allcolumns} lies in
$\Z[t,t^{-1}]$, including twisted stabilizers. If all $d_C=1$, it
lies in $\Z_{\ge0}[t,t^{-1}]$. Its exponents lie in
\[
 \left[-\sum_Cd_Cn(\kappa_C),\quad
 \sum_Cd_Cn(\kappa_C')\right].
\]
\end{corollary}
\begin{proof}
Plethysm multiplicities are integers and Theorem~\ref{arith:local-positive}
applies to each factor. When every $d_C=1$, the coefficients are
Littlewood--Richardson multiplicities and $\sigma_s=1$.
The exponent bounds add under products.
\end{proof}
For twisted columns the Laurent coefficients can have either
sign. At $t+t^{-1}=M+2$ the values are still algebraic integers,
since $t$ is a unit. The inverse Fourier average needed for
fusion is the additional step in
Section~\ref{cont:independent-integrality}.

\subsection{The formal charged Hecke boundary ring}\label{paperII:sec:boundary-ring}
\label{sec:boundary}
We next consider restriction to the boundary. Recall from
the introduction that the boundary keeps all modules over
the lattice algebra, including the nonlocal ones. For the
arithmetic question we need only the based ring described in Theorem~\ref{thm:RM} and its extension by weight charges.
We describe the neutral part first and then adjoin the
charges in $P/Q$.

\subsubsection{The based ring \texorpdfstring{$R_M(A_r)$}{RM(Ar)}}
Here $T$ denotes a finite abelian group. Let $T=(\Z/M)^N$, $G=\ker(\sum\colon T\to\Z/M)\cong Q/MQ$, and for $w\in S_N$ let $c(w)$ be the number of cycles, $d(w)=N-c(w)$ and $H_w=(1-w)T\subset G$.

\begin{theorem}\label{thm:RM}
For all $M,r\ge1$ there is a based ring $R_M(A_r)$ with basis
\[
 b_{a,w},\qquad w\in S_N,\quad a\in G/H_w ,
\]
realised inside the degree-zero part of the centraliser of $\C T$ in the Yokonuma--Hecke algebra $Y_{M,N}(q)$, $q=\sqrt t$ and $q-q^{-1}=\sqrt M$, with non-negative integral structure constants and
\begin{gather*}
 b_{a,w}^*=b_{-a,w^{-1}},\qquad
 \FPdim b_{a,w}=M^{d(w)/2}t^{\ell(w)/2},\\
 \operatorname{rank}R_M(A_r)=\prod_{i=1}^r(M+i),\qquad
 \FPdim R_M(A_r)=M^rP_{S_N}(t).
\end{gather*}
The elements $z^a=b_{a,1}$, $a\in G$, form the group $Q/MQ$, and $z^ab_{c,w}=b_{a+c,w}$.  For a simple reflection $s$ with root $\alpha_s$, the element $X_s=b_{0,s}$ satisfies the near-group rule
\[
 X_s^2=\sum_{g\in\Z/M}z^{g\alpha_s}+M\,X_s ,\qquad \FPdim X_s=\sqrt{Mt}=t-1=\tfrac12\bigl(M+\sqrt{M(M+4)}\bigr).
\]
\end{theorem}

\begin{proof}
\emph{The algebra.}  The Yokonuma--Hecke algebra $Y=Y_{M,N}(q)$, in its normalised form, is generated by the group algebra of $T$, with basis $z^a$, $a\in T$, and by $g_1,\dots,g_r$ satisfying the braid relations and
\[
 g_iz^a=z^{s_ia}g_i,\qquad g_i^2=1+\sqrt M\,e_ig_i,\qquad e_i=\frac1M\sum_{j\in\Z/M}z^{j(\epsilon_i-\epsilon_{i+1})} .
\]
Write $g_w$ for the product along a reduced expression for $w$. The algebra has the basis $z^ag_w$, $a\in T$, $w\in S_N$.  For a subgroup $H\subset T$ put $e_H=|H|^{-1}\sum_{a\in H}z^a$, and define
\[
 b_{a,w}=M^{d(w)/2}\,z^a\,e_{H_w}\,g_w,\qquad a\in G/H_w .
\]
An element $\sum_wf_wg_w$, $f_w\in\C T$, commutes with $\C T$ exactly when each $f_w$ is invariant under translation by $H_w=(1-w)T$; so the $z^ae_{H_w}g_w$, $a\in G/H_w$, are a basis of the part of the centraliser of $\C T$ of degree zero for the grading of $Y$ by $T/G$.

\emph{Positivity.}  For a partition $\pi$ of $\{1,\dots,N\}$ let $H_\pi\subset T$ be the elements with zero sum on each block and $d(\pi)=N-|\pi|$; then $|H_\pi|=M^{d(\pi)}$, $H_\pi+H_\sigma=H_{\pi\vee\sigma}$ and $e_{H_\pi}e_{H_\sigma}=e_{H_{\pi\vee\sigma}}$; $H_w=H_\pi$ for the cycle partition of $w$.  If permutations $\sigma_1\cdots\sigma_n=1$ generate a group with $c$ orbits, then
\begin{equation}\label{eq:genus}
 \sum_id(\sigma_i)\ge2(N-c):
\end{equation}
replace each cycle by a minimal word in transpositions; along the resulting word, which starts and ends at the identity, joins and splits of cycles occur equally often, and there are at least $N-c$ joins.  Now fix a reduced word $u=s_1\cdots s_L$, with subscripts here indicating positions in the word, and expand $g_ug_v$ by $g_sg_x=g_{sx}$ if $\ell(sx)>\ell(x)$ and $g_sg_x=g_{sx}+\sqrt M\,e_{H_s}g_x$ otherwise.  A term of the expansion is a choice of a set $J=\{j_1<\dots<j_n\}$ of steps at which the second summand is taken; with $\tau_j=(s_1\cdots s_{j-1})s_j(s_1\cdots s_{j-1})^{-1}$ its permutation is $w=\tau_{j_1}\cdots\tau_{j_n}uv$, and moving all the averages to the left gives, with the normalisations of $b_{0,u}$ and $b_{0,v}$,
\[
 M^{(d(u)+d(v)+n)/2}\,e_{H_\pi}g_w=M^{g_*}\sum_{x\in H_\pi/H_w}b_{x,w},\qquad g_*=\tfrac12\bigl(d(u)+d(v)+n+d(w)\bigr)-d(\pi),
\]
where $\pi$ is the orbit partition of $\langle u,v,\tau_{j_1},\dots,\tau_{j_n}\rangle$.  The exponent $g_*$ is an integer by parity of permutations and non-negative by \eqref{eq:genus}.  So the structure constants are non-negative integers; translation by $G$ gives all products, and associativity is inherited from $Y$.

\emph{Duality, dimensions, rank.}  Use the involution $(z^a)^*=z^{-a}$, $g_i^*=g_i$. Let $\tau$ be the trace given by the coefficient of $1$.  Then
\[
 \tau\bigl((z^ag_u)(z^bg_v)^*\bigr)=\delta_{u,v}\delta_{a,b},\qquad\text{so}\qquad \tau(b_{a,u}b_{b,v}^*)=\delta_{u,v}\,\delta_{a+H_u,\,b+H_u},
\]
which gives the based-ring structure with $b_{a,w}^*=b_{-a,w^{-1}}$.  The character $z^a\mapsto1$, $g_i\mapsto q$ is positive on the basis, hence is the Frobenius--Perron dimension, with value $M^{d(w)/2}q^{\ell(w)}$ on $b_{a,w}$.  There are $M^{c(w)-1}$ cosets over $w$, and $\sum_wM^{c(w)}=M(M+1)\cdots(M+N-1)$ gives the rank; the sum of the squares of the dimensions is $\sum_wM^{c(w)-1}M^{d(w)}t^{\ell(w)}=M^rP_{S_N}(t)$.  For a simple reflection $s=s_i$, $H_s$ is generated by $\epsilon_i-\epsilon_{i+1}$ and
\[
 b_{0,s}^2=Me_{H_s}\bigl(1+\sqrt M\,e_{H_s}g_s\bigr)=\sum_{g\in\Z/M}z^{g\alpha_s}+Mb_{0,s}.\qedhere
\]
\end{proof}

The charges $z^a$ and the $r$ root elements $X_s$ generate the based ring under products and passage to simple constituents; $X_sX_{s'}=X_{s'}X_s$ for non-adjacent roots, and for adjacent roots $X_sX_{s'}X_s$ and $X_{s'}X_sX_{s'}$ have the same support on the longest element of the rank-two parabolic.  For $M=1$ the ring is the Fibonacci--Hecke ring, with basis $h_w$ and $h_sh_w=h_{sw}$ or $h_{sw}+h_w$ according as $\ell(sw)=\ell(w)\pm1$; for $r=1$ it is the near-group ring $\Z_M+M$; for $M=r=2$ it has rank twelve and dimension $180+100\sqrt3$.  For $r\ge2$ a categorification cannot be braided, since $X_sX_{s'}\ne X_{s'}X_s$ for adjacent roots.

\begin{proposition}[Fourier blocks]\label{prop:blocks}
For a colouring $c\in(\Z/M)^N$ let $m_a$ be the number of entries equal to $a$.  The class $[c]$ is taken modulo common shifts, which relabel the colours simultaneously. Then
\[
 R_M(A_r)\otimes\C\cong\bigoplus_{[c]\in(\Z/M)^N/\langle(1,\dots,1)\rangle}\ \bigotimes_{a}H_{m_a}(t),
\]
with $H_m(t)$ the Hecke algebra of $S_m$ at parameter $t$.  The irreducible representations are labelled by $([c],(\lambda_a\vdash m_a)_a)$, of dimension $\prod_af^{\lambda_a}$, where $f^\lambda=\dim S^\lambda$, and formal codegree
\[
 f_{[c],\lambda}=M^r\prod_a s_{\lambda_a}(t),\qquad s_\lambda(t)=t^{-n(\lambda)}\prod_{\square\in\lambda}[h(\square)]_t,
\]
where $n(\lambda)=\sum_i(i-1)\lambda_i$, $[m]_t=1+t+\dots+t^{m-1}$ and $h(\square)$ is the hook length.
\end{proposition}

\begin{proof}
For $c\in(\Z/M)^N$ let $E_c\in\C T$ be the idempotent of the character of $T$ with colours $c$.  By the isomorphism theorem for Yokonuma--Hecke algebras \cite[Theorem~3.1]{JP}, $E_cYE_c\cong\bigotimes_aH_{m_a}(t)$, the Hecke algebra of the Young subgroup of positions of equal colour.  The centraliser of $\C T$ is $\bigoplus_cE_cYE_c$, and its part of degree zero is the fixed algebra of the simultaneous shift of all colours, which permutes the summands freely; this gives the decomposition.  Since $\tau(E_c)=M^{-N}$, the trace of $R_M(A_r)$ on a block is $M^{-r}$ times the canonical trace of the Hecke algebra, whose Schur elements are the $s_\lambda(t)$; the formal codegree of a representation is the reciprocal of its weight in the trace.
\end{proof}

\subsubsection{The weight-torus completion}
Extending the root charges $Q/MQ$ to all weight charges $P/MQ$
gives the ring
\[
 \widetilde R_M(A_r)=\Z[P/MQ]\otimes_{\Z[Q/MQ]}R_M(A_r),\quad
 \operatorname{rank}=N\prod_{i=1}^r(M+i),\quad \FPdim=NM^rP_{S_N}(t).
\]
It is graded by $P/Q$ with neutral part $R_M(A_r)$, and its invertible basis elements are the group $P/MQ$.

\subsubsection{The charged Hecke fusion rule}\label{detail:ring-rules}
For the restriction calculation it is useful to write the
neutral multiplication inside a Yokonuma--Hecke algebra. Here
$n=N$, $E=(\mathbb Z/M)^n$ and $T=\ker(\sum:E\to\mathbb Z/M)$,
so the former $T$ is now $E$ and the former $G$ is now $T$. Put
$H_w=(1-w)E$ and $d(w)=n-c(w)$, with $c(w)$ the number of cycles.
In the neutral ring write $B_{g,w}$ for $b_{g,w}$, with $g\in T/H_w$.
In the normalized Yokonuma--Hecke algebra with coordinate torus $z^a$,
write $e_H=|H|^{-1}\sum_{a\in H}z^a$, and use the braid generators
$h_i$ (previously $g_i$) satisfying $h_i z^a=z^{s_i a}h_i$ and
$h_i^2=1+\sqrt M e_{H_{s_i}}h_i$. The basis and product are
\[
 B_{g,w}=M^{d(w)/2}z^g e_{H_w} h_w ,
 \qquad B_{g,u}B_{h,v}\ \text{computed in this algebra}.
\]
Theorem~\ref{thm:RM} gives nonnegative integral
coefficients; its algorithm resolves each length descent by the
quadratic relation. The rank is $\prod_{j=1}^{n-1}(M+j)$, with positive
dimensions $M^{d(w)/2}t^{\ell(w)/2}$.

\Needspace{12\baselineskip}
\subsection{Positivity of restriction to the charged Hecke ring}\label{arith:sec:restriction}
For each resolved Fourier label $X$ we seek the multiplicity
of a boundary basis element of charge $a$ and permutation $w$.
The formula for this number is a character sum. When $w$ has
minimal length in its conjugacy class we rewrite it as a sum
over assignments of primitive orbits to cycles. For general $w$
a recursion in the charged Hecke algebra reduces the length
while preserving positivity. Both steps keep the class in $P/Q$
and the multiplicities of coincident states.

\subsubsection{The restriction coefficients}\label{formal-definitions}

Put \(W=S_N\), \(Q=A_{N-1}\), \(P=Q^*\), \(G=P/MQ\) (now the full group of weights modulo \(MQ\)), and
\(t+t^{-1}=M+2\), with \(t>1\). Let
\(R=\widetilde R_M(A_{N-1})\otimes\mathbb C\) be the independently
defined based boundary algebra, with basis \(b_{a,w}\) for \(w\in W\), \(a\in G/H_w\), \(H_w=(1-w)G\), and trace
\(\tau(b)=\delta_{b,1}\). Its colored Hecke representations are denoted
\(E=(g,\boldsymbol\mu)\). Here \(g\in G\) gives the character \(a\mapsto e^{2\pi i((a,\rho)+(a,g)/M)}\) in the marked convention. The colours \(c\) are the residues of its coordinates modulo \(M\), with \(\mu_c\) a partition of the multiplicity of \(c\). Writing \(\mathfrak s_\lambda=s_\lambda\) for the Schur element of Proposition~\ref{prop:blocks}, we have formal codegrees \[
 f_E=|G|\prod_c\mathfrak s_{\mu_c}(t).
\tag{\thesubsection.1}\label{arith:restriction:eq:1}
\] These are the algebraic block and trace formulas of Proposition~\ref{prop:blocks} and its weight-torus completion.

Write \(X=(p,\boldsymbol\pi)\) for a label of Definition~\ref{def:labels}, with \(p\) its charged record. The record \(p\) has primitive ordered-state
orbits \(o\) of lengths \(l_o\) and multiplicities \(r_o\). The resolution \(\boldsymbol\pi\) consists of partitions
\(\pi_o\vdash r_o\). Let \(c_p\in P/Q\) be its source charge, and let
\(\sigma_o\in\mathbb Q/\mathbb Z\) be the sum of the first state
coordinates around orbit \(o\). The sum of the second coordinates is the
same.

Use the formal grafted matrix \(S\) of Theorem~\ref{thm:S}, with
the vacuum array in \eqref{paperII:eq:vacuum-positive}, the negative
Fourier kernel \eqref{eq:S} and the duality of
Proposition~\ref{prop:labelfacts}(4). The identity-record column of
\(E=(g,\boldsymbol\mu)\) is the label at \(z_g=g/M-\rho+Q\), with
partitions \(\boldsymbol\mu\) on the equal-coordinate blocks. Denote this label by \(X_{z_g,\boldsymbol\mu}\). To recover a central element from its values on the Hecke simples, set \[
 a_E(X)=\frac{S_{X,X_{z_g,\boldsymbol\mu}}}
               {S_{0,X_{z_g,\boldsymbol\mu}}},\qquad
 F_X=\sum_E a_E(X)e_E\in Z(R),
\tag{\thesubsection.2}\label{arith:restriction:eq:2}
\] where \(e_E\) are the central primitive idempotents of \(R\). The
denominator is nonzero by the principal specialization in Theorem~\ref{thm:localhecke}(1).
The coefficient of \(b_{a,w}\) in \(F_X\) is obtained by the trace pairing. With \(\chi_E\) the character of \(E\), put \[
 n_X(a,w)=\tau(F_Xb_{a,w}^*)
       =\sum_E a_E(X)\frac{\overline{\chi_E(b_{a,w})}}{f_E}.
\tag{\thesubsection.3}\label{arith:restriction:eq:3}
\] No central object with this label, and no categorical forgetful
functor, is assumed in \eqref{arith:restriction:eq:2}--\eqref{arith:restriction:eq:3}.

The two external character inputs are Ram's Hecke Frobenius formula
\cite[Theorem~4.14]{Ram} and the nonincreasing simple-conjugation
reduction of He--Nie \cite[Theorem~3.1(1)]{HeNie}.

\begin{lemma}[The genuine source trace]\label{arith:source-trace}
As in \eqref{cont:c15:eq:1}, choose a representative of \(p\), \(s=(X_0,g_pX_0)\), its strict stabilizer
\[
 H_p=\prod_o(S_{r_o})^{l_o},
 \qquad E_p=\bigotimes_o(S^{\pi_o})^{\otimes l_o},
\]
and the canonical representative \(g_p\), whose return on each
coordinate block is the identity. Write \(\pi\) for the action of \(H_p\) on \(E_p\). Let \(T_p\) permute equal tensor
factors so that
\(T_p\pi(h)T_p^{-1}=\pi(g_phg_p^{-1})\).
On \(\mathcal V=\operatorname{Ind}_{H_p}^W E_p\), in the convention
\([uh,v]=[u,\pi(h)v]\), define
\[
 A[u,v]=[ug_p,T_p^{-1}v].
\]
This is a finite-order operator commuting with \(W\). The formal
source array \(m(X)\), the vector \(\lambda^X\) of Definition~\ref{def:labels}, is
\[
 m(X)_{w,y}=
 \sum_{\substack{uH_p\in W/H_p\\uX_0=y}}
 \operatorname{tr}\bigl(L_w^{-1}A
          \text{ on the diagonal fibre at }uH_p\bigr).
\]
\end{lemma}
\begin{proof}
The covariance of \(T_p\) makes \(A\) well defined under the induction
relation. Both the canonical block permutation and its tensor-factor
action have finite order, and right transport commutes with the left
\(W\)-action. A diagonal contribution occurs precisely when
\(w^{-1}ug_p=uh\) for some \(h\in H_p\); its endomorphism is
\(\pi(h)T_p^{-1}\). The cyclic tensor-trace identity identifies its
trace with the twisted character of the inverse of \(u^{-1}wu\).
Symmetric-group characters are real and invariant under inversion,
so this is exactly the defining source coefficient. There is no
additional multiplicity: \(uH_p\) is the ordered pair \(us\); for
a fixed sector and first coordinate its second coordinate is forced
to be \(wy\). This proves the formula.
\end{proof}

\subsubsection{Allocating orbits to cycles of a minimal representative}\label{a-positive-allocation-formula-for-minimal-conjugacy-elements}

Suppose first that \(w\) is a product of Coxeter elements on disjoint
consecutive intervals \(B\). Write \(L_B=|B|\), \(d=N-\#\{B\}\), and \[
 J=\prod_B S_{L_B}.
\tag{\thesubsection.4}\label{arith:restriction:eq:4}
\] Thus \(\ell(w)=d(w)=d\). For a matrix of nonnegative integers
\(\mathbf m=(m_{B,o})\), interpret \(m_{B,o}\) as the number of copies of the whole orbit \(o\) assigned to interval \(B\). We impose \[
 \sum_Bm_{B,o}=r_o\quad\text{for every }o,\qquad
 \sum_o l_om_{B,o}=L_B\quad\text{for every }B.
\tag{\thesubsection.5}\label{arith:restriction:eq:5}
\] The boundary cycles \(B\) are distinguished, including cycles of
equal length. Define \(\mathcal A_{p,a,w}\) to be the matrices
satisfying \eqref{arith:restriction:eq:5} and the two charge conditions \[
 a+c_p-M\rho=0\quad\text{in }P/Q,
\tag{\thesubsection.6}\label{arith:restriction:eq:6}
\] and, for each \(B\), \[
 \frac1M\sum_{i\in B}a_i-\sum_{i\in B}\rho_i
                +\sum_o m_{B,o}\sigma_o=0
                  \quad\text{in }\mathbb Q/\mathbb Z.
\tag{\thesubsection.7}\label{arith:restriction:eq:7}
\] Representatives of \(a\in G/H_w\) may be used in \eqref{arith:restriction:eq:7}: changing one by
\(MQ\) or \(H_w\) does not change the condition.

For a partition \(\pi\vdash r\) and a composition \(\mathbf m\) of
\(r\), write \[
 K_{\pi,\mathbf m}
       =\dim(S^\pi)^{\prod_B S_{m_B}}.
\tag{\thesubsection.8}\label{arith:restriction:eq:8}
\] This is the usual Kostka number, with zero parts allowed and omitted
from the Young subgroup.

\begin{theorem}[Positive minimal-class restriction]\label{arith:minimal-restriction}

For every formal label \(X=(p,\boldsymbol\pi)\), every mass, and every
\(a,w\) as above, \[
 \boxed{\displaystyle
 n_X(a,w)=
      \sum_{\mathbf m\in\mathcal A_{p,a,w}}
            \prod_o K_{\pi_o,(m_{B,o})_B}.}
\tag{\thesubsection.9}\label{arith:restriction:eq:9}
\] In particular this is a nonnegative integer, without (H4).
\end{theorem}
\begin{proof}
\textit{Cancellation of the Hecke and lattice factors.}

Use \(q=t^{-1}\) for the symmetric functions and \(q_0=\sqrt t\) for the normalized braid generators. Let \(H_g\le W\) permute coordinates of the same colour of \(g\), and let \(H_w^\perp\le G\) denote the annihilator for \((a,g)/M\) modulo one. The average over \(H_w\) in \(b_{a,w}\) annihilates the character indexed by \(g\) unless \(g\in H_w^\perp\). In that case \(J\subseteq H_g\). Write \(\chi_{\boldsymbol\mu,t}\) for the Hecke character with generators \(T_s\) of eigenvalues \(t,-1\), and \(\chi^{\boldsymbol\mu}\) for the symmetric-group character. Then \[
 \chi_E(b_{a,w})
    =\chi_g(a)(1-q)^d\chi_{\boldsymbol\mu,t}(T_w),\qquad
 \chi_g(a)=e^{2\pi i((a,\rho)+(a,g)/M)}.
\tag{\thesubsection.10}\label{arith:restriction:eq:10}
\] Applying Theorems~\ref{thm:S} and \ref{thm:localhecke} to the identity-record column gives the Fourier and vacuum formulas
\[
 S_{X,X_{z_g,\boldsymbol\mu}}
  =\frac1{|H_g|}\sum_{h\in H_g}
       \frac{\chi^{\boldsymbol\mu}(h)}{v_h}
       \sum_{y\in D_h}m(X)_{h,y}
                   e^{-2\pi i(y,K_hz_g)},
\tag{\thesubsection.11}\label{arith:restriction:eq:11}
\] and \[
 \begin{aligned}
 v_h^{-1}&=C\prod_{D\in\operatorname{Cyc}(h)}(1-q^{|D|})^{-1},
       &C&=\sqrt{M/N}\,t^{-N/2},\\
 f_ES_{0,X_{z_g,\boldsymbol\mu}}
       &=|G|\epsilon_gC(1-q)^{-N},
       &\epsilon_g&=e^{-2\pi i(\rho,g-M\rho)}.
 \end{aligned}
\tag{\thesubsection.12}\label{arith:restriction:eq:12}
\]

Define a class function on \(J\) by \[
 \varphi_w(h)=
   \prod_B\frac{\prod_{D\in\operatorname{Cyc}(h|_B)}
                             (t^{|D|}-1)}{t-1}.
\tag{\thesubsection.13}\label{arith:restriction:eq:13}
\] Ram's formula gives, as a class function on \(H_g\), \[
 \sum_{\boldsymbol\mu}
     \chi_{\boldsymbol\mu,t}(T_w)
                    \chi^{\boldsymbol\mu}
       =\operatorname{Ind}_J^{H_g}\varphi_w.
\tag{\thesubsection.14}\label{arith:restriction:eq:14}
\] For completeness, its normalization follows from \[
 Q_L(X;t)=\frac1{t-1}[z^L]
    \exp\left(\sum_{j\ge1}
                    (t^j-1)p_j(X)z^j/j\right).
\] Here \(X\) is an alphabet and \(L\) the length of one interval. The power-sum coefficient at cycle type \(\eta\vdash L\) is
\(z_\eta^{-1}\prod_{d\in\eta}(t^d-1)/(t-1)\). Taking the product over
the cycles on the separate intervals \(B\), with \(z_\eta\) the centralizer order at type \(\eta\), is induction from \(J\), proving \eqref{arith:restriction:eq:14}. The Hecke
characters of any Coxeter element of an interval agree with this
formula: moving a first generator to the end is conjugation by an
invertible Hecke generator, and these moves and commuting disjoint
generators connect the Coxeter orders in type A.

For fixed \(g\), the remaining \((h,y)\)-sum in \eqref{arith:restriction:eq:11} is a class function
on \(H_g\). Thus Frobenius reciprocity replaces its average against \eqref{arith:restriction:eq:14}
by the average over \(J\). For every \(h\in J\), \[
 \frac{\varphi_w(h)}{v_h}
       =\frac{C t^N}{(t-1)^{\#\{B\}}},
\tag{\thesubsection.15}\label{arith:restriction:eq:15}
\] independently of its cycle type. Consequently all positive scalar
factors in \eqref{arith:restriction:eq:3} reduce to \[
 \frac{(1-q)^{N+d}t^N}
            {|G|(t-1)^{N-d}}
       =\frac{M^d}{|G|}.
\tag{\thesubsection.16}\label{arith:restriction:eq:16}
\] The remaining factor \(M^d/|G|\) will cancel the size of the annihilator in the charge sum.

For a contributing \((h,y)\), the remaining phase is exactly \[
 \chi_g(a)^{-1}\epsilon_g^{-1}
         e^{-2\pi i(y,K_hz_g)}
 =e^{2\pi i(M\rho-a-K_hy,g)/M}
       e^{-2\pi i(\rho,a+M\rho-K_hy)}.
\tag{\thesubsection.17}\label{arith:restriction:eq:17}
\] Summing \(g\in H_w^\perp\) forces \[
 a=M\rho-K_hy\pmod{H_w}
\tag{\thesubsection.18}\label{arith:restriction:eq:18}
\] and contributes \(|G|/M^d\). The second phase in \eqref{arith:restriction:eq:17} is one when
\eqref{arith:restriction:eq:18} holds: write \(a=M\rho-K_hy+h_0\) with \(h_0\in Q\) modulo \(MQ\),
and use \(2\rho\in Q\), \(K_hy\in P\), and
\((\rho,Q)\subseteq\mathbb Z\). The finite pairing on \(G\) is perfect,
including its central torsion. There is no coprimality assumption.

We have proved the exact formula \[
 n_X(a,w)=\frac1{|J|}\sum_{h\in J}\sum_{y\in D_h}
       m(X)_{h,y}\,
       \mathbf1_{\{a=M\rho-K_hy\pmod{H_w}\}}.
\tag{\thesubsection.19}\label{arith:restriction:eq:19}
\]

\smallskip\noindent\textit{The remaining trace is a dimension.}

Use the genuine source module of Lemma~\ref{arith:source-trace}: \[
 \mathcal V=\operatorname{Ind}_{H_p}^{W}E_p,\qquad
 H_p=\prod_o(S_{r_o})^{l_o},\quad
 E_p=\bigotimes_o(S^{\pi_o})^{\otimes l_o},
\] with canonical source operator \(A[u,v]=[u g_p,T_p^{-1}v]\). Its
trace identity is purely finite symmetric-group character theory; it
does not invoke VOA recognition.

The double cosets in \(J\backslash W/H_p\) are matrices \(m_{B,s}\)
distributing the copies of each ordered state \(s\) among the
distinguished intervals \(B\). There is exactly one double coset for
each such matrix, since \(J\) permutes all slots inside each interval.
The source operator permutes these double cosets by moving \(s\) to its
next state. Only fixed double cosets contribute to its trace. Fixity is
precisely \(m_{B,s}=m_{B,o}\) for every state \(s\) of primitive orbit
\(o\), giving \eqref{arith:restriction:eq:5}.

On this fixed double coset, the invariant source fibre is \[
 \bigotimes_o
     \left((S^{\pi_o})^{\prod_B S_{m_{B,o}}}\right)^{\otimes l_o}.
\tag{\thesubsection.20}\label{arith:restriction:eq:20}
\] Choose the same allocation of copy indices at every phase of a
primitive orbit. The permutation taking the slots for state \(j\) of each orbit to those for state
\(j+1\) then lies in \(J\). After taking \(J\)-invariants, the remaining
action of \(A\) on \eqref{arith:restriction:eq:20} is the literal cyclic permutation of these equal
invariant spaces. There is no return permutation on their copy indices:
this is the canonical source transport. Its trace is therefore \[
 \prod_o\dim (S^{\pi_o})^{\prod_B S_{m_{B,o}}},
\tag{\thesubsection.21}\label{arith:restriction:eq:21}
\] not a potentially signed irreducible character at another
permutation.

It remains to evaluate \eqref{arith:restriction:eq:18} on that double coset. Its central class is
\eqref{arith:restriction:eq:6}. Since \(h\in J\) preserves each interval, \[
 \sum_{i\in B}(K_hy)_i=M\sum_{i\in B}y_i.
\] The subgroup \(H_w\) consists of the integral classes whose sum on
each interval is zero modulo \(M\). Thus, after its central class
vanishes, \eqref{arith:restriction:eq:18} is exactly \eqref{arith:restriction:eq:7}. The interval sum of \(y\) is
\(\sum_o m_{B,o}\sigma_o\) modulo one. The central condition and all
these interval sums are independent of the chosen representative;
together they retain every torsion condition in \eqref{arith:restriction:eq:18}. Equation \eqref{arith:restriction:eq:19} is
precisely the invariant-space average just computed, so \eqref{arith:restriction:eq:21} proves \eqref{arith:restriction:eq:9}.
\end{proof}

\subsubsection{A central trace on the weight torus}\label{a-full-weight-yokonuma-algebra-and-a-formal-central-trace}
To pass between conjugate permutations we must also transport
the boundary charges. We therefore extend the preceding formula
to a trace on the Yokonuma algebra for the full weight torus.

We use the PBW bases, block isomorphism, and symmetric trace of
Jacon--Poulain d'Andecy \cite[(12), (17), Theorem~3.1 and
Proposition~4.5]{JP}. These hold over the generic parameter ring and
after the present specialization. In their two-parameter presentation,
take \(q_0=\sqrt t\), \(u=1\) and \(v=q_0-q_0^{-1}=\sqrt M\); the normalized generators
then satisfy \eqref{arith:restriction:eq:23}. The framing order need not be a prime power.

Start with the ordinary normalized Yokonuma--Hecke algebra
\(Y_{NM,N}(q_0)\), with \(q_0=t^{1/2}\) and \(q_0-q_0^{-1}=\sqrt M\).
Its framing characters are vectors \(\mathbf h\in(\mathbb Z/NM)^N\).
Retain the invariant subset \[
 \Omega=\{\mathbf h:h_i\equiv h_j\pmod N\text{ for all }i,j,
                      \ \sum_i h_i=0\pmod{NM}\}.
\tag{\thesubsection.22}\label{arith:restriction:eq:22}
\] The map \(g\mapsto Ng\pmod{NM}\) is a \(W\)-equivariant bijection
\(P/MQ\to\Omega\): choose representatives of common fractional part, and
correct their total by multiples of \(M\) to obtain sum zero. The kernel of the map from \(P\) before passage to the quotient
is exactly \(MQ\).

Let \(e_\Omega\) be the sum of these torus character idempotents, and
set \(Y=e_\Omega Y_{NM,N}(q_0)\). It is a central direct summand.
Identify its framing algebra with \(\mathbb C G\) by Fourier transform,
using \(z^a(g)=\chi_g(a)\) from \eqref{arith:restriction:eq:10}. The pivotal factor in \(\chi_g\)
does not affect Weyl equivariance because \(w\rho-\rho\in Q\). The
standard normalized generators obey \[
 g_s z^a=z^{sa}g_s,\qquad
 g_s^2=1+\sqrt M\,e_{H_s}g_s,
 \qquad e_H=|H|^{-1}\sum_{h\in H}z^h.
\tag{\thesubsection.23}\label{arith:restriction:eq:23}
\] Indeed, on \(\Omega\) the ordinary framing average in the quadratic
relation is one exactly when the \(i\)-th and \((i+1)\)-st coordinates of the weight \(g\) agree modulo \(M\). This is also
the value of \(e_{H_s}\).

The usual PBW basis of the ordinary Yokonuma algebra restricts, after
this finite Fourier transform, to \(z^ag_w\), \(a\in G,w\in W\). Its
torus centralizer is exactly \(R\), with \[
 b_{a,w}=M^{d(w)/2}z^ae_{H_w}g_w.
\tag{\thesubsection.24}\label{arith:restriction:eq:24}
\] Here \((1-w)G=H_w\): the equations for successive integral
differences around each cycle have a solution in \(P\), obtained by
subtracting the common mean. The coefficient-of-unit trace \(\tau_Y\)
restricts to \(\tau\) on \(R\). Equivalently it is the ordinary Yokonuma
trace on the central summand, rescaled so that each retained torus
idempotent has trace \(1/|G|\).

For completeness, the block map of \cite[Theorem~3.1]{JP} gives both the centralizer and the trace normalization.
Let \(\mathcal O\subset\Omega\) be one color orbit, choose a
representative \(\theta_0\) whose equal colors are in consecutive
blocks, and choose the minimal coset representatives \(\pi_i\) with
\(\theta_i=\pi_i\theta_0\). Denote by \(E_\theta\) the torus idempotent at colour vector \(\theta\), and by \(E_{ij}\) the matrix units. If \(w\theta_j=\theta_i\), the map is \[
 E_{\theta_i}g_w\longmapsto
 E_{ij}\otimes \widetilde T_{\pi_i^{-1}w\pi_j}
 \quad\text{in}\quad
 \operatorname{Mat}_{|\mathcal O|}
       \!\left(\bigotimes_c H_t(S_{m_c})\right),
\tag{\thesubsection.24a}\label{arith:restriction:eq:24a}
\] where \(\widetilde T_x=t^{-\ell(x)/2}T_x\) is the normalized Hecke
basis of the strict color stabilizer. The torus idempotents become the
diagonal matrix units. Their centralizer is therefore the direct sum of
the diagonal Hecke corners, exactly the PBW subspace spanned by \eqref{arith:restriction:eq:24}.
The symmetric trace is explicitly \[
 \tau_Y\big|_{\mathcal O}
   =\frac1{|G|}\operatorname{Tr}_{\operatorname{Mat}_{|\mathcal O|}}
          \otimes\tau_{H},
 \qquad \tau_H(\widetilde T_x)=\delta_{x,1}.
\tag{\thesubsection.24b}\label{arith:restriction:eq:24b}
\] Indeed \eqref{arith:restriction:eq:24a} has a nonzero matrix trace only when \(i=j\), and its
Hecke trace then vanishes unless \(w=1\). Thus
\(\tau_Y(E_\theta g_w)=\delta_{w,1}/|G|\), proving the
coefficient-of-unit normalization directly. On a diagonal color corner
this gives Schur denominator \(|G|\prod_c s_{\mu_c}(t)\), the formal
codegree used in \eqref{arith:restriction:eq:1}. Since \(t>1\), all these Hecke algebras are split
semisimple; the generic isomorphism and the trace remain valid without
any limiting or numerical argument.

\begin{lemma}[Centrality in the larger algebra]\label{arith:central-trace}

The element \(F_X\) of \eqref{arith:restriction:eq:2} lies in \(Z(Y)\). Consequently \[
 L_X(y)=\tau_Y(F_Xy)
\tag{\thesubsection.25}\label{arith:restriction:eq:25}
\] is a trace on \(Y\), and \(n_X(a,w)=L_X(b_{a,w}^*)\).

\end{lemma}
\begin{proof} In the color decomposition of \(Y\), a \(W\)-orbit of
colors gives a matrix algebra over the Hecke algebra of its strict color
stabilizer. The torus centralizer retains its diagonal corners. A
central element of that centralizer extends centrally precisely when its
scalar on a labelled Hecke simple is unchanged by Weyl transport of the
color and the corresponding partition factors.

For \(v\in W\), \[
 z_{vg}=v z_g+(v\rho-\rho),
\] and the difference in parentheses lies in \(Q\). Thus the formal
identity-record columns in \eqref{arith:restriction:eq:2}, with their transported partitions, are
the same record labels. Both numerator and denominator of \eqref{arith:restriction:eq:2} are
unchanged. This proves the required equivariance, hence centrality. The
stated trace property follows from centrality and the symmetric trace
\(\tau_Y\). \end{proof}

In the notation of Proposition~\ref{prop:Fcheck}, the calculation so far concerns \((X,0)\). The second entry is a lattice charge. Replacing it by \(\delta\in G\) translates the boundary object by \(U_\delta\), so the coefficient at \(b\) is \(n_X(b\otimes U_{-\delta})\), where \(n_X(b_{a,w})=n_X(a,w)\). The preceding Weyl-invariance argument is needed only at charge zero.

\subsubsection{Reduction to minimal length in the cocenter}\label{positive-charged-cocenter-reduction}
The trace \(L_X\) of \eqref{arith:restriction:eq:25} factors through the cocenter. There, conjugation by
a simple reflection gives a recursion whose coefficients are
nonnegative after the charge factors are included.

Write \([y]\) for the image of \(y\in Y\) in \(Y/[Y,Y]\), the quotient
by the linear span of commutators.

\begin{lemma}[Charged simple-conjugation identities]\label{arith:cocenter}

Let \(s\) be a simple reflection.

\begin{itemize}
\tightlist
\item
  If \(\ell(sws)=\ell(w)\), then \([b_{a,w}]=[b_{sa,sws}]\).
\item
  If \(\ell(sws)=\ell(w)-2\), put \(v=sw\) and \(\Pi\) equal to the join of the cycle partitions of \(sws\) and \(s\). Thus \(H_\Pi=H_{sws}+H_s\) and \(d(\Pi)=N-|\Pi|\).
  Then \[
   \boxed{\displaystyle
   [b_{a,w}]=[b_{sa,sws}]
       +\sum_{x\in H_\Pi/H_{sw}}[b_{sa+x,sw}].}
  \tag{\thesubsection.26}\label{arith:restriction:eq:26}
  \]
\end{itemize}

All coefficients are one. The second sum has one or \(M\) terms,
according as multiplication by \(s\) joins or splits two cycles.

\end{lemma}
\begin{proof} Suppose first that \(\ell(sw)=\ell(w)-1\), and put
\(v=sw\). In the cocenter move \(g_v\) to the front of \[
 M^{d(w)/2}z^ae_{H_w}g_sg_v.
\] Its new form is \[
 M^{d(w)/2}z^{va}e_{vH_w}g_vg_s.
\tag{\thesubsection.27}\label{arith:restriction:eq:27}
\] We have \(vH_w=H_{sws}\), and \(va-sa=s(wa-a)\in H_{sws}\). If the
final multiplication is an ascent, \eqref{arith:restriction:eq:27} is exactly \(b_{sa,sws}\), since
conjugation preserves \(d(w)\). This proves the equal-length case with a
left descent. The right-descent case is the same calculation with left
and right reversed. If neither is a descent but conjugation preserves
length, the type-A exchange criterion gives \(sw=ws\); then \(g_s\)
commutes with \(g_w\), and conjugation by the invertible \(g_s\) gives
the same charge transport directly.

In the length-drop case \(\ell(sw)=\ell(w)-1\) and \(\ell(vs)=\ell(v)-1\), and
\eqref{arith:restriction:eq:23} gives \[
 g_vg_s=g_{sws}+\sqrt M\,e_{vH_s}g_v.
\] The additional average in \eqref{arith:restriction:eq:27} is over \[
 vH_w+vH_s=H_{sws}+H_s=H_\Pi.
\] The charge \(va\) may again be replaced by \(sa\). The subgroup
\(H_{sw}\) is contained in \(H_\Pi\), so its contribution becomes \[
 M^{(d(w)+1+d(sw))/2-d(\Pi)}
       \sum_{x\in H_\Pi/H_{sw}}b_{sa+x,sw}.
\tag{\thesubsection.28}\label{arith:restriction:eq:28}
\] If \(s\) joins cycles, \(d(sw)=d(w)+1=d(\Pi)\). If it splits a cycle,
\(d(sw)=d(w)-1\) and \(d(\Pi)=d(w)\). In either case the exponent in
\eqref{arith:restriction:eq:28} is zero. The quotient has respectively one or \(M\) elements. The
first contribution in \eqref{arith:restriction:eq:27} is \(b_{sa,sws}\), proving \eqref{arith:restriction:eq:26}. All subgroup
equalities are equalities of the saturated cycle-sum lattices reduced
modulo \(M\), so this calculation is valid for composite masses.
\end{proof}

\begin{theorem}[Uniform independent positive restriction]\label{arith:positive-restriction}

For every \(N\ge2\) and \(M\ge1\), every formal source \(X\), and every
boundary label \(b_{a,w}\), \[
 \boxed{n_X(a,w)\in\mathbb Z_{\ge0}.}
\tag{\thesubsection.29}\label{arith:restriction:eq:29}
\] The conclusion includes all resolved and twisted source records and
all central torsion. Every formal source has at least one positive
coefficient.

\end{theorem}
\begin{proof} The Red-Min theorem of He--Nie \cite[Theorem~3.1(1)]{HeNie} says
that every \(w\) can be taken to an element of minimum length in its
conjugacy class by simple conjugations which never increase length.
Apply Lemma~\ref{arith:cocenter} along such a path. At a strict decrease, the first
term has length two less and each additional term has length one less.
Induction on length therefore expresses every \([b_{a,w}]\) as a
nonnegative integral combination of classes of minimal conjugacy
elements, with their full charges retained. Equal-length steps do not
cause an infinite recursion: take the finite path supplied by Red-Min up
to its first strict decrease.

In \(S_N\), the minimum length in a class is \(d(w)=N-c(w)\). A
permutation of that length has a reduced word using each simple
reflection in its support only once: reflection length is at most the
number of generators in its support, which is at most its Coxeter
length, and equality forces both inequalities to be equalities. Its
support components are intervals, and it is a product of Coxeter
elements on them. Thus Theorem~\ref{arith:minimal-restriction} applies to every minimal term,
including its inverse.

Apply the same positive reduction to \(b_{a,w}^*\), and then the trace
\(L_X\). The values on minimal terms are the nonnegative integers \eqref{arith:restriction:eq:9},
with their inverse labels as appropriate. Equation \eqref{arith:restriction:eq:25} proves \eqref{arith:restriction:eq:29}.

Finally choose the boundary cycle lengths to be \(l_o\), repeated
\(r_o\) times, and an admissible charge. At least one allocation in \eqref{arith:restriction:eq:5}
places exactly one copy of a primitive orbit in each cycle. For that
allocation the Young subgroup in \eqref{arith:restriction:eq:8} is trivial, so every factor is
\(\dim S^{\pi_o}>0\). The charge can be obtained from any ordered
realization of the record with its cycles placed in the chosen intervals. Indeed, for the first-coordinate vector \(y\) of this placement, take \(a=M\rho-K_hy\) modulo \(H_w\), with \(h\in J\) carrying the record to its next state. Then \eqref{arith:restriction:eq:18} gives both conditions as above. Hence some coefficient is positive. \end{proof}

\subsubsection{The underlying boundary object}\label{the-exact-categorical-consequence-and-its-limit}

Let \(\mathcal B^{\mathrm{ind}}\) be any fusion category with a fixed identification of its based ring with \(\widetilde R_M(A_{N-1})\). Use \(b_{a,w}\) also for the corresponding simple object. The formula \[
 \mathcal F_X=\bigoplus_{a,w}n_X(a,w)\,b_{a,w}
\tag{\thesubsection.30}\label{arith:restriction:eq:30}
\] now defines a nonzero object for every formal central label,
independently of (H4). For a pointed translate we tensor with
the corresponding marked invertible object. The allocation
formula \eqref{arith:restriction:eq:9} and the recursion
\eqref{arith:restriction:eq:26} compute all the multiplicities
directly.

This determines the underlying object of a proposed central
lift. A lift also requires a half-braiding with the prescribed
traces. In particular, positivity after restriction in
\eqref{arith:restriction:eq:29} does not imply positivity of
the individual bulk fusion coefficients. We return to the bulk
formula for the two smallest cases beyond the Flohr family.

\subsection{Fusion positivity in three slots}\label{arith:sec:three}
The formula of Proposition~\ref{prop:fullgraftfusion} has a useful
feature in three slots. After combining the contributions from
the walls and the centre we obtain two nonnegative corrections.
It remains to compare their sizes with the negative terms of the
signed convolution. We make the comparison on the full groups
$D_w$, keeping all three central cosets.

\begin{theorem}\label{arith:three-slot}
Let $N=3$ and $M\ge1$ be an integer. Every Verlinde coefficient of the
full Evans--Riesen Weyl--theta data of Theorem~\ref{thm:S} is a nonnegative integer. No
coprimality assumption on $M$ and $3$ is required.
\end{theorem}

\subsubsection{Free orbits, walls and central points}
Let $W=S_3$, fix a reflection $s$ and a three-cycle $c$, and put
\[
 D_e=M^{-1}P/Q,\qquad D_s=K_s^{-1}P/Q,\qquad
 D_c=(M+3)^{-1}P/Q,\qquad Z=P/Q.
\]
The orders of $D_e,D_s,D_c$ are $3M^2$, $3M(M+4)$, and $3(M+3)^2$. The subgroup
$F=D_e^s=D_s^s$ has order $3M$. The $c$-fixed subgroup of both $D_e$
and $D_c$ is $Z$. Every element of $Z$ is fixed by $W$.

In the notation of Section~\ref{sec:N3}, $F$ here is $F'$ for the full groups. Write $E_x,S_x,C_x$ for free orbits in the three sectors. A wall orbit
is an orbit with reflection stabilizer. It has a unique point $X\in F\setminus Z$ fixed by $s$; its resolved labels
are $W_X^\pm$. At each central point $b\in Z$, write
\[
 O_b=(b,\mathrm{triv}),\quad J_b=(b,\sgn),\quad F_b=(b,\mathrm{std}).
\]
The label $F_b$ is distinct from the group $F$. For a label $a$, its
sector arrays $A_e,A_s,A_c$ (upper-case letters will correspond to the lower-case labels) and two integers $\sigma_a,\tau_a$ are:
\begin{center}\small
\begin{tabular}{c|ccc|rr}
\toprule
Label&$A_e$&$A_s$&$A_c$&$\sigma_a$&$\tau_a$\\\midrule
$E_x$&$\one_{Wx}$&$0$&$0$&1&2\\
$S_x$&$0$&$\delta_x+\delta_{sx}$&$0$&1&0\\
$C_x$&$0$&$0$&$\delta_x+\delta_{cx}+\delta_{c^2x}$&1&$-1$\\
$W_X^+$&$\delta_X+\delta_{cX}+\delta_{c^2X}$&$\delta_X$&$0$&1&1\\
$W_X^-$&$\delta_X+\delta_{cX}+\delta_{c^2X}$&$-\delta_X$&$0$&0&1\\
$O_b$&$\delta_b$&$\delta_b$&$\delta_b$&1&0\\
$J_b$&$\delta_b$&$-\delta_b$&$\delta_b$&0&0\\
$F_b$&$2\delta_b$&$0$&$-\delta_b$&0&1\\\bottomrule
\end{tabular}
\end{center}
Explicitly,
\[
 \sigma_a=\frac{\widehat a(e,0)+3\widehat a(s,0)+2\widehat a(c,0)}6,
 \qquad \tau_a=\frac{\widehat a(e,0)-\widehat a(c,0)}3.
\]
All nonzero sector components of a label have the same conserved charge
$q(a)=K_wx+Q\in P/Q=\Z/3$ for any supported pair $(w,x)$.

\subsubsection{Combining the wall and central corrections}\label{arith:three-slot-corrections}
The two sectors meeting along a wall have a common subgroup $F$.
Restriction to $F$ puts their characters in the same group, where
we can count triples by an ordinary convolution.
The forms $B_e$ and $B_s$ agree on $F$. Let
\[
 \nu_e:D_e\longrightarrow\widehat F,\qquad
 \nu_s:D_s\longrightarrow\widehat F
\]
send $x$ to the restriction of $e^{-2\pi iB_w(x,\cdot)}$, for $w=e,s$, respectively. Write $\nu$ for their common restriction to $F$. Define
\[
 m_a=\frac12\bigl((\nu_e)_*A_e+(\nu_s)_*A_s\bigr).
\]

\begin{lemma}\label{lem:positive}
The function $m_a$ is nonnegative and integer valued for every label $a$.
\end{lemma}
\begin{proof}
Since $s$ fixes $F$ pointwise, $\nu_e(sx)=\nu_e(x)$ and
$\nu_s(sx)=\nu_s(x)$. A free $W$-orbit comprises three reflection
pairs, and a free reflection orbit comprises one pair. Their
pushforwards are even and nonnegative. For a wall orbit the two points
$cX,c^2X$ are exchanged by $s$. With
$\eta=\nu_e(cX)=\nu_e(c^2X)$,
\[
 m_{W_X^+}=\delta_{\nu(X)}+\delta_\eta,
 \qquad m_{W_X^-}=\delta_\eta.
\]
For $b\in Z$, $m_{O_b}=m_{F_b}=\delta_{\nu(b)}$ and $m_{J_b}=0$.
Also $m_{C_x}=0$. No injectivity of either restriction homomorphism is
used.
\end{proof}

For inputs $a,b$ and output $d$, denote the central and wall contributions, before the charge test on the first, by
\begin{align*}
 \mathfrak m(a,b;d)&=(M+2)\sigma_a\sigma_b\sigma_d
 +\tau_a\sigma_b\sigma_d+\sigma_a\tau_b\sigma_d
 +\sigma_a\sigma_b\tau_d,\\
 \mathfrak p(a,b;d)&=\sum_{\xi+\eta=\zeta}
 m_a(\xi)m_b(\eta)m_d(\zeta).
\end{align*}

\begin{lemma}\label{lem:formula}
For all masses and labels,
\begin{equation}\label{eq:full}
 N_{ab}^{\ d}=T_{ab}^{\ d}
 +\one_{q(a)+q(b)=q(d)}\mathfrak m(a,b;d)
 +\mathfrak p(a,b;d),
\end{equation}
where $T$ is the signed sectorwise convolution term. Moreover,
$\mathfrak p(a,b;d)\in\Z_{\ge0}$, and every term in
\eqref{eq:full} vanishes if charge is not conserved.
\end{lemma}
\begin{proof}
Use the full-graft formula of Proposition~\ref{prop:fullgraftfusion}. At a central point $u\in Z$
the pairing is $B_w(x,u)=-q(x)u/3\pmod1$. Therefore every Fourier
component of a label $a$ acquires the same phase
$e^{2\pi iq(a)u/3}$. Summing over the three central points gives the
charge indicator in \eqref{eq:full}. The final term in that formula is
\[
 \frac1{24M}\sum_{X\in F}\widehat\mu_a(X)
 \widehat\mu_b(X)\overline{\widehat\mu_d(X)},\qquad \mu_a=2m_a.
\]
Since $|F|=3M$, finite Fourier inversion gives exactly $\mathfrak p$,
which is nonnegative integral by Lemma~\ref{lem:positive}.

Group addition preserves sector charge, so $T=0$ when charge is not
conserved. Every character in the support of $m_a$, restricted further
to $Z\subset F$, has charge $q(a)$. Thus an equation
$\xi+\eta=\zeta$ in the last sum also forces charge conservation.
\end{proof}

The local identities underlying the full-graft formula are exact
rational identities. In this coefficient calculation $q$ without argument denotes a scalar, distinct from the charge $q(a)$. Set $M=(t-1)^2/t$ and
\[
 p=1/M,\qquad q=t/(t^2-1),\qquad r=t/(t^2+t+1).
\]
The fixed-point matrix with sector coordinates $e,s,c$ is
$L_{\pi i}=\chi_\pi(i)\,d_i/|C_W(i)|$, where
$(d_e,d_s,d_c)=(p,q,r)$. Its vacuum values are
$v_\pi=L_{\pi e}-L_{\pi s}+L_{\pi c}$. For each of the $27$ ordered
triples of sectors $(i,j,k)$, where $k$ is a sector index, the coefficient identity is
\begin{align*}
 \sum_{\pi\in\Irr S_3}\frac{L_{\pi i}L_{\pi j}L_{\pi k}}{v_\pi}
 -\one_{i=j=k}\frac{\sgn(i)d_i^2}{|C_W(i)|}
 ={}&(M+2)\sigma_i\sigma_j\sigma_k
 +\tau_i\sigma_j\sigma_k\\
 &+\sigma_i\tau_j\sigma_k+\sigma_i\sigma_j\tau_k
 +\frac{h_i h_j h_k}{8M},
\end{align*}
with $\sigma=(1/6,1/2,1/3)$, $\tau=(1/3,0,-1/3)$ and $h=(1,1,0)$.
The two-label calculation at $X_\pm$ in the proof of Theorem~\ref{thm:closedfusion} has eight coefficients, each equal to
$1/(8M)$ after subtracting its signed group term. All these identities
hold in $\mathbb Q(t)$; the full-group normalization multiplies both
trilinear forms by $1/3$. The $35$ coefficient identities reduce to equalities in $\mathbb Q(t)$ after clearing their displayed denominators. The script \texttt{checks/three\_slot.py} verifies all $35$ identities in $\mathbb Q(t)$.

\subsubsection{Positivity at every mass}
\begin{proof}[Proof of Theorem~\ref{arith:three-slot}]
The signed term $T$ is integral by Theorem~\ref{thm:Tintegral},
or directly by Theorem~\ref{thm:N3integral} in three slots.
Equation~\eqref{eq:full} then gives integrality of $N$. By
Lemma~\ref{lem:formula} we may assume that charge is conserved.

The sector table at the start of this subsection gives $\sigma\in\{0,1\}$ and $\tau\ge-1$, with
$\tau\ge0$ whenever $\sigma=0$. If all three $\sigma$ are one, then
$\mathfrak m=M+2+\tau_a+\tau_b+\tau_d\ge M-1\ge0$.
If a $\sigma$ vanishes, each surviving summand is nonnegative.
By Lemma~\ref{lem:positive}, only negative contributions from $T$ need
attention.

The labels $J_b$ are formal simple currents: the Weil pairing shows
that multiplication translates every sector by $b$, and hence permutes
labels. A coefficient with an input $J_b$ is consequently zero or one.
For output $J_b$ let $a,c$ be the inputs with arrays $A_w,C_w$. All corrections vanish and
\[
 T_{ac}^{\ J_b}=\frac16\sum_{w\in W}\sum_x A_w(x)C_w(b-x).
\]
This is the label inner product with a translated dual label, and is
zero or one by label orthogonality. Assume henceforth that none of
$a,b,d$ is a current.

For inputs $a,b$ write $P=A_e*B_e$, $Q=A_s*B_s$, $R=A_c*B_c$, now using $P,Q,R$ for ordinary convolutions without sector signs. The output coefficients are
\[
\begin{array}{c|c@{\qquad}c|c}
d&T_{ab}^{\ d}&d&T_{ab}^{\ d}\\\hline
E_z&P(z)&S_z&-Q(z)\\
C_z&R(z)&W_Z^+&(P-Q)(Z)/2\\
W_Z^-&(P+Q)(Z)/2&O_d&(P-3Q+2R)(d)/6\\
F_d&(P-R)(d)/3&&
\end{array}
\]
The subscripts of $O_d,F_d$ range over the central subgroup $Z$. In $W_Z^\pm$ alone the letter $Z$ indexes a noncentral point of $F$. We have $P\ge0$.
The only remaining negative reflection component belongs to a
$W_X^-$ and is supported in $F$. Positive nonzero reflection components
belong to $S_x,W_X^+,O_b$. For two such inputs, $0\le Q\le2$
pointwise, both $\sigma$ are one, and both $\tau$ are nonnegative.
The only negative three-cycle component belongs to $F_b$.

\paragraph*{Output $E_z$.}
Here $T=P(z)\ge0$.

\paragraph*{Output $C_z$.}
Negative $R(z)$ requires exactly one input $F_b$. An $O_{b'}$ as the
other input gives support only at the central point $b+b'$, so
$R(z)=0$. A free three-cycle input gives $R(z)\ge-1$, while
$\mathfrak m=1$. These are all possibilities.

\paragraph*{Output $S_z$.}
If both reflection components are positive, $T\ge-2$ and
$\mathfrak m\ge M+2\ge3$. If both are negative, the inputs are
$W_X^-,W_Y^-$ and $Q=\delta_{X+Y}$ is supported in $F$, whereas
$z\notin F$. Thus $Q(z)=0$. Mixed signs cannot give negative $T$.

\paragraph*{Output $W_Z^+$.}
For two positive reflection components, $T\ge-1$ and
$\mathfrak m\ge M+3\ge4$. For two negative ones,
$Q=\delta_{X+Y}$ and $P\ge\delta_{X+Y}$ because the identity terms
belong to both wall orbits. All other cases have $Q\le0$ or $Q=0$.

\paragraph*{Output $W_Z^-$.}
Negative $Q(Z)$ requires one input $W_X^-$. If the other is $S_y$,
then $Z-X\in F$ cannot belong to the free reflection orbit of $y$.
If the other is $W_Y^+$, then $Q=-\delta_{X+Y}$ and
$P\ge\delta_{X+Y}$. If the other is $O_b$, then
$Q=-\delta_{X+b}$ and $P\ge\delta_{X+b}$. In every case
$P(Z)+Q(Z)\ge0$.

\paragraph*{Output $O_d$ at an arbitrary central point.} We use brackets for the indicator of an equality.
First suppose $R(d)<0$. One input is $F_b$. A free three-cycle input
cannot yield a central sum, since its translate by a central point
remains noncentral. An $O_{b'}$ input gives
$P(d)=2[d=b+b']$, $Q(d)=0$, and $R(d)=-[d=b+b']$, so $T=0$.
In the remaining cases $R(d)\ge0$; negativity requires $Q(d)>0$.
Two positive reflection components give $T\ge-1$ and
$\mathfrak m\ge M+2$. For two negative reflection components,
$Q(d)=[X+Y=d]$. If this indicator is one, $Y=d-X$; because $d$
is fixed by $W$, the two size-three wall orbits are related exactly by
$y=d-x$. Hence $P(d)=3$, $R(d)=0$, and $T=(3-3)/6=0$.
If the indicator is zero, there is no negative term.

\paragraph*{Output $F_d$ at an arbitrary central point.}
For two free three-cycle inputs, $P=0$ and $R(d)\in\{0,3\}$.
Indeed, one solution $x+y=d$ gives its two simultaneous cyclic
translates, and these are the only three solutions. Thus $T\ge-1$,
compensated by $\mathfrak m=1$. A free three-cycle input and an
$O_b$ give $R(d)=0$. Two $O$ inputs give $P(d)=R(d)$, and two
$F$ inputs give $P(d)=4R(d)\ge R(d)$. These exhaust positive $R(d)$.

In each case the two corrections in \eqref{eq:full} together
dominate the negative part of the signed convolution.
\end{proof}

\subsection{Fusion positivity in four slots}
\label{n4pos:section}

In four slots the return of a periodic state can interchange
two blocks of the same size. A negative contribution for one
partition can then be cancelled by a positive contribution for
another. The two depend on the same state coordinates. Keeping
track of this dependence allows us to make a finite comparison
that works for every mass.

\begin{theorem}[Four-slot independent positivity]
\label{n4pos:main}
For $N=4$ and every positive integer $M$, every structure constant of
the Verlinde product of the full matrices of Theorem~\ref{thm:S} is a
nonnegative integer.  This includes all Specht resolutions and the
central cases in which $\gcd(M,4)>1$.
\end{theorem}

Integrality is Theorem~\ref{cont:c14:thm:integral}. For the sign
we use the graded trace of Theorem~\ref{cont:c20:thm:trace}.
We hold the states and their balance conditions fixed and vary
only the parameter of the connected factors in this trace. The
result is a polynomial. Its positive-degree terms are controlled
by representation theory. For its constant term we need to know
which balance conditions can hold simultaneously.

The orbit lengths, multiplicities and resolving partitions give twenty-three possible profiles for one
label. Triples of fixed-state profiles are covered by
Theorem~\ref{cont:c20:thm:fixed-positive}. A three-cycle or
four-cycle leaves few possible block decompositions. After
treating these directly we are left with returns of order at
most two. The arithmetic comparison for these returns uses both
coordinates of each state (Lemma~\ref{cont:c15:lem:two-time}).

\subsubsection{The source representations and the polynomial in the mass parameter}
\label{n4pos:sources}

Put $W=S_4$, $Q=A_3$, $P=Q^*$ and
$\rho=(3/2,1/2,-1/2,-3/2)$.  A source record consists of primitive
ordered-state orbits $o$, with lengths $d_o$, multiplicities $m_o$ and
a choice of resolving partitions $\pi_o\vdash m_o$, where $\sum_o d_om_o=4$. For the
$i$th source choose a representative $(X_i,g_iX_i)$ as in \eqref{cont:c15:eq:1}. Write $W_i$ for the Specht tensor product formerly denoted $E_i$, and $V_i$ for its induced module. The representation and its return are
\begin{equation}\label{n4pos:source}
 H_i=\prod_o(S_{m_o})^{d_o},\qquad
 W_i=\bigotimes_o(S^{\pi_o})^{\otimes d_o},\qquad
 V_i=\operatorname{Ind}_{H_i}^{W}W_i,\qquad
 A_i[u,v]=[ug_i,T_i^{-1}v].
\end{equation}
A phase is a position on a primitive orbit. Here $g_i$ moves each phase block to the next phase with the copy index
unchanged, and $T_i$ cyclically permutes the equal Specht factors.  In
particular the return after one complete phase cycle is the identity
on the copy indices.  A source is \emph{fixed-state} if all $d_o=1$,
and \emph{free} if its record stabilizer is trivial.

The three source charges $c_i=K_{g_i}X_i+Q$ must satisfy
\begin{equation}\label{n4pos:central}
 c_1+c_2-c_3+M\rho=0\quad\text{in }P/Q.
\end{equation}
If \eqref{n4pos:central} fails, the coefficient is zero. Suppose it holds. Fix a partition of the four positions into blocks. A coarse cell specifies a placement of each source up to permutations within each block. Choose representatives $u_iH_i$ of these placements. Balance requires integral coordinate sums on every block for both vectors
\[
 u_1X_1+u_2X_2-u_3X_3+\rho,
 \qquad
 u_1g_1X_1+u_2g_2X_2-u_3g_3X_3+\rho.
\]
By Lemma~\ref{cont:c15:lem:two-time}, these two conditions together
are equivalent to balance at every time. We retain both.

For explicit arithmetic, use one residue
$x_{i,c}\in\mathbb Q/\mathbb Z$ for each colour $c$, meaning one distinct ordered state with multiplicity $m_{i,c}$, in the shifted
word $X_i+\rho$.  The second coordinate of this ordered state is
$x_{i,\operatorname{prev}(c)}$, where $\operatorname{prev}$ denotes
the preceding phase.  Each source has the background relation
\begin{equation}\label{n4pos:background}
 \sum_c m_{i,c}x_{i,c}=0\quad\text{in }\mathbb Q/\mathbb Z.
\end{equation}
The two balance equations on a block are its signed colour-count sums,
with signs $(+,+,-)$, first in the variables $x_{i,c}$ and then in
$x_{i,\operatorname{prev}(c)}$.  Indeed $u\rho-\rho\in Q$ for
$u\in W$, so the shift introduces only integral block sums.
With $p$ the projection to vectors constant on each block, membership in the projected lattice $p(Q)$ means precisely that every
block total is integral; it does not permit division by the block size.
Distinct source colours mean distinct \emph{ordered states}.  Their
first scalar coordinates alone need not be distinct.

For a coarse partition with block sizes $\mathbf m$, let
$J_{\mathbf m}=\prod_BS_{m_B}$ and let $G_{\mathbf m}$ permute its
equal-size blocks.  Write $\mathcal V_\infty$ for the tensor product
of the three sources restricted by the two-time balance projector.
Let $E_m(t)$ denote the graded module of \eqref{cont:c20:eq:7} evaluated at $t$. By Theorem~\ref{cont:c20:thm:trace} the fusion coefficient is
the sum, over the block types, of the traces of the source return on
\begin{equation}\label{n4pos:trace-space}
 \left(
  \operatorname{Hom}_{J_{\mathbf m}^{3}}
       \left(\mathcal V_\infty,\bigotimes_B E_{m_B}(t)\right)
       \otimes\varepsilon_{\mathbf m}
 \right)^{G_{\mathbf m}},
 \qquad t+t^{-1}=M+2.
\end{equation}
The grading operator acts by $t^j$ in degree $j$.  A $d$-cycle of
size-$m$ blocks has coordinate sign $(-1)^{m(d-1)}$; these signs define
$\varepsilon_{\mathbf m}$.  The local sign twists are already included
in $E_m$.  On the source dual the normalizer contribution is the trace
of $L_\sigma^{-1}A$ for $\sigma\in G_{\mathbf m}$, with $A=A_1\boxtimes A_2\boxtimes A_3$.
Thus a source return cannot in general be replaced by the dimension
of its space.

Fix the three source records, their resolutions and all balance
conditions at the given mass $M$. Substitute $1+z$ for the mass
only in the connected factors, denoting their characters after substitution by $E_m(z)$, and call the resulting polynomial
$F(z)$. The desired coefficient is $F(M-1)$. Its constant term
$F(0)$ keeps the original records, which need not exist at mass
one. We will treat mass one separately.

For a partition $\nu$, let $h_\nu$ denote the character of the Young
permutation module $\operatorname{Ind}_{S_\nu}^{S_m}\mathbf1$;
superscripts specify which of the three sources is meant. In partition subscripts we suppress commas, for example $31=(3,1)$.  The complete connected kernels
through degree four, in the sign convention of
\eqref{n4pos:trace-space}, are
\begin{align}
 E_1(z)&=E_2(z)=\mathbf1,\nonumber\\
 E_3(z)&=z\prod_i h_3^{(i)}
       +\sum_i h_{21}^{(i)}\prod_{j\ne i}h_3^{(j)},
       \label{n4pos:kernel3}\\
 E_4(z)&=(z^3+6z^2+8z+3)\prod_i h_4^{(i)}\nonumber\\
 &\quad +(z^2+4z+3)\sum_i h_{31}^{(i)}\prod_{j\ne i}h_4^{(j)}
       +z\sum_i h_{22}^{(i)}\prod_{j\ne i}h_4^{(j)}\nonumber\\
 &\quad +\sum_i h_{211}^{(i)}\prod_{j\ne i}h_4^{(j)}
       +(z+1)\sum_{i<j}h_{31}^{(i)}h_{31}^{(j)}h_4^{(k)}\nonumber\\
 &\quad +\sum_{i\ne j}h_{22}^{(i)}h_{31}^{(j)}h_4^{(k)}
       +\prod_i h_{31}^{(i)}.
       \label{n4pos:kernel4}
\end{align}
In the last two sums, $k$ is the unused leg.  These are exact character
identities, obtained by the connected logarithm and Adams expansion
of the reciprocal kernel.  They can also be checked directly using
the character tables in \S\ref{n4pos:finite-source-formula}; the
reproduction records below include an independent reconstruction of
all their coefficients.

\begin{lemma}[Positive degree with the original balance pattern]
\label{n4pos:positive-degree}
For every resolved source triple, every coefficient of $z^a$ in
$F(z)$ with $a\ge1$ is nonnegative rational.  For the identity permutation of equal blocks, each
coarse contribution is coefficientwise nonnegative.
\end{lemma}

\begin{proof}
First consider a product of Young permutation characters at the
identity of the group $G_{\mathbf m}$ permuting equal blocks.  Refine each ordered coarse block into
the ordered Young subblocks for that product.  Frobenius reciprocity
and the Mackey decomposition identify the source pairing with a
return trace on refined Young invariants.  Nonfixed Mackey cells have
trace zero.  In a return-fixed cell, choose aligned representatives;
the return then preserves every ordered Young subblock.  For a
primitive orbit of length $d$, multiplicity $m$ and Specht label
$\lambda$, let $n_b$ copies be allocated to subblock $b$ at each
phase.  The allocations are equal at all phases, and the multiplicity
space is the cyclically permuted tensor product of $d$ copies of
\[
 U_\lambda(\mathbf n)
       =(S^\lambda)^{\prod_b S_{n_b}}.
\]
The trace of that cyclic permutation is
$\dim U_\lambda(\mathbf n)=K_{\lambda,\mathbf n}\ge0$.
These factors multiply over primitive orbits and source legs.  The
original coarse balance projector is constant on each refined cell,
so it retains or removes the whole cell and adds no sign.  This
proves the required positive allocation, including all Specht factors.
For one orbit the same multiplicity is \(\langle\psi_d(s_\lambda),h_\nu\rangle\), where \(\nu\) records the sizes \(d n_b\) contributed to the subblocks and \(\psi_d\) is the \(d\)th Adams operation.

All coefficients in \eqref{n4pos:kernel3}--\eqref{n4pos:kernel4}
are nonnegative in $z$.  A nonidentity permutation of equal coarse
blocks in four slots occurs only for $22$, $211$ or $1111$.
Its local factors are all $E_1$ or $E_2$, hence constant.  It cannot
contribute a positive power of $z$.  Positive normalizer denominators
complete the assertion.
\end{proof}

For the four nontrivial block sizes and shapes needed in the connected term put
\begin{equation}\label{n4pos:uvrw}
 (u_i,v_i,r_i,w_i)=
 \left(\operatorname{tr}(A_i\mid V_i^{S_4}),
 \operatorname{tr}(A_i\mid V_i^{S_3\times S_1}),
 \operatorname{tr}(A_i\mid V_i^{S_2\times S_2}),
 \operatorname{tr}(A_i\mid V_i^{S_2\times S_1^2})\right).
\end{equation}
They are nonnegative integers by the allocation proof.  The complete
connected contribution on one block of size four is always retained under
\eqref{n4pos:central}, and equals
\begin{align}
 C(z)={}&(z^3+6z^2+8z+3)u_1u_2u_3+v_1v_2v_3\nonumber\\
 &+\sum_i\bigl((z^2+4z+3)v_i+zr_i+w_i\bigr)u_ju_k
   +(z+1)\sum_{i<j}v_iv_ju_k
   +\sum_{i\ne j}r_iv_ju_k.
 \label{n4pos:connected}
\end{align}

\subsubsection{The twenty-three representation profiles}
\label{n4pos:profiles}

A profile specifies the orbit lengths, multiplicities and
partitions of a source, keeping distinct states separate.
The condition $\sum_o d_om_o=4$ leaves the following possibilities.
Each row allows arbitrary admissible residues and charges in \(P/Q\). For a two-element stabilizer \(+\) and \(-\) mean its trivial and sign characters. In \(T_\pm\) the sign belongs to the repeated fixed state. In \(R_\pm\) it belongs to the repeated two-orbit.
\begin{center}
\small
\begin{tabular}{p{.55\linewidth}cl}
\toprule
Primitive-state multiplicities & Number & Notation\\
\midrule
One fixed state of multiplicity four, all $S_4$ resolutions &5&$\mathrm{Fix}_4(\lambda)$\\
Two fixed states of multiplicities $3,1$, all $S_3$ resolutions &3&$\mathrm{Fix}_{31}(\lambda)$\\
Two fixed states of multiplicities $2,2$, ordered $S_2$ signs &4&$\mathrm{Fix}_{22}(\epsilon_1,\epsilon_2)$\\
Three fixed states of multiplicities $2,1,1$, both $S_2$ signs &2&$\mathrm{Fix}_{211}(\epsilon)$\\
Four distinct fixed states &1&$F_{1111}$\\
One primitive two-orbit, multiplicity two, repeated $S_2$ sign &2&$R_+,R_-$\\
One primitive two-orbit and one fixed state of multiplicity two &2&$T_+,T_-$\\
Two distinct primitive two-orbits &1&$F_{22}$\\
One primitive two-orbit and two distinct fixed states &1&$F_{211}$\\
One primitive three-orbit and one fixed state &1&$F_{31}$\\
One primitive four-orbit &1&$F_4$\\
\bottomrule
\end{tabular}
\end{center}
The first fifteen profiles are supported on fixed states.
For the remaining profiles every Specht factor is one dimensional,
so $T_i=1$ in the induced coordinates of \eqref{n4pos:source}.
Passing to smaller permutation models can introduce a sign in
the return.
For $R_+$ the two positions of the first phase specify a two-element subset. The return takes this subset to its complement. For $R_-$ the ambient $S_4$-action is twisted by the sign character and the complement return is unchanged. For $T_+$ the return exchanges the two entries of the ordered pair of moving positions. For $T_-$ the ambient action again has the sign twist, and the return is \emph{minus} this exchange. All calculations use \eqref{n4pos:source}, which
fixes these conventions without a choice of an extension character.

In applying the trace formula we may put any chosen source first. The three-point expression is symmetric after dualizing the output. Duality negates the shifted residues since \(2\rho\in Q\), and preserves the primitive orbit lengths and Specht partitions.

We begin with the profiles $F_4$ and $F_{31}$. The long cycle in
one source restricts the possible block decompositions regardless
of the resolutions of the other two sources.

\subsubsection{A source with a four-cycle}
\label{n4pos:four-cycle}

\begin{proposition}\label{n4pos:free4}
If at least one source has profile $F_4$, the fixed-balance
polynomial $F(z)$ is coefficientwise nonnegative.
\end{proposition}

\begin{proof}
Put $F_4$ in the first leg.  A contributing block partition must be permuted by this four-cycle. Its only possibilities are the full block of size four,
exchanged $22$ blocks, and singleton blocks with a four-cycle return.
Its values in \eqref{n4pos:uvrw} are $(1,0,0,0)$, so the connected
constant \(C=C(0)\) is
\begin{equation}\label{n4pos:four-connected}
 C=3u_2u_3+3(v_2u_3+u_2v_3)
       +w_2u_3+u_2w_3+v_2v_3+r_2v_3+v_2r_3.
\end{equation}
Write \(B\) for the term with the two blocks exchanged and \(D\) for the term with a four-cycle of singleton blocks.

Let $J=S_{\{1,2\}}\times S_{\{3,4\}}$ and let $n$ interchange its
blocks. For a \(J\)-orbit \(\eta\) in \(W/H_i\), let \(b_{i,\eta}\) be the diagonal trace of \(L_n^{-1}A_i\) on its summand of \(V_i^J\). Each such fibre carries the sums of the shifted coordinates at both times. The first free four-cycle has two return-fixed opposite-pair
decompositions, each of trace one.  Their simultaneous exchange
cancels the normalizer factor $1/2$.  After fixing the first-source
phase, sum over fibres \(\eta,\theta\) in sources two and three satisfying both balance equations with that phase. For singleton blocks let \(c_{i,\eta}\) be the analogous trace with \(J=1\) and \(n\) a fixed four-cycle. Then
\begin{equation}\label{n4pos:four-BD}
 B=\sum_{\text{balanced }(\eta,\theta)}b_{2,\eta}b_{3,\theta},
 \qquad
 D=-\sum_{\text{balanced }(\eta,\theta)}c_{2,\eta}c_{3,\theta}.
\end{equation}
For the singleton formula the normalizer has six
four-cycles and the first free source has four compatible phases;
$6\cdot4/24=1$.  The minus sign is its coordinate sign.  Thus the
entire constant is $C+B+D$, with the original balance conditions
in both sums.

For each of the last two sources every nonzero exchanged fibre has weight $1$ or $-1$, and each profile
has only one sign among its nonzero fibres.  In the next tables \(N,P\) index negative and positive profiles, respectively. The negative profiles are
\begin{center}
\begin{tabular}{lcc}
\toprule
Negative profile $N$ & $(u_N,v_N,r_N,w_N)$ & Number of fibres\\
\midrule
$\mathrm{Fix}_4(31)$ &$(0,1,1,2)$&1\\
$\mathrm{Fix}_{22}(+,-)$ or $\mathrm{Fix}_{22}(-,+)$
 &$(0,1,1,3)$&1\\
$T_-$ &$(0,1,0,1)$&2\\
\bottomrule
\end{tabular}
\end{center}
For $T_-$ write $c$ for the shifted residue at the fixed state and $a,b$ for the shifted residues along the primitive two-orbit. The first-block sums $c+a$ and $c+b$ are distinct in $\mathbb Q/\mathbb Z$. For any one fibre of
the other source, first-time balance therefore allows at most one
negative fibre; second-time balance can only remove it.  The other
negative profiles already have one fibre.

The complete positive list, with $p_P$ the number, before imposing balance, of
exchanged fibres, is
\begin{center}
\begin{tabular}{lcc@{\qquad}lcc}
\toprule
$P$&$(u_P,v_P,r_P)$&$p_P$&$P$&$(u_P,v_P,r_P)$&$p_P$\\
\midrule
$F_4$&$(1,0,0)$&2&$F_{22}$&$(1,0,2)$&4\\
$R_+$&$(1,0,1)$&3&$R_-$&$(0,0,1)$&1\\
$T_+$&$(1,1,2)$&2&$\mathrm{Fix}_4(4)$&$(1,1,1)$&1\\
$\mathrm{Fix}_4(22)$&$(0,0,1)$&1
 &$\mathrm{Fix}_{22}(+,+)$&$(1,2,3)$&1\\
$\mathrm{Fix}_{22}(-,-)$&$(0,0,1)$&1&&&\\
\bottomrule
\end{tabular}
\end{center}
All omitted profiles have zero exchanged trace.  To verify these
tables directly, use
$\operatorname{Ind}_{S_2^2}^{S_4}\mathbf1=S^{(4)}\oplus
S^{(31)}\oplus S^{(22)}$.  Block exchange acts on these three
invariant lines by $+1,-1,+1$.  A fixed-state swap fibre must split
every state multiplicity evenly between the two blocks, leaving only
the fixed $4$ and $22$ profiles.  In the latter its sign is the
product of the two $S_2$ signs.  The $R_+$ fibres have allocations
$(2,0),(1,1),(0,2)$, all positive; the sign resolution $R_-$ retains
only $(1,1)$, still positive.  The two $T_\pm$ fibres have their
indicated common sign.  Free fibres are permutation traces.  Young
invariants give the displayed $u,v,r,w$.

Every positive row satisfies $p_P\le4u_P+v_P+r_P$.  For the pair
$P,N$, \eqref{n4pos:four-connected} becomes
\[
 C=(3+w_N)u_P+(1+r_N)v_P+r_P
      \ge4u_P+v_P+r_P\ge p_P.
\]
Since each positive fibre meets at most one negative fibre,
$B\ge-p_P$.  Thus $C+B\ge0$ whenever $B$ can be negative.

For the singleton term a word lists the shifted residues in the cyclic order of the chosen four-cycle. When phase choices are counted, the complete nonzero support consists of
$F_4$ (four phase words, each of weight $1$), $R_\pm$ (two alternating
words, each of weight $\pm1$), and $\mathrm{Fix}_4(\lambda)$ (one
constant word, of weight $\chi_\lambda(4)$).  The latter weights,
for $\lambda=4,31,22,211,1111$, are respectively $1,-1,0,1,-1$.
This list follows either from the induced source formula or by asking
which canonical return cosets contain a four-cycle.

If neither remaining source is $F_4$, both possible words have period
at most two.  Their signed sum would give that period to the first
free word, contrary to its primitive ordered-state orbit.  Hence
$D=0$.  If a second source is $F_4$, fixing a word in the third source
and imposing balance at two consecutive times determines an ordered
state pair in that second source.  Its freeness permits at most one
matching phase.  A negative $D$ can therefore occur only as follows:
\begin{center}
\begin{tabular}{lcc}
\toprule
Third source & Upper bound on $-D$ & $C$\\
\midrule
$R_+$&2&3\\
$\mathrm{Fix}_4(4)$&1&7\\
$\mathrm{Fix}_4(211)$&1&1\\
$F_4$&4&3\\
\bottomrule
\end{tabular}
\end{center}
In the first three rows of the bound for $-D$, we have $B\ge0$.  In the last row write the positive
exchanged count as $a_2$ and the singleton count as $a_4$.  Fixing a
phase of the first source leaves four choices in the second; two-time
balance determines an ordered pair in the third, hence $a_4\le4$.
If $a_4>0$, grouping a balanced singleton matching into opposite pairs
gives a balanced exchanged configuration, so $a_2\ge1$.  Therefore
$3+a_2-a_4\ge0$.  This uses ordered pairs; repeated individual scalar
coordinates would not justify the phase bound.

Finally, when $B$ can be negative, only
$\mathrm{Fix}_4(31)$ in its negative list has a nonzero singleton
fibre, and that fibre has weight $-1$.  Against another $F_4$ it
makes $D$ positive; otherwise $D=0$ by the period restriction.  Thus
negative $B$ and negative $D$ never accumulate.  We have proved
$F(0)\ge0$ in every case.  Lemma~\ref{n4pos:positive-degree}
completes the proof.
\end{proof}

\subsubsection{A source with a three-cycle}
\label{n4pos:three-cycle}

\begin{proposition}\label{n4pos:free3}
If at least one source has profile $F_{31}$, the fixed-balance
polynomial $F(z)$ is coefficientwise nonnegative.
\end{proposition}

\begin{proof}
Place \(F_{31}\) first. Invariance under its three-cycle permits only the full block of size four, its moving
three-block with a fixed singleton, and four singleton blocks with
return type $31$.  The first two coarse contributions have identity
block permutation, so Lemma~\ref{n4pos:positive-degree} makes them
coefficientwise nonnegative.  The singleton term is constant and has
positive coordinate sign.  There are eight three-cycles and three
compatible first-source phases, so its normalizer factor is
$8\cdot3/24=1$ after a first-source phase is fixed.

The possible singleton fibres are precisely: $F_{31}$, with three
phase words of weight $1$; $\mathrm{Fix}_4(\lambda)$, with its
constant word of weight $\chi_\lambda(31)$; and
$\mathrm{Fix}_{31}(\pi)$, with the triple-state value on the moving
cycle and weight $\chi_\pi(3)$.  The two character lists are
\[
 \begin{array}{c|rrrrr}
 \lambda&4&31&22&211&1111\\ \hline
 \chi_\lambda(31)&1&0&-1&0&1
 \end{array}
 \qquad
 \begin{array}{c|rrr}
 \pi&3&21&111\\ \hline
 \chi_\pi(3)&1&-1&1.
 \end{array}
\]
If neither remaining source is $F_{31}$, both possible words are
constant on the moving three-cycle.  Balance would force the first
word to be constant there as well.  The Weyl-vector coordinates differ
by integers, so the shift cannot change this conclusion modulo one.
This contradicts primitivity, and the singleton term vanishes.

A negative term consequently needs a second $F_{31}$ and one of
$\mathrm{Fix}_4(22)$ or $\mathrm{Fix}_{31}(21)$.  Each negative
profile has one word, of weight $-1$.  Two consecutive balance
equations determine an ordered state pair of the second free source,
so at most one phase contributes.  The entire negative term is at
least $-1$.  For the compensating connected term the traces of \eqref{n4pos:uvrw} are
\[
 \begin{array}{c|rrrr}
 &u&v&r&w\\ \hline
 F_{31}&1&1&0&0\\
 \mathrm{Fix}_4(22)&0&0&1&1\\
 \mathrm{Fix}_{31}(21)&0&1&2&4.
 \end{array}
\]
The positive summand $h_4^{(1)}h_4^{(2)}h_{211}^{(3)}$ in
\eqref{n4pos:kernel4} already contributes $w_3\ge1$ and compensates
this negative term.  All remaining connected and proper identity
coarse contributions are nonnegative.  This exhausts the singleton
support and proves the assertion.
\end{proof}

\subsubsection{Three free double-transposition sources}
\label{n4pos:free22-section}

Among the triples with returns of order at most two, the
triple $F_{22}^3$ requires a separate cancellation. Each source
consists of two pairs. The possible alignments of these pairs
relate the terms for different partitions.

\begin{lemma}[Binary alignment]\label{n4pos:binary}
Let $A=(a_0,a_1)$, $B=(b_0,b_1)$ and $C=(c_0,c_1)$ be pairs of
distinct elements of $\mathbb Q/\mathbb Z$, with
\[
 a_0+a_1+b_0+b_1-c_0-c_1=0.
\]
A balanced matching uses each entry once in two triples satisfying \(a_i+b_j=c_k\). There is at most one such matching,
modulo simultaneous exchange of its two triples.
\end{lemma}
\begin{proof}
Fix the $A$-coordinate of the first triple to be $a_0$.  If two
alignments existed, the two-element sets $a_0+B$ and $C$ would agree.
Their sums give $2a_0+b_0+b_1=c_0+c_1$.  Subtracting the assumed
pair-sum relation yields $a_0=a_1$, a contradiction.  No division by
two is used, so the argument includes even torsion.
\end{proof}

\begin{proposition}\label{n4pos:free22}
For three sources of profile $F_{22}$, $F(z)$ is coefficientwise
nonnegative.
\end{proposition}
\begin{proof}
Each source has two distinguished primitive two-cycles.  Let
$\mathcal B$ be the unordered matchings of these cycles across the
three sources for which each matched triple of cycle sums is balanced, meaning that the first two sums add to the third in \(\mathbb Q/\mathbb Z\).
For $B\in\mathcal B$, let $k_B,k'_B\in\{0,1\}$ be the binary
alignment counts on its two matched triple-cycles.  The scalars within
one primitive two-orbit are distinct, so Lemma~\ref{n4pos:binary}
applies.

The identity $22$ contribution is $|\mathcal B|$: the normalizer
factor $1/2$ forgets its two block labels.  An exchanged singleton
pair in coarse type $211$ chooses an alignment on one matched
triple-cycle, leaving the other as its two-block.  Total balance gives
the remaining block equation.  Its negative contribution is exactly
$-\sum_B(k_B+k'_B)$; its factor $1/2$ forgets the two singleton
labels.  A complete equivariant singleton matching consists of the
two aligned triple-cycles, so its positive contribution is
$\sum_B k_Bk'_B$.  The factor $1/24$ forgets the four simultaneous
singleton labels and introduces no further multiplicity.

The exchanged $22$ contribution, denoted $P_{\mathrm{swap}}$, is
nonnegative because these sources are permutation modules and its
coordinate sign is positive.  Coarse type $31$ and identity $211$
vanish because no source has a fixed coordinate.  At a double
transposition the Young characters have values
$(h_4,h_{31},h_{22},h_{211})=(1,0,2,0)$.  Substitution in
\eqref{n4pos:kernel4} proves the exact identity
\begin{equation}\label{n4pos:free22-formula}
 F(z)=z^3+6z^2+14z+3+P_{\mathrm{swap}}
          +\sum_{B\in\mathcal B}(1-k_B)(1-k'_B).
\end{equation}
All terms are nonnegative.  This accounts for the two-time balance
through the equivariant alignments; it does not assert positivity of
the individual $211$ contribution.
\end{proof}

\subsubsection{The trace formula for involutive returns}
\label{n4pos:finite-source-formula}

Removing $F_4$ and $F_{31}$ leaves fifteen fixed profiles and six
with nontrivial involutive return. We express their traces using
only symmetric-group characters and integer relations among the
state coordinates. This is also the formula used in the finite
verification.

For a labelled coarse partition let $J$ be its Young subgroup,
$\sigma$ a permutation of its equal blocks, and $\mathcal O$ a
$J$-orbit in $W/H_i$. For each such orbit we record a trace and the two sets of block sums on which balance is tested. We call this pair of data a source atom in the calculation below. For the trivial character on each target block its weight is
\begin{equation}\label{n4pos:Reynolds}
 a_i(\mathcal O;\sigma)=\frac1{|J|}
   \sum_{uH_i\in\mathcal O}\sum_{h\in J}
       \chi_{W_i}(u^{-1}h\sigma^{-1}ug_i),
\end{equation}
where a summand is zero unless its argument belongs to $H_i$.
This is the diagonal Reynolds trace of $L_\sigma^{-1}A_i$ in the
induced source.  The cyclic tensor factor in
\eqref{n4pos:source} is the identity in all remaining profiles with nonidentity return
under consideration; fixed profiles have $g_i=1$.  Thus ordinary
$S_2,S_3,S_4$ Specht characters suffice.  For the $h_{21}$ target on
a three-block, multiply the summand by the number of fixed points
of $h$ on that block.  This is its three-point permutation character.

The following tables give the irreducible and Young permutation characters of $S_4$ in the same class order
\begin{equation}\label{n4pos:characters}
\begin{array}{c|rrrrr}
 &1111&211&22&31&4\\ \hline
4&1&1&1&1&1\\
31&3&1&-1&0&-1\\
22&2&0&2&-1&0\\
211&3&-1&-1&0&1\\
1111&1&-1&1&1&-1
\end{array}
\qquad
\begin{array}{c|rrrrr}
 &1111&211&22&31&4\\ \hline
h_4&1&1&1&1&1\\
h_{31}&4&2&0&1&0\\
h_{22}&6&2&2&0&0\\
h_{211}&12&2&0&0&0.
\end{array}
\end{equation}
For $S_3$, the rows $3,21,111$ at classes $111,21,3$ are
$(1,1,1),(2,0,-1),(1,-1,1)$; the $S_2$ rows are its two signs.
These tables, the phase-block convention in \eqref{n4pos:source},
and the inventory in \S\ref{n4pos:profiles} completely determine
every source atom.

An atom also records, for every coarse block, the number of each phase
colour at both times.  Balance is constant on this entire double-coset
cell, so it multiplies its whole Specht trace by one indicator.
Multiplying the three source atoms and taking the following complete
coarse sum gives the constant $F(0)$:
\begin{center}
\begin{tabular}{l>{\raggedright\arraybackslash}p{.72\linewidth}}
\toprule
Coarse type & Terms and normalizer factors\\
\midrule
$4$ & The full connected constant $C(0)$.\\
$31$ & Three terms, one chosen leg with target $h_{21}$ on the
three-block and the other two trivial; factor $1$.\\
$22$ & Identity and block exchange, each with factor $1/2$.\\
$211$ & Identity with factor $1/2$; singleton exchange with factor
$-1/2$.\\
$1111$ & One representative of every $S_4$ class, with factor
$(\text{class size})(\text{sign})/24$.\\
\bottomrule
\end{tabular}
\end{center}
In the class order of \eqref{n4pos:characters}, the class sizes are $1,6,3,8,6$ and the signs are $+,-,+,+,-$. Simultaneous conjugation of the coordinates permutes the summands, transporting both sets of block sums and preserving the root-lattice shift. Thus the contribution of a representative is multiplied by its class size.
In particular the $h_{21}$ terms in $31$ are not dropped.  Every
partition of four and every equal-block normalizer is included.

\subsubsection{A uniform lower bound for triples of profiles}
\label{n4pos:lower-bound}

For most triples it suffices to bound the total possible negative
contribution, ignoring which balance conditions can hold together.
We can then reserve the simultaneous conditions for the cases in
which this bound is too weak.

For a nonidentity permutation of equal coarse blocks, let $p_i,n_i$ be the sums of the
positive and negative absolute atom weights of source $i$ in
\eqref{n4pos:Reynolds}.  With coordinate sign $\epsilon$, the total
absolute weight of potentially negative products is
\begin{equation}\label{n4pos:negative-bound}
 \frac12\left(\prod_i(p_i+n_i)
                 -\epsilon\prod_i(p_i-n_i)\right).
\end{equation}
Weighting this expression by the corresponding positive normalizer factor from the coarse table and summing gives a bound \(B\), distinct from the exchanged contribution in \eqref{n4pos:four-BD}. The original balance equations select a subset
of these products, so their negative contribution has absolute value
at most $B$. No independence of the balance conditions is required. Contributions from the identity permutation of the blocks are nonnegative by
Lemma~\ref{n4pos:positive-degree}.

One refinement used in this calculation is worth making explicit.
Call a source active if it has a nontrivial primitive orbit. With only one active source every contribution of type \(1111\) vanishes.
Subtracting its two pointwise balance equations leaves the fixed
sources and the Weyl shift unchanged, and forces the active source
word to be fixed by its return.  Its ordered states would then be
diagonal, contradicting its declared active primitive orbit.

For any actual $M\ge2$ we have $z=M-1\ge1$ and hence
\begin{equation}\label{n4pos:bound}
 F(M-1)\ge C(1)-B.
\end{equation}
Independent integrality makes a strict lower bound greater than $-1$
sufficient.  The calculation of \eqref{n4pos:negative-bound} uses
only the finite tables and exact rational operations.

There are $\binom{25}{3}=2300$ unordered triples from the twenty-three
profiles.  The connected and source expressions are symmetric in
their three legs after dualizing the output.  Formal duality preserves
the profile and negates its shifted residues, using $2\rho\in Q$.
Thus the unordered list covers every ordered coefficient.  The initial
disjoint partition is
\begin{equation}\label{n4pos:initial-routing}
 2300=680+529+1091,
\end{equation}
where $680=\binom{17}{3}$ triples have only fixed states
(Theorem~\ref{cont:c20:thm:fixed-positive}) and $529$ contain
$F_4$ or $F_{31}$ (Propositions~\ref{n4pos:free4}
and~\ref{n4pos:free3}).

For the remaining $1091$ involutive triples, those containing
$\mathrm{Fix}_4(1111)$ are formal-current cases.  The formal Fourier
translation identity \eqref{paperII:eq:formal-current-translation}
in the arithmetic argument proves that these products permute labels.  More explicitly,
writing \(\mu_c\) for any weight of class \(c\), the row ratio of the sign label at $\rho+\omega_c$ is
$e^{-2\pi i(\mu_c,\omega_a)}$ on a column of raw charge $a$;
translation by $\mu_c$ multiplies every Fourier row by that same
ratio.  Invertibility of the formal matrix gives the permutation
product, including its physical current phase.  No actual
simple-current theorem is required.

We divide the remaining triples into four disjoint classes, in
the order shown.
\begin{center}
\begin{tabular}{lr}
\toprule
Route among the $1091$ involutive triples & Number\\
\midrule
Contains a formal current &111\\
Bound \eqref{n4pos:bound} is sufficient at $M\ge2$ &814\\
The analytic free triple $F_{22},F_{22},F_{22}$ &1\\
The integer balance-predicate calculation below &165\\
\midrule
Total &1091\\
\bottomrule
\end{tabular}
\end{center}
Of the $814$ cases settled by the bound, $788$ have $C(1)-B\ge0$.
For the other $26$ we have $-1<C(1)-B<0$, which suffices by
integrality. For example, the eight all-free triples with at least one nonidentity involutive return
other than $F_{22}^3$ have the following
gaps, where $I=F_{1111}$.
\begin{center}
\begin{tabular}{lc@{\qquad}lc}
\toprule
Triple & $C(1)-B$ & Triple & $C(1)-B$\\
\midrule
$F_{22},F_{22},F_{211}$&34&$F_{22},F_{22},I$&88\\
$F_{22},F_{211},F_{211}$&76&$F_{22},F_{211},I$&138\\
$F_{22},I,I$&216&$F_{211},F_{211},F_{211}$&114\\
$F_{211},F_{211},I$&212&$F_{211},I,I$&322\\
\bottomrule
\end{tabular}
\end{center}
For $F_{22}^3$ the gap is $-8$. This explains the separate
cancellation in \eqref{n4pos:free22-formula}. The calculation enumerates the profiles, their cosets and the groups \(J\), evaluates \eqref{n4pos:Reynolds}, and compares the difference from \eqref{n4pos:connected} and \eqref{n4pos:negative-bound} with \(-1\). The certificate \path{checks/profile_routes.json} records every triple and the terms of its bound.

\subsubsection{Simultaneous balance conditions for the remaining triples}
\label{n4pos:predicates}

For the remaining $165$ triples we exploit the fact that a
negative term and a positive term can be forced by the same
relations among the phases. Keep all constant terms, including
positive contributions from proper block decompositions. For
each product of three source atoms append its balance rows at the two times to the three
background rows \eqref{n4pos:background}. Let $L\subset\mathbb Z^s$
be their integer row lattice, where $s$ is the number of source
phase colours. Write \(x\) for the vector of the \(s\) shifted residues \(x_{i,c}\) and set
\begin{equation}\label{n4pos:predicate}
 I_L(x)=\mathbf1_{\{r\cdot x=0\text{ in }\mathbb Q/\mathbb Z
                              \text{ for all }r\in L\}}.
\end{equation}
The elementary rules are
\begin{equation}\label{n4pos:lattice-rules}
 L_1\subset L_2\ \Longrightarrow\ I_{L_2}\le I_{L_1},
 \qquad I_{L_1}I_{L_2}=I_{L_1+L_2}.
\end{equation}
We take no saturation of the row lattice: the equations $2x=0$
and $x=0$ must remain different.  Column Hermite normal form (HNF) of the
transpose of the row matrix gives a canonical integer basis.  Equal
normal forms therefore represent the same balance condition, including their torsion.

If $L$ contains both difference rows identifying the first and the
preceding-phase coordinates of two declared distinct states in one
source, the atom is impossible and is discarded.  Requiring both
rows is essential.  Otherwise the atom is retained, even when
additional recurrence restrictions might make it unrealizable.  The
inequalities are proved on this larger set, which is enough for all
actual records.  Grouping equal integer lattices gives the exact
constant coefficient as a function of the shifted residues,
\begin{equation}\label{n4pos:grouped}
 F(0)=\sum_L c_L I_L,
 \qquad c_L\in\mathbb Q.
\end{equation}
In $103$ of the $165$ profile triples every grouped coefficient is already
nonnegative.  The remaining triples require the following two elementary
certificate rules.

\begin{lemma}[Implication covers]
\label{n4pos:cover}
Suppose a positive term has coefficient $a>0$ and lattice $L_p$.
Let $\mathcal N$ be a family of negative terms, of absolute weights
$w_n$, such that $L_p\subset L_n$ for all $n\in\mathcal N$.
Make a graph on $\mathcal N$ with an edge whenever the sum of the
two negative lattices has not been shown to force a forbidden
ordered-state equality.  If the weight of every clique is at most
$b\le a$, then
\[
 b I_{L_p}-\sum_{n\in\mathcal N}w_n I_{L_n}\ge0.
\]
One may remove those negative terms and consume only $b$ of the
positive coefficient.
\end{lemma}
\begin{proof}
At a legal source record the true negative predicates form a clique:
no pair whose joint rows force a forbidden state equality can hold.
If one is true, all its rows annihilate $x$, and $L_p\subset L_n$
forces $I_{L_p}=1$.  Their total weight is at most $b$.  If none
is true, the asserted inequality is immediate.  Keeping an edge for
an actually impossible pair only weakens the estimate.
\end{proof}

The cover calculation lists all maximal compatibility cliques for
each removed family, checks the lattice inclusions with integer
membership, and compares their exact rational weights.  It subtracts
the consumed $b$ from the positive term and leaves $a-b$ available.  These
explicit inequalities settle $54$ additional profile triples.

\begin{lemma}[Joint negative predicates]
\label{n4pos:joint}
For a residual sum of the form \eqref{n4pos:grouped}, enumerate every
subset $D$ of every maximal compatibility clique of its remaining
negative predicates, including the empty subset.  Let $L_D$ be the
sum of their lattices and the background lattice.  Discard a subset
if $L_D$ forces a forbidden ordered-state equality or forces a
negative predicate outside $D$.  For every other subset, suppose
\begin{equation}\label{n4pos:joint-bound}
 \sum_{p:\,L_p\subset L_D}c_p
       -\sum_{n\in D}|c_n|\ge0,
\end{equation}
where the first sum is over the remaining positive terms.
Then the residual constant is nonnegative on every legal source record.
\end{lemma}
\begin{proof}
Take the exact set $D$ of true remaining negative predicates at that
record.  It is a clique, so it occurs in the enumeration.  It cannot
be discarded: its rows hold at a legal record, and a forced additional
negative predicate would contradict its definition as the exact set.
Every positive term counted in \eqref{n4pos:joint-bound} is forced
true by \eqref{n4pos:lattice-rules}.  Dropping all other positive
terms proves the claim.  The method does not need to decide whether
every nondiscarded abstract subset is realizable.
\end{proof}

Eight profile triples remain after the implication covers.  Exhausting the
subsets in Lemma~\ref{n4pos:joint} gives the following exact result.
The middle column counts the subsets \(D\) surviving both exclusions; the
last column is the minimum of \eqref{n4pos:joint-bound}.
\begin{center}
\begin{tabular}{lrr}
\toprule
Profile triple & Subsets & Minimum\\
\midrule
$\mathrm{Fix}_4(22),F_{22},F_{22}$ &17&1\\
$\mathrm{Fix}_{22}(+,+),R_-,R_-$ &7&0\\
$R_+,T_+,R_-$ &11&1\\
$R_+,R_-,F_{22}$ &17&0\\
$T_+,R_-,R_-$ &11&0\\
$T_+,R_-,F_{22}$ &61&1\\
$R_-,R_-,F_{22}$ &17&0\\
$R_-,F_{22},F_{22}$ &161&0\\
\bottomrule
\end{tabular}
\end{center}
This proves nonnegativity of all $165$ constant functions, with the
disjoint counts $103+54+8$.  For these triples
Lemma~\ref{n4pos:positive-degree} proves coefficientwise
nonnegativity of the entire fixed-balance polynomial.

For the finite verification, the profiles in \S\ref{n4pos:profiles} have consecutive copy indices in each phase block, with \(g_i\) carrying each block cyclically to the next. The enumeration runs through all permutations of four positions, the cosets \(uH_i\) and their \(J\)-orbits. Formula~\eqref{n4pos:Reynolds} and the coarse table give the weights and phase counts. After discarding only the stated collisions of ordered pairs, terms with the same unsaturated HNF are combined.

For the lattice membership test, elimination proceeds from the last pivot of the HNF basis to the first. Every coefficient must be integral and the remainder zero. The verification enumerates the maximal cliques and their subsets for the covers and joint sets and checks the inequalities of Lemmas~\ref{n4pos:cover} and~\ref{n4pos:joint} over \(\mathbb Q\), with lattice operations over \(\mathbb Z\). The certificate records each group of terms, the positive weight used and the subsets tested.

\subsubsection{The Fourier product at mass one}
\label{n4pos:mass-one}

The bound \eqref{n4pos:bound} applies for $M\ge2$. At $M=1$ we
can compute the entire Fourier product on the records for that
mass. This is where the distinction between $F(0)$ and the
coefficient of a mass-one triple matters.

\begin{proposition}\label{n4pos:M1}
At $N=4,M=1$, all formal coefficients are nonnegative integers.
The $29$-label neutral product has coefficients between $0$ and $37$;
the full $116$-label product is its arithmetic product with the group
ring of $\mathbb Z/4$.
\end{proposition}

\begin{proof}
Here \(K_w=3-w-w^{-1}\). The neutral groups \(K_w^{-1}Q/Q\) and the centralizers of the sector representatives \(w\) in \(S_4\) have the following orders.
\[
 \begin{array}{c|rrrrr}
 \text{cycle type}&1111&211&22&31&4\\ \hline
 |K_w^{-1}Q/Q|&1&5&25&16&45\\
 |C_{S_4}(w)|&24&4&8&3&4.
 \end{array}
\]
The kernels \(e^{-2\pi i B_w(x,y)}\) on the neutral groups, glued by the ordinary resolved
record characters, give a $29\times29$ matrix $S^0$. Put \(\zeta_{60}=e^{2\pi i/60}\) and write \(A\) for the scaled matrix \(120S^0\), so that
\begin{equation}\label{n4pos:M1matrix}
 S^0=A/120,\qquad A_{ij}\in\mathbb Z[\zeta_{60}],\qquad
 \Phi_{60}(x)=x^{16}+x^{14}-x^{10}-x^8-x^6+x^2+1.
\end{equation}
The vacuum is the zero ordered-state record with sign partition
$1111$, index $4$ in the zero-based ordering of \path{checks/pointed.json}. The vacuum subscript \(0\) in \(S^0_{00}\) or \(A_{0\alpha}\) therefore refers to index $4$. All partitions here label ordinary Specht modules, without a generic-degree transpose.
As a direct normalization check, the sector vacuum sums give
\begin{equation}\label{n4pos:M1vacuum}
 S^0_{00}=\frac1{24}+\frac1{4\sqrt5}+\frac1{40}
                 +\frac1{12}+\frac1{12\sqrt5}
           =\frac{18+8\sqrt5}{120}.
\end{equation}
The two sign factors in a sector's vacuum-vacuum term square to one.

The finite input is generated by enumerating the five displayed
groups, their sum-zero lifts, Fourier exponents and symmetric-group
record characters.  All entries are polynomials modulo $\Phi_{60}$.
The Fourier products in \path{checks/verify_fourier_29.py} use arbitrary-precision
integer arithmetic. The twist exponents in \path{checks/pointed.json} are rational.  Thus neither
a floating Fourier matrix nor an inferred category enters this input.
The following exact identities are checked in that same field:
\[
 A=A^{\mathsf t},\qquad A\overline A^{\mathsf t}=120^2I.
\]
Conjugation means $\zeta_{60}\mapsto\zeta_{60}^{-1}$ followed by
polynomial reduction.  Invert each $A_{0\alpha}$ in the rational
cyclotomic field and set $R_{i\alpha}=A_{i\alpha}/A_{0\alpha}$.
With \(\alpha\) running over array positions, the Verlinde formula is
\begin{equation}\label{n4pos:M1Verlinde}
 N^0_{ij}{}^k=\frac1{120^2}\sum_{\alpha=0}^{28}
       R_{i\alpha}A_{j\alpha}\overline{A_{k\alpha}}.
\end{equation}
For all $29^3=24389$ entries, the nonconstant cyclotomic coordinates
of the numerator vanish and the constant coordinate is divisible by
$120^2$.  The resulting complete integer array has $4314$ zeros,
$20075$ positive entries, minimum $0$ and maximum $37$.  Vacuum
multiplication is the identity, and the zero-output column agrees
with the independently computed permutation $(S^0)^2$.  The array
and its exact field arithmetic are preserved; no integer is selected
from a residue using a presumed nonnegative bound.

For completeness, the passage to all four classes in \(P/Q\) is purely
arithmetic.  Let $\omega_a$, $a\in\mathbb Z/4$, be the standard
weight representatives, with $\omega_0=0$, and put $v_a=\rho+\omega_a$.
Since $K_w$ acts as the identity on $P/Q$ at mass one,
\begin{equation}\label{n4pos:M1cosets}
 K_w^{-1}P/Q=\coprod_{a\in\mathbb Z/4}
                    \bigl(v_a+K_w^{-1}Q/Q\bigr).
\end{equation}
All coordinates of $v_a$ have the same fractional part.  Its
translation therefore preserves primitive periods, record stabilizers
and canonical copy returns, and carries the same Specht partitions.
The raw charge is $\rho+\omega_a+Q$, so the recentered vacuum charge
is $a=0$.

For $x,y\in K_w^{-1}Q/Q$, the mixed pairings with $v_a,v_b$ are
integral.  Also
$(v_a,K_wv_b)\equiv(v_a,v_b)\pmod{\mathbb Z}$, because
$(2-w-w^{-1})v_b\in Q$.  The group order grows by four, giving a
Fourier factor $1/2$.  Thus the full resolved matrix factors directly
as follows, with \(i,j\) indexing neutral labels and \(i^{ab}\) denoting the power of the imaginary unit,
\begin{equation}\label{n4pos:M1factor}
 S_{(a,i),(b,j)}=P_{ab}S^0_{ij},\qquad
 P_{ab}=\frac12e^{-2\pi i(v_a,v_b)}
       =\frac12(-1)^{a+b}i^{ab}.
\end{equation}
The last equality uses $\rho^2=5$,
$(\rho,\omega_a)=a(4-a)/2$ and
$(\omega_a,\omega_b)\equiv-ab/4\pmod{\mathbb Z}$.
The pivotal signs remain in this calculation.  Their pointed Verlinde
sum is nevertheless
\[
 \sum_{d=0}^3\frac{P_{ad}P_{bd}\overline{P_{cd}}}{P_{0d}}
  =\frac{(-1)^{a+b+c}}4\sum_{d=0}^3i^{(a+b-c)d}
  =\mathbf1_{\{c=a+b\pmod4\}},
\]
since the sign is positive on its support.  Combining this with
\eqref{n4pos:M1Verlinde} gives
\begin{equation}\label{n4pos:M1full}
 N_{(a,i),(b,j)}{}^{(c,k)}
      =\mathbf1_{\{c=a+b\pmod4\}}N^0_{ij}{}^k.
\end{equation}
This specifies all $116^3$ coefficients and proves the proposition.
\end{proof}

\subsubsection{Completion of the proof and verification}
\label{n4pos:completion}

The calculation at $M=1$ is independently reproducible from
\path{checks/verify_fourier_29.py}. Its output \path{checks/neutral_29.json}
includes the scaled matrix, the list of labels, the position of
the vacuum (index $7$) and all $29^3$ coefficients. The file \path{checks/pointed.json} gives the permutation from
the principal-record ordering (vacuum at index $4$) to this ordering.
The array \path{checks/fusion_116.bin.gz} uses index $29a+j$
for the charge $a$ and neutral label $j$.
For the general calculation, \path{checks/verify_kernel.py} computes
the connected kernels over $\Q(t)$ through degree four.
The programs \path{checks/verify_profiles.py} and
\path{checks/verify_cycles.py} give the $2{,}300$ profile cases
and the character tables for the long cycles.
The integer calculation in \path{checks/verify_predicates.py}
gives the $103+54+8$ cases and the eight minima above.
A second computation in \path{checks/verify_lattice_audit.py}
uses one representative per double coset and integer row operations.
It gives the same grouped sums. For the $62=54+8$ grouped sums with negative coefficients it checks
all $2{,}193$ closed sets of negative predicates directly, before
any implication covers. The terms forced by each such set have
nonnegative sum.

\begin{proof}[Proof of Theorem~\ref{n4pos:main}]
Charge-incompatible triples give zero. For $M=1$ the result is
Proposition~\ref{n4pos:M1}. For $M\ge2$ we use the partition
\eqref{n4pos:initial-routing}. Theorem~\ref{cont:c20:thm:fixed-positive}
settles the $680$ triples of fixed-state profiles.
Propositions~\ref{n4pos:free3} and~\ref{n4pos:free4} settle the
$529$ triples with a three-cycle or four-cycle.

Of the remaining $1091$ triples, $111$ contain a formal simple
current, $814$ satisfy the uniform bound, and one is the triple
$F_{22}^3$ of \eqref{n4pos:free22-formula}.
Section~\ref{n4pos:predicates} treats the last $165$ by simultaneous
balance. Each argument keeps the original Specht factors, charges
and state coordinates. Together with
Theorem~\ref{cont:c14:thm:integral} this proves the assertion.
\end{proof}

\paragraph*{Verification files.}

The following paths are relative to \path{verification/} in the
supplement. The programs are reconstructions from the formulas in
this section. The command \texttt{python3 reproduce.py} at the top
level regenerates the tables in a new directory.
\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.66\linewidth}}
\toprule
Calculation & Exact checker and output\\
\midrule
Source profiles and lower bounds &
\path{CHECKS/stream_B/N4_profile_domination.py}
and \path{N4_profile_domination.json} in the same directory.\\
Complete constant atoms and HNF &
\path{CHECKS/stream_B/N4_balance_lattice_grouping.py}
(argument \texttt{--all-residual}); output
\path{N4_balance_lattice_residuals.json}.\\
Implication and joint covers &
\path{CHECKS/stream_B/N4_balance_lattice_cover.py}
and \path{N4_balance_lattice_joint.py}, with their matching
\texttt{.json} outputs.\\
Predicate replay &
\path{CHECKS/verify_N4_predicate_certificates_independent.py};
report \path{AUDITS/N4_predicate_certificates_independent.json}.\\
Source interface replay &
\path{AUDITS/stream_C/audit_N4_balance_lattice_interfaces.py};
report \path{N4_balance_lattice_interfaces_audit.json}
in the same directory.\\
Complete mass-one Fourier product &
\path{CHECKS/stream_C/verify_N4_M1_all_formal_fusion.py};
output \path{N4_M1_all_formal_fusion_exact.json}.\\
\bottomrule
\end{tabular}
\end{center}
The generators use the finite formulas of
\S\ref{n4pos:finite-source-formula}. For each of the $1{,}091$
involutive triples the replay recomputes its case using the same profile definitions.
For the $165$ residual profile triples it tests $F(0)$ and the lower bound $F(0)+C(1)-C(0)$ for $F(1)$, omitting the nonnegative linear contribution of type $31$ in the latter.
The two evaluations use the same covers. Together they give
$330$ checks of the grouped predicates, $166$ cover steps and
$604$ admissible subsets across both evaluations. For lattice membership the program
solves for rational coordinates on the pivot columns and tests
integrality and equality on all columns. In particular the check
does not replace a row lattice by its saturation.

The output hashes and the interpretation of the records appear in
\path{AUDITS/stream_B/N4_all_source_certificate_manifest.json}
and \path{AUDITS/stream_B/N4_all_source_certificate_schema.md}.

The long-cycle checkers are
\path{CHECKS/stream_A/total_trace_filtration/verify_four_cycle_resolved_threshold.py},
\path{verify_three_cycle_resolved_threshold.py} and
\path{verify_four_slot_free_threshold.py} in that directory.
The connected-kernel calculation is also reported by
\path{AUDITS/stream_C/audit_four_slot_threshold_kernel.py}.
The mass-one input, including its arbitrary-precision Fourier replay
and pointed separation, is indexed by
\path{AUDITS/stream_C/N4_M1_formal_positivity_manifest.json}.
These four-slot positivity checks use exact arithmetic.

\paragraph*{The general case.}
Theorems~\ref{arith:three-slot} and~\ref{n4pos:main} give two
ways of seeing positivity directly in the finite data. In three
slots the stabilizer corrections compensate for the signs of
the convolutions. In four slots it is the shared balance
conditions that relate contributions of different block types.
In arbitrary rank Theorem~\ref{cont:c20:thm:fixed-positive} proves positivity directly for fixed states. For general twisted sources the problem of proving nonnegativity from the finite trace formula alone remains open.
For the vertex algebras $V_{N,k}$ the identification of the
simple modules in Section~\ref{main:A5} already gives nonnegativity in every rank. The decomposition in Section~\ref{main:A6} identifies the lattice algebra $A$ as an object of $\Rep(V_{N,k})$. Part~II studies the tensor category of right $A$-modules. Part~III studies its centre, extensions and boundary conditions, and the associated modular invariants.
\clearpage
\phantomsection
\end{document}